\documentclass[10pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[width=158mm,height=238mm,hcentering,headheight=15pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage{mathtools,amssymb,amsthm,mathpazo,mathrsfs,booktabs,microtype}
\usepackage[shortlabels]{enumitem}
\usepackage{tikz,fancyhdr,titlesec,needspace,xurl}
\usepackage[titles]{tocloft}
\definecolor{link}{HTML}{12645F}
\definecolor{ink}{HTML}{162F40}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,
  pdftitle={Local integrality and Brauer theory for modular categories},
  pdfauthor={},pdfsubject={Geometric blocks, formal codegrees and relative defect groups},
  pdfdisplaydoctitle=true,hypertexnames=false]{hyperref}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.6em}{}
\titleformat{\subsection}[runin]{\bfseries}{\thesubsection.}{.45em}{}[.]
\titlespacing*{\section}{0pt}{2.6ex plus 1ex minus .3ex}{1.15ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .5ex minus .2ex}{.5em}
\newcommand{\paperpart}[2]{\clearpage\refstepcounter{part}%
  \addcontentsline{toc}{part}{\protect\numberline{\thepart}#1}%
  \noindent{\large\color{link}\textsc{Part \thepart}}\par
  \vspace{4pt}\noindent{\LARGE\bfseries\color{ink}#1}\par
  \vspace{5pt}\hrule height .5pt\relax\vspace{9pt}%
  \noindent #2\par}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt,leftmargin=2em}
\allowdisplaybreaks[1]
\newcommand{\ppr}{p^{\prime}}
\newcommand{\cZ}{\mathcal Z}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Alt}{Alt}

\DeclareMathOperator{\Syl}{Syl}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{conj}[thm]{Conjecture}
\newtheorem*{thma}{Theorem A}
\newtheorem*{thmb}{Theorem B}
\newtheorem*{thmc}{Theorem C}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{counter}[thm]{Counterexample}
\newtheorem{question}[thm]{Question}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\M}{\mathcal M}
\newcommand{\D}{\mathcal D}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}

\newcommand{\V}{\mathcal V}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\p}{\mathfrak p}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\one}{\mathbf 1}

\newcommand{\ee}{\mathbf e}

\newcommand{\I}{\mathrm i}
\renewcommand{\Vec}{\operatorname{Vec}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\mi}[4]{\left(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\right)}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\IBr}{IBr}
\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Inv}{Inv}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\br}{br}
\DeclareMathOperator{\CF}{CF}
\DeclareMathOperator{\Blocks}{Bl}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\id}{id}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\supprepo}{sebastienpalcoux/grothendieck-ring-classification}
\newcommand{\supprev}{59a6ccc7540607e4a13291efadc0bdbf21cf1ea9}
\newcommand{\suppdir}{manuscripts/revised/local-integrality-brauer}
\newcommand{\suppbase}{https://github.com/\supprepo/blob/\supprev/\suppdir}
\newcommand{\suppguide}[1]{\href{\suppbase/README.md\#computational-supplement}{#1}}
\newcommand{\suppfile}[2]{\href{\suppbase/computations/#1}{#2}}
\newcommand{\suppdata}[2]{\href{https://raw.githubusercontent.com/\supprepo/\supprev/\suppdir/computations/#1}{#2}}
\newcommand{\Bpdf}[2]{\href{https://arxiv.org/pdf/1405.5903\#page=#1}{#2}}
\newcommand{\mref}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\hgrp}[1]{{}^{#1}\!}

\theoremstyle{plain}
\newtheorem*{thmd}{Theorem D}
\newtheorem*{thme}{Theorem E}
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink}Local integrality and Brauer theory\\[3pt]
    for modular categories\par}
  \vspace{7pt}
  {\small\itshape Suggested by Dmitri Nikshych and prompted by Sebastien Palcoux to GPT-6.3 Astra. Human verification is pending.\par}
  \vspace{4pt}
  {\small 27 December 2026\par}

\end{center}
\smallskip
\begingroup
\normalsize
\noindent\textsc{Abstract.}
For a complex modular category, the geometric $p$-blocks of the
fusion ring are the connected components of the support of
the $p$-part of the modular $S$-matrix. We prove this by local
integrality and recover the completed block orders. We use
formal codegrees to define defects and heights, bound a weighted
sum of heights and classify positive defects below one half.
The local action detects Frobenius powers and fixes decomposition
columns under induction to the center. At two this gives a
criterion for sphericality. For spherical fusion categories of rank
at least five with irrational Frobenius--Perron dimension and
a one-dimensional character of codegree three, ramification of
three in the dimension field leaves exactly three dimension lists,
in ranks five, six and nine.
A Tannakian subcategory with trivial twist gives relative defect
groups and a normalizer correspondence preserving minimum heights
at each sector and twist. For twisted group doubles we compute these
minima, recover Brauer contributions for all subsections and
characterize vanishing of all heights by an alternating form on
an abelian defect group. A height-zero count refined by sector
and twist is equivalent prime by prime to the Alperin--McKay conjecture.

\par\medskip
\noindent\textit{2020 Mathematics Subject Classification.} 18M20, 16T05, 20C20.\par
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Let $G$ be a finite group and $p$ a prime. The inner product of ordinary
characters restricted to the $p$-regular elements of $G$ is
\begin{equation}\label{eq:start}
  (\psi,\chi)_{\ppr}=\frac{1}{|G|}
       \sum_{x\in G_{\ppr}}\overline{\psi(x)}\,\chi(x).
\end{equation}
In Brauer theory this form records the contribution of the identity
subsection. Dmitri Nikshych observed that it also occurs in the modular
representation of the Drinfeld double of $G$. Separate the action of
$\mathrm{SL}_2(\Z)$ into its commuting prime-power factors and apply the
matrix $\mathsf s=\mi{0}{-1}{1}{0}$ only at $p$. In the resulting matrix
$s_p$, the entry in row $(1,\psi)$ and column $(1,\chi)$ is precisely
\eqref{eq:start}. The factor $1/|G|$ is important here.

What does the rest of $s_p$ measure? Which features of Brauer theory
make sense when the modular category does not come with a finite group?
We first study the information carried by the matrix alone. We then
specify a Tannakian subcategory and explain how it gives rise to defect
groups and a normalizer correspondence. Returning to the double, we
identify the contributions of all subsections, including the effect of
a $3$-cocycle.

\subsection{The local theorem}
Let $\M$ be a modular fusion category over $\C$, with normalized matrix
$S$ and twist matrix $T$ of order $N$. The columns of $S$ index the
characters of the fusion ring $R=K_0(\M)$. Reducing their values at a
place above $p$ partitions the simple labels into \emph{geometric
$p$-blocks}. All reduction takes place in the character values and the
fusion order. The category stays over $\C$.

\begin{thma}[Local integrality and the block graph]
For every multiple $b$ of the $p$-part of $N$, the matrix $ST^bS^{-1}$
is integral at every place above $p$. Equivalently, the prime-to-$p$
part of the twist is constant on each geometric $p$-block.
The blocks are precisely the connected components of the graph on
simple labels with an edge $ij$ whenever $(s_p)_{ij}\ne0$.
\end{thma}

Section~\ref{sec:local} gives a proof from the indicator and
congruence theorems. The key steps are a reduction identity for rotations
and the observation that an orthogonal projection whose entries are
algebraic integers, and whose conjugates remain orthogonal projections,
must be diagonal. No restriction on the rank or unitarity hypothesis
on the category is needed.

\subsection{Defects and heights}
Write $v(p)=1$ and let $f_i=S_{0i}^{-2}$ be the formal codegree at $i$,
with $0$ the tensor unit. For a block $B$ put
\[
 \delta_i=\tfrac12v(f_i),\qquad
 d_B=\max_{i\in B}\delta_i,\qquad h_i=d_B-\delta_i,\qquad
 B^0=\{i\in B:h_i=0\}.
\]
We call these three numbers the label defect, the block defect and the
height. In the double of $G$ one has
$\delta_{(1,\chi)}=v_p(|G|/\chi(1))$, which explains the factor $1/2$.

Consider an Ising category at $2$. Its simples $1,\psi,\sigma$ satisfy
$\psi^2=1$, $\psi\sigma=\sigma$ and $\sigma^2=1+\psi$, with
\[
     S=\frac12
       \begin{pmatrix}1&1&\sqrt2\\1&1&-\sqrt2\\
                       \sqrt2&-\sqrt2&0\end{pmatrix}.
\]
The twist order is a power of two, so $s_2$ agrees with $S$ up to
a scalar root of unity. The three eigenvalues of multiplication by
$\sigma$ are $\sqrt2,-\sqrt2,0$. They reduce to zero, and the three
labels form a single block with residue algebra $k[x]/(x^3)$.
The negative valuations in the first row give defects $1,1,1/2$.
The two height-zero rows have full support. The last row vanishes
only in the column of positive height.

\begin{thmb}[The local order and the height bound]
For $i,j\in B$ one has
\[
 v((s_p)_{ij})\ge-\delta_i,\qquad
 v((s_p)_{ij})=-\delta_i\quad\Longleftrightarrow\quad j\in B^0 .
\]
For $a\in B^0$, the functions $k\mapsto (s_p)_{ik}/(s_p)_{ak}$,
$i\in B$, form a basis of the completed block order $R_B$ over a
splitting valuation ring $\Ocal$. Their structure constants belong
to $\Z_{(p)}$. Moreover
\[
                   |B|\le\sum_{i\in B}p^{2h_i}\le p^{2d_B}.
\]
The outer terms agree exactly when $R_B$ is isomorphic as an
$\Ocal$-algebra to the group algebra of a finite abelian $p$-group.
\end{thmb}

The two inequalities distinguish different phenomena. For Ising the
weighted sum is $1+1+2=4$, while the rank is three. For Fibonacci at
$5$ both labels have defect $1/4$ and height zero, giving
$2<\sqrt5$ for the second inequality. In particular $p^{d_B}$ need
not be an integer. Sections~\ref{sec:order} and~\ref{sec:sym} prove
Theorem~B and recover an intrinsic finite abelian $p$-group $\Gamma_B$
from the torsion units of the order modulo scalars.

There is also a way to locate the largest defect at a given twist.
For every $p$-part $u$ that occurs among the twists, some simple
in the principal block has twist exactly $u$ and its dimension has
the least valuation among all simples with this twist component.
Every block has a height-zero label of twist order prime to $p$.
Both statements follow from the character test in
Theorem~\ref{thm:slices}.

\subsection{The reduced algebra}
Let $p^a$ be the local level of a linear lift, $\rho_p$ its local action,
$H_X$ the diagonal of character values of $X$, and $k$ the residue field.
Let $\mathrm{Fr}$ denote the Frobenius endomorphism of $k\otimes R$.

\begin{thmc}[Frobenius kernels]
For $g\in\SL_2(\Z/p^a)$ the map
$\mathcal A_g(X)=\rho_p(g)H_X\rho_p(g)^{-1}$ is integral at $p$.
On the whole ring and on each block separately,
\[
 \ker\overline{\mathcal A}_g=\ker\mathrm{Fr}^{\,j},
 \qquad j=\min\{v_p(g_{21}),a\}.
\]
\end{thmc}

The rotation identity used in Theorem~A yields this statement for
all $g$ (\mref{sec:frob}). Corollary~\ref{cor:torsfrob} gives the lower bounds
$\dim_k\mathrm{Fr}^{\,j}(\bar R_B)\ge|\Gamma_B^{p^j}|$
for the reduction $\bar R_B$ of the block order. For a spherical
category with possibly noncommutative fusion ring the corresponding
test involves induction to its center (Theorem~\ref{thm:sphfr}).
The columns of the decomposition matrix are fixed by the local
action. Applying this fact at two to a sphericalization gives
matching identities for the two quotient orders. In particular,
a fusion category whose Frobenius--Perron dimension has odd
absolute norm admits a spherical structure
(Corollary~\ref{cor:dec-odd}). If all signed codegrees outside
the spherical dimension orbit are rational, a field of degree
at most three for the Frobenius--Perron dimension suffices for
a pseudo-unitary conjugate (Proposition~\ref{prop:shortdescent}).
The comparison also restricts small formal codegrees. In rank
at least five, a scalar character of codegree three forces an
irrational Frobenius--Perron dimension to be quadratic, with
three split or ramified in its field. This holds without
commutativity (Theorem~\ref{thm:scalarthree}). If three
ramifies and the category admits a spherical structure,
the only possible ranks are $5,6,9$. Each occurs with one
dimension list, and a modular structure exists precisely in
ranks six and nine (Theorem~\ref{thm:ramrank}).
The Fourier estimates in Theorem~\ref{thm:fourierrot} and
Corollary~\ref{cor:splitfourier} bound the two sectors of
a sphericalization simultaneously. They use the contribution
of every simple module, including those of degree greater
than one. The constant coefficient gives a rank-dependent
bound on the second indicator sum \eqref{eq:rankvariance}.
In particular, in ranks two and three this bounds the
Frobenius--Perron dimension after descent.

A single label with
$0<\delta_i<1/2$ determines the entire local representation of its block
once its eigenvalue in the lifted matrix $t_p$ is specified. Such labels cannot occur in the
center of a spherical fusion category. In a center the first
possible positive defect is at least one at $2$.
At an odd prime a single label of defect $1/2$ forces the whole
block to have that defect and precisely two inertia orbits.
The local matrix is either a Fourier matrix or a cosine matrix
with a two-dimensional corner (Theorems~\ref{thm:half}
and~\ref{thm:halfodd}). In a spherical center the second
case gives a common restriction formula for all the labels
of nontrivial local twist in the block of an induction label
(Corollary~\ref{cor:halfinduction}).
Sections~\ref{sec:small}--\ref{sec:sections} relate the resulting sine
matrices to the $\SU(2)$ family and give criteria for a Deligne
factorization from the block partitions at complementary primes.

\subsection{Relative defect groups}
The same modular category can have two realizations as untwisted
group doubles with nonisomorphic defect groups
(Counterexample~\ref{ex:dual}). We therefore specify a symmetric
tensor embedding $\E=\Rep(G)\subseteq\M$ with trivial twist, called
a \emph{marking}. De-equivariantization gives a $G$-graded category
$\F$ with neutral component $\D$. Write
$\M_H=(\bigoplus_{h\in H}\F_h)^H$ for a subgroup $H\le G$.
Thus $\M_G\simeq\M$ and $\M_1=\D$.

\begin{thmd}[Relative correspondence]
Every block $B$ has a relative defect group $P$, unique up to
$G$-conjugacy, with $|P|\le p^{d_B}$. The blocks with relative
defect group $P$ correspond bijectively to those with this group in
$\M_{N_G(P)}$. The correspondence preserves the numerical defect
and, for each pair of a $G$-sector and a twist, the least height
of a label with that pair. Absent pairs have minimum $+\infty$.
If $G$ is a $p$-group, blocks in
$\M_G$ correspond to $G$-orbits of blocks $b$ in $\D$, with
$P=G_b$ and $d_B=d_b+\log_p|G_b|$.
\end{thmd}

The construction in Part~II uses cyclic traces on multiplicity spaces.
If $s$ is the prime-to-$p$ part of a degree in $B$, choose $P$
in $C_G(s)$. Theorem~\ref{thm:leastreduction} reduces all these
minima to a single block for $\langle s\rangle\times P$, even
with the original $G$-orbit of a simple in $\F$ specified.
The difference $d_B-\log_p|P|$ occurs as the defect of a block in
$\M_{\langle s\rangle}$. This restricts its possible positive
values below $1/2$.

\subsection{Doubles and counting}
For the standard marking of a group double the residual defect vanishes.
The untwisted specialization recovers Bonnafé's parametrization
\cite[Theorem~1.2]{Bon}. In the twisted case the $p'$-part of the
cocycle enters through a central extension of a centralizer. Its
$p$-part appears in the individual subsections.

\begin{thme}[Twisted doubles]
In $\cZ(\Vec_G^{\,\omega^{-1}})$ with its standard marking, a block
with defect group $D$ has $d_B=\log_p|D|$. At each prescribed
$p$-part of a twist, the least height agrees with the least height
in the twisted double of $D$ for $\omega|_D$. All labels have
height zero if and only if $D$ is abelian and
$\Alt_\omega|_{D^3}=1$.
For each subsection, the Gram matrix of the associated rectangle of
$s_p$ is its contribution matrix divided by the order of the
subsection's defect group.
\end{thme}

The precise rectangles and normalization are given in
Theorem~\ref{thm:rectangles}. A separate question asks whether the
correspondence for a general marking preserves the \emph{multiplicities}
of sector and twist pairs on height-zero labels.
Theorem~\ref{thm:count} proves that this assertion for all markings
at a given prime is equivalent to the ordinary Alperin--McKay conjecture
at that prime. The earlier theorems do not depend on this conjecture.

\paperpart{Intrinsic local theory}{We work with the modular representation and the integral fusion ring.
The local factor detects the blocks, determines their orders and records
the effect of Frobenius after reduction.}

\section{Local integrality}\label{sec:local}

\subsection{Modular matrices and the fusion order}
Let $\M$ be a complex modular category, $I$ its set of simple
labels and $0$ the tensor unit. We use the convention of
Ng and Schauenburg~\cite{NS}. Write $S$ for the normalized
modular matrix, $S^2=C$ for charge conjugation
and $T=\diag(\theta_i)$ for the twists. Let $N=\ord(T)$.
The normalization has $S_{0i}=d_i/\sqrt{\dim\M}$, where
$d_i$ is the categorical dimension. Choose the positive square
root $\mathscr D=\sqrt{\dim\M}>0$. Here $\dim\M$ denotes the
global dimension for the given ribbon structure. Our $S$ uses the trace
of double braiding with one entry dualized. In particular
\[
  R=K_0(\M),\qquad
  \chi_i(a)=\frac{S_{ia}}{S_{i0}},\qquad
  f_i=\sum_{a\in I}\chi_i(a)\chi_i(a^*)=S_{i0}^{-2}.
\]
We identify $a$ with its class in $R$ and write $X^\vee$ for
the linear extension of $a\mapsto a^*$. The $\chi_i$ are all
the characters of $R$. With columns for inputs, put
$H_X=\diag(\chi_i(X))$ and let $L_X$ denote multiplication
by $X$. Verlinde diagonalization gives
\[
     S L_X=H_X S,\qquad S H_X S^{-1}=L_{X^\vee}.
\]
For calculations with the columns of $S$ we use the equivalent convention
\begin{equation}\label{eq:verlinde}
 \lambda_j(X)=\chi_j(X^\vee),\qquad
 \lambda_j(i)=S_{i^*,j}/S_{0j},\qquad
 L_X=S\diag(\lambda_j(X))S^{-1}.
\end{equation}
The two conventions give the same partition of the labels upon reduction,
since $X\mapsto X^\vee$ is an automorphism of $R$.
The matrices $L_a$ are commuting normal matrices with
$L_{a^*}=L_a^{\mathsf t}$. Hence
$\chi_i(a^*)=\overline{\chi_i(a)}$ and $d_i$ is real.
It follows that $\overline S=SC$ and $S$ is unitary as
a matrix. No unitarity assumption on the category is used.

We take a linear lift $\rho$ with
\[
  \rho\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)=S,
 \qquad
  \rho\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)=t=\kappa T
\]
for a root of unity $\kappa$. Denote these group generators by
$\mathsf s,\mathsf t$. By the congruence and Galois theorems
\cite[Theorems~6.7--6.8]{NS}, \cite[Theorem~II]{DLN},
the projective action has level $N$ and the lift has level
$n=\ord(t)$, with $N\mid n\mid 12N$. Its matrices belong
to $\Q(\zeta_n)$. For a Drinfeld center we use the canonical
lift $t=T$.

Fix a prime $p$. For any positive integer $m$ write $m_p=p^{v_p(m)}$ and
$m_{\ppr}=m/m_p$. Put $p^a=n_p$, the $p$-part of $n$.
The Chinese remainder decomposition of $\SL_2(\Z/n)$ gives
commuting factors. A subscript $p$ indicates the factor at
$p^a$ and $\ppr$ the product of the others. In particular
\[
        S=s_p s_{\ppr},\qquad t=t_p t_{\ppr}.
\]
An absent factor acts as the identity. We use $T_p$ for
the diagonal of $p$-parts of the original twists and
$T_{\ppr}$ for their prime-to-$p$ parts. Thus $t_p$ is a
scalar times $T_p$. Changing the lift only changes the
local matrices by scalar roots of unity, by passing to a
common multiple of the levels.

Here are two consequences of the cited Galois theorem.
For $r$ prime to $n$ and $\sigma_r(\zeta_n)=\zeta_n^r$,
\[
  \sigma_r(\rho(g))=\rho\left(
     \begin{pmatrix}r&0\\0&1\end{pmatrix}
     g\begin{pmatrix}r^{-1}&0\\0&1\end{pmatrix}\right).
\]
Indeed this holds on $\mathsf t$, and on $\mathsf s$
it is the identity
$\sigma_r(S)S^{-1}=\rho(\diag(r,r^{-1}))$.
The latter matrix is a signed permutation.
In particular the matrices of the $p$-factor lie in
$\Q(\zeta_{p^a})$, and the local diagonal subgroup acts
by signed permutations. All complex embeddings preserve
matrix unitarity. Also $s_p$ is symmetric. In fact the
inverse Weyl element is a product of an upper unipotent at
one, a lower unipotent at minus one and the same upper
unipotent. Both unipotents have symmetric matrices, since
the lower one is conjugate by $S$ to a power of $t$ and
$S^2$ commutes with $t$.

Fix a splitting $p$-modular system with complete discrete
valuation ring $\Ocal$, fraction field of characteristic zero
and residue field $k$. Enlarge it when required, always with
finite residue field. We normalize the valuation by $v(p)=1$, with $v(0)=+\infty$,
and write $\p$ for the maximal ideal. By integrality
at $p$ without a specified place we mean integrality at
every place over $p$. Set $R_{\Ocal}=\Ocal\otimes R$ and
$R_k=k\otimes R$. A bar on an element of the order or a character
denotes reduction when the target has characteristic $p$. A bar on
a complex matrix entry denotes complex conjugation.

\begin{defn}\label{def:block}
A \emph{geometric $p$-block} is a fiber of
$j\mapsto\bar\lambda_j\in\Hom_{\rm alg}(R_k,k)$.
Write $\Blocks_p(\M)$ for the resulting partition. Distinct characters
related by Frobenius remain separate.
\end{defn}

Evaluation by the $\lambda_j$ embeds $R_{\Ocal}$ as an order of full
rank in $\Ocal^I$. Every residue character occurs, by lying over for
this integral extension. The primitive idempotents of $R_k$ lift uniquely
to $R_{\Ocal}$ by completeness. In the split fraction algebra write $e_i$
for the idempotent of $\lambda_i$, so the idempotent of $\chi_i$ is
$e_i^\vee$. Put $e_B=\sum_{i\in B}e_i$ and $R_B=e_B R_{\Ocal}$.
This is a local ring with residue field $k$ and rank $|B|$.
Write $\mathbf e_i$ for a coordinate vector and $P_J$ for the
diagonal projector onto a subset $J\subset I$. We have
\begin{equation}\label{eq:test}
 SP_JS^{-1}\text{ integral at }\p
 \quad\Longleftrightarrow\quad \sum_{i\in J}e_i\in R_{\Ocal}
 \quad\Longleftrightarrow\quad J\text{ is a union of blocks}.
\end{equation}
Indeed the matrix on the left represents multiplication by the middle
idempotent by \eqref{eq:verlinde}. Its unit column tests membership
in the order. In particular $L_{e_B}=SP_BS^{-1}$.

\subsection{A reduction identity for rotations}

For $m\ge1$ put
\[
    U_m=ST^m S^{-1},\qquad
    F_m(X)=U_m H_X U_m^{-1}
           =(ST^m)L_X(ST^m)^{-1}.
\]
Write $A^{\circ q}$ for entrywise $q$-th power.

\begin{lem}\label{lem:rotation}
The matrix $F_m(X)$ is integral for $X\in R_{\Ocal}$.
For $q$ a power of $p$ and $l\ge1$ one has
\begin{equation}\label{eq:rot}
            F_{ql}(X)^{\circ q}\equiv F_l(X^q)
                       \pmod{\p}.
\end{equation}
\end{lem}
\begin{proof}
For a simple $a$, the $(i,j)$ entry of $F_m(a)$ is
the generalized indicator $\nu_{m,1}^{(i,j^*)}(a)$
under $\cZ(\M)\simeq\M\boxtimes\M^{\rm rev}$.
Indeed replace the second summation label by its dual in
\cite[Proposition~6.1]{NS} and use
$N_{b,c^*}^{a}=N_{a,c}^b$.
This is the trace of rotation on
$\Hom(i\otimes j^*,a^{\otimes m})$.
Its $m$-th power as an operator is the scalar
$\theta_j/\theta_i$ by \cite[Lemmas~2.5 and~2.7]{NS}.
In particular the trace is integral.
Reduction of the $q$-th power of the trace gives the
trace of the $q$-th power. The latter, at $m=ql$, is
\[
       \nu^{(i,j^*)}_{ql,q}(a)
          =\nu^{(i,j^*)}_{l,1}(a^{\otimes q})
\]
by \cite[Proposition~2.8(ii)]{NS}.
The indicator on the right is additive by the same
matrix formula. For $X=\sum x_a a$ the coefficients on
the left after powering become $x_a^q$ modulo $\p$.
Since $R$ is commutative, $\sum x_a^q a^q$ reduces to
$X^q$. This proves \eqref{eq:rot}.
\end{proof}

\subsection{Removing the complementary factor}

\begin{thm}[Local integrality]
\label{thm:integral}
If $N_p\mid b$, the matrix $ST^bS^{-1}$ is integral at $p$.
Every element of the prime-to-$p$ factor acts by an
invertible matrix over $\Ocal$. Equivalently, the prime-to-$p$
part of the twist is constant on every geometric $p$-block.
\end{thm}
\begin{proof}
Put $A=ST^bS^{-1}$. This is a multiplication matrix by
Verlinde diagonalization. Suppose it has a denominator.
For a uniformizer $\pi$ take the least $d>0$ for which
$\pi^d A$ is integral. Its unit column gives
$X\in R_{\Ocal}$ with $L_X=\pi^d A$. All eigenvalues
reduce to zero, so the reduction of $X$ is nilpotent.

Choose $b'$ divisible by $n_p$ and congruent to $b$ modulo
$N_{\ppr}$, so $T^{b'}=T^b$. Take $m=p^j$ sufficiently large
with $m\equiv1\bmod n_{\ppr}$. This is possible as $p$ is
invertible modulo $n_{\ppr}$. By Lemma~\ref{lem:rotation},
$F_m(X)$ reduces to zero. On the other hand in $\SL_2(\Z/n)$
we have, with $U=\mathsf s\mathsf t^{b'}\mathsf s^{-1}$,
\[
            (\mathsf s\mathsf t^m) U (\mathsf s\mathsf t^m)^{-1}
                  =\mathsf t^{-m} U \mathsf t^m .
\]
On the $p$-part $U$ is the identity. On the complement use
$\mathsf s\mathsf t=\mathsf t^{-1}\mi1011$
and commutativity of lower unipotents. Since $\rho(U)=\kappa^{b'}A$,
applying the linear lift gives $F_m(X)=T^{-m}L_X T^m$.
The right side has a unit entry by minimality of $d$, a contradiction.

Upper and lower unipotents generate the complementary
factor. Their matrices are, up to scalar roots of unity,
the powers of $T$ and their $S$-conjugates with parameters
zero on the $p$-part of $n$. This gives the second assertion,
including inverses. Choose $b$ congruent to zero on $N_p$
and one on $N_{\ppr}$. Then $A$ is multiplication by an
integral element with character values $\theta_{i,\ppr}$
(the twist is invariant under duality).
Equal reductions of these roots of unity imply equality.
Conversely, constancy gives the first assertion by
\eqref{eq:test}.
\end{proof}

\begin{cor}[Block graph]
\label{cor:graph}
The geometric $p$-blocks are precisely the connected
components of the support graph of $s_p$ on $I$.
Their coordinate projections commute with the entire
$p$-local action. In particular the partition of the given
labels is independent of the choice of place above $p$.
\end{cor}
\begin{proof}
We give a proof using integral orthogonal projections.
For a block $B$, the matrix $S P_B S^{-1}$ is integral
at the chosen place by \eqref{eq:test}. Hence
\[
      Q=s_p P_B s_p^{-1}
        =s_{\ppr}^{-1}(S P_B S^{-1})s_{\ppr}
\]
is integral there. It belongs to $\Q(\zeta_{p^a})$,
which has a unique place at $p$. At any other rational
prime the matrices $s_p^{\pm1}$ are integral by
Theorem~\ref{thm:integral}. Thus $Q$ has algebraic integer
entries. Every complex conjugate matrix is an orthogonal
projection. Each diagonal entry therefore has all conjugates
in $[0,1]$, so is zero or one by taking its norm.
The equality $\sum_j|Q_{ij}|^2=Q_{ii}$ makes $Q$ diagonal.

Consequently $P_B$ commutes with $s_p^{-1}t_p s_p$
as well as $t_p$. These generate the local action.
Conversely, if $P_J$ commutes with $s_p$, then
$S P_J S^{-1}=s_{\ppr}P_J s_{\ppr}^{-1}$ is integral.
Its unit column and \eqref{eq:test} show that
$J$ is a union of blocks. The subsets with commuting
projection are exactly the unions of connected components.
\end{proof}

\begin{rem}\label{rem:fieldtest}
One can compute the partition without a splitting field for
the characters. For a subset $J$ the condition $[P_J,s_p]=0$
is equivalent to
\[
             [P_J,S^{-1}T_p S]=0.
\]
Indeed $P_J$ commutes with $t_p$, and $S^{-1}T_p S$ differs
from $s_p^{-1}t_p s_p$ only by a scalar. The two unipotents
generate the local group. This also gives the block projectors
from the lower unipotent alone.
\end{rem}

\subsection{A normalization compatible with restriction}
In comparing two categories we will use representatives depending only
on $S,T$. Choose $e\equiv1\bmod N_p$, $e\equiv0\bmod N_{p'}$, and set
\begin{equation}\label{eq:word}
 W(c)=T^{-c}(ST^{-c}S^{-1})T^{-c},\qquad
 W=W(e)=(w_{ij}),\qquad V=W(1-e).
\end{equation}
These operators are independent of the representative $e$.
Since $N\mid n$, we can choose $e$ to satisfy the same congruences
modulo $n_p$ and $n_{p'}$. The word
$\mathsf t^{-1}\mathsf s\mathsf t^{-1}\mathsf s^{-1}\mathsf t^{-1}$
equals $\mathsf s$. Substituting $t=\kappa T$ into this word on
each factor gives
\begin{equation}\label{eq:crt}
 W=\kappa^{3e}s_p,\qquad V=\kappa^{3(1-e)}s_{p'},\qquad
 WV=VW=\xi S,\qquad \xi=\kappa^3 .
\end{equation}
Here $\kappa$ has order dividing $n$, since it is the vacuum entry of
$t$. Thus $W$ and $s_p$ have identical support, valuations and ratios of
entries. They coincide for the canonical lift of a center.

\begin{lem}[Local field and Galois action]\label{lem:field}
The matrices $V^{\pm1}$ are integral at $p$ and $W^{\pm1}$ are integral
away from $p$. All conjugates are unitary. The entries of $W$ lie in
$\Q(\zeta_{p^a})$. Every Galois automorphism acts on $W$ by a signed
permutation of its columns times a common root of unity. The permutation
preserves each block.
\end{lem}
\begin{proof}
Apply Theorem~\ref{thm:integral} at the indicated primes and use
\eqref{eq:crt}. Since the entries are cyclotomic, unitarity is preserved
by Galois conjugation. To calculate the Galois action on $W$, extend
an automorphism at $p$ to act trivially away from $p$. The formula for
$\sigma_r$ above gives $\sigma_r(s_p)=D_r s_p$, where $D_r$ is the
signed permutation representing the local diagonal
$\diag(r,r^{-1})$. By transposition this is $s_pD_r^{-1}$. Only a
common phase is introduced by the scalar in \eqref{eq:crt}.
The local action preserves each block by Corollary~\ref{cor:graph}.
\end{proof}

\section{Defects, heights and a basis of each block}\label{sec:order}

\subsection{The size of a denominator}
The formal codegree is the reciprocal of the weight of a character in
the trace functional extracting the coefficient of the unit.
Since $S_{0j}^2=1/f_j$, half the valuation of $f_j$ measures the
denominator of the normalizing entry of column $j$.

\begin{defn}\label{def:height}
For $j\in B$ define the \emph{label defect}, \emph{block defect} and
\emph{height} by
\[
 \delta_j=\tfrac12 v(f_j)=-v(S_{0j}),\qquad
 d_B=\max_{i\in B}\delta_i,\qquad h_j=d_B-\delta_j .
\]
Write $B^0=\{i\in B:h_i=0\}$. We refer to these as the height-zero labels.
\end{defn}

With $e_i$ indexed as in \eqref{eq:test}, orthogonality gives
\begin{equation}\label{eq:ei}
        f_i e_i=\sum_{a\in I}\lambda_i(a^*)a,\qquad
        f_i e_i^\vee=\sum_{a\in I}\chi_i(a^*)a.
\end{equation}
The defects are nonnegative rationals. Formal codegrees are algebraic
integers and $d$-numbers \cite[Thm.~1.2]{Ostrik}, so each $\delta_j$ is
independent of the place above $p$. In particular the principal block, which contains the unit, has
$d_B=\tfrac12v(\dim\M)$ and $h_i=v(d_i)$ because the $d_i$ are
algebraic integers. If all $d_i$ are integers and $\dim\M$ is a square in $\Z$,
the defects and heights are integers.

\begin{thm}[Height zero and the local order]\label{thm:lead}
For each block $B$, the rows
\[
                 y_i=\left(\frac{w_{ij}}{S_{0j}}\right)_{j\in B},
                         \qquad i\in B,
\]
form an $\Ocal$-basis of $R_B$ in evaluation coordinates. A basis
element $y_i$ is a unit exactly when $i\in B^0$. For $i,j\in B$,
\begin{equation}\label{eq:valuation}
 v(w_{ij})\ \ge\ -\min(\delta_i,\delta_j),
 \qquad\text{with equality exactly if }i\in B^0\text{ or }j\in B^0.
\end{equation}
Thus a height-zero row has support exactly $B$, the graph of each block
has diameter at most two, and $\delta_j=-\min_i v(w_{ij})$.
Equivalently, $v(w_{ij})\ge-\delta_i$ with equality exactly when
$j\in B^0$. For $v(\eta)=d_B$ the reduction of $\eta W_{B,B}$ has
rank one and support $B^0\times B^0$.
\end{thm}

\begin{proof}
By \eqref{eq:crt}, dividing each column of $W$ by $S_{0j}$ gives
$\xi V^{-1}$ times the matrix of evaluations of the dual simple basis.
This is an integral change of basis by Lemma~\ref{lem:field}. Corollary
\ref{cor:graph} splits these rows by blocks. For $j\in B$ the resulting
columns have common nonzero reduction
\begin{equation}\label{eq:resvec}
 r_B=\overline{\left(w_{ij}/S_{0j}\right)_{i\in I}}
      =\overline{\xi V^{-1}}\,
                 \bigl(\bar\lambda_B(i^*)\bigr)_{i\in I}.
\end{equation}
Here $\bar\lambda_B$ is the common residue character. It takes the value
one on the unit. A row is a unit in $R_B$ exactly when its entry in $r_B$
is nonzero.

Symmetry gives both bounds in \eqref{eq:valuation}. If $r_B(i)\ne0$ then
$v(w_{ij})=-\delta_j$ for all $j\in B$, forcing $\delta_i=d_B$. Such an
$i$ exists. For every $j$ with $\delta_j=d_B$ we now have
$v(w_{ji})=-d_B=-\delta_i$, so $r_B(j)\ne0$ as well.
When both heights are positive, apply the vanishing of the reduced row
to the column of smaller defect to get strict inequality. Multiply each column in \eqref{eq:resvec} by
the reduction of $\eta S_{0j}$. The resulting columns are multiples
of $r_B$, nonzero precisely for $j\in B^0$. This proves the final claim.
\end{proof}

\begin{cor}\label{cor:singleton}
For $i\in B$ one has $\delta_i=0$ if and only if $d_B=0$, or equivalently $B=\{i\}$.
In a block of positive defect one has
\[
      \delta_i,\ h_i\in \frac{1}{\varphi(p^a)}\Z,\qquad
      |B^0|\ge 2.
\]
Moreover $|B^0|$ is even for $p=2$, is divisible by three
for $p=3$, and cannot be two for $p\equiv3\bmod4$.
\end{cor}
\begin{proof}
By \eqref{eq:ei}, $\delta_i=0$ makes $e_i$ integral. On a singleton
$W$ acts by a root of unity, so its defect is zero.
The value group assertion follows from Theorem~\ref{thm:lead}.

Fix $i\in B^0$ and $b\in B^0$. The ratios
$w_{ij}/w_{ib}$ reduce to elements $z_j$ of $\FF_p$, since
$\Q_p(\zeta_{p^a})$ is totally ramified. Complex conjugation
acts trivially on this residue field.
Divide $\sum_j |w_{ij}|^2=1$ by $|w_{ib}|^2$.
For $d_B>0$ this gives
\[
               \sum_{j\in B^0} z_j^2=0
           \quad\text{with every } z_j\in\FF_p^\times.
\]
The assertions follow.
\end{proof}

The bound can also be written $v(\eta w_{ij})\ge h_i$ with equality
precisely in height-zero columns. Compare the bounds for contribution
matrices in \cite[Proposition~1.31]{SambaleBook}.

\begin{cor}[Fixed labels]\label{cor:fixed}
A $p$-group of simultaneous permutations preserving $S,T$, the unit
and $B$ fixes at least one member of $B^0$.
\end{cor}
\begin{proof}
The group fixes $r_B$. In the vacuum coordinate of $V r_B$, a nonfixed
orbit contributes its cardinality times a common value, hence zero.
That coordinate is the reduction of $\xi\ne0$ by \eqref{eq:resvec}.
\end{proof}

\subsection{A weighted bound}
\begin{thm}[Block mass]\label{thm:bound}
Every block satisfies
\begin{equation}\label{eq:bound}
 \mu(B):=\sum_{i\in B}p^{-2\delta_i}\le1,\qquad
              |B|\le\sum_{i\in B}p^{2h_i}\le p^{2d_B}.
\end{equation}
For any $a\in B^0$, equality $\mu(B)=1$ holds if and only if each
$p^{\delta_i}w_{ia}$, $i\in B$, is a root of unity.
\end{thm}
\begin{proof}
In a Galois number field $K$ containing the entries put $n=[K:\Q]$.
At every place over $p$ the valuation of $w_{ia}$ is $-\delta_i$.
At all other finite places the valuations are nonnegative. The product
formula and the arithmetic--geometric mean inequality give
\[
 p^{-2\delta_i}\ \le\ |N_{K/\Q}(w_{ia})|^{2/n}
              \ \le\ \frac1n\sum_{\sigma:K\hookrightarrow\C}
                                  |\sigma(w_{ia})|^2 .
\]
Summation gives the bound since every conjugate column has unit norm.
Equality forces every finite valuation away from $p$ to vanish and
every conjugate to have modulus $p^{-\delta_i}$. Adjoin $p^{\delta_i}$
and use Kronecker's theorem. The converse follows by summing squared
moduli in the given column.
\end{proof}

\subsection{Multiplication with a chosen unit}
A block need not contain the vacuum. Choosing a height-zero label
allows us to replace it in the normalization of the columns.
For $a\in B^0$ put
\begin{equation}\label{eq:x}
 x_i(k)=\frac{w_{ik}}{w_{ak}}\quad(i,k\in B),\qquad
                       F_k^a=\sum_{i\in B}|x_i(k)|^2 .
\end{equation}

For a full lattice $A\subset\Ocal^B$ let $\ell_v(\Ocal^B/A)$ be its
colength divided by the absolute ramification index of $\Ocal$.

\begin{thm}[Local multiplication, colength and conductor]\label{thm:localalg}
The $x_i$ form an $\Ocal$-basis of $R_B$ with $x_a=1$. In this basis
\begin{equation}\label{eq:constants}
 x_i x_j=\sum_m n_{ij}^m x_m,\qquad
 n_{ij}^m=\sum_{k\in B}\frac{w_{ik}w_{jk}\overline{w_{mk}}}{w_{ak}}
                    \in\Z_{(p)},\qquad F_k^a=|w_{ak}|^{-2}.
\end{equation}
In particular $R_B$ descends as a free algebra to $\Z_{(p)}$.
In evaluation coordinates the colength and conductor are
\begin{equation}\label{eq:conductor}
 \ell_v(\Ocal^B/R_B)=\sum_{i\in B}\delta_i,\qquad
 \{x\in\Ocal^B:x\Ocal^B\subset R_B\}
       =\bigoplus_{i\in B}f_i\Ocal\,\mathbf e_i .
\end{equation}
The following are equivalent.
\begin{enumerate}[(i)]
\item $\mu(B)=1$.
\item For one choice of $a$, all $F_k^a$ are rational integers.
\item For every $a\in B^0$ one has $F_k^a=p^{2\delta_k}$ for all $k$.
\end{enumerate}
In these cases $2\delta_k\in\Z$ for all $k$ and every $n_{ij}^m$
is an integer.
\end{thm}

\begin{proof}
Divide the basis of Theorem~\ref{thm:lead} by the unit $y_a$.
Unitarity of $W$ gives both formulas in \eqref{eq:constants}.
By Lemma~\ref{lem:field} Galois acts by permuting the summands, since
the common phase and the column signs cancel. Hence the coefficients
are rational. Their integrality over $\Ocal$ gives membership in
$\Z_{(p)}$.

The determinant of $W_{B,B}$ is a root of unity because $W$ has
finite order. Dividing its $j$-th column by $S_{0j}$ gives the matrix
of the basis $y_i$ of Theorem~\ref{thm:lead}. The valuation of its
determinant gives the colength. For the conductor, the element
$x_i e_i$ belongs to $R_{\Ocal}$ precisely when $x_i/f_i$ is integral,
by \eqref{eq:ei} and the coefficient of the unit. Test each coordinate
separately to obtain \eqref{eq:conductor}.

By Theorem~\ref{thm:bound}, (i) implies (iii). In the equality case all
conjugates of $|w_{ak}|^2$ are equal, so $p^{2\delta_k}$ is rational.
A rational power of $p$ is rational only for an integral exponent.
This gives (ii). Conversely an integer $F_k^a$ has nonpositive
valuation at every prime away from $p$ by its formula as an inverse
squared modulus. It must therefore be a power of $p$, of exponent
$2\delta_k$ by \eqref{eq:valuation} at all places over $p$. Unit norm
of row $a$ now gives (i). In this case $w_{ak}$ is a unit at every
finite place away from $p$, and \eqref{eq:constants} gives the remaining
integrality assertion.
\end{proof}

\begin{rem}
The coefficients in \eqref{eq:constants} define an algebra with a
distinguished basis. No positivity or categorification is implicit.
Changing $a$ divides the basis by a unit and may change the signs of
structure constants. For example take the Fibonacci fusion ring
$X^2=1+X$ at $p=5$ with $a=X$. The other basis element is
$X^{-1}=X-1$, whose square is $1-X^{-1}$.
\end{rem}

\begin{prop}[Products]\label{prop:product}
For a Deligne product the blocks are $B_1\times B_2$. The defects and
heights add, the masses multiply and the normalized bases
\eqref{eq:x} are tensor products.
\end{prop}
\begin{proof}
Test character congruences first on each factor and then on pure
tensors. Codegrees multiply. A common selector for both twist orders
in \eqref{eq:word} gives $W=W_1\otimes W_2$.
\end{proof}

\subsection{Defect at a prescribed twist}\label{sec:slices}
A restriction on the simple labels can also be used to select
characters in a block. The relevant sets $A\subset I$ are those
for which $P_A$ commutes with $V$. For example, for each $p$-power
root of unity $u$ one may take
\[
              I(u)=\{a\in I:(\theta_a)_p=u\},
\]
since $V$ commutes with $T_p$. Write
$R(A)=\bigoplus_{a\in A}\Ocal a$ in the simple basis and put
$d(J)=\max_{j\in J}\delta_j$, with $d(\varnothing)=-\infty$.

\begin{prop}\label{prop:slices}
The elements of $R_{\Ocal}$ whose multiplication operators commute
with $T_p$ form the algebra $\bigoplus_B\Ocal e_B$.
If $P_A V=V P_A$, then
\begin{equation}\label{eq:slices}
 R(A)=\bigoplus_B e_B R(A),\qquad
           \rank_{\Ocal}e_B R(A)=|B\cap A|.
\end{equation}
In particular $e_B$ is supported on the connected component of $0$
in the support graph of $V$. For $a\in A$ and $b\notin A$ we have
$\sum_{i\in B}\chi_i(a)\chi_i(b^*)/f_i=0$.
\end{prop}
\begin{proof}
Conjugate $L_X$ by $S^{-1}$ as in \eqref{eq:verlinde}. The
diagonal of the $\lambda_i(X)$ commutes with $t_p$.
The other condition is that it commute with
$S^{-1}t_p S=s_p^{-1}t_p s_p$. These two unipotents generate
the local group, so it suffices and is necessary that the
diagonal commute with $s_p$. By Corollary~\ref{cor:graph}
this means constancy on the blocks.

Now $L_{e_B}=SP_BS^{-1}=V P_B V^{-1}$, and $V$ is an
automorphism of $R(A)$ as an $\Ocal$-module. This proves
\eqref{eq:slices}. Apply the same identity to the unit and take
the $(a,b)$ entry, respectively, for the last two assertions.
\end{proof}

\begin{thm}[Maximum defect on a set of labels]\label{thm:slices}
Suppose $A\ne\varnothing$ and $P_A V=V P_A$. For $i\in B$,
\begin{equation}\label{eq:sliced}
 \delta_i-\min_{a\in A}v(\chi_i(a))
   =\max_{a\in A}\bigl(\delta_a-v(\chi_a(i))\bigr)
   \ \le\ d(B\cap A).
\end{equation}
When $B\cap A\ne\varnothing$, equality in the inequality holds
exactly for $i\in B^0$. For \emph{any} $i\in B$,
\begin{equation}\label{eq:unit-slice}
 B^0\cap A\ne\varnothing
   \quad\Longleftrightarrow\quad
   \chi_i(a)\text{ is a unit for some }a\in A .
\end{equation}
In particular every such $A$ containing the unit meets $B^0$ for
every block $B$. For the principal block $B_*$ one has
$d(B_*\cap A)=d(A)$.
\end{thm}
\begin{proof}
Both expressions on the left of \eqref{eq:sliced} are
$-\min_{a\in A}v(S_{ia})$ by symmetry. On the coordinates in
$A$, row $i$ of $S$ and row $i$ of $W$ generate the same
fractional ideal, possibly zero. Indeed $WV=\xi S$ and the
restriction of $V$ is invertible over $\Ocal$. In row $i$ of $W$
only columns in $B$ can contribute. For $a\in B$,
$v(w_{ia})\ge-\delta_a$, with equality precisely for $i\in B^0$,
by Theorem~\ref{thm:lead}. This proves the bound and the equality
criterion. Using $v(w_{ia})\ge-\delta_i$ instead gives
\eqref{eq:unit-slice}. Finally $\chi_i(0)=1$ and $0\in B_*^0$.
Use $a=0$ in \eqref{eq:unit-slice} and $i=0$ in \eqref{eq:sliced}.
\end{proof}

\begin{cor}\label{cor:prescribed}
Every block has a height-zero label of twist order prime to $p$.
For each occurring $p$-part $u$ of a twist the principal block
contains a label of twist exactly $u$ with
\[
                v(d_i)=\min_{a\in I(u)} v(d_a).
\]
If an invertible simple has twist with $p$-part $u$, every block has
a height-zero label in $I(u)$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:slices} to $I(1)$ and $I(u)$.
Use $\delta_i=\delta_0-v(d_i)$, triviality of $T_{p'}$ on $B_*$
and the fact that all character values on an invertible simple
are roots of unity.
\end{proof}

\section{Symmetries intrinsic to a block}\label{sec:sym}

\subsection{Torsion units}
In this section restrict $W$ to the rows and columns of $B$.
Write $w_j$ for its $j$-th column and fix $a\in B^0$.
A diagonal operator taking the lines $\C w_j$ into one another
is determined up to a scalar by the image of $\C w_a$, since $w_a$
has full support. Put
\begin{equation}\label{eq:gamma}
 \Gamma_B=\{D=\diag(z_i): z_a=1,\quad W^{-1}DW
                   \text{ is monomial}\}.
\end{equation}
Here monomial means one nonzero entry in each row and column.
Changing $a$ just changes the choice of representative modulo scalars.

\begin{thm}\label{thm:tors}
The group $\Gamma_B$ is a finite abelian $p$-group. It acts on $B$ by
height-preserving permutations of the column lines and acts freely on
$B^0$. Evaluation gives an isomorphism
\[
          (R_B^\times)_{\rm tors}/\mu(\Ocal)e_B\ \simeq\ \Gamma_B .
\]
Here $\mu(\Ocal)$ denotes the roots of unity in a splitting ring
containing the entries of the modular lift.
\end{thm}
\begin{proof}
The action on lines is faithful by full support at $a$, hence the
group is finite. Since the matrices are diagonal, their entries are
roots of unity. For $D_g\in\Gamma_B$ write
\[
           P_g=W^{-1}D_gW,\qquad P_g e_j=c(g,j)e_{\pi_g j},
\]
where $e_j$ here denotes a coordinate vector. The entries of $D_g$
are ratios of column entries after scalar normalization, so they lie
in the splitting field. All conjugates of $P_g$ are unitary. Both
$P_g$ and its inverse are integral away from $p$, and at any place
above $p$ the column minima of Theorem~\ref{thm:lead} give
\[
                     v(c(g,j))=\delta_{\pi_g j}-\delta_j .
\]
This is independent of the place, so the product formula forces it
to be zero. Thus heights are preserved, and all $c(g,j)$ are roots
of unity by Kronecker's theorem. An element fixing any height-zero
line is scalar, proving freeness.

By symmetry $P_g^t=WD_gW^{-1}$. Conjugating by $V$ in the full label
space, extending $D_g$ by $1$ outside $B$, gives an integral
multiplication operator with integral inverse. The unit column gives
the desired torsion unit on $B$. Its values have common reduction in
the local ring. Since $z_a=1$, the other roots of unity have $p$-power
order. This proves the $p$-group assertion.

Conversely the values of a torsion unit, divided by the value at $a$,
are $p$-power roots for the same reason. Call this diagonal $D$ and
extend it by $1$. Then $WDW^{-1}=V^{-1}SDS^{-1}V$ is integral at the
chosen prime. Its entries are in a cyclotomic field of $p$-power
conductor by Lemma~\ref{lem:field}, so there is only one prime above $p$.
They are integral at all other primes as well. Every conjugate is unitary.
Kronecker's theorem makes each nonzero entry a root of unity, hence the
matrix is monomial. Transpose and restrict to the block. This construction
inverts evaluation modulo scalars.
\end{proof}

\begin{cor}[Equality cases]\label{cor:sharp}
The equality $\mu(B)=1$ holds exactly when $\Gamma_B$ is transitive
on $B^0$ and for some $a\in B^0$ all the constants
\eqref{eq:constants} are integers. The following are equivalent.
\begin{enumerate}[(i)]
\item $|B|=p^{2d_B}$.
\item $\Gamma_B$ acts regularly on $B$.
\item $R_B\simeq\Ocal[A]$ as an $\Ocal$-algebra for a finite abelian
$p$-group $A$.
\end{enumerate}
In this case $A\simeq\Gamma_B$.
\end{cor}
\begin{proof}
If $\mu(B)=1$, for $a,b\in B^0$ the values $x_b(k)$ in \eqref{eq:x}
are roots of unity by symmetry and Theorem~\ref{thm:bound}.
The corresponding diagonal takes column $a$ to column $b$ up to
scalar. Apply Theorems~\ref{thm:tors} and \ref{thm:localalg}.
Conversely, Galois conjugation carries a column at $a$ to one at some
$b\in B^0$, up to phases, by the valuation formula and
Lemma~\ref{lem:field}. Under transitivity these columns have identical
entrywise moduli. Hence $F_k^a$ is rational. If the structure constants
are integers, the $x_i(k)$ are algebraic integers as eigenvalues of
integral multiplication matrices. Thus $F_k^a$ is an integer and
Theorem~\ref{thm:localalg} applies.

In (i) both inequalities in \eqref{eq:bound} are equalities, whence
$B=B^0$ and (ii) follows. In (ii) all entries have modulus $|B|^{-1/2}$
by transitivity and unitarity. The normalized diagonals, evaluated as
functions, are the basis $x_i/x_i(a)$ indexed by the images of $a$.
The divisors $x_i(a)$ are units by \eqref{eq:valuation}. Thus this is a
group basis, proving (iii). Also
$|B|^{-1}=w_{ij}\overline{w_{ij}}$ gives $v_p(|B|)=2d_B$, and $|B|$ is
a $p$-power, proving (i). Finally in (iii) the group basis gives
$|A|=|B|$ different torsion units modulo scalars. Freeness on $B^0$
forces (ii) and $A\simeq\Gamma_B$.
\end{proof}

\subsection{A pairing and the twist}
Write $D_g=\diag(z_i(g))$. Each $z_i$ is a character of $\Gamma_B$.
The following result gives additional structure on the group by using
the symmetry of the matrix and the modular relation.

\begin{thm}\label{thm:grading}
The function $\beta(g,h)=z_{\pi_h a}(g)$ is a symmetric bicharacter,
and $z_{\pi_h i}(g)=\beta(g,h)z_i(g)$. The basis \eqref{eq:x} grades
$R_B$ by $\widehat{\Gamma_B}$ with $\deg x_i=z_i$.
Every character $\eta$ occurs, and
\begin{equation}\label{eq:grades}
     \sum_{z_i=\eta}p^{-2\delta_i}
           \ \le\ \sum_{z_i=\eta}|w_{ia}|^2=\frac1{|\Gamma_B|}.
\end{equation}
With $t_i=(\theta_i)_p$ and $q(g)=t_{\pi_g a}/t_a$ one has
\begin{equation}\label{eq:quadratic}
 \frac{t_{\pi_g i}}{t_i}=\frac{q(g)}{z_i(g)},\qquad
 q(gh)=\frac{q(g)q(h)}{\beta(g,h)},\qquad
 c(g,i)^2=q(g)^2\beta(g,g).
\end{equation}
\end{thm}
\begin{proof}
The line action gives
\begin{equation}\label{eq:lines}
              w_{i,\pi_g j}=z_i(g)c(g,j)^{-1}w_{ij}.
\end{equation}
For $w_{ij}\ne0$, apply this formula and symmetry in the two orders
to $w_{\pi_h i,\pi_g j}$. The result is
$z_{\pi_h i}(g)/z_i(g)=z_{\pi_g j}(h)/z_j(h)$.
Take $j=a$ and then $i=a$ to obtain the first assertions.
Since $x_i(\pi_g k)=z_i(g)x_i(k)$, products respect the grading.
Orthogonality of the distinct columns $\pi_g a$ says
$\sum_i z_i(g)|w_{ia}|^2=0$ for $g\ne1$. Fourier inversion gives the
equality in \eqref{eq:grades}. It holds for every conjugate matrix
as well, by conjugating the orthogonality relations. Apply the norm
estimate of Theorem~\ref{thm:bound} to these rows only.

For the twist relation put $T_0=T_p|_B$, $A=P_g^t$ and $D=D_g$.
By \eqref{eq:word}, $T_0 W T_0=W T_0^{-1}W^{-1}$ on the block
since $V$ commutes with $T_p$ in the linear lift.
It therefore commutes with $A=WDW^{-1}$. Set
$Q=T_0^{-1}A T_0 A^{-1}$, a diagonal with entries $t_{\pi_g i}/t_i$.
Using $AW=WD$ in the commutation relation gives
\[
                  Q W D=W Q^{-1} A .
\]
Thus $W^{-1}QW=Q^{-1}AD^{-1}$ is monomial with the permutation of
$P_g^{-1}$. Faithfulness modulo scalars gives $Q=q(g)D^{-1}$.
This proves the first formula of \eqref{eq:quadratic}, and composition
gives the second. Substitute into the last matrix identity and use
$DAD^{-1}=\beta(g,g)^{-1} A$ to obtain the third.
\end{proof}

\begin{thm}[Splitting a nondegenerate subgroup]\label{prop:split}
Suppose $A\le\Gamma_B$ and $\beta|_{A\times A}$ is nondegenerate.
One can choose a height-zero origin $a$ in its $A$-orbit so that
$q|_A$ is a quadratic form. With this choice put
$I_1=\{i:z_i|_A=1\}$ and $R_1=\Span_{\Ocal}\{x_i:i\in I_1\}$.
Then
\[
       B=A\times I_1\quad\text{via }(g,i)\mapsto\pi_g i,\qquad
                         R_B\simeq \Ocal[A]\otimes_{\Ocal}R_1 .
\]
In this order of labels, a simultaneous sign change of basis gives
\begin{equation}\label{eq:spldata}
 W\ \sim\ \left(\frac{\beta(g,h)}{\sqrt{|A|}}\right)_{g,h\in A}
                 \otimes\sqrt{|A|}\,W_{I_1,I_1},\qquad
 T_p|_B\ \sim\ \diag(q(g))_{g\in A}\otimes T_p|_{I_1}.
\end{equation}
Thus the first tensor factor is the modular datum of the pointed
category of the metric group $(A,q|_A)$ in our convention.
\end{thm}
\begin{proof}
Begin with any $a\in B^0$. By \eqref{eq:quadratic} the function
$\ell(g)=q(g)^2\beta(g,g)$ is a character of $A$. If $g^2=1$ then
$q(g)^2=\beta(g,g)$, so $\ell(g)=1$. Thus even at $p=2$ this character
is a square in $\widehat A$. Indeed $g^2\mapsto\ell(g)$ is well defined
on $A^2$ and extends to a character of $A$. By nondegeneracy choose
$h\in A$ such that $\beta(g,h)^2=\ell(g)$ for all $g\in A$.
Replace $a$ by $\pi_h a$ and renormalize the diagonals there.
The pairing is unchanged, while $q(g)$ is divided by $\beta(g,h)$.
Now $q(g)^2\beta(g,g)=1$, equivalently $q(g^{-1})=q(g)$.
Its polar pairing is $\beta^{-1}$. By \eqref{eq:quadratic} the
renormalized $c(g,i)$ for $g\in A$ are all signs.

The map $g\mapsto\beta(-,g)|_A$ bijects $A$ with $\widehat A$, giving
the label factorization. The unit represented by $D_g$ is
a scalar unit times $x_{\pi_g a}$ by \eqref{eq:lines}. These homogeneous
units form a group mapping isomorphically onto the grading group
$\widehat A$. Multiplication by them identifies $R_1$ with each component.
For $i,j\in I_1$, $g,h\in A$, formula \eqref{eq:lines} twice gives
\[
     w_{\pi_g i,\pi_h j}
                    =\frac{\beta(g,h)}{c(g,i)c(h,j)}w_{ij}.
\]
Conjugating by the signs $c(g,i)$ gives the first matrix
in \eqref{eq:spldata}. The second follows from \eqref{eq:quadratic}.
Use \cite[Prop.~2.41 and \S2.11.5]{DGNO}, dualizing one $S$ index.
\end{proof}

\begin{cor}[Maximal rank gives pointed data]\label{cor:pointed}
If $|B|=p^{2d_B}$, the pair $(W|_B,T_p|_B)$ is, up to individual
scalar factors and a signed permutation of the basis, the modular
datum of a pointed modular category on $\Gamma_B$.
\end{cor}
\begin{proof}
By Corollary~\ref{cor:sharp} the action is regular. The grading in
\eqref{eq:grades} is onto, so $g\mapsto z_{\pi_g a}$ is bijective.
Hence $\beta$ is nondegenerate and $I_1$ is a singleton in
Theorem~\ref{prop:split}.
\end{proof}
The statement concerns the local matrices of a block. It does not
assert that its simple objects form a fusion subcategory.

\begin{rem}\label{rem:porder}
If $N$ is a $p$-power then $W$ equals $S$ up to scalar and the vacuum
row is full, so there is one block. Now $P_g^t$ is a monomial multiplication
matrix. Its unit column makes it multiplication by a scalar times a simple
object, necessarily invertible by multiplying by its dual. Conversely
invertible objects give permutations. Thus $\Gamma_B\simeq\Inv(\M)$.
In a general block $\Gamma_B$ can be computed by testing the column
ratios $w_{ib}/w_{ia}$ for $b\in B^0$ in \eqref{eq:gamma}.
\end{rem}

\section{The local action and Frobenius}\label{sec:frob}

The diagonal character matrices of a modular category admit a
description in terms of induction to the center. We first treat
this construction for a spherical category, then specialize to
the modular case. In the last part of the section we use the
resulting control of induction to compare the two quotient rings
of a sphericalization.

\subsection{Induction and the local action}\label{subsec:inductionkernels}

Let $\D$ be an arbitrary complex spherical fusion
category. Its ring $A=K_0(\D)$ need not be commutative.
Use hats for the modular data and the canonical representation of the left center
$\cZ(\D)$, whose level is $N=\ord(\widehat T)$. We may inflate
$\widehat\rho_p$ to any level $p^b$ with $b\ge v_p(N)$.
Let $F$ be the forgetful functor and write $\iota$ for the map
on classes given by its right adjoint. For the coefficient $\tau$
of the unit and the linear duality $x\mapsto x^\vee$ we have
\[
     \iota(x)_Y=\tau([FY]^\vee x),\qquad
     \iota(x^\vee)=\widehat S^2\iota(x).
\]
Indeed these are adjunction and duality. Since $[FY]$ is central
and $\tau$ is a trace, $\iota$ kills additive commutators.
The pairing $\tau(xy)$ is perfect over $\Z$, with dual bases
$X,X^*$. The complex algebra is semisimple since its left
regular image is closed under Hermitian adjoints.

For a simple module $V$ of the split characteristic-zero algebra
write $\Tr_V$ for its trace, $\varphi_V$ for the scalar action
of the center and $f_V$ for its formal codegree, defined by
$\tau=\sum_V\Tr_V/f_V$. The induction labels $A_V$ of
\cite[Example~2.9 and Theorems~2.5, 2.13]{OstrikPiv} satisfy
\begin{equation}\label{eq:sphlabels}
  \theta_{A_V}=1,\qquad [\iota(\one):A_V]=\dim V,\qquad
  \widehat S_{Y,A_V}=\frac{\varphi_V([FY])}{f_V}.
\end{equation}
Indeed the character $\widehat\chi_{A_V}$ of the center in
the convention of \mref{sec:local} is $\varphi_V\circ F$.
We dualize the label when passing from an $S$-matrix with
neither argument dualized. In particular $\widehat\lambda_{A_V}$
would give $\varphi_V\circ F$ evaluated on the dual class. Thus
\begin{equation}\label{eq:sphtrace}
     h(x):=\widehat S\iota(x)
           =\sum_V\Tr_V(x)\,\ee_{A_V}.
\end{equation}
In fact applying $\widehat S$ to the sum gives
$\sum_V\Tr_V([FY]x)/f_V=\iota(x^\vee)_Y$ at $Y$.
Thus the trace on $V$ itself occurs, without a factor
$\dim V$ or a change to the dual module.

Write $L(z)=\mi{1}{0}{z}{1}$,
$U(z)=L(z)^{\mathsf t}$ and $D(r)=\diag(r,r^{-1})$ for $r$ a unit.
For $g\in\SL_2(\Z/p^b)$ put
\[
   \mathcal R_g(x)=\widehat\rho_p(g)h(x),\qquad
   j=\min\{v_p(g_{21}),b\},\qquad q=p^j .
\]
Let $v_0$ be the minimum valuation of the entries of a vector
or matrix, with $v_0(0)=+\infty$.

\begin{thm}[Local induction]\label{thm:sphfr}
For $x\in A_{\Ocal}=\Ocal\otimes A$ the vector $\mathcal R_g(x)$
is integral and
\begin{equation}\label{eq:sphval}
 \min\{1,q\,v_0(\mathcal R_g(x))\}
       =\min\{1,v_0(\iota(x^q))\}.
\end{equation}
In particular over $k$ its kernel is $\{x:\iota(x^q)=0\}$.
For every power $Q$ of $p$ and $\ell\ge1$,
\begin{equation}\label{eq:sphfr}
 \mathcal R_{L(-Q\ell)}(x)^{\circ Q}
       \equiv \mathcal R_{L(-\ell)}(x^Q)\pmod{p\Ocal}.
\end{equation}
\end{thm}
\begin{proof}
First take the full lower unipotent, acting by
\[
 r_m(x)=\widehat\rho(L(-m))h(x)
       =\widehat S\widehat T^m\iota(x),\qquad m\ge1.
\]
For an object $X$ the $Y$-entry is the generalized indicator
$\nu_m^Y(X)$, the trace of rotation on $\Hom(FY,X^{\otimes m})$.
Indeed in \cite[Theorem~5.1(ii)--(iii)]{DLN} take
$\gamma=\left(\begin{smallmatrix}m&1\\-1&0\end{smallmatrix}\right)$.
It sends the row $(1,0)$ to $(m,1)$, and conjugating by
$\diag(1,-1)$ gives $\mathsf t^m\mathsf s$. Transposing its
action against the multiplicity vector gives the formula above.
The rotation has $m$th power $\theta_Y^{-1}$, so its trace is
integral. As in Lemma~\ref{lem:rotation}, taking the $Q$th power
of the trace modulo $p$ gives the trace of the $Q$th power.
Thus $r_{Q\ell}(X)^{\circ Q}\equiv r_\ell(X^{\otimes Q})$
by \cite[Lemmas~2.5, 2.7 and Proposition~2.8(ii)]{NS}.
The congruence holds modulo $p\Ocal$, since we may adjoin the
rotation eigenvalues and then contract the ideal generated by $p$.

For $x=\sum_X x_X X$ the left side is additive modulo $p\Ocal$,
with coefficients $x_X^Q$. Expand $x^Q$ on the right. Cyclic
permutations of a word have the same image under $r_\ell$,
since $\iota$ kills commutators. Each nonconstant word has orbit
size divisible by $p$. Thus only the constant words remain and
\begin{equation}\label{eq:sphglobal}
        r_{Q\ell}(x)^{\circ Q}\equiv r_\ell(x^Q)\pmod{p\Ocal}.
\end{equation}

Put $P_m=\widehat\rho_{\ppr}(L(-m))$. Then
$r_m(x)=P_m\mathcal R_{L(-m)}(x)$ and $P_m^{\pm1}$ are integral
by Theorem~\ref{thm:integral}. Their entries belong to the
prime-to-$p$ cyclotomic field, unramified at $p$. On these local
integers raising to the $Q$th power agrees modulo $p\Ocal$ with
$\zeta_{N_{\ppr}}\mapsto\zeta_{N_{\ppr}}^Q$.
The Galois formula of Section~\ref{sec:local} conjugates
$L(-Q\ell)$ by $\diag(Q,1)$ on this factor, giving $L(-\ell)$.
Thus $P_{Q\ell}^{\circ Q}\equiv P_\ell\bmod p\Ocal$.
Cancellation proves \eqref{eq:sphfr}.

Right multiplication of $g$ by $U(z)$ preserves $\mathcal R_g(x)$
by \eqref{eq:sphlabels}. Left multiplication by an upper
triangular matrix acts by a monomial matrix with unit entries.
If $c=g_{21}$ is a unit, use
\begin{equation}\label{eq:sph-bigcell}
 g=U(g_{11}/c)D(c^{-1})\mathsf s\,U(g_{22}/c),\qquad
 \widehat s_p h(x)=\widehat s_{\ppr}^{-1}\iota(x^\vee).
\end{equation}
Both $\widehat s_{\ppr}$ and its inverse are integral, so
$v_0(\mathcal R_g(x))=v_0(\iota(x))$.
If $b>0$ and $c$ is a nonunit, $r=g_{11}$ is a unit and
$g=D(r)L(cr)U(g_{12}/r)$. Write $cr=-q\ell$ modulo $p^b$
with $p\nmid\ell$, taking $\ell=1$ when $c=0$.
Equation~\eqref{eq:sphfr} and the unit case for $L(-\ell)$
give \eqref{eq:sphval}, since congruent vectors modulo $p\Ocal$
have the same minimum valuation truncated at one.
For $b=0$ the full $\widehat S$ is invertible over $\Ocal$,
which gives the result directly. Reduction of \eqref{eq:sphval}
detects the kernel by strict positivity of the minimum valuation.
\end{proof}

The power map $x\mapsto x^q$ is semilinear on the quotient of $k\otimes A$
by the linear span of commutators. Indeed the cyclic argument
proves additivity there, and $xy$ and $yx$ have cyclically
equivalent powers. In particular no commutativity hypothesis
on $A$ enters the kernel assertion.

\subsection{Conjugation on a modular space}
We return to the modular category $\M$ of \mref{sec:local} and its lifted local representation $\rho_p$. We now
associate a map out of the fusion algebra to every matrix in
$\SL_2(\Z/p^a)$. Write
\[
  \mathcal A_g(X)=\rho_p(g) H_X\rho_p(g)^{-1},
  \qquad
  \nu(g)=\max\{j:0\le j\le a,\ g_{21}\equiv0\bmod p^j\}.
\]
In particular $\nu(g)=a$ if $g_{21}=0$. Denote by
$\mathrm{Fr}$ the Frobenius endomorphism $x\mapsto x^p$
of $R_k=k\otimes R$. Its iterated kernels are $k$-subspaces.

\begin{thm}[Frobenius kernels]\label{thm:frob}
The map $\mathcal A_g$ sends $R_{\Ocal}$ to
$\End_{\Ocal}(\Ocal^I)$. Its reduction satisfies
\begin{equation}\label{eq:ker}
    \ker\overline{\mathcal A}_g
                          =\ker(\mathrm{Fr}^{\,\nu(g)}:R_k\to R_k).
\end{equation}
The same equality holds on each block, using the corresponding
coordinate subspace of the modular representation. More precisely,
with $L(x)=\left(\begin{smallmatrix}1&0\\x&1\end{smallmatrix}\right)$,
one has, for every power $q$ of $p$ and $l\ge1$,
\begin{equation}\label{eq:localfr}
   \overline{\mathcal A_{L(-ql)}(X)}^{\circ q}
       =\overline{\mathcal A_{L(-l)}(X^q)} .
\end{equation}
\end{thm}
\begin{proof}
We apply the local induction theorem (Theorem~\ref{thm:sphfr})
to $\D=\M$. In
$\cZ(\M)\simeq\M\boxtimes\M^{\rm rev}$ identify the coordinate
$(i,j^*)$ with matrix entry $(i,j)$. The canonical action
becomes conjugation by $\rho$, also on each local factor.
Indeed the two factors act by $\rho$ and its complex conjugate
\cite[(6.1)--(6.4) and Lemma~6.2]{NS}. Relabeling the
second by duality commutes with both generators, the scalar
lifts cancel, and $\rho$ is unitary. The level in the center
is $N$, since the twists are $\theta_i/\theta_j$, so inflation
to $p^a$ is allowed.

For a simple $X$ the $(i,j)$ entry of $\iota(X)$ is
$[i\otimes j^*:X]=[X\otimes j:i]$ by rigidity.
Consequently $\iota(X)=L_X$, $h(X)=SL_XS^{-1}=H_X$ and
$\mathcal R_g(X)=\mathcal A_g(X)$, also for linear combinations.
Now $L_x$ is injective as a function of $x$ even after reduction,
by its unit column. This proves \eqref{eq:ker}, and
\eqref{eq:sphfr} gives \eqref{eq:localfr} even modulo $p\Ocal$.
The identity $e_B^\vee$ in the $\chi$ convention maps to $P_B$
by Corollary~\ref{cor:graph}. Duality identifies $e_B^\vee R_{\Ocal}$
with $R_B$ and commutes with Frobenius. Thus either convention
gives the same assertion on each summand.
\end{proof}

In fact \eqref{eq:sphval} gives a valuation test before reduction.
Write $v_R(X)$ for the minimum valuation of its simple coefficients. Since the unit
column of $L_X$ records $X$,
\begin{equation}\label{eq:mod-val}
  \min\{1,q\,v_0(\mathcal A_g(X))\}
       =\min\{1,v_R(X^q)\},\qquad q=p^{\nu(g)} .
\end{equation}
For an element of a block we may compute $v_R$ in any basis of the
block order, since it is a direct summand. Here reduction modulo
$p\Ocal$ gives the truncated valuations, whereas the kernel
in \eqref{eq:ker} uses reduction modulo $\p$.

The rank of the reduced map depends only on the divisibility
of a single matrix entry. In particular upper triangular matrices
give one copy of the residue character of each block, repeated on
its coordinate space. Matrices with $g_{21}$ a unit retain the
whole reduced fusion algebra.

\begin{cor}[The multiplicative monoid]\label{cor:monoid}
Put $\V=\overline{\A}_{\mathsf s}(R_k)$. The multiplicative monoid
of $\Z/p^a$ acts on this commutative algebra by $k$-algebra
endomorphisms $\Psi_c$ such that, for $c=g_{21}$ and $q=p^{\nu(g)}$,
\[
  \overline{\A}_g=\Psi_c\overline{\A}_{\mathsf s},\qquad
  \im\overline{\A}_g=\overline{\A}_{\mathsf s}
        (\mathrm{Fr}^{\nu(g)}(R_k)).
\]
In particular all these images commute and are nested.
There is a single $P_g\in\GL_{|I|}(k)$ such that
\[
  \overline{\A}_g(x)^{\circ q}=P_g L_{x^q}P_g^{-1}
  \qquad(x\in R_k).
\]
Hence $\rank_k\overline{\A}_g(x)=\dim_k x^q R_k$.
The assertions hold on each block as well.
\end{cor}
\begin{proof}
Put $E=s_{\ppr}$. We have $\A_{\mathsf s}(X)=E^{-1}L_{X^\vee}E$.
If $a=0$, take the trivial action and $P_g=\overline E^{-1}C$.
Suppose $a>0$. Write $d_p(u)=\rho_p(D(u))$ for $u$ a unit
and use analogous notation on the complementary factor.
These signed permutations normalize the order of multiplication
matrices. Indeed over the fraction field this algebra is the conjugate
by $S$ of all diagonal matrices, and $S$ inverts the diagonal
subgroup of the modular group by conjugation. Its integral matrices
are exactly $L_X$ with $X\in R_{\Ocal}$, by the unit column.

Consequently $\Delta_u=\Ad(\overline{d_p(u^{-1})})$ preserves
$\V$, since $d_p(u)$ commutes with $E$. So does entrywise Frobenius
$\Phi$ on matrices. Indeed
$\Phi(\overline E)=\overline{d_{\ppr}(p)}\,\overline E$
by the Galois formula, and $\Phi$ preserves the algebra of
multiplication matrices since the structure constants are integers.
On $\V$ put $J(M)=\Phi^{-1}(M^p)$, where $M^p$ denotes ordinary
matrix multiplication. This is a $k$-algebra endomorphism by
commutativity, and commutes with all $\Delta_u$, since signed
permutations are defined over $\FF_p$.

For any expression $c=p^j u$ in $\Z/p^a$, with $u$ a unit
and $j\ge0$, we claim
\[
       \overline{\A}_g=\Delta_u J^j\overline{\A}_{\mathsf s}.
\]
For $j=0$ this follows from the factorization at a unit lower
left entry, since local upper unipotents reduce to the identity.
Otherwise $r=g_{11}$ is a unit and $g=D(r)L(cr)U(g_{12}/r)$.
Choose $\ell>0$ congruent to $-ur$ modulo $p^a$.
By \eqref{eq:localfr} with $p^j$, and the unit case for
$L(-\ell)$, the reduced map for $L(cr)$ is
$J^j\Delta_{ur}\overline{\A}_{\mathsf s}$.
Conjugation by $\overline{d_p(r)}$ gives the claim.
This includes $c=0$ with arbitrary $j\ge a$.

Thus $\Psi_c=\Delta_u J^j$ on $\V$ is independent of the
expression for $c$, and the commuting factors give
$\Psi_c\Psi_{c'}=\Psi_{cc'}$. Taking $j=\nu(g)$ gives
the image assertion since $\Delta_u$ and $\Phi$ preserve
the set of $q$th powers of $\V$. Applying $\Phi^j$ to the
display gives the simultaneous conjugation with
$P_g=\overline{d_p(u^{-1})}\,\overline E^{-1}C$,
using $C L_x C=L_{x^\vee}$. Entrywise Frobenius preserves rank.
Finally the block identities $e_B^\vee$ map to the coordinate
projections by Corollary~\ref{cor:graph}. Thus $\Psi_c$ fixes the
projections and $P_g$ carries each regular block space
(in the $\chi$ convention) to its coordinate space.
\end{proof}

\begin{cor}\label{cor:nilpotence}
Let $p^{b_B}$ be the order of the image of $T_p|_B$ in the
projective linear group. For $\mathfrak r=\rad(k\otimes_{\Ocal} R_B)$
one has
\[
       x^{p^{b_B}}=0\quad(x\in\mathfrak r),\qquad
       \mathfrak r^{\,1+r(p^{b_B}-1)}=0,\qquad
       r=\dim_k\mathfrak r/\mathfrak r^2.
\]
In particular $T_p$ is scalar on $B$ if and only if $B$ is
a singleton.
\end{cor}
\begin{proof}
The matrix of $L(-p^{b_B})$ on $B$ is scalar by conjugation
with $s_p$. Thus its reduced map is the diagonal residue map,
whose kernel on this factor is $\mathfrak r$. Apply
Theorem~\ref{thm:frob}. By Nakayama's lemma $\mathfrak r$
is generated by $r$ elements. A monomial of the stated
degree contains at least $p^{b_B}$ copies of some generator.
If $b_B=0$ the local algebra is the residue field, and its
dimension is $|B|$.
\end{proof}

\begin{prop}\label{prop:bigcell}
Let $M=\rho_p(g)$ and $i,j\in B$. Then
\begin{equation}\label{eq:boundM}
             v(M_{ij})\ \ge\ -\min\{\delta_i,\delta_j\}.
\end{equation}
On a block of positive defect, equality with $-\delta_i$
holds exactly when $g_{21}$ is a unit and $j\in B^0$.
On such a block, if $p\mid g_{21}$ the right side of \eqref{eq:boundM}
may be increased by $1/(2p)$.
\end{prop}
\begin{proof}
By \eqref{eq:ei} put $X=f_j e_j^\vee\in R_{\Ocal}$.
The $i$th diagonal entry of $\mathcal A_g(X)$ is
$f_j M_{ij}\overline{M_{ij}}$, with the bar denoting complex
conjugation. At the unique $p$-place of the local cyclotomic
field $M_{ij}$ and $\overline{M_{ij}}$ have equal valuation.
This proves the bound by $-\delta_j$, and applying it to
$g^{-1}$ gives the other bound.

Suppose the block has positive defect and $p\mid g_{21}$.
Then $(p-1)v(f_j)\ge1$. Indeed if $v(f_j)<1$ this follows
from the independent small-defect calculation in
Theorem~\ref{thm:small}. Thus $X^p=f_j^{p-1}X\in pR_{\Ocal}$.
In the factorization $g=D(r)L(cr)U(g_{12}/r)$ with
$c=g_{21}$ and $r=g_{11}$, the outer factors preserve the minimum entry valuation. Write $cr=-p\ell$ modulo $p^a$ with $\ell\ge1$.
By \eqref{eq:sphfr} with $Q=p$, each entry of
$\mathcal A_{L(cr)}(X)$ has $p$th power in $p\Ocal$.
Hence $v(M_{ij})\ge-\delta_j+1/(2p)$.
Apply the argument also to $g^{-1}$.
For $g_{21}$ a unit use \eqref{eq:sph-bigcell} and
Theorem~\ref{thm:lead}. The left diagonal subgroup permutes
labels preserving defects by the Galois action on $S$ and
independence of the place.
\end{proof}

At $p=2$ the improvement is sharp. In the Ising category
$\SU(2)_2$ the entry $(0,0)$ of the matrix for $L(-2)$ is a
root of unity times $(1+\zeta_8^3)/2$, by the data in
\mref{sec:examples}. Its valuation is $-3/4$ and $\delta_0=1$.

\begin{rem}
The two uses of Frobenius here are distinct. The map in
\eqref{eq:rot} raises individual entries to powers. The kernel
in \eqref{eq:ker} uses multiplication in the fusion ring.
The rotation formula is what relates them.
\end{rem}

\subsection{Torsion units and the images of Frobenius}
Theorem~\ref{thm:tors} gives an intrinsic lower bound for the ranks in
Theorem~\ref{thm:frob}. Put $\bar R_B=k\otimes_{\Ocal}R_B$ and let
$p^{m_B}$ be the least power of $p$ annihilating every element
of its radical under powering. We count $p^0=1$ as a power of $p$.

\begin{cor}[Bounds from the symmetry group]\label{cor:torsfrob}
For every $j\ge0$ one has
\[
   \dim_k \mathrm{Fr}^{\,j}(\bar R_B)\ \ge\ |\Gamma_B^{p^j}|,
   \qquad
   \exp(\Gamma_B)\ \le\ p^{m_B}\ \le\ p^{b_B}.
\]
Here $\Gamma_B^{p^j}$ is the image of the $p^j$-power map.
If $|B|=p^{2d_B}$ then the dimension bound is an equality for all
$j$, and $p^{m_B}=\exp(\Gamma_B)$.
\end{cor}
\begin{proof}
Fix $a\in B^0$. For $g\in\Gamma_B$ let $z(g)$ be the torsion unit
normalized to take value $1$ at $a$. Formula~\eqref{eq:lines} gives
$z(g)=x_{\pi_g a}/x_{\pi_g a}(a)$. The denominator is a unit and the
indices are distinct by freeness on $B^0$. These elements form part of
an $\Ocal$-basis and multiply according to the group law. Consequently
their images in $\bar R_B$ give an embedded group algebra $k[\Gamma_B]$.
Although their values at the residue character all equal $1$, their
images in the algebra remain linearly independent. Frobenius on this
subalgebra has image $k[\Gamma_B^{p^j}]$, since $k$ is perfect.
As $\bar z(g)-1$ lies in the radical, its $p^{m_B}$-th power
vanishes. This proves the exponent bound, the other inequality being
Corollary~\ref{cor:nilpotence}. At maximal rank the group basis fills
the algebra by Corollary~\ref{cor:sharp}, so its augmentation ideal is
the radical and the stated equalities follow.
\end{proof}

\begin{cor}[A rank bound from the twists]\label{cor:twist-rank}
Write $t_i=(\theta_i)_p$ and put $d=p^{\max(b_B-j,0)}$.
For $j=\nu(g)$, each matrix $\A_g(X)$ vanishes in entries
$i,k\in B$ with $t_i^d\ne t_k^d$, even before reduction.
For every $j\ge0$ one has
\[
   \dim_k\mathrm{Fr}^j(\bar R_B)\le
   \min_{r\in B^0}\#\{k\in B:t_k^d=t_r^d\}.
\]
\end{cor}
\begin{proof}
For a singleton the assertions are immediate. Otherwise the
projective action on $B$ factors through reduction modulo $p^{b_B}$.
Indeed the upper and lower unipotents depend projectively only on
their parameters modulo $p^{b_B}$. So does
$D(u)=U(u)L(-u^{-1})U(u)\mathsf s$ for a unit $u$.
The factorization $D(r)L(cr)U(g_{12}/r)$ therefore acts by
scalars on the kernel of this reduction. Since $p^{b_B}\mid dg_{21}$,
\[
      g^{-1}U(d)g\equiv U(dg_{22}^2)\pmod{p^{b_B}} .
\]
Its action on $B$ is diagonal and commutes with $H_X$.
Thus $\A_g(X)$ commutes with $T_p^d$ on $B$.

By Corollary~\ref{cor:monoid} the reduced image is that of
$\overline{\A}_{\mathsf s}$ on $\mathrm{Fr}^j(\bar R_B)$,
identifying the two block conventions by duality.
For $y\in R_B$ the $r$th row of
$\A_{\mathsf s}(y^\vee)=W\diag(\lambda_i(y))W^{-1}$
on $B$ records the coefficients of $x_r y$ in \eqref{eq:x}.
It determines $y$ even after reduction when $r\in B^0$, since
$x_r$ is a unit. Counting the allowed entries proves the bound
for $j\le a$, hence for all $j$ by Corollary~\ref{cor:nilpotence}.
\end{proof}

\begin{cor}[A rank test in each degree]\label{cor:degree-rank}
Set $q=p^j$, $d=p^{\max(b_B-j,0)}$, $t_i=(\theta_i)_p$,
$G=\Gamma_B$ and $H=\{g\in G:g^q=1\}$.
For $\eta\in\widehat G^{\,q}$ and $r\in B^0$ put
\[
    I_{\eta,r}=\{k\in B:z_k=z_r\eta,\ t_k^d=t_r^d\},\qquad
    J_\eta=\{i\in B:z_i^q=\eta\}.
\]
Choose $L_\eta$ containing one representative of each $H$-orbit
in $J_\eta$. Form the matrix over $\FF_p$
\[
  C_{\eta,r}=\bigl([\bar x_r\bar x_i^q:\bar x_k]\bigr)_{k\in I_{\eta,r},\ i\in L_\eta}
\]
in the basis \eqref{eq:x}. Its rank $n_\eta$ is independent of $r$.
It is constant on cosets of $\{\beta(-,g)^q:g\in G\}$ in
$\widehat G^{\,q}$. In particular
\[
  |G^q|\le \dim_k\mathrm{Fr}^j(\bar R_B)
   =\sum_\eta n_\eta
   \le \sum_\eta\min\left\{|L_\eta|,\min_{r\in B^0}|I_{\eta,r}|\right\}.
\]
\end{cor}
\begin{proof}
The coefficients in \eqref{eq:constants} reduce into $\FF_p$.
The grading of Theorem~\ref{thm:grading} gives $\bar x_i^q$
degree $z_i^q$. By symmetry and \eqref{eq:lines} the normalized
torsion units satisfy $z(g)x_i=c(g,i)x_{\pi_g i}$ with $c(g,i)$
a root of unity. Thus for $h\in H$ the labels $i,\pi_h i$
give the same degree after powering and proportional columns.
Since $k$ is perfect these powers span the image. Multiplying
its degree-$\eta$ component by the unit $\bar x_r$ sends it
injectively into the span indexed by $I_{\eta,r}$ by the row
calculation of Corollary~\ref{cor:twist-rank}.
This proves the rank formula and independence of $r$.
Multiplication by $\bar z(g)^q$ bijects the image in degree
$\eta$ with that in degree $\eta\beta(-,g)^q$, proving the
coset assertion. Use Corollary~\ref{cor:torsfrob} for the lower bound.
\end{proof}

\begin{cor}[Loewy length]\label{cor:dec-length}
For $A_j=\mathrm{Fr}^{\,j}(\bar R_B)$ write
$r_j=\dim_k\bigl((\rad A_j)/(\rad A_j)^2\bigr)$. In particular $r_j=0$ for $j\ge m_B$.
Then
\[
 |B|\le p^{\sum_{j\ge0}r_j},\qquad
 \mathfrak r^{\,1+(p-1)\sum_{j\ge0}p^j r_j}=0,\quad
 \mathfrak r=\rad \bar R_B .
\]
The second exponent is at most $1+r_0(p^{b_B}-1)$.
Both bounds are sharp when $|B|=p^{2d_B}$.
\end{cor}
\begin{proof}
Since $k$ is perfect, $\mathrm{Fr}^j$ induces a semilinear
surjection $\mathfrak r/\mathfrak r^2\to
(\rad A_j)/(\rad A_j)^2$. Its kernel consists of classes
having a representative killed by the $p^j$th power. Indeed
$(\rad A_j)^2=\mathrm{Fr}^j(\mathfrak r^2)$, so we can subtract
a suitable element of $\mathfrak r^2$. Choose a basis adapted
to the increasing kernels, lifting each vector to $x_i$ killed
at the first such index $b_i$. Thus $r_j=\#\{i:b_i>j\}$.
These $x_i$ generate the algebra together with its unit, by
successive expansion modulo powers of the nilpotent radical.
Consequently it is a quotient of
$k[X_1,\ldots,X_{r_0}]/(X_i^{p^{b_i}}:1\le i\le r_0)$.
Counting monomials and their maximum degree proves both bounds.
In the equality case of Corollary~\ref{cor:sharp}, write
$\Gamma_B$ as a product of cyclic $p$-groups. Subtracting the
unit from each cyclic generator gives precisely such a truncated
polynomial presentation of $k[\Gamma_B]$.
\end{proof}

\subsection{Decomposition columns}\label{sec:dec-columns}

We return to the notation of \mref{subsec:inductionkernels}.
Work over a modular system splitting $A=K_0(\D)$ in both
characteristics. For each simple residue module $B$ choose an
idempotent $\epsilon_B\in A_{\Ocal}$ lifting a rank-one diagonal matrix unit at $B$
and zero on the other factors of the semisimple residue quotient.
Such idempotents lift first through the nilpotent radical and then
by completeness. On a stable lattice for $V$ the rank of $\epsilon_B$
is unchanged on reduction. By additivity it equals the multiplicity
$d_{VB}$ of $B$ as a composition factor. This proves independence
of the lattice. Stable lattices exist by taking the span over the
order of a vector-space basis. In particular
\[
  h_B:=h(\epsilon_B)=\sum_V d_{VB}\ee_{A_V},\qquad
  (\widehat S h_B)_Y=\tau([FY]\epsilon_B).
\]
All labels in $h_B$ lie in one geometric $p$-block of the center.
Indeed $\varphi_V([FY])=\widehat\chi_{A_V}(Y)$ reduces to the scalar by which $[FY]$
acts on $B$ whenever $d_{VB}\ne0$.

For the endpoint $j=b$, the reduced rank is the rank of the
decomposition matrix over $k$. Indeed the vector
$(\overline{\Tr_V(x)})_V$ is this matrix applied to the vector
of traces on the simple residue modules, which takes all values
by the lifted matrix units. In general the ranks decrease weakly
with $j$ since the sets of $p^j$th powers decrease.

One cannot discard $\iota$ from the kernel formula, even if $A$
is commutative. Take $\D=\Vec_G^{\,\omega^{-1}}$ for
$G=\FF_p^3$ and $\omega(x,y,z)=\zeta_p^{x_1y_2z_3}$.
For the first basis vector $g$, formula~\eqref{eq:alpha} gives
$\alpha_g(x,y)=\zeta_p^{x_2y_3}$. In every projective representation
with this factor set the second and third generators commute up
to a primitive $p$th root. Determinants imply that $p$ divides
the dimension. Hence $\iota(g)$ vanishes after reduction, although
$\iota(g^p)=\iota(\one)$ does not. Conversely $\one-g$ is killed by $p$th powering
but has nonzero induced reduction. Thus the kernels for
successive values of $j$ need not be nested.

\begin{thm}[Local invariance]\label{thm:dec-fixed}
Every $h_B$ is fixed by $\widehat\rho_p$. More precisely, put
$a=v_p(N)$ and $d=v_p(\ord(\theta_Y))$. If $d>0$, then
\begin{equation}\label{eq:cyclic-divisibility}
  \tau([FY]x^{p^j})\in p^{\max(0,j+d-a)}\Ocal
     \qquad(x\in A_{\Ocal},\ j\ge0).
\end{equation}
\end{thm}
\begin{proof}
For an object $X$ the left side is the dimension of
$\Hom(F(Y^*),X^{\otimes p^j})$. On this space rotation has
$p^j$th power $\theta_Y^{-1}$ and the traces of all its powers
lie in $\Q(\zeta_N)$ by \cite[Lemmas~2.5 and 2.7]{NS} and
\cite[Theorem~5.1(i)]{DLN}. The characteristic polynomial lies
in this field by Newton's identities. Each eigenvalue has
$p$-part of order $p^{j+d}$. Its orbit over $\Q(\zeta_N)$
therefore has size divisible by $p^{\max(0,j+d-a)}$, also at
$p=2$ since $a\ge d\ge1$. This proves the assertion for objects.

In the expansion of $x^{p^j}$, a word of cyclic period $p^i$
is a $p^{j-i}$th power of a word representing an object.
Its orbit contributes $p^i$ copies of the same trace with the
same coefficient. The object case supplies the remaining
divisibility. This proves \eqref{eq:cyclic-divisibility}.
Taking $x=\epsilon_B$ and letting $j$ grow gives
$(\widehat S h_B)_Y=0$ for $d>0$. The same holds for
$\widehat S^{-1}h_B$ by duality. Thus $h_B$ is fixed by the
local lower unipotents, and by the upper ones since its labels
have twist one. These subgroups generate the local factor.
\end{proof}

\begin{cor}[Prime support]\label{cor:dec-support}
For a simple module $V$ the following are equivalent.
\begin{enumerate}
\item The codegree $f_V$ is a unit at the chosen place over $p$.
\item Some decomposition column is supported just on $V$.
\item $\ee_{A_V}$ is fixed by the local factor.
\item Every twist on the support of $\widehat S\ee_{A_V}$
has order prime to $p$.
\end{enumerate}
In this case $V$ splits off a full matrix order and reduces
to a simple module. Equivalently $A_V$ is a singleton geometric
$p$-block of the center. Thus the primes occurring on the
column are exactly the prime divisors of the absolute norm of
$f_V$.
\end{cor}
\begin{proof}
The primitive central idempotent of $V$ is
$f_V^{-1}\sum_X\Tr_V(X^\vee)X$ by trace duality, with $X$
running over the simple basis. Its numerator acts by $f_V$ on
$V$, so $f_V$ is integral. If $f_V$ is a unit, the idempotent
is integral. Its summand of $A_{\Ocal}$ is self-dual for
$\Tr_V(xy)/f_V$ and lies in the full matrix order on a stable
lattice, also self-dual. Thus the orders agree and (2) follows.
Theorem~\ref{thm:dec-fixed} gives (2)$\Rightarrow$(3), and
(3) and (4) are equivalent by the two unipotent subgroups.
Under (3) the full column is
$\widehat s_{\ppr}\ee_{A_V}$, integral at $p$.
Its vacuum entry is $1/f_V$, proving (1).
The codegree of $A_V$ in the center is $f_V^2$ by
\eqref{eq:sphlabels}, so Corollary~\ref{cor:singleton} applies.
Finally (4) is independent of the place.
\end{proof}

If the norm of $f_V$ is a power of $p$, then
$\widehat S\ee_{A_V}=\widehat s_p\ee_{A_V}$.
The nonzero vacuum entry puts $A_V$ in the principal geometric
$p$-block of the center. Pairing with $h_B$ and using unitarity
gives the exact formula
\begin{equation}\label{eq:dec-pair}
     \sum_W d_{WB}\widehat S_{A_W,A_V}=d_{VB}.
\end{equation}

\subsection{Inserted indicators}

For $m\ge1$ and a central simple $Y$ put
$\boldsymbol\nu_m^Y=\sum_X\nu_m^Y(X)X$, with $\boldsymbol\nu_m$
denoting the vacuum case. The coefficient formula in the proof of
Theorem~\ref{thm:sphfr} gives
\begin{equation}\label{eq:dec-indicators}
 \boldsymbol\nu_m^Y=\sum_Z\widehat S_{Y,Z}\theta_Z^m[FZ],
 \qquad
   \frac{\varphi_V(\boldsymbol\nu_m^Y)}{f_V}
       =(\widehat S\widehat T^m\widehat S)_{Y,A_V}.
\end{equation}
The first identity follows from adjunction and proves centrality.
In particular the quotient is integral at $p$ when $N_p\mid m$
by Theorem~\ref{thm:integral} and charge conjugation.

\begin{prop}\label{prop:dec-rot}
For $q$ a power of $p$ and $\ell\ge1$,
\[
   \varphi_V(\boldsymbol\nu_{q\ell}^Y)^q
       \equiv f_V^{q-1}\varphi_V(\boldsymbol\nu_\ell^Y)
       \pmod{p\Ocal}.
\]
In particular $\boldsymbol\nu_1^Y=\theta_Y^{-1}[FY]$.
For a nonzero rational column $u=\sum_V u_V\ee_{A_V}$ let $M$
be the least common multiple of twist orders on
$\supp(\widehat S u)$. If $(m,M)=1$, choose $l$ prime to $N$
with $l\equiv m\bmod M$ and put $\sigma=\sigma_{l^{-1}}$
on $\Q(\zeta_N)$. Then
\begin{equation}\label{eq:dec-coprime}
   \sum_V u_V\frac{\varphi_V(\boldsymbol\nu_m^Y)}{f_V}
       =\sigma\big(\theta_Y^{-1}(\widehat S u)_Y\big).
\end{equation}
\end{prop}
\begin{proof}
In the $V$-factor choose a rank-one matrix idempotent $E$
on a stable lattice and extend by zero. Then $x=f_V E$ belongs
to $A_{\Ocal}$, since $\tau(xz)=\Tr_V(Ez)$ is integral on the
order and the pairing is perfect. We have
$h(x)=f_V\ee_{A_V}$ and $x^q=f_V^{q-1}x$. Apply charge
conjugation to \eqref{eq:sphglobal}, a permutation commuting
with entrywise powers. This replaces
$\widehat S\widehat T^m\widehat S^{-1}h(x)$ by
$\widehat S\widehat T^m\widehat S h(x)$, proving the congruence.
At $m=1$ the rotation is multiplication by $\theta_Y^{-1}$,
giving the stated class.

For the last assertion replace $m$ by $l$ on $\widehat S u$.
The identity
\[
  \mathsf s\mathsf t^l\mathsf s
       =\mathsf t^{-l^{-1}}\mathsf s D(l)\mathsf t^{-l^{-1}}
       \quad\bmod N
\]
and $\widehat S\widehat\rho(D(l))=\sigma(\widehat S)$
give \eqref{eq:dec-coprime}, since $\widehat T u=u$.
\end{proof}

For example, if $m$ is prime to the norm of $f_V$, then
$\varphi_V(\boldsymbol\nu_m)=f_V/\sigma(f_V)$ with
$u=\ee_{A_V}$. When $(m,N)=1$, take $l=m$ for every
$V$. If the Galois permutation and sign are written as
$\sigma(\widehat S_{Y,Z})=\epsilon_\sigma(Y)\widehat S_{\sigma Y,Z}$,
then
\[
   \boldsymbol\nu_m^Y=
     \epsilon_\sigma(Y)\sigma(\theta_Y^{-1})[F(\sigma Y)]
\]
by separation of central elements. At the vacuum the sign is
positive. To see this, take $V$ to be the dimension character,
so that $A_V=0$. Both $\sigma(\widehat S_{0,0})$ and
$\widehat S_{\sigma 0,0}$ are positive since $\sigma$ permutes
induction labels.
Indeed $1/f_V$ is positive for every $V$ by positivity
of the trace on $xx^*$, where $*$ is conjugate-linear duality, and \eqref{eq:sphlabels} gives
$\sigma(\widehat S_{Y,A_V})=\widehat S_{Y,A_{\sigma V}}$.
The conjugated representation is determined by its trace, whose
values lie in $\Q(\zeta_N)$ by \eqref{eq:sphtrace}.

For $u=h_B$ one may take $m=p^j$ and $l$ congruent to $1$ on
the $p$-part and to $p^j$ on the complement. In particular
\begin{equation}\label{eq:dec-moment}
  \sum_V d_{VB}\frac{\varphi_V(\boldsymbol\nu_{p^j})}{f_V}
       =\sigma\left(\sum_V\frac{d_{VB}}{f_V}\right).
\end{equation}
The sum before conjugation is
$\tau(\epsilon_B)=(\widehat s_{\ppr}h_B)_0$, integral at $p$ and in
the prime-to-$p$ cyclotomic field. Its conjugate is $\tau(\epsilon_{B^{(-j)}})$, where
$B^{(-j)}$ is obtained by applying inverse Frobenius $j$ times
to the matrices of $B$. Indeed take a finite Galois splitting
field over $\Q_p$. Inverse Frobenius to the $j$th power on its
unramified part extends while fixing the $p$-power roots in
$\mu_N$, by total ramification of their field. Conjugation of
stable lattices preserves decomposition numbers when both
indices are conjugated.

\subsection{Splitting an induction vector}\label{sec:ind-split}

A block of $A_{\Ocal}$ means a primitive central idempotent
of this order, identified with the corresponding set of simple
modules in characteristic zero. No commutativity of $A$ is required.

\begin{prop}[Integral splitting]\label{prop:ind-split}
Let $x\in A$ and suppose that every twist on $\supp\iota(x)$
has $p$-power order. For each block $C$ of $A_{\Ocal}$ put
\[
 h_C(x)=\sum_{V\in C}\Tr_V(x)\,\ee_{A_V},\qquad
             w_C=\widehat s_p^{-1} h_C(x).
\]
The vectors $w_C$ are mutually orthogonal and satisfy
\begin{equation}\label{eq:ind-split}
  w_C\in\Z^{\Irr\cZ(\D)},\qquad
  \sum_C w_C=\iota(x),\qquad
  \|w_C\|^2=\sum_{V\in C}|\Tr_V(x)|^2.
\end{equation}
If $\iota(x)$ has coefficients zero or one, these vectors
partition its simple constituents.
\end{prop}
\begin{proof}
Both $\iota(x)$ and $\widehat S\iota(x)=h(x)$ are fixed by
the upper unipotents away from $p$, by hypothesis and
\eqref{eq:sphlabels}. It follows that $\iota(x)$ is also
fixed by the lower unipotents there. Thus
$\widehat s_{\ppr}\iota(x)=\iota(x)$ and
$h(x)=\widehat s_p\iota(x)$. Orthogonality, the sum and the
norm formula follow.

Let $P_C$ project onto the coordinates $A_V$ for $V\in C$.
The matrix $\widehat s_p^{-1}P_C\widehat s_p$ is rational.
Indeed it lies in the $p$-power cyclotomic field. Inertia acts
on $\widehat s_p$ by left multiplication by a signed permutation,
which preserves the set of these coordinates. To see this, the
permutation acts on the $A_V$ by Galois conjugation up to
inversion by \eqref{eq:sphlabels}. Inertia preserves the block
idempotent $e_C$, since the conjugate has the same reduction
and two congruent central idempotents coincide. For the latter
assertion, their products with each other's complements are
idempotents in $\p A_{\Ocal}$, hence zero. Inertia acts on the
$p$-power cyclotomic field through its whole Galois group.

Now $w_C$ is rational, integral away from $p$ by integrality of
the traces and Lemma~\ref{lem:field}, and integral at the chosen
place over $p$ since $w_C=\widehat s_{\ppr}\iota(e_C x)$.
Finally $\|w_C\|^2=\langle w_C,\iota(x)\rangle$. If
$\iota(x)_Y\in\{0,1\}$ then each integer
$w_C(Y)(w_C(Y)-\iota(x)_Y)$ is nonnegative, so they all vanish.
\end{proof}

For self-dual $x$ one may use $\widehat s_p$ in place of
$\widehat s_p^{-1}$ with the same blocks. Indeed
$\widehat s_p^2$ commutes with $P_C$ by the local diagonal
action just proved. It fixes $h(x)$ since
$\widehat s_{\ppr}$ fixes $h(x)$ and $\widehat S^2 h(x)=h(x)$.

\subsection{Comparison at two}\label{subsec:dyadic-orders}

Let $\A$ be any
complex fusion category. Write $D=\FPdim(\A)$
and $E=\dim\A$ for its Frobenius--Perron and intrinsic global
dimensions. Apply \mref{sec:dec-columns} to its sphericalization
$\D$, of dimensions $2D,2E$. Recall from \cite[Def.~7.21.9, Cor.~7.21.10 and Rem.~7.21.11]{EGNO}
that each simple has two lifts of opposite nonzero dimensions,
exchanged by the negative lift $\varepsilon$ of the unit.
Tensoring on either side by $\varepsilon$ negates the lift
structure, so the unit constraints downstairs give a half-braiding.
This central lift $J$ has order two, dimension $-1$ and twist
$-1$, since its self-braiding is trivial.

The ordinary and signed orders are $A_\pm=A/(\varepsilon\mp1)$,
where $A=K_0(\D)$ and $A_+=K_0(\A)$. Choose one lift of each
simple, including the unit, as basis in both quotients. The tables
agree modulo two. The unit coefficient gives a perfect trace pairing
in either order since the dual basis consists of the images of the
dual lifts. On either summand upstairs the trace is half that
downstairs, by the idempotents $(1\pm\varepsilon)/2$.
Hereafter $f_V$ denotes the \emph{quotient} codegree, so that
the codegree upstairs is $2f_V$. The quotient codegrees are
integral by the trace-duality argument of Corollary~\ref{cor:dec-support}.
The adjoint on the regular algebra descends to each quotient,
so both trace pairings are positive on $xx^*$ for $x\ne0$.

Fix a dyadic place. Let $D_\pm=(d_{VB})$ be the decomposition
matrices, with columns indexed by the same simple residue modules.
The central element $\varepsilon-1$ has square zero after reduction
and kills all simple modules. Hence the decomposition matrix of
$A$ is obtained by stacking $D_+$ and $D_-$.

\begin{thm}[Dyadic transfer]\label{thm:dec-dyadic}
One has $D_+^{\mathsf t}D_+=D_-^{\mathsf t}D_-$ and, writing
$V\pm$ for the simple modules of $A_\pm$,
\begin{equation}\label{eq:dec-mass}
 Q_B:=\sum_{V+}\frac{d_{VB}}{f_V}
      =\sum_{V-}\frac{d_{VB}}{f_V},\qquad
 \sum_{V+}d_{VB}[FA_V]_-
       =\sum_{V-}d_{VB}[FA_V]_- .
\end{equation}
Reduction matches the dyadic-unit codegrees of the two orders,
preserving both the dimension and the codegree of the simple module.
\end{thm}
\begin{proof}
Choose common lifts of rank-one diagonal matrix units through
the radical of the shared residue algebra. Lift these idempotents
in each order over $\Ocal$, writing $\epsilon_B,\epsilon_C$ for the
result. The corner
$\epsilon_B(A_\pm)_{\Ocal}\epsilon_C$ is a direct summand as
an $\Ocal$-module. Its rank is $\sum_V d_{VB}d_{VC}$ by the
split characteristic-zero decomposition. The reductions of
the two corners agree, giving the matrix identity.

Write $\eta_V=\varphi_V(\varepsilon)=\pm1$.
By Theorem~\ref{thm:dec-fixed}, $\widehat S h_B$ vanishes at
labels of even twist order. At $J$ the contribution of $V$ is
$d_{VB}\eta_V/(2f_V)$ by \eqref{eq:sphlabels}, giving the mass
identity. For any $W$, the ratio
$\widehat S_{J,A_W}/\widehat S_{0,A_W}=\eta_W$ is the dimension
of $J$ times the scalar of double braiding with $A_W$, since
$J^*=J$. Balancing gives $\theta_{JA_W}=\eta_W$.
For signed $W$ evaluate at $JA_W$. Its row on $A_V$ is
$\eta_V\widehat S_{A_W,A_V}$ by character multiplicativity.
Thus \eqref{eq:sphlabels} and symmetry give equal central scalars
on every signed $W$ for the two sums of forgotten classes.

The full matrix order argument of Corollary~\ref{cor:dec-support}
applies to either quotient. A dyadic-unit codegree gives a
column with a single $1$, orthogonal to all other columns.
The matrix identity gives the same property on the opposite
side. Both rows therefore reduce simply to $B$, with dimension
$\dim B$, and \eqref{eq:dec-mass} gives equal codegrees.
\end{proof}

\paragraph{Transfer with a common reduction.}
The Cartan identity and the matching of modules of unit
codegree apply to any two symmetric orders over a complete
discrete valuation ring with isomorphic residue algebras.
Assume both generic algebras are split semisimple and the
residue algebra is split. Define the codegrees for each
perfect symmetrizing trace by $\tau=\sum_V\Tr_V/f_V$.
They are integral by the dual basis argument in
Corollary~\ref{cor:dec-support}. The corner ranks used above
still agree. A module with unit codegree again splits off a
full matrix order. Hence its decomposition column consists
of a single one, orthogonal to all others, in both orders.
In the other order this gives a single simple module of
the same dimension, reducing simply to the same residue
module. On a lifted primitive idempotent for this column
the trace is $1/f_V$, so the matched codegree is a unit too.
If the traces agree in residue the unit codegrees are
congruent. The exact equality in Theorem~\ref{thm:dec-dyadic}
uses the additional identity \eqref{eq:dec-mass}.

\begin{cor}[Even rotations]\label{cor:dec-even}
For $q=2^j$, $j\ge1$, the class
$z_q=\sum_{X\in\Irr\A}\nu_q(\widetilde X)[\widetilde X]_-$
is central and independent of the lifts $\widetilde X$ in $\D$.
For $\sigma$ acting by $q^{-1}$ on the odd part of the roots of
unity of order dividing $N$ and trivially on the dyadic part,
\begin{equation}\label{eq:dec-even}
   \sum_{V-}d_{VB}\frac{\varphi_V(z_q)}{f_V}=\sigma(Q_B)=Q_{B^{(-j)}},
   \qquad
   \sum_B(\dim B)\frac{\sigma(Q_B)^2}{Q_B}
           \le \sum_{X\in\Irr\A}|\nu_q(\widetilde X)|^2.
\end{equation}
For $q=2$ the right side counts the self-dual simples of $\A$.
\end{cor}
\begin{proof}
By adjunction $\iota(\varepsilon x)=J\iota(x)$.
Multiplication of a central label by $J$ negates its dimension
and changes its twist by at most a sign, since the double braiding
scalar squares to one. Thus the vacuum coordinate of
$\widehat S\widehat T^q\iota(x)$ changes sign under
$x\mapsto\varepsilon x$ for every even $q$.
Consequently $\boldsymbol\nu_q$ maps to $0,2z_q$ in the
two orders. Use \eqref{eq:dec-moment} upstairs, with codegrees
$2f_V$, and \eqref{eq:dec-mass}.
The masses $Q_B$ are positive as every column is nonzero
by lifting its nonzero matrix unit. Apply weighted
Cauchy--Schwarz to the first equality in \eqref{eq:dec-even}
and use $\sum_B d_{VB}\dim B=\dim V$. The resulting bound is
\[
    \sum_{V-}\frac{(\dim V)|\varphi_V(z_q)|^2}{f_V}
       =\sum_X|\nu_q(\widetilde X)|^2
\]
by evaluating the unit coefficient of $z_qz_q^*$, with $*$ the
conjugate-linear duality on the signed order. Here central
scalars of $z_q^*$ are the complex conjugates of those of
$z_q$, since the left regular representation respects adjoints.
Finally the lifts of a self-dual
simple are self-dual since their dimensions are opposite and
nonzero. The second rotation is an involution on a space of
dimension one for these lifts and zero otherwise.
\end{proof}

\begin{cor}[Spherical descent and prime support]
\label{cor:dec-odd}
If $D$ has odd absolute norm, $\A$ admits a spherical structure.
For every $\A$ the norms of $D,E$ have the same prime divisors,
including all primes in the norms of codegrees of either order.
If $\A$ is spherical, this common set is the prime support of
its Frobenius--Schur exponent.
\end{cor}
\begin{proof}
Suppose the norm of $D$ is odd. By Theorem~\ref{thm:dec-dyadic}
the Frobenius--Perron character has a signed partner of dimension
one and codegree $D$. Denote its pullback to $A$ by $\psi$.
A scalar character of a fusion ring takes duals to complex
conjugates by the adjoint operation in the regular representation.
Thus
\[
  \sum_{Z\in\Irr\D}|\psi(Z)|^2
       =2D=\sum_{Z\in\Irr\D}\FPdim(Z)^2 .
\]
Perron domination is an equality termwise. The phases
$u_Z=\psi(Z)/\FPdim(Z)$ multiply on all summands of tensor
products by equality in the triangle inequality.
Since $u_\varepsilon=-1$, their squares define a faithful grading
of $\A$ by the finite group of values, say of order $m$.
Each component has the same Frobenius--Perron dimension.
Indeed left multiplication by a simple of degree $g$ sends the
degree-$h$ part of $\sum_X\FPdim(X)X$ to the degree-$gh$ part
times that simple's Frobenius--Perron dimension, by rigidity.
Applying $\FPdim$ gives the assertion. Hence $D/m$ is an
algebraic integer and $m$ is odd. The signs $u_Z^m$ give a grading
of $\D$ whose neutral subcategory contains exactly one lift of
each simple. Forgetting is a tensor equivalence there by the
bijections on simple Hom spaces, transporting the spherical structure.

For a spherical category, the columns of its dimension and
Frobenius--Perron characters have full support by
\eqref{eq:sphlabels}, since every central simple has nonzero
dimension and nonzero image. Their codegrees are $E$ and $D$.
Apply Corollary~\ref{cor:dec-support} and
\cite[Theorem~5.5]{NSexp}. This recovers the categorical Cauchy
theorem of \cite[Theorem~3.9]{BNRW} for $E$.
For arbitrary $\A$, application to the sphericalization
settles every odd prime. Also $E/f_V$ is the dimension of the
induction label upstairs, so is an algebraic integer. In
particular $E/D$ is integral. Even norm for $D$ therefore
forces even norm for $E$, and odd norm for $D$ was settled
by spherical descent.
\end{proof}

\subsection{Congruences modulo higher powers of a prime}\label{sec:higher}

The Frobenius congruence compares two powers of a rotation.
All its powers together determine the weights of its eigenvalues
by Fourier inversion. We give the resulting divisibility by $p^j$.

Return to the induction labels of \eqref{eq:sphlabels} for an
arbitrary spherical category. Use a finite unramified extension of
$\Q_p$ containing the prime-to-$p$ roots of the level, enlarged as
needed. Write $\gamma$ for inverse Frobenius there, extended to
fix the $p$-power roots, and $\sigma_u$ for the automorphism taking
$p$-power roots to their $u$th powers and fixing the unramified
field. Fix compatible $\zeta_{p^r}$ and compatible $m$th roots
of the local twists for $m=1,p,p^2,\ldots$. On vectors $w$
supported on induction labels put
\[
 B_m(w)=\widehat T_p^{1/m}\widehat s_p
                    \widehat T_p^m\widehat s_p w.
\]
In particular $B_1(w)=\widehat s_p w$ by the modular relation.

\begin{thm}[Weighted rotations]\label{thm:higher}
Let $x$ have integral unramified coefficients in the simple
basis. For $0\le r\le j$ put
\[
 b=j-r,\qquad w_r=\gamma^b h(x^{p^b}),\qquad Z_r=B_{p^r}(w_r).
\]
Each $Z_r$ is integral over the unramified base and lies in
its extension by $\zeta_{p^r}$. For all $l\in\Z$,
\begin{equation}\label{eq:higher}
 Z_0+\sum_{r=1}^j\ \sum_{u\in(\Z/p^r)^\times}
       \zeta_{p^r}^{-lu}\sigma_u(Z_r)\equiv0\pmod{p^j}.
\end{equation}
In the modular case $\D=\M$, identify vectors with matrices
as in Theorem~\ref{thm:frob}. Then $w_r=(\gamma^b H_x)^{p^b}$
and, taking ratios of the chosen roots for the two inputs,
\[
 B_m(w)=T_p^{1/m}R_m w R_m^{-1} T_p^{-1/m},
                   \qquad R_m=s_p T_p^m s_p .
\]
\end{thm}

\begin{proof}
First take roots constant on each eigenspace of $\widehat T_p$.
On the complementary factor use the unique roots of order prime
to $p$. Put $G_m(w)=\widehat T^{1/m}\widehat S\widehat T^m
\widehat S w$. At $h(x)$ this is the trace of the rotation for
$x^\vee$, rescaled by the chosen root of the insertion twist,
by the proof of Theorem~\ref{thm:sphfr}. Its $m$th power as an
operator for an object is the identity. The complementary
matrix identity in Proposition~\ref{prop:dec-rot} gives
\[
 G_m(w)=J_m B_m(w),\qquad
 J_m=\widehat s_{\ppr}\widehat\rho_{\ppr}(D(m)).
\]
Indeed the rightmost complementary twist fixes $w$, and the
leftmost cancels the root in $G_m$. The matrices $J_m$ are
unramified and integral with integral inverses. Moreover
$\gamma^b(\widehat S)=\widehat\rho_{\ppr}(D(p^b))^{-1}\widehat S$,
so
\[
 G_{p^r}\big(h((\gamma^b x)^{p^b})\big)=J_{p^j} Z_r .
\]
Here the complementary diagonal commutes with the local
operators, including the root by our choice.

By continuity take the coefficients of $x$ to be sums of
prime-to-$p$ roots of unity. Indeed their reductions include
every nonzero residue, and one can lift one digit at a time.
Form an object $U$ with a copy of $X^\vee$ for each such
summand $\lambda$ at $X$, and let $L$ act on the copy by
$\gamma^j\lambda$. For a fixed insertion let $E$ be the rescaled
rotation on $p^j$ factors of $U$. It commutes with $L^{\otimes p^j}$.
Give each eigenspace of $E$ the weight equal to the trace of
$L^{\otimes p^j}$ on it. These weights are integral and
unramified by the choice of $L$.

The weighted trace of $E^{p^b}$ is the corresponding entry of
$G_{p^r}(h((\gamma^b x)^{p^b}))$. In fact group the factors
into $p^r$ consecutive packets of length $p^b$ as in the proof
of \eqref{eq:sphglobal}. The rescalings agree by compatibility.
Only repeated identical choices of summands in the packets
contribute to the trace. Reversing the order in a packet under
duality simply reindexes the sum over ordered choices. Each
chosen scalar contributes
$(\gamma^j\lambda)^{p^r}=\gamma^b\lambda$. At $r=0$ the
rotation is the identity. This proves the field and integrality
assertions after removing $J_{p^j}$. The weighted trace of
$E^{u p^b}$ is now obtained by $\sigma_u$, which fixes the
weights. Fourier inversion therefore gives $J_{p^j}$ times the
left side of \eqref{eq:higher} as $p^j$ times the weight at
$\zeta_{p^j}^l$. This proves the congruence.

For a different compatible choice each coordinate of $Z_r$
is multiplied by $\zeta_{p^r}^a$ with $a$ independent of $r$.
This replaces $l$ by $l-a$ in that coordinate. Finally in the
modular case $h(x)=H_x$ and the action is conjugation, giving
the stated formula.
\end{proof}

At $p=2$ the congruence has an especially simple coefficient
form. Write $Z_r=\sum_{k=0}^{2^{r-1}-1}\zeta_{2^r}^k z_{r,k}$
for $r>0$ over the unramified base, extending the coefficients
by $z_{r,k+2^{r-1}}=-z_{r,k}$. The expansion is unique by total
ramification. The sum over odd $u$ in \eqref{eq:higher} is
$2^{r-1}z_{r,l}$ by the geometric series. Hence
\[
           Z_0+\sum_{r=1}^j 2^{r-1}z_{r,l}
                                  \equiv0\pmod{2^j}.
\]

\subsection{Descent from the signed dimension orbit}\label{subsec:shortdescent}

Return to the quotient orders of \mref{subsec:dyadic-orders}.
Let $d$ be the ordinary Perron character, $e$ the signed dimension
character and $K=\Q(D)$, of degree $k$. In the signed order call
a simple module \emph{complementary} if it lies outside the
Galois orbit of $e$. Its codegree can be rational even when
its character is irrational.

\begin{prop}[A descent criterion]\label{prop:shortdescent}
All quotient codegrees belong to the totally real abelian
field $K$. Suppose the complementary codegrees are rational.
If $k\le3$ or $D$ is a unit at a dyadic place, then some
Galois conjugate of $\A$ is pseudo-unitary, so $\A$ admits a spherical
structure. No commutativity or equality of
the two dimension character fields is needed.

For $k=2$ the conclusion already follows from
$\Tr_{K/\Q}(1/D)\le\Tr_{K/\Q}(1/E)$, regardless of the
complement. Every complex fusion category of rank at most
three has a pseudo-unitary Galois conjugate.
\end{prop}

\begin{proof}
Write $P=FA_d$, $U_g=FA_{ge}$ for $g$ in the Galois group of
a cyclotomic field containing the character values, which exists by \eqref{eq:sphtrace}.
Both contain the unit once by adjunction and neither contains
$\varepsilon$. Indeed $\varepsilon$ occurs in no $XX^*$ for a
simple lift $X$, hence is absent from $F\iota(\one)$.
For a simple module $V$ of either order, symmetry in
\eqref{eq:sphlabels} gives
\[
 \varphi_V(U_g)=f_V/g(f_V),\qquad
 \beta_V:=\varphi_V(P)=(f_V/D)\,d(FA_V)>0.
\]
For the first identity use $e(FA_V)=E/f_V$. The ratios
$f_V/g(f_V)$ are units, by applying the identity also to
$g^{-1}$ and conjugating. Thus every codegree is a $d$-number,
meaning that its conjugates are associates.
If $gD=D$ then $d(U_g)=1$, so $U_g=\one$ and $g$ fixes
all the codegrees. These are totally positive by the trace
pairing on both orders. This proves the field assertion.
In particular $\alpha=E/D=\beta_e$ is a totally positive
algebraic integer, and $K\subseteq\Q(e)$.

In general $E\le D$ and equality gives a positive spherical
structure \cite[Props.~8.21--8.23]{ENO05}. One can transport a
spherical structure back along a field automorphism. If $D$ is
rational, $\alpha$ is a positive integer at most one. If $D$
is irrational and a dyadic unit, it occurs as a signed codegree by
Theorem~\ref{thm:dec-dyadic}. The corresponding module lies in the orbit of $e$,
so some conjugate of $E$ is $D$, as required.

Now let $k=2,3$, with no assumption yet on the complement.
Transport the category to maximize $E$. Now $q=1/E$ and $\alpha$ are both least at
the chosen embedding, the latter since
$E/g(E)=e(U_g)\le d(U_g)=D/g(D)$.

In degree two, write $x=1/D$ and use primes for conjugation.
If $x+x'\le q+q'$ then $x\le q\le q'$ gives
\[
       xx'\le x(q+q'-x)=qq'-(q-x)(q'-x)\le qq'.
\]
But $xx'/(qq')$ is the positive integral norm of $\alpha$.
Hence equality holds and $x=q$.

Suppose now that all complementary codegrees are rational.
Put $m=[\Q(e):K]$. In the signed unit coefficient $\tau(P)=1$ the dimension
orbit contributes $m\Tr_{K/\Q}(q\alpha)$. On each complementary
orbit the $\beta_V$ are conjugate positive algebraic integers
with mean at least one, and $(\dim V)/f_V$ is constant.
Comparison with $\tau(\one)=1$ gives
$\Tr_{K/\Q}(q\alpha)\le\Tr_{K/\Q}(q)$, settling degree two.
In degree three $U_g$ acts as one on the complement, so
\[
 m\Tr_{K/\Q}\big((g(q)-q)\alpha\big)=\tau(U_gP)-1\ge0,
\]
since $\tau(U_gP)$ is a sum of positive terms and is integral.

If $\alpha<1$ then $\alpha$ is irrational and generates $K$.
Order the embeddings by increasing $q_i$, with the chosen
embedding first at $i=0$. In degree three the cyclic shift
$i\mapsto i-1$ modulo $k$ comes from a field automorphism.
Using it in the last inequality gives
\[
   0\ge \sum_i(q_i-q_{i-1})\alpha_i
       =\sum_{i=1}^{k-1}(q_i-q_{i-1})(\alpha_i-\alpha_0).
\]
Since $\alpha_i>\alpha_0$ for $i>0$, $q$ is rational. Thus
$\Tr_{K/\Q}\alpha\le k$, impossible by strict arithmetic--geometric
mean and the positive integral norm of $\alpha$.

Finally in rank at most three, irrational $D$ forces the
signed dimension orbit to have at least two members since
$K\subseteq\Q(e)$. Hence $k\le3$ and at most one complementary
module remains. Its codegree is rational by uniqueness.
\end{proof}

\begin{prop}[Fields and sign gradings]\label{prop:signfields}
Let $\mathcal G$ be the group of sign functions on simples
of $\A$ that multiply on every summand of a product.
Both $\Gal(\Q(d)/K)$ and $\Gal(\Q(e)/K)$ embed in
$\mathcal G$. For a simple module $V$ of either quotient
of dimension $m_V$, and a cyclotomic automorphism $g$,
\[
        m_V f_V\le D,\qquad
        f_V/g(f_V)\le D/g(D).
\]
If $\mathcal G$ is trivial, $D$ occurs as a signed
codegree exactly when $\A$ admits a spherical structure.
With no nontrivial grading at all, $D$ occurs just once
in the ordinary order.

If $g$ fixes $\alpha=E/D<1$, the constituents of $U_g$
in the proof of Proposition~\ref{prop:shortdescent} project
into a proper fusion subcategory. For any proper fusion
subcategory of rank $b$, the field generated by its simple
Perron dimensions has degree at most
$\min(b,\rank\A-b)$.
\end{prop}

\begin{proof}
Suppose $g$ fixes $D$. The real values $g(d_X)$ have the
same sum of squares as the $d_X$ and are bounded in modulus
by them. The signs $g(d_X)/d_X$ therefore multiply on
constituents by equality in the triangle inequality.

For the signed character, $A_{ge}$ lies over the unit by
Proposition~\ref{prop:shortdescent}. It is invertible and
self-dual since $ge$ takes real values. Its half-braiding is
a tensor automorphism of the identity of the sphericalization,
with signs $s_Z$ on its simples. At $\varepsilon$ the sign
is one, since $\widehat S_{A_{ge},J}/\widehat S_{0,J}=1$
by \eqref{eq:sphlabels}. Thus signs descend to $\A$.
For a central simple $Y$ the double braiding with $A_{ge}$
is scalar. Its image is this automorphism on $FY$, so for
every constituent $Z$ of $FY$,
$\widehat S_{A_{ge},Y}=s_Z\widehat S_{0,Y}$.
Apply \eqref{eq:sphtrace} to $Z$ to obtain $g(e_Z)=s_Ze_Z$.
In both cases the signs determine the automorphism, and
they are rational so composition multiplies them.

For the first inequality the sum of $ZZ^*$ over one lift
per simple acts in $V$ by $m_V f_V$. Indeed this is the
Casimir for the unit trace, and in matrix units the dual
of $E_{ij}$ in this factor is $f_V E_{ji}$. On the full
regular algebra upstairs this nonnegative element has Perron
eigenvalue $D$. The second inequality follows by the same
domination applied to $U_g$.

In particular any module of codegree $D$ is one-dimensional.
Its phases relative to the Perron character give a grading,
as in Corollary~\ref{cor:dec-odd}. For an ordinary character
this grading is on $\A$ itself, proving uniqueness under the
stated hypothesis. For a signed character the squares of the
phases give a cyclic grading of $\A$, necessarily of odd order
if $\mathcal G$ is trivial. The argument of that corollary now
gives a spherical structure. Conversely a spherical structure
selects lifts closed under products and duals, identifying the
signed order with the ordinary one.

If $g(\alpha)=\alpha$ then $e(U_g)=d(U_g)$. Thus every
constituent is a lift attaining its positive Perron dimension.
These lifts are closed under duals and all summands of products
by the triangle inequality. They project onto a proper
subcategory when $E<D$. Finally a proper fusion subcategory
acts on its simple basis and also on the complement by rigidity.
On each space its Perron character occurs by the dimension
vector, and so do all its conjugates by rationality. Counting
these characters gives the claimed degree bound.
\end{proof}

\section{Small defects and the conductor}\label{sec:small}

For a label of defect strictly between zero and one half, its
eigenvalue in the linear lift $t_p$ determines the representation
on the entire block.
If the label is the tensor unit, it also determines a modular
tensor factor.

\subsection{The conductor and the first two cases}

The threshold in this section can be read in the character fields.
We give the order argument for a commutative finite free order $A$
over a complete discrete valuation ring $\mathfrak o$ of characteristic
zero, with separable generic algebra $\prod_i L_i$ over its fraction
field $F$. We require a perfect trace pairing $\tau(xy)$, writing
\[
              \tau(x)=\sum_i\Tr_{L_i/F}(x_i/f_i).
\]
This includes the unit coefficient of a commutative fusion ring.
It also includes the ordinary and signed orders of
\mref{subsec:dyadic-orders} whenever commutative. Neither positivity
of the structure constants nor a choice of spherical signs is needed.
Write $\mathcal O_i$ for the integers of $L_i$, $\mathfrak D_i$
for the different and $\mathcal O'=\prod_i\mathcal O_i$.
The symbol $\sharp$ denotes the lattice dual for this pairing.

\begin{prop}[Conductor and a residue field quotient]\label{prop:glue}
The conductor and index satisfy
\begin{align}
 (A:\mathcal O')&=(\mathcal O')^\sharp
                 =\prod_i f_i\mathfrak D_i^{-1},\label{eq:ordconductor}\\
 \operatorname{disc}(\mathcal O'/\mathfrak o)
           [\mathcal O':A]^2&=\prod_i N_{L_i/F}(f_i)\mathfrak o,
                  \label{eq:index}
\end{align}
where the index is an ideal. The intersection of $A$ with any
set of factors, zero on the others, is the dual of its projection
to those factors.

Suppose a local block projects onto $\mathcal O_i$ and
$f_i\mathfrak D_i^{-1}$ is its maximal ideal. Then the block has
exactly two field factors and is their fiber product over the
common residue field. The other projection is also maximal and
has the same maximal-ideal condition.
\end{prop}
\begin{proof}
By self-duality $x\mathcal O'\subset A$ if and only if
$\tau(x\mathcal O')\subset\mathfrak o$, giving
\eqref{eq:ordconductor}. The intersection assertion follows by
testing against $A$. Taking the determinant of the trace pairing
on $A$ gives \eqref{eq:index}.

Write $B$ for the projection of the block to all factors but $i$.
By the intersection assertion the common quotient in the fiber
product is
$\mathcal O_i/\mathcal O_i^\sharp\simeq B/B^\sharp$.
It is a field, so $B$ is nonzero and local with maximal ideal
$\mathfrak m=B^\sharp$. By duality
$(\mathfrak m:\mathfrak m)=(B:B)=B$.
For a uniformizer $\pi$ of $\mathfrak o$, lift a nonzero element
of the socle of $B/\pi B$ and divide by $\pi$. The resulting
$y\notin B$ satisfies $y\mathfrak m\subset B$, whence
$y\mathfrak m=B$ by the endomorphism equality.
Thus $\mathfrak m$ is generated by a nonzerodivisor.
The one-dimensional regular local ring $B$ is a discrete valuation
ring, hence the full ring of integers of a single factor.
\end{proof}

Take $F$ to be the maximal unramified subfield of a finite Galois
splitting field over $\Q_p$, enlarging the unramified base of the
order accordingly. Each $L_i$ is totally ramified of degree $e_i$,
and its characters form one inertia orbit. The residue field $k$
now splits the reduced order. Write $d_i'$ for the different
exponent in $L_i$ and put
\[
                  c_i=e_i v(f_i)-d_i'.
\]
These nonnegative integers are the exponents in
\eqref{eq:ordconductor}. In particular the description applies
to geometric blocks.

\begin{lem}[The first two conductor exponents]\label{lem:smallorder}
If $c_i=0$, the entire block is $\mathcal O_i$. If $c_i=1$, the
entire block has two inertia orbits $i,j$ with $c_j=1$, and is
$\mathcal O_i\times_k\mathcal O_j$.

In particular if $v(f_i)<1$, the block consists of one inertia
orbit of size $e_i$ and
\[
       p\nmid e_i,\qquad v(f_i)=1-1/e_i,\qquad
       \bar A_{\rm block}\simeq k[z]/(z^{e_i}).
\]
If $v(f_i)=1$, the two-orbit case holds for tame $L_i/F$.
For wild $L_i/F$ one must have $d_i'=e_i$ and $c_i=0$.
\end{lem}
\begin{proof}
When $c_i=0$, the conductor contains the entire factor.
When $c_i=1$, it contains the maximal ideal, and scalars
supply the residue field. Apply Proposition~\ref{prop:glue}.

In a totally ramified extension of degree $e$ the powers of
a uniformizer through degree $e-1$ form an integral basis,
by their distinct valuations modulo $\Z$. Its minimal
polynomial is Eisenstein. In the derivative at this root,
the leading term has valuation at least $(e-1)/e$, with equality
precisely when $p\nmid e$, and all other terms have valuation at
least one. The discriminant is up to sign the norm of this
derivative, giving $d_i'\ge e_i-1$ with equality exactly in
the tame case. Now use $c_i\ge0$ and reduce the Eisenstein
polynomial to obtain the assertions.
\end{proof}

\begin{cor}[Frobenius for a pair of orbits]\label{cor:pairfr}
In the two-orbit case, put $e=e_i$ and $e'=e_j$. The reduced
block has Loewy length $1+\max(e,e')$. For $q=p^a$ its subspace
of $q$th powers has dimension
\[
  1+\lfloor e/q\rfloor+\lfloor e'/q\rfloor-
           \mathbf 1_{\{q\mid e,\ q\mid e'\}} .
\]
\end{cor}
\begin{proof}
In the fiber product take $x=(\pi_i,0)$ and $y=(0,\pi_j)$ for
uniformizers of the two fields. After reduction $xy=0$, and
$x^e$ and $y^{e'}$ are nonzero scalar multiples of each other.
Indeed $(p,0)$ and $(0,p)$ reduce to opposite, nonzero elements,
each annihilated by the maximal ideal, and the two powers differ
from these elements by units. The powers up to these exponents
together with $1$ span by the integral bases. The dimension $e+e'$
leaves only the indicated relation. Taking $q$th powers over
the perfect residue field proves the formula.
\end{proof}

\subsection{The sine matrix}

\begin{thm}[Small positive defects]\label{thm:small}
In a modular category suppose $0<\delta_i<1/2$ and let $B$
be the block of $i$. Then $p\ge5$ and
\[
       |B|=(p-1)/2,\qquad \delta_j=d_B=
             \frac{p-3}{2(p-1)}\quad(j\in B).
\]
For the chosen linear lift put $\zeta=\exp(2\pi\mathrm i/p)$.
Write $(t_p)_{ii}=\zeta^r$. Then $r\ne0$ modulo $p$. There
is a signed coordinate basis of $B$ indexed by representatives
$u\in\FF_p^\times/\{\pm1\}$ in which
\begin{equation}\label{eq:smallmatrix}
 (t_p)_{uu}=\zeta^{ru^2},\qquad
 (s_p)_{uv}=
 \frac{\zeta^{-2ruv}-\zeta^{2ruv}}{G_r},
 \qquad G_r=\sum_{x\in\FF_p}\zeta^{rx^2}.
\end{equation}
\end{thm}

\begin{proof}
By Lemma~\ref{lem:smallorder}, inertia acts transitively on $B$
and $e=|B|>1$ is prime to $p$. Its orbit size divides
$\varphi(p^a)$ by the cyclotomic field of definition, hence
$e\mid p-1$. By Corollary~\ref{cor:singleton},
$\varphi(p^a)(e-1)/(2e)$ is integral. This excludes $p=2$,
and for odd $p$ gives $e\mid(p-1)/2$.

Write $D_u$ for the local diagonal at a unit $u$ modulo
$p^a$. The signed permutations $D_u$ induce the inertia
action up to inversion. If $(t_p)_{ii}$ has order $p^b$,
its orbit under the squares of units is the spectrum on
$B$, since
$D_u t_p D_u^{-1}=t_p^{u^2}$.
A scalar $t_p$ on $B$ is impossible. The group is generated
by the upper unipotents and their conjugates, so $s_p$
would also be scalar there, contrary to
Corollary~\ref{cor:graph}. Thus $b\ge1$ and
$\varphi(p^b)/2\le e$. This forces $b=1$, $e=(p-1)/2$
and $p\ge5$. The defect formula follows.

We compute the matrix to fix both its scale and its signs.
The subgroup $u\equiv1\bmod p$ fixes every label in $B$
and has odd order, so acts trivially even with the signs.
By $\sigma_u(s_p)=D_u s_p$ the entries on $B$ belong to
$\Q(\zeta)$. Choose the signed basis $D_u^{-1}\mathbf e_i$,
one vector for each representative, including $u=1$.
With $w=(s_p)_{ii}$ the entry at $u,v$ in this basis is
$\sigma_{uv}(w)$, since $s_p D_v^{-1}=D_v s_p$.

Now $G_r\overline{G_r}=p$, by summing over $x-y,x+y$
in the squared modulus. The quotient $\overline{G_r}/G_r$
is a sign, by counting squares in $\FF_p$. Theorem~\ref{thm:lead}
gives $v(G_rw)=1/(p-1)$. At other primes $w$ is integral by
Theorem~\ref{thm:integral}. Hence $z=G_rw$ lies in $\Z[\zeta]$.
Write $z=\sum_{j=0}^{p-1}b_j\zeta^j$ with $b_j\in\Z$.
The sum of the coefficients is divisible by $p$ by reduction
at $1-\zeta$. Subtracting a common integer, take
$\sum b_j=0$. Row unitarity and the two occurrences of each
label under the units modulo $p$ give
\[
      2p=\Tr_{\Q(\zeta)/\Q}(z\bar z)=p\sum_j b_j^2 .
\]
Thus $z$ is a difference of two distinct powers. Complex
conjugation on $w$ acts by a sign, since $D_{-1}$ fixes the
label. The same holds for $z$, so
$z=\zeta^c-\zeta^{-c}$ for some $c\ne0$.
Here the expression with coefficient sum zero is unique.

In the chosen basis, $\sigma_{uv}(G_r)/G_r$ is the quadratic
character of $uv$. Absorb its two factors into the signs
of the basis vectors. The matrix entries are now
$(\zeta^{cuv}-\zeta^{-cuv})/G_r$. The $(1,1)$ entry of
$s_p t_p s_p=t_p^{-1}s_p t_p^{-1}$, after completing the
square and multiplying by $G_r$, gives
\[
 \zeta^{-c^2/(2r)}
    \big(\zeta^{-c^2/(2r)}-\zeta^{c^2/(2r)}\big)
           =\zeta^{-2r}(\zeta^c-\zeta^{-c}).
\]
The two differences are nonzero and purely imaginary. Their
ratio is a real $p$th root of unity, hence one. It follows that
$c^2=4r^2$ and then $c=-2r$ in $\FF_p$, proving
\eqref{eq:smallmatrix}.
\end{proof}

\subsection{Centers and the principal block}

\begin{cor}[The gap for centers]\label{cor:gap}
If $(t_p)_{00}=1$,
each label has defect zero or at least $1/2$. In particular
this holds at every prime for the Drinfeld center of a
spherical fusion category.
\end{cor}
\begin{proof}
Every block contains a height-zero label with $(\theta_i)_p=1$
by Corollary~\ref{cor:prescribed}. Its $t_p$ entry is then
$(t_p)_{00}=1$, which is impossible in a block of small positive
defect by Theorem~\ref{thm:small}. For a center use the canonical lift.

\end{proof}

\begin{thm}[The boundary at one half]\label{thm:half}
Assume $(t_p)_{00}=1$, as for the canonical representation of
a spherical center.
\begin{enumerate}[(i)]
\item At $p=2$ every label satisfies $\delta_i=0$ or $\delta_i\ge1$.
\item At an odd prime, if $\delta_i=1/2$ then the whole block has
defect $1/2$ and height zero. It consists of two tame inertia
orbits. On one the $p$-part of the twist is one. On the other,
the values are a primitive $p$th root raised to the nonzero
squares modulo $p$, each occurring once or twice.
\end{enumerate}
In (ii) Corollary~\ref{cor:pairfr} gives the Frobenius ranks from
the two orbit sizes alone.
\end{thm}
\begin{proof}
Here $t_p=T_p$. In any positive-defect block some entry of $t_p$
is one, even at height zero, by Corollary~\ref{cor:prescribed}.
Some other entry is different from one, since otherwise the local
group acts trivially. The inertia action raises these entries to
squares of units. Thus there are at least two inertia orbits, and
each conductor exponent $c_i$ is positive by Lemma~\ref{lem:smallorder}.
These are the orbits of the characters of the fusion algebra.
The local Galois formula preceding Lemma~\ref{lem:field} identifies
the inertia permutations with those of $D_u$, up to inversion.

First suppose $p$ is odd and $\delta_i=1/2$. The lemma gives
$c_i=1$ and exactly two orbits. Write $J$ for the orbit with
nontrivial $t_p$ entries. Its defect is at most $1/2$ since the
other orbit contains a label of maximum defect. By
Corollary~\ref{cor:gap} it is $1/2$. Thus $J$ is tame, so its
size divides $p-1$ by cyclotomicity. If its twist entries have
order $p^b$ in $t_p$, the number of distinct entries is
$\varphi(p^b)/2$. Hence $b=1$.

On this block $D_u$ depends only on $u$ modulo $p$. Indeed for
the local unipotents of \mref{sec:frob} use
\begin{equation}\label{eq:diagword}
                D(u)=U(u)L(-u^{-1})U(u)\mathsf s ,
\end{equation}
and conjugate upper unipotents by $\mathsf s$ to obtain the
lower ones. Both orbits are therefore tame. Both have conductor
exponent one, so on each $v(f)=1$. This proves (ii).

Now take $p=2$. An inertia orbit of size $e$ corresponds to
the fixed field of a subgroup $H$ of index $e$ in
$G=(\Z/2^a)^\times$ acting on $F(\zeta_{2^a})$ over the
unramified field $F$. Take $a\ge3$, inflating if necessary.
Its different exponent $d'$ satisfies
\[
 \frac{d'}e=\frac1{|G|}\sum_{u\in G\setminus H}2^{v_2(u-1)}
 \ \ge\ 2(1-1/e)+2\max\{0,1/2-1/e\}.
\]
Indeed $\zeta_{2^a}-1$ is a uniformizer in the top field.
For the full and relative extensions, the derivative of its
minimal polynomial is the product of differences with its
other conjugates. The valuations of these differences are
$2^{v_2(u-1)}/|G|$. Subtraction gives the formula by transitivity
of the different. For the bound count all terms and then those
with $u\equiv1\bmod4$.

If $0<\delta_i<1$, we have $d_i'<2e_i$ and $c_i\ge1$.
The bound excludes $e_i\ge4$. At $e_i=2$ we must have
$d_i'=2$ and $v(f_i)=3/2$, since $e_i v(f_i)$ is an integer
strictly below four. Equality forces $H=\{u:u\equiv1\bmod4\}$.
This group is generated by $5$, as follows by squaring and
using $v_2(5^{2^j}-1)=j+2$. By the local Galois formula, each
entry of row $i$ of $s_p$ is fixed or negated by $\sigma_5$.
Since $\sigma_5(\zeta_8)=-\zeta_8$, each entry lies in
$\Q(\I)$ or $\zeta_8\Q(\I)$. Its valuation cannot be $-3/4$,
contradicting Theorem~\ref{thm:lead}.

Thus every label of positive defect below one has $e_i=1$,
$v(f_i)=1$ and $c_i=1$. Again there are two orbits, and the one
with nontrivial $t_p$ entries has defect below one. Hence it is
a singleton. Write $z$ for its $t_p$ entry. On the whole block
$\det s_p=z^{-3}$ by the word for the Weyl element in
\eqref{eq:word}, using the linear lift. Since $s_p^4=1$, we
obtain $z^4=1$. Equation~\eqref{eq:diagword} shows that $D_u$
on the block depends only on $u$ modulo four. Thus
$\sigma_u(s_p)=D_u s_p$ puts the entries on the block in
$\Q(\I)$. The singleton's row is real or purely imaginary,
since $\overline{s_p}=s_p^{-1}=D_{-1}s_p$ by symmetry and
unitarity. In $\Q(\I)$ all these entries have integral valuation
when nonzero, contradicting the row minimum $-1/2$.
\end{proof}

In particular if $\D$ is spherical and $Y$ is a central simple,
\[
 v_2\bigl(\dim(\D)/\dim(Y)\bigr)=0
              \quad\text{or}\quad
 v_2\bigl(\dim(\D)/\dim(Y)\bigr)\ge1.
\]
Taking $Y=A_V$ gives the same alternative for every formal
codegree of $K_0(\D)$, without a commutativity assumption.

\begin{thm}[Half defect at odd primes]\label{thm:halfodd}
Suppose $p$ is odd, $(t_p)_{00}=1$ and a block contains a label
of defect $1/2$. The sizes of its two inertia orbits in Theorem~\ref{thm:half},
with the orbit where $t_p=1$ first, are
\[
              (1,p-1)\qquad\text{or}\qquad (2,(p-1)/2).
\]
Let $\zeta=\exp(2\pi\I/p)$ and fix an entry
$\zeta^r$ of $t_p$ on the second orbit. In the first case
index the block by $u\in\FF_p$, in the second case index the
second orbit by $u\in\FF_p^\times/\{\pm1\}$. In each case the
indexed diagonal entries of $t_p$ are $\zeta^{ru^2}$.

Write $G=\sum_{x\in\FF_p}\zeta^{rx^2}$ and use $J$ for all-ones
matrices of the indicated sizes. In signed coordinate bases the
first case has the Fourier matrix
\[
                s_p|_B=G^{-1}(\zeta^{-2ruv})_{u,v\in\FF_p},
\]
and the second has the cosine matrix
\[
  s_p|_B=
  \begin{pmatrix}
    I_2+(G^{-1}-1)J/2 & G^{-1}J\\
    G^{-1}J & G^{-1}(\zeta^{2ruv}+\zeta^{-2ruv})_{u,v}
  \end{pmatrix}.
\]
\end{thm}

\begin{proof}
Use Theorem~\ref{thm:half}. Write $A$ for the orbit with $t_p=1$
in the block $B$ and $C$ for the other. Since $D_u$ depends only
on $u\bmod p$, the local Galois formula puts $s_p|_B$ in $\Q(\zeta)$.
Put $e=|A|$ and $h=(p-1)/2$. Then $|C|=h$ or $2h$.
Theorem~\ref{thm:bound} gives $|B|\le p$, forcing $e=1$ if
$|C|=2h$.

Put $Z=G s_p|_B$. All entries of $Z$ are algebraic integers
and units at $p$, by Theorems~\ref{thm:lead} and~\ref{thm:integral}
and $G\overline G=p$. The Galois action on $Z$ is by signed
permutations of the rows, or of the columns, transitive on the
indices in each orbit. Indeed Galois sends $G$ to $\pm G$.
Whenever the associated permutation fixes a row index the
automorphism fixes that row entrywise, since negation of a unit is impossible on reduction
in the totally ramified field at the odd prime $p$.
The analogous assertion holds for columns.

\emph{The Fourier case.}
Let $|C|=2h$. Then $|B|=p$ and all entries of $Z$ have modulus
one by Theorem~\ref{thm:localalg}. Label the point of $A$ by
$0$ and use the regular inertia action on $C$ to label its
points by units. Use $D_u^{-1}$ on the initial point of twist
$\zeta^r$ to obtain the point indexed by $u$.
The row on $A$ is rational. By signs make $Z_{0u}=1$ for
$u\ne0$. In $Zt_p Z=G t_p^{-1} Z t_p^{-1}$ the $(0,0)$
entry gives $1+G-1=G Z_{00}$, so $Z_{00}=1$.
Thus $\sigma_v(Z_{i,u})=Z_{i,uv}$, since the first row removes
the column signs. By symmetry and Kronecker's theorem the
remaining entries are $\epsilon\zeta^{cuv}$ for $u,v\ne0$,
with $\epsilon=\pm1$. Orthogonality to row zero forces
$c\ne0$ and $\epsilon=1$. Completing the square in the same
modular identity gives
\[
       -c^2(u+v)^2/(4r)=-r(u^2+v^2)+cuv\qquad\text{in }\FF_p .
\]
Take $u=1,v=-1$ to obtain $c=-2r$.

\emph{The cosine case.}
Let $|C|=h$. The columns of $Z$ indexed by $C$ are real, since their $t_p$
entries are distinct and the automorphism $-1$ fixes their indices.

If $e=1$, the row of $Z$ on $A$ consists of ordinary integers, say $u$
on $A$ and $\pm v$ on $C$. The entry on $A\times A$ in
$s_p t_p s_p=t_p^{-1}s_p t_p^{-1}$ gives
\[
               u^2+(G-1)v^2/2=Gu .
\]
Since $G^2=\pm p$, this implies $2u^2=v^2$, an impossibility.

For $z=\sum_{j=0}^{p-1} b_j\zeta^j\in\Z[\zeta]$ one has
\[
       \Tr_{\Q(\zeta)/\Q}(z\bar z)=\sum_{i<j}(b_i-b_j)^2 .
\]
For nonzero $z$ other than $\pm\zeta^c$ this is at least
$2(p-2)$. Indeed if all but one coefficient agree the exceptional
difference has modulus at least two. Otherwise at least $2(p-2)$
pairs have unequal entries, since the multiplicities sum to $p$
and none exceeds $p-2$. For $p\ge5$, equality requires two equal
exceptions differing by one from the common value, with the
roles of the values allowed to interchange. In the real case
this gives $z=\pm(\zeta^c+\zeta^{-c})$ with $c\ne0$.
For $p=3$ the real entries of trace norm two are $\pm1$,
of the same displayed form.

For $a\in A$, $b\in C$ the sum of squared moduli of the $A$ entries
in row $a$ is at least $e$ by transitivity and the norm inequality.
Thus
\[
       \tfrac12\Tr(Z_{ab}\overline{Z_{ab}})
           =\sum_{k\in C}|Z_{ak}|^2\le p-e .
\]
If $e>2$, the entire rectangle $Z_{A,C}$ consists of signs.
Its rows are proportional by Galois transitivity. The space of
vectors supported on $A$ whose $s_p$ images are supported on $A$
then has dimension $e-1$. Both upper and lower unipotents fix this
space pointwise, so it is fixed by the local group. The signed
diagonal action is transitive on $A$ and has fixed space there
of dimension at most one. This contradiction proves $e=2$.

The rectangle still consists of signs. Otherwise the trace estimate
is an equality, giving $Z_{ab}=\pm(\zeta^c+\zeta^{-c})$.
Its degree is $h$, at most two by the row stabilizer. Only $p=5$
remains. Here $-1$ fixes both orbit indices on $A$ as well, since
it is a square. Thus all entries of $Z$ and also $G$ are real.
In the $(a,a)$ entry of $Zt_p Z=G t_p^{-1} Z t_p^{-1}$,
the two primitive $t_p$ entries are conjugate, whereas the squares
of the corresponding entries in row $a$ are distinct, being
$(\zeta+\zeta^{-1})^2$ and $(\zeta^2+\zeta^{-2})^2$.
The left side has nonzero imaginary part, a contradiction.

By proportionality we can choose the signs so that $Z_{A,C}=J$.
In this basis $\sigma_v(Z_{i,u})=Z_{i,uv}$ on columns indexed by
$C$, since the signs are determined by the rectangle. The sum
of squared moduli in each row of $Z_{C,C}$ is $p-2$.
The equality case of the trace estimate therefore gives
\[
          Z_{u,v}=\epsilon(\zeta^{cuv}+\zeta^{-cuv})
          \quad(\epsilon=\pm1,\ c\ne0).
\]
The difference of the two basis vectors on $A$ is fixed by the
local group as above. Orthogonality with the rows on $C$ gives
row sum $\epsilon$ on $Z_{A,A}$, since each row sum on $Z_{C,C}$
is $-\epsilon$. On the constant line of the $A$-corner the
relation $Zt_p Z=G t_p^{-1}Zt_p^{-1}$ gives
$\epsilon^2+G-1=G\epsilon$, hence $\epsilon=1$.
In the rectangle the same relation gives
\[
     1+\sum_{v\in\FF_p^\times/\{\pm1\}}
        (\zeta^{cuv}+\zeta^{-cuv})\zeta^{rv^2}
       =G\zeta^{-ru^2}.
\]
Completing the square yields $c^2=4r^2$, proving the matrix formula.
\end{proof}

\begin{cor}[Induction at half defect]\label{cor:halfinduction}
In the notation of \eqref{eq:sphlabels} suppose $p$ is odd and
$v(f_V)=1/2$. The geometric block of $A=A_V$ in $\cZ(\D)$
has the second form of Theorem~\ref{thm:halfodd}. Its two labels
of local twist one are $A$ and $A'=A_{V'}$, interchanged by
inertia. For each of the other $(p-1)/2$ labels $Y$,
\begin{equation}\label{eq:halfforget}
           [FY]=\epsilon\bigl([FA]-[FA']\bigr),
           \qquad \epsilon\in\{1,-1\},
\end{equation}
with the same sign for all $Y$. Moreover
$\widehat S_{X,A}+\widehat S_{X,A'}=0$ whenever
$(\theta_X)_p\ne1$. In particular, if $v(\dim\D)=1/2$, take
$A=\one$ and obtain $[FY]=[FA']-[\one]$ in the principal block.
\end{cor}
\begin{proof}
The defect of $A$ is $v(f_V)$ by \eqref{eq:sphlabels}.
Inertia permutes the induction labels by conjugation on their
characters $\varphi_V\circ F$. It moves $A$, since its vacuum
entry $1/f_V$ has nonintegral valuation. Thus the orbit of
local twist one has size two by Theorem~\ref{thm:halfodd}.

Let $P$ project to all labels of local twist one and write
$C=\widehat s_p$, $H=\widehat s_{\ppr}$. The vector
$\iota(\one)$ is fixed by $\widehat S,\widehat T$ by
\eqref{eq:sphlabels} and \eqref{eq:sphtrace}, hence also by $C$.
Its component on this block is
$(\dim V)(\ee_A+\ee_{A'})$. In the signed basis of the cosine
formula the fixed line supported on the first two positions
is their difference. The two signs there must therefore be
opposite. Returning to the original basis gives
\[
 C(\ee_A+\ee_{A'})=\ee_A+\ee_{A'},\qquad
 PC\ee_Y=\pm G^{-1}(\ee_A-\ee_{A'})
          =\pm PC(\ee_A-\ee_{A'}).
\]
Since $H$ commutes with $P$ and $\widehat S=HC$, the first
identity gives the assertion for $X$. Read the second, after
applying $H$, at each induction label $A_U$. By symmetry and
\eqref{eq:sphlabels} this gives \eqref{eq:halfforget} under
every central character $\varphi_U$, with sign depending at
most on $Y$. All the classes in the formula are central.
Semisimplicity gives equality of classes, and positivity of
Frobenius--Perron dimension fixes the sign. For $A=\one$ it
must be negative, since $FA'$ contains the unit.
\end{proof}

\begin{cor}[Indicators at half defect]\label{cor:halfrotate}
Keep the notation of Corollary~\ref{cor:halfinduction}.
For $q=p^j$, $j\ge1$, let $\sigma$ fix the $p$-power roots
in $\Q(\zeta_N)$ and act by the inverse of $q$ on the roots
of prime-to-$p$ order. With $G$ from Theorem~\ref{thm:halfodd},
\begin{equation}\label{eq:halfrotate}
  2\boldsymbol\nu_q^A
    =(1+\overline G)[F(\sigma A)]
     +(1-\overline G)[F(\sigma A')].
\end{equation}
Interchange $A,A'$ for the other formula. When $A=\one$
this determines the ordinary indicator of every simple object.
\end{cor}
\begin{proof}
Put $x_\pm=\ee_A\pm\ee_{A'}$ and use $C,H,P$ as above.
Then $PCx_\pm=a_\pm x_\pm$ with $a_+=1$, $a_-=1/G$.
Also $C\widehat T_p^q Cx_\pm=C^2x_\pm=b_\pm x_\pm$
where $b_+=1$ and $b_-=p/G^2$. Indeed $\widehat T_p^p$
is trivial on the block. On $x_-$ the second application
of the cosine matrix cancels the other coordinates and gives
$(1+2\cdot(p-1)/2)/G^2$.

At a row $A_U$, the complementary product
$H\widehat T_{\ppr}^q H$ on $x_\pm$ gives
$\sigma(Hx_\pm)$ by the matrix identity in the proof of
Proposition~\ref{prop:dec-rot}, since both endpoints have
twist one. At this row $\widehat S x_\pm=a_\pm H x_\pm$
since $H$ preserves $P$. Thus
\[
 (\widehat S\widehat T^q\widehat S x_\pm)_{A_U}
     =(b_\pm/a_\pm)\,\sigma\big((\widehat S x_\pm)_{A_U}\big).
\]
The two factors are $1$ and $\overline G$.
Galois acts without signs on induction columns by
\eqref{eq:sphlabels}. Use symmetry and \eqref{eq:dec-indicators},
then separate the central classes as before.
\end{proof}

\begin{cor}[An induction norm bound]\label{cor:halftrace}
Under the hypotheses of Corollary~\ref{cor:halfinduction}, let $X$
be simple with $\Tr_V(X)\ne\Tr_{V'}(X)$. Then
\[
 M_X:=\|\iota(X)\|^2
   =\sum_Z\dim\Hom(XZ,ZX)\ \ge\ (p+1)/2 ,
\]
where $Z$ runs over the simple objects. Equality forces $p=5$
and the Fibonacci fusion ring.
\end{cor}
\begin{proof}
The equality is adjunction and $F\iota(X)=\sum_Z ZXZ^*$ on
classes. Put $a=\Tr_V(X)$, $b=\Tr_{V'}(X)$, $w=a+b$ and
$z=(a-b)/G$. The number $z$ is an algebraic integer. Indeed
it is integral away from $p$, and on the second orbit the
entries of $C h(X)$ are $\pm z$ by the cosine formula.
Apply Theorem~\ref{thm:sphfr} at every place over $p$,
keeping the same matrix $C=\widehat s_p$.
By \eqref{eq:sphtrace} and unitarity,
\[
       2M_X=2\sum_U|\Tr_U(X)|^2\ge |w|^2+p|z|^2 .
\]
This inequality also holds for all conjugates, since Galois
permutes the traces. The average squared modulus of the
conjugates of a nonzero algebraic integer is at least one,
by the norm inequality. Thus $2M_X\ge p$, giving the bound.

Suppose $2M_X=p+1$. If $w=0$, then $z/2=a/G$ is integral
away from $p$ and also at $p$ since $p$ is odd, which is
impossible by the same bound. Hence $w,z$ are roots of unity
by equality in the norm inequality and Kronecker's theorem.
All other traces vanish. Since $G\equiv1\bmod 2$ we have
$w\equiv z\bmod 2$. The conjugates of $(w-z)/2$ have modulus
at most one, so either $w=z$ or $w=-z$.

One of $V,V'$ is the Frobenius--Perron character, say $V$.
Both traces are real since this character agrees with its
dual, as does every conjugate. Thus $w=\pm1$, $G^2=p$ and
$a,b=(1\pm\sqrt p)/2$ in that order by $a\ge|b|$.
Now $\tau(X)=0$ gives $f_V/f_{V'}=-a/b$, a unit by
\cite[Theorem~1.2]{Ostrik}. Its quadratic trace $2(p+1)/(p-1)$
is integral, giving $p=5$ since $p\equiv1\bmod4$.

We have $M_X=3$. If $X\ne X^*$, the terms $Z=\one,X,X^*$
each contribute at least one. Thus $X^2$ is simple of dimension
$(3+\sqrt5)/2$ and gives a fourth positive term, impossible.
Hence $X=X^*$ and $X^2=\one+Y$ with $Y$ simple by dimension.
The terms at $\one,X$ exhaust the sum. Since $Y$ commutes
with $X$, this forces $Y=X$.

If any other simples exist, choose $Z$ of largest
Frobenius--Perron dimension among them. Neither $XZ$
nor $ZX$ contains $\one$ or $X$, by reciprocity.
Both have larger Frobenius--Perron dimension than $Z$,
so both are reducible. But
\[
  1<\dim\End(XZ)=[X^2Z:Z]=1+[XZ:Z],
\]
and likewise $[ZX:Z]>0$. Hence $\Hom(XZ,ZX)\ne0$,
contrary to exhaustion of the sum.

\end{proof}

\begin{cor}[The principal block at small defect]\label{cor:factor}
A modular category $\M$ satisfies $0<v(\dim\M)<1$
if and only if $p\ge5$ and it is a Deligne product of
a Galois conjugate of the adjoint subcategory of
$\mathcal C(\mathfrak{sl}_2,p-2)$ and a modular category
whose global dimension is a unit at $p$.
In this case the first factor is the full subcategory
on the principal $p$-block.
\end{cor}
\begin{proof}
Let $B$ be the principal block under the valuation hypothesis.
The restriction of $t_p$ to $B$ has simple spectrum by
Theorem~\ref{thm:small}. Every component of $V$ meets $B$ by
Theorem~\ref{thm:slices}, and it meets $B$ only once since
$V$ commutes with $t_p$. Theorem~\ref{thm:split} below, whose
proof uses only \mref{sec:local} and the modular identities, now
gives $\M\simeq\mathcal K\boxtimes\mathcal K'$ with $\mathcal K$
the full subcategory on $B$. The characters of $\mathcal K$
are the restrictions of the $\chi_j$ for $j\in B$ and are
permuted transitively by inertia by Lemma~\ref{lem:smallorder}.

Its twists
have order dividing $p$, since $T_{\ppr}$ is constant
on $B$, and at least one twist has order $p$.
The classification of transitive modular categories
\cite[Theorems~5.14 and 6.5]{NWZ} identifies $\mathcal K$
with the stated factor.
In fact, writing $(t_p)_{00}=\zeta^r$ as above, the factor is
$\mathcal A^{(0)}_{p-2,l}$ of \cite[Lemma~4.2]{NWZ}, with $l$
the unique odd class modulo $2p$ congruent to $4r$ modulo $p$.
Indeed let $H$ be the nonzero squares modulo $p$. By
\eqref{eq:smallmatrix} the exponents of its twists form the set
$r(H-1)$, whereas \cite[(4.14)]{NWZ} gives $(l/4)(H-1)$.
Sum these sets modulo $p$, using $\sum_{h\in H}h=0$.

The squared sine ratios give
\[
         \dim\mathcal K=\frac{p}{(1-\zeta^{4r})(1-\zeta^{-4r})}.
\]
The valuation $(p-3)/(p-1)$ equals $2\delta_0$, so
$\dim(\mathcal K')$ is a unit at $p$. The same dimension formula
proves the converse. In that product the first factor has
one block at $p$ by Theorem~\ref{thm:small} and its rank.
The blocks of the other factor are singletons by
Corollary~\ref{cor:singleton}, so Proposition~\ref{prop:product}
identifies the principal block.

\end{proof}

\subsection{A decomposition column of a symmetric order}
\label{subsec:scalarcone}

The two-factor conclusion of Proposition~\ref{prop:glue}
can also be used in a noncommutative order. In that setting
the conclusion concerns a single decomposition column.

\begin{prop}\label{prop:scalarcorner}
Let $R$ be a finite free order over $\Z_p$ with semisimple
generic algebra and a perfect symmetric trace pairing
$\tau(xy)$. Write $\tau=\sum_V\Tr_V/f_V$ over a splitting
field. Suppose a one-dimensional character $\lambda$ has
values in $\Z_p$ and $v(f_\lambda)=1$. In the decomposition
column of $B=\bar\lambda$, the nonzero entries are all one.
They occur at $\lambda$ and on exactly one other inertia orbit.
For $V$ in this other orbit, its local character field is
totally ramified of degree $e$ and
\[
                   e\,v(f_V)=1+d',
\]
where $d'$ is its different exponent. In particular
$v(f_V)=1$ in the tame case.
\end{prop}

\begin{proof}
Lift the identity of the $\FF_p$ factor for $B$ in the
semisimple residue quotient, zero on the other factors, to an
idempotent $b$ of $R$. Over the splitting field the rank of
$b$ on $V$ is $d_{VB}$, as in \mref{sec:dec-columns}. This
residue factor stays simple under residue extension. The
corner $bRb$ is local and self-dual, since $x\mapsto bxb$
is a self-adjoint projection. Its generic algebra has the form
$\Q_p\times C$, with first projection given by $\lambda$.
Let $U$ be its projection order on $C$.

The first projection order is $\Z_p$, whose trace dual is
$p\Z_p$. The intersection of the corner with each side is
the dual of its projection there, by self-duality. Hence
$bRb$ is the fiber product along
\[
                 \FF_p\simeq U/U^\sharp .
\]
In particular $U$ is nonzero, local and has radical
$\mathfrak m=U^\sharp$. Here the dual uses the trace on
the complementary algebra $C$.

Lift a nonzero element of the right socle of $U/pU$ and
divide by $p$, obtaining $y\notin U$ with
$y\mathfrak m\subset U$. If $y\mathfrak m\subset\mathfrak m$,
taking traces gives $y\in\mathfrak m^\sharp=U$.
Thus $y\mathfrak m$ contains a unit and is all of $U$.
In particular $y$ is invertible in $C$, and
$\mathfrak m=wU$ for $w=y^{-1}$. Since $U/\mathfrak m=\FF_p$,
$U=\Z_p+wU$. Iterating up to a power of $\mathfrak m$
contained in $pU$ gives $U=\Z_p[w]+pU$. Nakayama's lemma
gives $U=\Z_p[w]$.

Thus $U$ is commutative, with principal maximal ideal, and
is a discrete valuation ring as in Proposition~\ref{prop:glue}.
Its fraction field is totally ramified. Over a splitting
field the corresponding factors of the corner are
one-dimensional, so the contributing modules have $d_{VB}=1$.
Their character fields come from the center of this generic
summand, unchanged on taking its nonzero corner. Its embeddings
form one inertia orbit. The trace on the summand is therefore
the field trace with weight $1/f_V$. Now
$U^\sharp=f_V\mathfrak D^{-1}=\mathfrak m$ gives the formula.
\end{proof}

\subsection{A scalar formal codegree three}\label{subsec:scalarthree}

Return to a complex fusion category $\A$ and the two quotient
orders of \mref{subsec:dyadic-orders}. Put $K=\Q(D)$, with
$D=\FPdim(\A)$ and $E=\dim\A$. A scalar character means a
one-dimensional representation. In the ordinary order take
the Frobenius--Perron character, and in the signed order the
spherical dimension character of the sphericalization. We
call these the two dimension characters.

\begin{thm}\label{thm:scalarthree}
Suppose $\A$ has rank at least five and $D$ is irrational.
If either order has a scalar character of codegree three, then
\begin{enumerate}[(i)]
\item each order has a unique such character, necessarily rational,
\item the two dimension characters both generate the quadratic
field $K$, in which three splits or ramifies, and
$v_3(D)=v_3(E)=1$ at all places over three,
\item if $\A$ admits a spherical structure, some Galois conjugate
is pseudo-unitary.
\end{enumerate}
Here neither order is assumed commutative.
\end{thm}

\begin{proof}
Work in the sphericalization $\D$, writing $S,T$ for its center
matrices and $q_Y=S_{0Y}$. By \eqref{eq:sphlabels} we have
$q_{A_V}=1/(2f_V)$ in terms of quotient codegrees.
Both dimension fields contain $K$. Indeed the signed one
contains $E$ and $E/D$, the dimension of the ordinary Perron
induction label. In particular each dimension orbit has at
least $k=[K:\Q]$ members. These fields are abelian by
\eqref{eq:sphtrace}.

Theorem~\ref{thm:dec-dyadic} matches the scalar characters of
codegree three. Their number $j$ in each order is one or two,
since $\sum_V(\dim V)/f_V=1$ and all summands are positive.
Each such character has at most three nonzero entries in
the simple basis. In fact its squared norm is three, also
on every Galois conjugate, and a nonzero algebraic integer
has mean squared modulus at least one. Hence these characters
miss both dimension orbits, whose entries never vanish.

\paragraph{Two integral columns.}
Let $u_+,u_-$ be the sums of the corresponding induction
vectors $\ee_{A_V}$ from the ordinary and signed orders,
respectively. Put $u=u_++u_-$, $C=\widehat s_3$,
$H=\widehat s_{3'}$ and
\[
             \beta=3Su,\qquad \beta_\pm=3Cu_\pm .
\]
The entries of $\beta$ are integers. By \eqref{eq:sphlabels}
each is half the sum of the two sets of character values
on a forgotten class. Both sums are rational integers by
Galois invariance. They agree in residue at two by the
matching, and hence have the same parity. Also $u$ is fixed
by all local factors away from three. At two each matched pair
is a decomposition column by Theorems~\ref{thm:dec-fixed}
and~\ref{thm:dec-dyadic}, and elsewhere away from three the
upstairs codegrees six are units. Thus $\beta=\beta_++\beta_-$.

Write $J$ also for tensoring by the central sign, and
$L$ for the diagonal with values $S_{J,Y}/S_{0,Y}$. The two
involutions are interchanged by $S$ and commute with $T^2$,
since $\theta_{JY}/\theta_Y=L_{YY}=\pm1$. Thus each commutes
with the local group at three, generated by suitable powers of $T^2$
and their $S$-conjugates. Now $Lu_\pm=\pm u_\pm$, so the
two parts of $\beta$ have disjoint support. Also
\begin{equation}\label{eq:threeparts}
        H u_\pm=(u\pm Ju)/2,\qquad
        S u_\pm=(\beta\pm J\beta)/6 .
\end{equation}
In particular each $\beta_\pm$ is integral and supported at
twists of three-power order.

\paragraph{Moments in one order.}
Use either sign, writing $w=u_\pm$, $b=\beta_\pm$ and
$a_A=b_A$ at the $j$ chosen positions. Symmetry of $C$ and
the local modular relation give
\begin{equation}\label{eq:threebounds}
 \sum_Y b_Y^2=9j,\qquad
 \sum_Y \theta_Y b_Y^2=3\sum_A a_A,\qquad
 \sum_Y q_Y b_Y=0,\qquad
 \sum_Y q_Y\theta_Y b_Y=j/2 .
\end{equation}
Indeed $C^2w=w$ by the diagonal Galois action on induction,
so $Sb=3Hw$, whose vacuum entry vanishes by
\eqref{eq:threeparts}. Neither a chosen label nor its
$J$-translate is the vacuum, since $J$ has twist $-1$.
Also $STb=3T_3^{-1}Sw$.

At three the two orders split apart. For every decomposition
column of the chosen order, Theorem~\ref{thm:dec-fixed} gives
\begin{equation}\label{eq:threepair}
 \sum_V d_{VB} b_{A_V}=3\sum_{A_V\,\mathrm{chosen}} d_{VB},
 \qquad \sum_V(\dim V)b_{A_V}=3j .
\end{equation}
The second identity follows by summing with weights $\dim B$.
The entries at the dimension orbit of this order are constant
integers at least $j$. At the vacuum they equal $j$. At the
Perron label $P$ the $2j$ summands before halving are positive
algebraic integers since
$\varphi_V([FP])=3\FPdim(FA_V)/D$ by symmetry for chosen $V$.
They form a Galois-stable set with multiplicities, so their mean
is at least one. Constancy on either orbit follows by Galois
action on the induction rows of $S$.

A three-power root has rational mean at least $-1/2$, with
equality only at order three. Averaging the first twist
moment in \eqref{eq:threebounds} gives
\begin{equation}\label{eq:threebudget}
 kj^2+\sum_A a_A^2\le M:=\sum_{\theta_Y=1}b_Y^2
                \le3j+2\sum_A a_A .
\end{equation}
Thus $kj\le4$. At equality every $a_A=1$ and there are no
other twist-one entries besides these and the $k$ dimension
entries $j$. For $(k,j)=(4,1)$ this violates \eqref{eq:threepair}.

\paragraph{Excluding degree three and a repeated character.}
Suppose $k=3,j=1$ and put $a=a_A$. The character at $A$
is rational by uniqueness. Outside $A$ and three dimension
positions the weighted induction sum is at most $-a$.
Thus if $a>0$ at least one extra square is required.
Since $a^2+\mathbf1_{a>0}\le 2a$, equality holds and $a=0$
or $1$. There are exactly three dimension entries, all one.
At $a=1$ the remaining square is a negative entry on
induction. In the decomposition column of the reduction of
the chosen character, the other inertia orbit of
Proposition~\ref{prop:scalarcorner} has sum two by
\eqref{eq:threepair}. Its entries are constant by Galois
symmetry, so it must consist of two dimension positions.
But inertia orbits in a cyclic cubic field have size one or
three.

This leaves $(k,j)=(3,1)$ with $a=0$, or $(2,2)$ with
both $a_A=1$. In both cases the upper bound in
\eqref{eq:threebudget} is attained, so all remaining
nonzero entries are at primitive cube roots. Taking real
parts in the last two identities of \eqref{eq:threebounds}
gives, for the reciprocal mass $s$ of the dimension orbit,
\[
 \frac j3=\sum_{\theta_Y=1}q_Y b_Y
              =\frac{js}{2}+\frac16\sum_A a_A .
\]
This forces $s=1-j/3$ in each case, impossible since the
scalar positions counted here have total rank four.

\paragraph{The companion orbit.}
Now $k=2,j=1$, so each order has a unique rational scalar
character of codegree three. Write $a=b_A$ again. The
dimension orbit has exactly two positions and their entries
are one. Indeed its size is a multiple of two. Four positions
would force $a=1$ and exhaust \eqref{eq:threebudget}, violating
\eqref{eq:threepair}. Thus the dimension character generates
$K$. Beyond the pair and $A$ the remaining twist-one squared
mass is at most
\[
                    2-(a-1)^2,\qquad a=0,1,2 .
\]
The column for $\bar\lambda$, where $\lambda$ is our selected
character, must meet the dimension pair. Otherwise the other
orbit of Proposition~\ref{prop:scalarcorner} has sum $3-a$,
costing at least $3-a$ squares. A further negative entry is
needed by the weighted induction sum, exceeding the bound.
Hence that other orbit is in the dimension pair. In particular
the corresponding completion of $K$ is totally ramified, so
three cannot be inert. Its degree is one or two and the
valuation of its codegree is one. This holds at all places
over three by Galois invariance of the codegree ideals
\cite[Theorem~1.2]{Ostrik}, applied upstairs.

Finally suppose $\A$ is spherical. Use its own center, and
take $b=3S\ee_A$ for the unique scalar character of codegree
three. The same calculation applies, now with $S\ee_A=C\ee_A$
by Corollary~\ref{cor:dec-support}. If the Perron and vacuum
orbits are disjoint, then $4+a^2\le3+2a$. Thus $a=1$ and
the four dimension positions all have entry one, with no
further twist-one support. Their weighted induction sum with
$A$ is five instead of three. The two orbits therefore
coincide, proving (iii).
\end{proof}

\begin{cor}\label{cor:threesplit}
Use the notation of the proof of Theorem~\ref{thm:scalarthree}.
In either order $b=3C\ee_A$ is supported on one whole geometric
block at three, every position there of defect one. Its entries
at the corresponding dimension pair are one.
\begin{enumerate}[(i)]
\item At ramification $b_A=1$.
\item At a split prime $b_A=2$. There is exactly one more
nonzero entry at twist one, equal to $-1$ at a rational
scalar character of codegree $h$. For the dimension
codegree $F_0$ in this order,
\[
 \Tr_{K/\Q}(1/F_0)=1/h,\qquad h\equiv3\bmod9,\qquad h\ge12 .
\]
All other codegrees in the order, apart from the dimension
pair, three and $h$, are units at three.

Denote the two values of $h$ by $h_+$ in the ordinary order
and $h_-$ in the signed order. Then $h_-/h_+$ is a positive
integer congruent to one modulo three. If either value is odd
the two coincide. Equality gives a pseudo-unitary conjugate,
even without assuming a spherical structure.
\end{enumerate}
\end{cor}

\begin{proof}
The companion orbit has size two or one, giving the two
diagonal entries by \eqref{eq:threepair}. In particular $b_A$
is a unit at three. Since $A$ has defect one,
Theorem~\ref{thm:lead} at $(A,A)$ says it has maximum
defect and its local column has full support on its block.
Every nonzero entry is a unit by integrality and squared
norm nine, so all the defects there are one.

In the split case only one square remains at twist one.
The weighted sum in \eqref{eq:threepair} requires one more
scalar position with entry $-1$. Its uniqueness makes the
character rational. The upper bound in \eqref{eq:threebudget}
is attained, so the remaining support is at primitive cube
roots. The same real-part calculation now gives
\[
 \frac13=\frac12\Tr_{K/\Q}(1/F_0)+\frac26-\frac1{2h}.
\]

Write $A_-$ for the selected signed label. Its geometric
block contains the vacuum by the dimension entry of
$\beta_-$. On every induction label $A_V$ we have
\[
      E/f_V\equiv S_{A_-,A_V}/S_{A_-,0}
          =\beta_{A_V}\pmod{\p}.
\]
Indeed all twist-one support is on induction, which is
disjoint from its $J$-translate. To see disjointness, the
coefficient of $\varepsilon$ in $F\iota(\one)=\sum_X XX^*$
is zero since $\varepsilon X\not\simeq X$. Use
\eqref{eq:threeparts} and compare the vacuum and $A_-$
on $A_V$. Thus $E/3\equiv 2$ and $E/h\equiv-1$, giving
$h/3\equiv1$ at three. Uniqueness excludes $h=3$.
At every other position the congruence gives $v_3(f_V)<1$.
By Proposition~\ref{prop:shortdescent}, $f_V\in K$, so these
valuations are integral since three splits.

Write $P=A_d$ for the Perron label and $P'$ for its conjugate.
Let $U_-=A_{\mu_-}$ be the signed position of codegree $h_-$
with entry $-1$. Take $b=\beta_-$. Its two positions $Y$
at primitive cube roots have $S_{Y,A_+}=b_Y/6$ by
\eqref{eq:threeparts}, since $\theta_{JY}=-\theta_Y$ there.
The ordinary decomposition column through $A_+$ consists of
$A_+$ and one of $P,P'$. Its $S$-transform vanishes at $Y$
by Theorem~\ref{thm:dec-fixed}. Thus $S_{Y,P}=-b_Y/6$,
even if the companion is $P'$, since induction columns are
permuted without signs and $b_Y/6$ is rational.

Now $Sb=3H\ee_{A_-}$ since $C^2$ fixes the rational source.
By \eqref{eq:threeparts} its $P$-entry vanishes. The two
primitive terms cancel $2S_{P,A_-}$, and the signed dimension
pair contributes $\Tr_{K/\Q}(1/D)/2$ by \eqref{eq:sphlabels}.
Thus
\[
        \frac{\mu_-([FP])}{2h_-}=\frac1{2h_+}.
\]
The left numerator is a rational algebraic integer.
The congruences for $h_\pm$ give the asserted residue of
their ratio. If one is odd, Theorem~\ref{thm:dec-dyadic}
matches it in the other order. Neither dimension pair
can supply that match, since $D$ is irrational and rational
$E$ would equal $2h_-$. Thus $h_+=h_-$.

Finally if $h_+=h_-$ then $\Tr_{K/\Q}(1/D)=\Tr_{K/\Q}(1/E)$.
Proposition~\ref{prop:shortdescent} gives a pseudo-unitary
conjugate.

\end{proof}

\begin{thm}[Ramification at three]\label{thm:threeplane}
Suppose three ramifies in Theorem~\ref{thm:scalarthree}.
For each of the two columns of Corollary~\ref{cor:threesplit}
the local block is the hyperbolic plane over $\FF_3$.
More precisely, in the basis $b_Y\ee_Y$ on that block all
$b_Y=\pm1$ and, for $\omega=\exp(2\pi\I/3)$,
\begin{equation}\label{eq:threeplane}
   C_{(r,t),(r',t')}=\omega^{-rt'-r't}/3,\qquad
   (T_3)_{(r,t)}=\omega^{rt}.
\end{equation}
The selected label $A$ is the origin. The only other induction
labels there are the dimension pair, which may be taken to
be $\pm(1,0)$. Every other quotient codegree, outside
the dimension pair and three in each order, has valuation
less than one at three.

On the union of the two blocks put
\begin{equation}\label{eq:threek}
 k_Y=\frac{S_{A_+,Y}}{q_Y}=\frac{S_{A_-,Y}}{q_Y}
     =\frac{\beta_Y}{6q_Y}\equiv1\pmod{\p}.
\end{equation}
These are algebraic integers in $K$ dividing $E/3$.
Opposite points give conjugate values. In either block use
$k_0,k_1,k_2,k_3$ for one value on each of the four pairs
through $(1,0),(0,1),(1,1),(1,-1)$, respectively. Write
$\Delta_i=1/k_i-1/k_i'$ with prime denoting conjugation.
Then $k_0=F_0/3$ for a suitable choice in the dimension pair, and
\begin{align}
 \Tr_{K/\Q}(1/k_0+1/k_1)&=1,\qquad
    \Tr_{K/\Q}(1/k_2)=\Tr_{K/\Q}(1/k_3)=-1,\label{eq:threetrace}\\
 \{\Delta_2^2,\Delta_3^2\}&=
       \{(\Delta_0+\Delta_1)^2,(\Delta_0-\Delta_1)^2\}.
       \label{eq:threeangles}
\end{align}
\end{thm}

\begin{proof}
The three specified entries of $b$ are one. The remaining
six squares have zero twist moment. None can be four, by
the triangle inequality. Thus every entry on the block is
a sign and it has nine positions. Corollary~\ref{cor:pointed}
applies. In the metric group the column at $A$ is real up
to signs, so its point is zero. Indeed a real character of
a group of odd order is trivial. The diagonal value $1/3$
and the twist one at $A$ fix both scalar factors.

A cyclic group would have exactly three isotropic elements,
the two dimension positions and the origin, and six primitive
ninth roots elsewhere. On either triple of ninth roots related
by powers by squares, $q_Y b_Y$ is constant. Indeed a local
unit congruent to four modulo nine fixes the quadratic field
$K$, containing all the $q_Y$ by the signed dimension field.
Its signed permutation fixes $b$ since the source is rational,
so the Galois signs on the two factors cancel. The twists on
each triple sum to zero. The last equality of
\eqref{eq:threebounds} would give
$\Tr_{K/\Q}(1/F_0)+1/3=1$, exhausting the reciprocal mass
with three scalar characters.

The group is therefore a plane over $\FF_3$ with a nonzero
isotropic vector. Choosing isotropic axes gives
\eqref{eq:threeplane}, and $C^2$ is negation.

The two additional isotropic positions cannot be on induction.
If one were, so would be the other by inertia, with the same
entry because the diagonal action has no sign on induction.
This contradicts \eqref{eq:threepair}.
Moreover $J$ permutes the blocks by commutation with $C$
and Corollary~\ref{cor:graph}. A translate of either block
meeting one of the two blocks would carry the unique position
fixed by the permutation underlying $C^2$ to the unique such
position in the target. This would send a selected induction
label to an induction label, whereas $J$ takes all induction
labels off induction.

Equation~\eqref{eq:threeparts} gives the equalities in
\eqref{eq:threek}. These are character values, congruent to
their value one at the selected position of each block.
Also $2E q_Y$ is integral, giving the divisibility.
Comparing $A_-$ with the vacuum on induction now gives
$E/f_V\equiv\beta_{A_V}$ as in the split case, proving
the valuation assertion.

On the two blocks inertia at $-1$ acts by $C^2$, fixing
$\beta$. Its signs on $q$ therefore cancel those on $\beta$.
It acts nontrivially on $K$, so opposite points give
conjugate $k$-values. Write $P,P'$ for the signed
dimension pair, with $P$ the vacuum. By
Proposition~\ref{prop:scalarcorner} their decomposition
column at three has just $P,P',A_-$, all with coefficient
one. Its $S$-transform vanishes on the primitive positions
by Theorem~\ref{thm:dec-fixed}. Thus
\[
             q_Y+q'_Y=-\beta_Y/6
\]
there, giving the two primitive traces. Use $\sum_Y q_Y b_Y=0$
for the other trace.

Finally project $H(\ee_P-\ee_{P'})/\sqrt2$ onto either
block. The projection commutes with the local group.
Since $H$ commutes with that group as well, this vector is
odd under negation and supported on the two isotropic
pairs. Its image by $C$ has coordinates $\Delta_i/6$
on the normalized differences of opposite points in the
signed basis, by \eqref{eq:threek} and Galois symmetry.
In \eqref{eq:threeplane} the two columns on the isotropic
differences are, up to orientations,
\[
      \frac{-\I}{\sqrt3}(0,1,1,-1)^{\mathsf t},
      \qquad \frac{-\I}{\sqrt3}(1,0,1,1)^{\mathsf t}.
\]
This proves \eqref{eq:threeangles}.
\end{proof}

\begin{rem}\label{rem:unstacked}
For a spherical category in Theorem~\ref{thm:scalarthree}
one can use its own center after taking a positive conjugate.
There is a single column $b=3S\ee_A=3C\ee_A$, with $A$ the
label of the unique scalar character of codegree three.
The single-column assertions of Corollary~\ref{cor:threesplit}
and Theorem~\ref{thm:threeplane} hold with $q_Y=\dim Y/D$ and $k_Y=b_Y/(3q_Y)$ in the
ramified case, now dividing $D/3$. Indeed the same proof
starts at \eqref{eq:threebounds} with last moment one,
omitting $J$, using $q_{A_V}=1/f_V$ and the ordinary
dimension pair throughout. In both cases
$D/f_V\equiv b_{A_V}$ follows by comparing $A$ and the
vacuum on induction.
\end{rem}

\subsection{A rank restriction at a ramified prime}\label{subsec:rankthree}

We use a compression estimate for congruence representations.
For $\ell=1$ compare \cite[Lemma~4.1]{Sch}. The general ideal
in the following formulation permits, for example, a simultaneous
projection onto twists $1$ and $-1$.

\begin{lem}[Unipotent projection]\label{lem:projection}
Let $\pi$ be a unitary representation of $\SL_2(\Z/n)$ and
write $U,L,D$ for its upper, lower and diagonal matrices as
in \mref{subsec:inductionkernels}. Let $\Pi_\ell$ be the
orthogonal projection onto the fixed space of $\pi(U(\ell))$.
Suppose $\Pi_\ell v=v$ and $\pi(D(a))v=\eta(a)v$ for a
character $\eta$ of conductor $c$. Then
\[
             \|\Pi_\ell\pi(\mathsf s)v\|^2
                    \le\frac{\gcd(c,\ell^2)}c\|v\|^2 .
\]
\end{lem}
\begin{proof}
The squared norm on the left is the average of
$F(t)=\langle v,\pi(L(t))v\rangle$ over the ideal $(\ell)$,
with inner product linear in the second slot. For $b\in(\ell)$
and $a=1+bt$ a unit, the factorization
\[
 U(b)L(t)=L(t/a)D(a)U(b/a)
\]
gives $F(t)=\eta(a)F(t/a)$. On each orbit of $t$ under
multiplication by units, the allowed $a$ form the same group,
those congruent to one modulo $\gcd(\ell t,n)$. Thus the orbit
sum vanishes unless $c\mid\ell t$. For $t=\ell r$ with
$r$ uniform, the proportion left is $\gcd(c,\ell^2)/c$.
Now $|F(t)|\le\|v\|^2$.
\end{proof}

\begin{thm}\label{thm:ramrank}
Let $\A$ be a complex fusion category of rank $r\ge5$ admitting
a spherical structure. Suppose $D=\FPdim(\A)$ is irrational,
there is a one-dimensional character of formal codegree three,
and three ramifies in $K=\Q(D)$. Then $r$ is $5,6$ or $9$.
More precisely, with $u=2+\sqrt3$, $w=3+2\sqrt3$ and
$v=(5+\sqrt{21})/2$, the multiset of simple dimensions is
determined by the rank as follows. All dimensions in the
table are Frobenius--Perron dimensions.
\[
\begin{array}{c|c|c|l}
 &r&D&\text{dimensions}\\ \hline
 \mathrm I&5&24u&1,1,2,\ w,w\\
 \mathrm{II}&9&48u^2&1,u^2,1+u^2,\ w,w,w,w,w,w\\
 \mathrm{III}&6&21v&1,v,1+v,\ v-1,v-1,v-1
\end{array}
\]

A modular structure exists precisely in cases $\mathrm{II}$
and $\mathrm{III}$. Each list is realized
(Examples~\ref{ex:ramfive} and~\ref{ex:rammodels}).
\end{thm}

\begin{proof}
By Theorem~\ref{thm:scalarthree} we may pass to a positive
conjugate, transporting a braiding and ribbon structure back
at the end. Use the single column of Remark~\ref{rem:unstacked},
with $P$ the vacuum, $P'$ its conjugate, $A$ the selected label
and $\lambda$ its character. The latter has integral entries of
squared sum three. By Perron orthogonality we may order the
simple classes $\one,X,Y,\ldots$ so that
\[
  \lambda=(1,1,-1,0,\ldots,0),\qquad d_Y=1+d_X,\qquad
  d_Z=\FPdim(Z).
\]
In particular $X,Y$ are self-dual. Their labels are distinguished
by the signs. All $d_Z$ belong to $K$ and $d_Z\equiv\lambda_Z$
at three by the common reduction in the proof of
Theorem~\ref{thm:scalarthree}.

\paragraph{Two Fourier planes.}
Let $c$ be the discriminant of $K$, write $N$ for the norm
from $K$ to $\Q$, and put
\[
 x=1/D,\quad s=x+x',\quad \delta=x'-x>0,\quad
 b=k_U,\quad \delta_U=|1/b-1/b'|/3 ,
\]
where primes denote conjugation and $U,U'$ are the other
isotropic pair in \eqref{eq:threeplane}, at $(0,\pm1)$.
Call the pairs $\pm(1,\epsilon)$, $\epsilon=\pm1$, primitive.
Use the signed basis in that formula. Let $z,y,v_+,v_-$ be
the differences of the unit vectors on the four pairs through
$(1,0),(0,1),(1,1),(1,-1)$, each divided by $\sqrt2$. Set
$\ell_\epsilon=(z+\epsilon y)/\sqrt2$. On the space odd under
negation, $C=s_3$ preserves the two planes with bases
$(\ell_\epsilon,v_\epsilon)$ and has respective matrices
\[
       \frac{-\I\epsilon}{\sqrt3}
           \begin{pmatrix}1&\sqrt2\\\sqrt2&-1\end{pmatrix}.
\]
Each plane is generated by its distinct simple $T_3$-weight
$v_\epsilon$. Thus every commuting operator for $C,T_3$ on this
space is scalar on each plane. This applies to the compression
of $s_{3'}$ to the block.

The full diagonal subgroup acts here by the quadratic
character of $K$. Indeed it preserves the block, as it fixes
$A$ and permutes the signed basis by invariance of $3C\ee_A$.
Its local factor acts by the identity or by $C^2$ according
to the parameter modulo three. For $a\equiv1\bmod3$ use
$D(a)=U(a-1)L(1)U((1-a)/a)L(-a)$ and $T_3^3=1$ on the block.
Consequently the diagonal action commutes with $C,T_3$ here,
and its value on $z$ determines its scalar on both planes.
On $z$ this is the asserted character by Galois action on
the induction labels. On each pair the permutation is
therefore the identity or exchange according to the same
character. In particular the two modular characters on a pair
are conjugates over $K$ in the sense that they take values
in $K$ and are interchanged by its nontrivial automorphism.

Let $a_\epsilon$ be the entry of $S$ on $\ell_\epsilon$
against itself. On $\langle z,y\rangle$ the compression
of $S$ has eigenvectors $\ell_\epsilon$. The first row is
real since the rows at $P,P'$ are the dimension row and
its conjugate, so both $a_\epsilon$ are real. In the signed
basis that first row has entries of moduli $\delta,\delta_U$.
The block has only three-power twists, so $\ell_\epsilon$ has
twist one. For $m_\epsilon=N_{K/\Q}(k_Z)$ on the corresponding
primitive pair, \eqref{eq:threetrace} and
Lemma~\ref{lem:projection} give
\begin{align}
 a_\epsilon^2&=|\langle v_\epsilon,Sz\rangle|^2
        =(1-4/m_\epsilon)/9\le1/c,\label{eq:threecost}\\
 2\delta&=|a_++a_-|,\qquad 2\delta_U=|a_+-a_-|.\notag
\end{align}
Indeed the two entries in the first column of the displayed
plane matrix have ratio $\sqrt2$, and the projection bound
applies to $\ell_\epsilon$ itself.

\paragraph{The two fields.}
Since $c$ is a positive fundamental discriminant divisible by
three, $c\ge12$. At least one $a_\epsilon$ is nonzero.
For such a sign, $m=m_\epsilon$ satisfies $m>4$, $m\equiv1\bmod3$
and $c\mid m(m-4)$ by the discriminant of $k_Z$, whose trace
is $-m$. Thus $m\ge7$ and $c\le21$, giving $c=12$ or $21$.
For $21$ we get $m=7$. For $12$ the element $1+k_Z$ is a
totally negative unit of norm one, since both reciprocal
values are between $-1$ and zero. The totally positive units
are generated by $u$, as $u$ is the smallest one greater than
one. Since $u$ reduces to $-1$ at three, we have
$1+k_Z=-u^{2j}$ with $j\ne0$. Thus $m\ge16$, with equality
by \eqref{eq:threecost}. In either field
\[
       a_\epsilon^2\in\{0,1/c\},\qquad 1/b+1/b'=1-3s .
\]

\paragraph{Unequal values at $U,U'$.}
If $\delta_U\ne0$, just one $a_\epsilon$ is zero and
$\delta=\delta_U=1/(2\sqrt c)$. On its primitive pair
$k_Z=-2$, so $S_{P,Z}=1/6$. The two corresponding modular
characters have difference of squared norm $72$ by row
orthogonality. Its entries lie in $\sqrt c\,\Z$ by the
diagonal action and integrality. Thus $c=12$.

The dimension $H=D/6=a+t\sqrt3$ at either position of that
pair is integral, with $a,t\in\Z$ and $t>0$. The difference
$\delta=1/(4\sqrt3)$ gives $N(H)=4t$.
Exchanging $U,U'$ if necessary, $1/b=1/2-3/D$ and
$b=2H/(H-1)$. Thus $H-1$ divides two. Its odd norm
$4t-2a+1$ is $\pm1$. Substituting $a=2t$ or $2t+1$ into
$a^2-3t^2=4t$ gives $H=4u$ and $s=1/6$.

On the other primitive pair one value of $k_Z$ is $-H$.
The corresponding central simple has dimension two and
$\lambda(FZ)=-1$ since the dimension is positive.
Hence $FZ$ contains $Y$, so $d_X=1$ and $d_Y=2$. The
character then gives $X^2=\one$, $XY=YX=Y$ and
$Y^2=\one+X+Y$ by rigidity and dimensions.
The idempotent $(\one+X+2Y)/6$ has unit coefficient $1/6$,
already accounted for by the two Perron conjugates. It acts
as zero on every other simple module since its trace there
is nonnegative. Left multiplication has rank two, one on the
three displayed classes. On the remaining classes multiplication
by the numerator is a symmetric nonnegative integral matrix
of rank one with positive eigenvector of eigenvalue six.
It is $a_0 nn^{\mathsf t}$ for a primitive positive integral
vector $n$, with $a_0$ integral by primitivity and
$a_0\sum n_i^2=6$. The exterior dimensions are proportional
to $n$, with factor $\sqrt{a_0}\,u$ since $D-6=6u^2$.
Thus $\sqrt{a_0}\in K$, so $a_0=1$ or $3$. Every partition
of six into positive squares contains a one.
This would give a simple of dimension $u$ when $a_0=1$.
Its product with its dual has dimension $u^2=4u-1$, impossible
since every available dimension has nonnegative constant term in
the basis $1,u$. Thus $a_0=3$ and $n=(1,1)$, giving case
$\mathrm I$.

In case $\mathrm I$ a modular structure is impossible.
Indeed double braiding with the nonunit invertible would give
a scalar sign on each simple, multiplicative on all summands
of any tensor product by the hexagon identities. These signs
cannot all be positive by nondegeneracy. Multiplying $d$ by
them gives a distinct character, orthogonal to $d$. But
$\pm1\pm1\pm4+(\pm1\pm1)w^2$ cannot vanish.

\paragraph{Equal values at $U,U'$.}
Otherwise $\delta=1/\sqrt c$, exhausting
Lemma~\ref{lem:projection} on $z$ already at $P,P'$.
All other codegrees are rational since the entry of $Sz$
at $A_V$ is $(1/f_V-1/f_V')/\sqrt2$. Apart from three
they are units at three by Remark~\ref{rem:unstacked}.
Thus their induction columns vanish at the primitive pairs
by Corollary~\ref{cor:dec-support}.

Now $b\in\Z$, $b\equiv1\bmod3$ and $3s=1-2/b$.
Since $D/(3b)$ is integral,
\[
       s^2-1/c=4/N(D)\le4/(9b^2),\qquad 1-4/b\le9/c .
\]
Hence $b>0$. These inequalities and $s>1/\sqrt c$ give
$b=16$ at $c=12$, $b=7$ at $c=21$. In each case
$N(D)=9b^2$, giving the two remaining values of $D$ in
the table. The corresponding $D'$ is less than five.
There is no nonunit invertible. Indeed such an object
would have nonzero $\lambda$ and hence be $X$, forcing
$d_Y=2$ and $D'\ge6$. No nonunit dimension is rational,
since an integer at least two also gives $D'\ge5$.

Write $d_i$ for the dimensions. At $c=12$ put
$d_i=a_i+t_i\sqrt3$ with $a_i,t_i\in\Z$. On a primitive
pair the vacuum entries are $(1\pm\sqrt3/2)/6$ and the
entries at $A$ are $-1/3$. Evaluating $\tau([FZ]X_i^*)$
by \eqref{eq:sphlabels} now gives
\[
           [FZ:X_i]=(a_i-\lambda_i)/3\pm t_i/2 .
\]
Thus all $t_i$ are even and $a_i\equiv\lambda_i\bmod3$.
The nonunit $t_i$ are positive by Perron domination. Also
$(d_i')^2\le D'-1<5/2$ for $i$ off the unit, so $a_i>0$.
By orthogonality of $d,d'$,
\[
       \sum a_i^2=168,\qquad \sum t_i^2=56,\qquad
       \sum a_it_i=96.
\]
Since $a_Y=a_X+1$, necessarily $a_X=1,4,7$. The first
violates the bound on $(d_X')^2$. At four $t_X=t_Y=2$
and $(4-2\sqrt3)^2+(5-2\sqrt3)^2>D'-1$. Thus $a_X=7$
and $t_X=t_Y=4$. On the remaining positions the three sums
are $54,24,36$, respectively. Equality in Cauchy--Schwarz
gives $d_i=n_i w$ with $n_i=a_i/3$ and $\sum n_i^2=6$.
The possibilities are $(1,1,2)$ and six ones. We exclude
the former after establishing modularity.

At $c=21$ use $d_i=(a_i+t_i\sqrt{21})/2$. Orthogonality gives
$\sum t_i^2=5$. The $r-1\ge4$ nonunit $t_i$ are positive
integers by irrationality and Perron domination, so there
are five of them, all one.

Since $(d_i')^2\le D'-1<7/2$, the odd integers $a_i$
there are in $\{1,3,5,7\}$. The congruence
$a_i\equiv2\lambda_i\bmod3$ and $a_Y=a_X+2$ give
$a_X=5$, $a_Y=7$ and all others three, proving case
$\mathrm{III}$.

\paragraph{Modularity in the two equality cases.}
First every nonunit simple generates. Here is a check
using only the dimensions and $\lambda$. For $Z$ simple,
write $i,j$ for the multiplicities of $X,Y$ in $ZZ^*$.
Then $1+i-j=\lambda_Z^2$. In case $\mathrm{II}$ compare
constant terms in the basis $1,w$, using $w^2=3+6w$.
In case $\mathrm{III}$ evaluate the dimension expression
in the basis $1,v$ at $v=1$ after reducing by $v^2=5v-1$.
This kills the other nonunit dimensions. In both cases
$j>0$ off the unit and $i>0$ at $Z=Y$. Explicitly,
\[
\begin{array}{c|cc|cc}
 &Z=X & Z=Y & d_Z=w,\ 2w & d_Z=v-1\\ \hline
 \mathrm{II}\ (i,j)&(4,4)&(5,5)&(0,1),\ (3,4)&\text{--}\\
 \mathrm{III}\ (i,j)&(1,1)&(2,2)&\text{--}&(0,1)
\end{array}
\]
Thus any nontrivial fusion subcategory contains $X,Y$,
whose squared dimensions sum to more than $D/2$.
A proper subcategory cannot have this dimension. Its
regular element $\sum d_i X_i$ acts on the complement
as a nonzero multiple of an idempotent, of trace at least
the subcategory dimension. Each diagonal entry at $Z$
is at most $d_Z^2$ by reciprocity.

The two central simples $U,U'$ have dimension $D/(3b)$.
We show that they centralize each other. In the signed basis
their signs are positive, and $a_+=a_-$ in \eqref{eq:threecost}.
Thus the compression of $S$ to $\langle z,y\rangle$ is scalar
$x-x'$. Negation commutes with $S$, giving
$S_{U,U}-S_{U,U'}=x-x'$. The twist relation and self-duality
of $A$ show that $S$ fixes
\[
 \ee_A+(1+T+T^{-1})S\ee_A
       =2\ee_A+\ee_P+\ee_{P'}+\ee_U+\ee_{U'}.
\]
Reading at $U$ gives $S_{U,U}+S_{U,U'}=1-2/3-2/(3b)=s$.
Hence $S_{U,U'}=x'=(D/(3b))^2/D$ whereas $S_{U,U}=x$.
By balancing \cite[eqs.~(15), (23)]{DGNO}, the normalized
trace of double braiding on $U^*\otimes U'$ is an average
of roots of unity with positive weights. Equality to one
forces each to be one. Thus $U$ and $U'$ centralize each
other, and so do the subcategories they generate. The value
at $U,U$ shows that the first is not symmetric.

Both forgetful functors are dominant, since $D/(3b)$
is irrational and every nonunit simple generates. Each subcategory
therefore has dimension at least $D$, by summing squared
dimensions of the images of its simples. The product is at
most $D^2$ by \cite[Theorem~3.10]{DGNO}. Equality forces
each forgetful functor to match simples bijectively and hence
be an equivalence. In the first subcategory the transparent
objects form a proper fusion subcategory and thus just the
unit sector. Its ribbon structure is therefore modular
\cite[Definition~2.31 and Proposition~3.7]{DGNO}.

\paragraph{Excluding the additional rank-six list.}
Suppose $(n_i)=(1,1,2)$. In the modular category just obtained
write $R=u^2$, $H=1+R=4u$, and order the simples as
$\one,X,Y,W_1,W_2,Z$ of dimensions $1,R,H,w,w,2w$.
In particular $\theta_X=1$ since $U$ maps to $X$.
Use the modular matrices of this category. Its codegrees
$D,D',3,16,16,4$ give $\chi_X=d'$, $\chi_Y=\lambda$ and a
rational character $\chi_Z$. Indeed the codegree at a label $i$ is $D/d_i^2$ and four
occurs just once. By symmetry $\chi_Z(X)=-1$ and
$\chi_Z(Y)=0$. The last three entries therefore have squared sum two.
Orthogonality to $d$ makes their scalar product with $(1,1,2)$
equal to $(R-1)/w=2$, giving
\[
                   \chi_Z=(1,-1,0,1,1,0).
\]
Now $STS=\alpha T^{-1}ST^{-1}$ for $|\alpha|=1$.
At $Z,Z$ this gives $2+\theta_{W_1}+\theta_{W_2}=0$, hence
both twists are $-1$. At $Y,\one$ and $Z,\one$ it gives
\[
              \alpha=\theta_Y(1-\theta_Y)/\sqrt3=-\theta_Z .
\]
Thus $\theta_Y$ is a primitive cube root and $\theta_Z^2=-1$.

By \eqref{eq:dec-indicators} on the center of this modular
category, identified with its product with the reverse
\cite[Prop.~3.7]{DGNO}, every real character satisfies
\[
 \chi(\boldsymbol\nu_2)
       =D^{-1}\left|\sum_i d_i\theta_i^2\chi(i)\right|^2 .
\]
Indeed the twist on $(i,j)$ is $\theta_i/\theta_j$ and its
image is $i\otimes j$. For $d$ this gives
$|R(8+16\theta_Y^2)|^2/D=4R=\sum_i d_i$, so all second
indicators equal one. For $\chi_Z$ it gives
$|1-R+2w|^2/D=0$, contradicting $\sum_i\chi_Z(i)=2$.
\end{proof}

\subsection{Two rotations and the dimension orbit}\label{subsec:twoRot}

Lemma~\ref{lem:projection} bounds a projected column. We give
simultaneous estimates for the induction coordinates of two
rotations. The local calculation also determines the support
at higher powers of a prime.

In a unitary congruence representation write $S$ for the action
of $\mathsf s$, $T=U(1)$ and $R_m=ST^mS=D(-1)L(-m)$. Compress
from the $U(1)$-fixed space of diagonal character $\eta$ to
the corresponding space of character $\eta^{-1}$. That is,
restrict the source and project orthogonally on the target.
Write brackets for this operation. For conductor $c$ of $\eta$
and $l,m\in\C$ put
\[
 \sqrt c\, H_\eta(l,m)=
 \begin{cases}
 \max\{|l+\eta(2)m|,|-l/2+\eta(2)m|,|m|\},&2\nmid c,\\
 \max\{|l|,2|m|\},&2\mid c .
 \end{cases}
\]

\begin{lem}[Local compressions]\label{lem:shell}
One has $\|[lS+mR_2]\|\le H_\eta(l,m)$.
More precisely, work at level $p^n$ with diagonal
character $\lambda$ of conductor $p^a$ and inflate the level
as needed. Let $E_i$ project onto the invariants of the
kernel of reduction modulo $p^i$, with $E_0$ projecting onto
all invariants. For $p\nmid h$ one has $[R_h]=\lambda(h)[S]$.
On source vectors $z$,
\begin{equation}\label{eq:shellkernel}
 E_i z=\operatorname{avg}_{t\in(p^i)}L(t)z,\qquad
 [S]=[S]E_i\qquad(i\ge\max(1,a)).
\end{equation}
For $a=0$ one has
\begin{equation}\label{eq:shelltriv}
 [S]=\frac{(p+1)E_0-E_1}p,\qquad
 \frac1{p-1}\sum_{h=1}^{p-1}[R_{ph}]=\frac{pE_1-E_2}{p-1}.
\end{equation}
For $1\le j<a$ and $p\nmid h$ the operator $[R_{p^j h}]$ is supported
on $E_{a+j}-E_{a+j-1}$ and
\begin{equation}\label{eq:shellgauss}
             \|[R_{p^j h}]\|\le\min(1,p^{j-a/2}).
\end{equation}
The same support holds for $p\nmid h$ and $j\ge1$ in
either of the following situations, with the bounds indicated.
\begin{itemize}
\item At two set $b=\min(j,3)$. If $a>b$ the bound is
$\min(1,2^{b-a/2})$.
\item For odd $p$, if $a\ge2$ or if $a=1$ and $\lambda$
is not quadratic, the bound is
$\min(1,2p^{1-a/2}/(p-1))$.
\end{itemize}
Let $\Pi$ instead project onto \emph{all} upper unipotent
invariants at this prime. For a source vector $z$ and $a>0$ one has
\[
 \|\Pi S z\|^2=p^{-a}\|E_a z\|^2,\qquad
 \|\Pi R_2 z\|^2=2^{2-a}\|(E_{a+1}-E_a)z\|^2\quad(p=2),
\]
where only the second formula requires $p=2$. Both images
have inverse diagonal character on their respective levels.
\end{lem}

\begin{proof}
For a unit $h$ factor $R_h=U(-1/h)SD(h)U(-1/h)$.
For \eqref{eq:shellkernel} factor each element of the
kernel uniquely as lower unipotent, diagonal and upper
unipotent in that kernel. Now $SL(t)=U(-t)S$ gives the
support, since $E_i$ commutes with the group. This argument
for \eqref{eq:shellkernel} still works if both spaces need
only be fixed by $U(p^i)$ instead of $U(1)$, with the
same diagonal types.
At trivial type on $E_1$ the two Bruhat cells modulo $p$
have sizes in ratio $1:p$, giving the formula for $[S]$.

For $t$ of valuation $j\ge1$ and $u\equiv1\bmod p^j$,
the factorization in Lemma~\ref{lem:projection} gives
$[L(tu)]=\lambda(u)[L(t)]$, by taking $1+btu=u$.
At trivial type, averaging $L(-ph)$ over the nonzero
residues $h$ thus averages it over all units. Subtract
the two averages in \eqref{eq:shellkernel} to get the
second formula in \eqref{eq:shelltriv}.

For $1\le j<a$, take $t=-p^j h$. The operator $[R_{-t}]$
is $\lambda(-1)$ times the compression of
\[
            \operatorname{avg}_{u\equiv1\bmod p^j}
                     \overline{\lambda(u)}L(tu).
\]
On a lower unipotent character the average vanishes unless
the additive character in $u$ has conductor $p^a$. For higher
conductor average over lifts modulo $p^a$, and for lower
multiply by $1+p^{a-1}$. Thus only lower characters of
conductor $p^{a+j}$ contribute, proving the support by
\eqref{eq:shellkernel}. For a primitive additive character
$\psi$ modulo $p^a$ the squared modulus is
\[
 \operatorname{avg}_{s\equiv1\bmod p^j}\overline{\lambda(s)}
       \operatorname{avg}_{u\equiv1\bmod p^j}\psi((s-1)u).
\]
The inner average vanishes unless $s\equiv1\bmod p^{a-j}$.
This leaves at most the fraction $\min(1,p^{2j-a})$.

For the assertion about $\Pi S$ use $SD(v)=D(v^{-1})S$
and the proof of Lemma~\ref{lem:projection} with $\ell=1$.
Only $t\in(p^a)$ survive in the scalar average. Their
conditional average is $\langle z,E_a z\rangle$ by
\eqref{eq:shellkernel}. Moreover, for $1\le j<a$,
\[
 \Pi L(t)z=\operatorname{avg}_{u\equiv1\bmod p^j}
                      \overline{\lambda(u)}L(tu)z
                  \qquad(v_p(t)=j).
\]
Indeed average $U(b)L(t)z$ with $u=(1+bt)^{-1}$.
For $p=2$, $t=-2$ this averages over all units. Each
primitive additive coefficient modulo $2^a$ has modulus
$2^{1-a/2}$ by Parseval and unit scaling, all others vanish.
Use \eqref{eq:shellkernel} to obtain the second norm.
Changing $u$ to $u/v^2$ under $D(v)$ gives inverse
diagonal character also here.

There is also the identity $[L(tv^2)]=\lambda(v^2)[L(t)]$
for any unit $v$, by conjugation with $D(v)^{-1}$. At two,
every unit congruent to one modulo eight is a square. Thus
we can average over $u\equiv1\bmod 2^b$ in place of the
smaller subgroup, and the same proof applies with $b$ in
the Gauss sum while $t$ retains valuation $j$.

For odd $p$ average instead over all square units, including
when $j\ge a$. This is the sum of two averages over all
units, with characters $\bar\lambda$ and $\bar\lambda$
times the quadratic character modulo $p$. Both have conductor
$p^a$ by hypothesis. Each average vanishes outside additive
conductor $p^a$ and there has modulus
$p^{a/2}/\varphi(p^a)$ by the primitive Gauss sum formula.
Indeed lower conductors cancel by multiplication by a unit
fixing the additive character and higher ones by averaging
over lifts. At conductor $p^a$ all primitive Fourier
coefficients have the same modulus by unit scaling, so use
Parseval. Since $a+j-1\ge a$, \eqref{eq:shellkernel}
again gives the support. In all cases one may also use
the norm bound one by unitarity.

Finally decompose into tensor products at the prime powers.
On the odd part $[R_2]=\eta_{\rm odd}(2)[S]$, with
$\eta_{\rm odd}$ the odd component of $\eta$. Bound $[S]$
by Lemma~\ref{lem:projection} with $\ell=1$.
At two with $a=0$, the possible pairs of
eigenvalues in \eqref{eq:shelltriv} are $(1,1),(-1/2,1)$,
$(0,-1),(0,0)$. For $a\ge2$ the two terms have orthogonal
sources and targets. Their norms are at most $2^{-a/2}$ and
$2^{1-a/2}$, respectively, by Lemma~\ref{lem:projection} and
\eqref{eq:shellgauss}. These give the stated maximum.
\end{proof}

For a spherical category $\D$ write $e$ for its dimension
character and $K_e$ for the field of its values. This is an
abelian extension of degree $k$ by \eqref{eq:sphtrace}. For
a character $\eta$ of $\Gal(K_e/\Q)$ define
\[
        \mathcal F(x)=\sum_{g\in\Gal(K_e/\Q)}\eta(g)g(x).
\]
Its conductor $c$ is that of the corresponding diagonal
character at the level of the center. We use the same
notation for the sphericalization of $\A$, with $e$ viewed
on the signed quotient. In sums over simple modules count
each module once, regardless of dimension.

\begin{thm}[Fourier bounds]\label{thm:fourierrot}
For a spherical category put $b_V=\varphi_V(\boldsymbol\nu_2)/f_V$.
For all $l,m\in\C$,
\begin{equation}\label{eq:fourierordinary}
 \frac1k\sum_V |l\mathcal F(1/f_V)+m\mathcal F(b_V)|^2
                                  \le H_\eta(l,m)^2 .
\end{equation}
For a sphericalization use quotient codegrees, put $q=1/E$
and $b_V=\varphi_V(z_2)/f_V$ on signed modules, and set
\[
 P=\frac1k\sum_{V+}|\mathcal F(1/f_V)|^2,\qquad
 Q=\frac1k\sum_{V-}|\mathcal F(1/f_V)|^2.
\]
Then
\begin{align}
 \frac{|l|^2}2P+\frac1k\sum_{V-}
  \left|\tfrac l2\mathcal F(1/f_V)+m\mathcal F(b_V)\right|^2
                         &\le H_\eta(l,m)^2,\label{eq:fouriersigned}\\
 c(2P+Q)&\le4,\qquad c\max(P,Q)\le\gcd(c,4),\notag\\
             \sqrt c\,|\mathcal F(q)|+cP&\le2.\label{eq:fouriercross}
\end{align}
If the ordinary Perron character has field $K_e$, then
$P\ge|\mathcal F(1/D)|^2$ and
$\sqrt c\,(2|\mathcal F(1/D)|+|\mathcal F(q)|)\le3$.
\end{thm}

\begin{proof}
In the center omit hats and use the source vector
$z=k^{-1/2}\sum_g\eta(g)\ee_{A_{ge}}$. The label $A_e$
is the vacuum. By \eqref{eq:sphlabels} the Galois action
on induction rows permutes them without signs, so $D(a)$
takes $A_V$ to $A_{\sigma_a^{-1}V}$ on coordinate vectors.
Thus $z$ has type $\eta$. On the induction coordinates
of $(lS+mR_2)z$ we obtain
\[
       k^{-1/2}\big(l\mathcal F(1/f_V)+m\mathcal F(b_V)\big).
\]
Indeed at $A_V$ the vacuum entries of $S,R_2$ are $1/f_V,b_V$.
Replacing the vacuum by $A_{ge}$ applies $g$ to both, since
they are $e([FA_V])/\dim\D$ and
$e(\boldsymbol\nu_2^{A_V})/\dim\D$ by
\eqref{eq:sphlabels} and \eqref{eq:dec-indicators}. Here
$\boldsymbol\nu_2^{A_V}$ is integral, since its rotations
square to the identity. This also proves membership in $K_e$.
As $1/f_V,b_V$ are equivariant in $V$, the displayed coordinates
already have inverse diagonal type. They have twist one, so
Lemma~\ref{lem:shell} proves \eqref{eq:fourierordinary}.

For the sphericalization divide the $S$ term by two when
using quotient codegrees. The $R_2$ term vanishes on ordinary
modules and uses the indicated $b_V$ on signed modules by
Corollary~\ref{cor:dec-even}. The translates $JA_V$ transform
as the original labels under the diagonals, since the sector
signs are rational. They are disjoint from induction since
their dimensions are negative. On them $Sz$ has the opposite
entries and $R_2z$ vanishes. Indeed $R_2$ commutes with
the permutation $J$, since $S$ interchanges this permutation
and the diagonal of sector signs, and $T^2$ commutes with both.
Thus $(R_2)_{JA_V,0}=(R_2)_{A_V,J}=0$ since
$\Hom(\varepsilon,U^2)=0$ for each simple lift $U$. This
zero propagates to $A_{ge}$ by the preceding calculation,
dividing the inserted indicator by $\I$ for twist $-1$ to
obtain an integral vector. The ordinary translates have twist
one. Counting them gives \eqref{eq:fouriersigned}.

Take $l=1,m=0$. The bound on $2P+Q$ follows.
The vectors $z_\pm=(z\pm Jz)/\sqrt2$ have
the same diagonal type and are fixed by $T^2$. In their
$S$-images the induction coordinates and their translates
contribute $P,Q$, respectively, to the squared norm at twists
$\pm1$, by the sector signs. Apply Lemma~\ref{lem:projection}
with $\ell=2$.

For the last bound let $B$ be spanned by
$(\ee_{A_V}-\ee_{JA_V})/\sqrt2$ for ordinary $V$.
It is fixed pointwise by $T$ and stable under diagonals.
The compression of $S$ to $B$ vanishes by the sector signs.
Let $b$ be the projection of $Sz$ to $B$, of squared norm
$P/2$ and inverse diagonal type. For $b\ne0$, compress $S$
from the orthonormal pair $z,\bar b/\|b\|$ to
$\bar z,b/\|b\|$. By symmetry the matrix is
\[
       \begin{pmatrix}
           \mathcal F(q)/2 & \sqrt{P/2}\\
           \sqrt{P/2}      & 0
       \end{pmatrix}.
\]
Its norm is at most $1/\sqrt c$ by Lemma~\ref{lem:projection}.
The determinant test for the squared norm gives
$\sqrt c\,|\mathcal F(q)|\le2-cP$, also immediate when $b=0$.
If the Perron orbit has field $K_e$ it alone contributes
$|\mathcal F(1/D)|^2$ to $P$. Now use $2t-t^2\le1$ at
$t=\sqrt c\,|\mathcal F(1/D)|$.
\end{proof}

\begin{cor}[The dyadic contribution]\label{cor:splitfourier}
For the sphericalization let $y=b_e$. At even $c$ one has
\begin{equation}\label{eq:strongtwo}
 \max\big\{\sqrt c\,|\mathcal F(q)|+cP,\ c(P+Q/2)\big\}
 +\max\bigg\{\sqrt c\,|\mathcal F(y)|,\
   \frac c{2k}\sum_{V-}|\mathcal F(b_V)|^2\bigg\}\le2.
\end{equation}
At odd $c$ there exists $cP\le h\le1$ such that for all
$l,m\in\C$, writing $A=|l+\eta(2)m|$ and
$B_0=\max\{|l-\eta(2)m|,|m|\}$, one has
\begin{align}
 \sqrt c\, |l\mathcal F(q)+m\mathcal F(y)|
        &\le hA+(1-h)B_0,\label{eq:oddscalar}\\
 \frac c k \sum_{V-}\big|l\mathcal F(1/f_V)+m\mathcal F(b_V)\big|^2
        &\le hA^2+(1-h)B_0^2.\label{eq:oddjoint}
\end{align}
\end{cor}

\begin{proof}
Coordinate conjugation preserves all principal congruence
projections. On $S,T$ it acts by inversion, hence on the
group by the automorphism induced by $\diag(1,-1)$.

At $a=v_2(c)\ge2$, let $F=E_a$ on the dyadic factor and
$h=\|Fz\|^2$. By Lemma~\ref{lem:shell}, $[S]$ and $[R_2]$
are supported on $F$ and $1-F$ respectively. Thus
$c(P+Q/2)\le2h$. Also $Fz$ is orthogonal to $B$.
Indeed even upper and lower unipotents commute with the
diagonal of sector signs. They generate a group containing
the kernel modulo $2^a$, by triangular factorization and
the identity of Lemma~\ref{lem:projection} with $t=2$,
$b=(u-1)/2$ for a diagonal parameter $u\equiv1\bmod4$.
Hence $F$ preserves the signed sector.
Repeat the last compression of Theorem~\ref{thm:fourierrot}
with $Fz/\sqrt h$ in place of $z$. Divide the upper left
entry by $h$ and each off-diagonal entry by $\sqrt h$.
This gives $\sqrt c\,|\mathcal F(q)|+cP\le2h$, also true
when $h=0$. Similarly $\|[R_2]\|\le2/\sqrt c$ gives
\[
 |\mathcal F(y)|=|z^{\mathsf t}R_2z|\le2(1-h)/\sqrt c,\qquad
 k^{-1}\sum_{V-}|\mathcal F(b_V)|^2\le4(1-h)/c.
\]
This proves \eqref{eq:strongtwo}.

Suppose now $c$ is odd. Use $z_-$, fixed by even upper
unipotents. In the signed coordinates
$(\ee_{A_V}-\ee_{JA_V})/\sqrt2$ the entries of
$(lS+mR_2)z_-$ are
$k^{-1/2}(l\mathcal F(1/f_V)+m\mathcal F(b_V))$
by the preceding proof. The coefficient against $\bar z_-$
is $l\mathcal F(q)+m\mathcal F(y)$. The signed differences span a diagonally stable
space fixed by even upper unipotents. The projected vector
has the required inverse type by Galois equivariance,
in particular trivial dyadic diagonal type.

At odd primes compress as before. The two terms have a
common factor of norm at most $1/\sqrt c$, with relative
phase $\eta(2)$. At two compress on both sides to invariants
of the even upper unipotents and all diagonals. On $E_1$
the local $S$ is an involution, and the local $R_2$ is the
identity. On $1-E_1$ the first compression vanishes by
\eqref{eq:shellkernel} and the second is a contraction.
The resulting three subspaces, for signs $+,-$ and the
complement, are preserved by conjugation. Let $h$ be the
squared norm of the first component of $z_-$. The bounds on
the three components after the odd compressions are
$A,B_0,B_0$, respectively, in units of $1/\sqrt c$.
Apply Cauchy--Schwarz separately on each component for
\eqref{eq:oddscalar} and sum squared norms for
\eqref{eq:oddjoint}.

Finally $Tz_-=z_+$. Only the first component contributes
to the twist-one projection of $STz_-$. At two the
complement of $E_1$ still gives zero, since $T$ preserves
the even upper invariants and \eqref{eq:shellkernel} applies.
On $E_1$ the local relation $TST=STS$ takes the negative
$S$-eigenspace by $ST$ to the negative $T$-eigenspace.
The projection onto $B$ has squared norm $P$ and the odd
compression costs $1/\sqrt c$, so $cP\le h$.
\end{proof}

\begin{prop}[The constant coefficient]\label{prop:fouriertriv}
Take $\eta=1$ in Theorem~\ref{thm:fourierrot}. For the
sphericalization use $q,y,P$ as above and put $r=\rank\A$.
For a single spherical category of rank $r$ use
$q=1/\dim\D$, $y=b_e$ and
$P=k^{-1}\sum_V|\mathcal F(1/f_V)|^2$.
In either case, writing $t=\mathcal F(q)$ and $M=\mathcal F(y)$,
\[
  P\ge k/r,\qquad t+M\ge3P-1,\qquad
  1\ge M\ge2|t-k/r|+2k/r-1 .
\]
Moreover $1-t\le2(1-P)$ and
$2(1-t)^2\le(1-P)(3+M-4t)$. These last two inequalities
remain valid with every field trace in $P,t,M$ replaced
by a sum over a subgroup and $k$ replaced by its order.

In particular, in any spherical category of rank $r>1$
and global dimension $D_0=\sum_X d_X^2$,
\begin{equation}\label{eq:rankvariance}
 \frac{(D_0-1)((4-r)D_0-3r)}{(r-2)D_0+r}
 \le \sum_{X\ne\one} d_X\nu_2(X)
 \le \sqrt{n(D_0-1)},
\end{equation}
where $n$ counts the self-dual nonunit simples.
\end{prop}

\begin{proof}
Use $z_\pm$ as before, both equal to $z$ in the single
category. Squaring the coordinates of $Sz_+$ gives rational
weights summing to one. Indeed $Sz$ at any label $Y$ is the
field trace of $e(FY)/\dim\D$ divided by $\sqrt k$, and
forming $Sz_+$ only selects a sector and rescales.
The ordinary induction coordinates, with their translates
in the two-sector case, give weight $P$ at twist one.
Cauchy--Schwarz gives $P\ge k/r$ since
$\sum_V(\dim V)/f_V=1$ and $\sum_V(\dim V)^2=r$ in
the corresponding order. The first two twist moments are
$t,M$, by $STS=T^{-1}ST^{-1}$, $T^{\pm1}z_+=z_-$
and the induction entries of $S,R_2$ computed above.

For a root of unity $\xi$ of order $n$, the mean of the
conjugates of $\xi+\xi^2$ is at least $-1$. For odd $n>1$
it is $2\mu(n)/\varphi(n)$, at twice an odd number it vanishes,
and at multiples of four the first term has trace zero.
Since $t,M$ are rational, this gives $t+M\ge3P-1$.
Off the specified weight $P$ the variable $1-\Re\xi$ is
between zero and two, with unnormalized first and second
moments $1-t,(3+M-4t)/2$. This gives the last two inequalities
by integration and Cauchy--Schwarz. For these two inequalities
the same argument applies to the normalized sum over a subgroup.
Indeed the products $gh$ run uniformly through that subgroup,
and rationality of the weights is unnecessary.

Take just the vacuum in the single category and put $x=1/D_0$.
Now $t=x$, $M=x\sum_X d_X\nu_2(X)$ and
$P=\sum_V f_V^{-2}\ge x^2+(1-x)^2/(r-1)$ by separating
the dimension character in Cauchy--Schwarz. Substitution into
$2(1-x)^2\le(1-P)(3+M-4x)$ gives the lower bound
in \eqref{eq:rankvariance}. The upper bound uses
$\nu_2(X)\in\{1,-1\}$ on self-dual simples and zero elsewhere.

For the bound involving $k/r$, take the unit vector
\[
 w=r^{-1/2}\sum_V(\dim V)\,u_V,
 \qquad u_V=(\ee_{A_V}-\ee_{JA_V})/\sqrt2
\]
on the signed modules. In the single order use $u_V=\ee_{A_V}$.
It is fixed by all diagonals, by $T^2$ and by $S$. For the last
assertion the coefficient of $Sw$ at $u_W$ is
$r^{-1/2}\sum_V(\dim V)\varphi_V([FA_W])/f_V=(\dim W)/\sqrt r$
by the unit coefficient, since no $\varepsilon$ occurs in
$FA_W$. This exhausts the norm.

On the space fixed by the diagonals and $T^2$ the real parts
of both $R_2\pm2S$ are bounded below by $-I$ as Hermitian
forms. At odd primes the compressions of $S,R_2$ agree
and their product over these primes has spectrum in
$[-1/3,1]$ by \eqref{eq:shelltriv}. At two the compression
of $S$ is supported on $E_1$ by \eqref{eq:shellkernel}.
There $S$ is an involution and $R_2$ is the identity.
This gives eigenvalues $3a,-a$ for $-1/3\le a\le1$, and
on the complement use $\|R_2\|=1$. Apply both inequalities
to $z_- -\sqrt{k/r}\,w$, using $\langle z_-,w\rangle=\sqrt{k/r}$
and expectations $t,M$ on $z_-$. Finally $M\le1$ by unitarity.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Realizations at the ramified prime}

\begin{ex}[Rank five in Theorem~\ref{thm:ramrank}]\label{ex:ramfive}
Take a unitary near-group category for $\Z/3$ with multiplicity
six, first observed by Liu and Snyder \cite[remark before
Definition~10.1]{LiuYB}. Its simples are $\alpha_i$ for $i\in\Z/3$
and $\rho$, with $\alpha_i\alpha_j=\alpha_{i+j}$,
$\alpha_i\rho=\rho\alpha_i=\rho$ and
$\rho^2=\sum_i\alpha_i+6\rho$. Thus $\FPdim\rho=w$.

In Izumi's model \cite[Theorem~10.19, Lemma~13.1 and
Example~13.10]{Izumi}, take $(x,y)=(\sqrt{\sqrt3/24},0)$.
Compose the two symmetries in that example at phase one.
With $M=2^{-1/2}\mi{1}{1}{1}{-1}$ the resulting Cuntz algebra
automorphism $\gamma$ satisfies
\[
      \gamma(S_i)=S_{-i},\qquad
      \gamma(T_i(\xi))=T_{-i}(M\xi).
\]
Indeed $M=R(\pi/4)\diag(1,-1)$ for planar rotation $R$.
On the parameters, reflection fixes $(x,0)$, rotation
through $\pi/4$ acts by a half-turn, and inversion contributes
another minus sign.
Since $M^2=I$, $\gamma^2=\id$. Conjugation by $\gamma$ on
endomorphisms and $\gamma$ on intertwiners give a strict unitary
$\Z/2$-action fixing $\rho$ and sending $\alpha_i$ to
$\alpha_{-i}$ \cite[paragraph before Lemma~13.2]{Izumi}.

In the equivariantization the fixed objects $\one,\rho$ each
give two simples with the two signs, denoted by $\one,g$ and
$X,Y$, respectively. The free orbit gives one simple $Z$
of dimension two \cite[Corollary~2.13]{BN}. These signs
and the interchange on the free orbit are unitary. Thus
equivariant maps are closed under adjoints, and the
category is unitary and hence spherical
\cite[\S8.4, Proposition~8.23]{ENO05}. The character on the
original ring taking $\alpha_i$ to $\exp(2\pi\I i/3)$ and $\rho$
to zero pulls back under forgetting to $(1,1,-1,0,0)$ in the
order $\one,g,Z,X,Y$, of codegree three. Here
$D=6+2w^2=24u$, and three ramifies in $\Q(\sqrt3)$.

For the products put $V=X+Y$. We have $g^2=\one$, $gX=Xg=Y$
and $gZ=Zg=Z$. The fixed inclusion $S_0:\one\to\rho^2$ and
the two three-dimensional eigenspaces on
$\Hom(\rho,\rho^2)$, where the involution has trace zero
by the factor $M$, give
\[
   X^2=Y^2=\one+Z+3V,\qquad XY=YX=g+Z+3V.
\]
Forgetting and invariance under $g$ give
$ZX=XZ=ZY=YZ=V$ and $Z^2=\one+g+Z$.
\end{ex}

\begin{ex}[The modular examples in Theorem~\ref{thm:ramrank}]\label{ex:rammodels}
Case $\mathrm{II}$ occurs in the category of local modules
for the regular algebra of the Tannakian subcategory
$\operatorname{Rep}(\Z/3)$ of $\SU(3)_9$
\cite[\S2.1, Lemmas~2.12--2.13 and p.~38 of the arXiv version]{EM}.
Indeed the local weights $(a,b)$ satisfy $a,b\ge0$, $a+b\le9$
and $a+2b\equiv0\bmod3$. The simple currents rotate
$(9-a-b,a,b)$. Writing $[j]=\sin(j\pi/12)/\sin(\pi/12)$,
the dimensions before induction are
$[a+1][b+1][a+b+2]/[2]$. Each of the six free orbits gives one
simple of unchanged dimension, as in the table below.
\[
 \begin{array}{c|rrrrrr}
 (a,b)&(0,0)&(4,1)&(2,2)&(1,1)&(3,0)&(0,3)\\ \hline
 \dim&1&u^2&1+u^2&w&w&w
 \end{array}
\]
The fixed weight $(3,3)$ of dimension $3w$ gives one
simple of dimension $w$ for each character of its stabilizer
$\Z/3$. Thus all six occurrences of $w$ are accounted for.

Case $\mathrm{III}$ occurs in $(G_2)_3$. With the long node
first, the labels $(0,0),(1,1),(0,2),(0,1),(1,0),(0,3)$
have respective dimensions $1,v,1+v,v-1,v-1,v-1$
\cite[\S4.4]{CRT}. In both examples the label of dimension
$1+u^2$ or $1+v$ has formal codegree three.
\end{ex}

\section{Pointed categories and the \texorpdfstring{$\SU(2)$}{SU(2)} family}\label{sec:examples}

\subsection{Pointed categories}
Let $\M$ be the modular category of a metric group $(A,q)$ with
its positive spherical structure. The polar pairing identifies $A$
with its character group. The blocks are the cosets of $A_p$, since
reduction keeps precisely the prime-to-$p$ character values distinct.
All $f_i=|A|$. Every block has
\[
       |B|=|A_p|=p^{2d_B},\qquad \Gamma_B\simeq A_p .
\]
The group basis of the summand, or the Fourier matrix on the
orthogonal factor $A_p$, gives the last assertion. In fact every
reduced block order is $k[A_p]$. By Theorem~\ref{thm:frob} the rank
of the reduced map on that block is $|A_p^{p^{\nu(g)}}|$ for the
element $g$ of the local modular group. This illustrates the equality
case of Corollary~\ref{cor:torsfrob}.

\begin{counter}[An exponent cannot be imposed]\label{ex:nine}
On $A=\Z/9$ take trivial associator, braiding $\zeta_9^{xy}$ and
$q(x)=\zeta_9^{x^2}$. The polar pairing is nondegenerate.
At $p=3$ there is a single block of defect $1$, all heights vanish,
and $\ord T_3=9$. Thus even with square integral codegrees no rule
can always assign a group of order $p^{d_B}$ whose exponent is the
order of the local twist. The algebra $\bigoplus_{x\in 3A}x$ with the ordinary group
multiplication is connected \'etale, since both the associator
and the braiding restrict trivially and the group algebra is
separable. Its dimension is three, hence it is Lagrangian.
Thus the category is a center by \cite[Cor.~4.1]{DMNO}.

\end{counter}

\subsection{The entire \texorpdfstring{$\SU(2)$}{SU(2)} series}
Write $m=k+2$ for level $k\ge1$. Only in this example use labels
$j=1,\ldots,m-1$ with vacuum $1$. Put $n=2m$, $\zeta=\exp(2\pi\I/n)$.
Here $n$ and $a$ refer to the cyclic model and its valuation,
independently of the level chosen for the linear lift.
The usual data \cite[\S6, (6.2)]{KO},
\cite[(4.11)--(4.12)]{NWZ} are
\[
 S_{ij}=\sqrt{2/m}\sin(\pi ij/m),\qquad
 T_j=\exp\!\left(\frac{\pi\I(j^2-1)}{2m}\right),\qquad
 f_j=\frac{2m}{|\zeta^j-\zeta^{-j}|^2}.
\]
Equivalently, the sine columns diagonalize the path adjacency matrix
for multiplication by label $2$. The recurrence for that matrix
generates the fusion ring. Write $n=P Q$ with $P=p^a=n_p$ and
$Q=n_{p'}$. Regard the labels as elements of $\Z/n$ modulo sign,
omitting the two elements equal to their own negatives.

\begin{thm}\label{thm:su}
The blocks are indexed by the nonempty fibers of
$j\mapsto\{\pm j\bmod Q\}$. Choose a representative $r\bmod Q$.
\begin{enumerate}[(i)]
\item If $r\ne-r$, the block has $P$ labels, all of defect $a/2$,
and $\Gamma_B\simeq\Z/P$. Its order is $\Ocal[\Z/P]$.
\item If $r=-r$, the labels are the pairs $\{\pm x\}$ in $\Z/P$
with $2x\ne0$. The rank is $(P-\gcd(P,2))/2$, and
\[
     2\delta_x=a-\frac{2}{\varphi(\ord(\zeta_P^{2x}))}.
\]
The height-zero labels are precisely the unit classes $x$, modulo sign.
The group $\Gamma_B$ is trivial for odd $P$ and for $P=4$, and is
cyclic of order two for $P\ge8$ even. In this case of a self-inverse
residue the equality $\mu(B)=1$ holds exactly for $P=3,4,8$.
\end{enumerate}
For the blocks in (ii), up to signs of basis vectors one can use the
fusion ring of $\SU(2)_{P/2-2}$ for $P$ even, and the even highest-weight
subring of $\SU(2)_{P-2}$ for $P$ odd, to give the local multiplication
with a suitable height-zero unit.
\end{thm}

\begin{proof}
The character on the generator is $\zeta^j+\zeta^{-j}$. Two nonzero
field elements have the same sum with their inverses exactly when
they agree up to inversion, by their quadratic polynomial.
Reduction removes the $P$-part of the roots of unity. This proves the
partition and the counts. In (i) the denominator of $f_j$ is a unit.
In (ii) use $v(1-\zeta_{p^d})=1/\varphi(p^d)$ for $d>0$.
The largest order of $\zeta_P^{2x}$ occurs exactly on the units.
For odd $P\ge5$ or even $P\ge16$, the maximum of $2\delta_x$ is
nonintegral, excluding equality by Theorem~\ref{thm:localalg}.
For $P=3,4$ the block is a singleton. For $P=8$ the three defects
are $1,\tfrac12,1$ and the sum in \eqref{eq:bound} is one.

For the remaining assertions realize the sine matrix as $\I$ times
the normalized negative Fourier transform on the odd subspace of
$\C[\Z/n]$, in the basis $(e_j-e_{-j})/\sqrt2$. The twist is, up to
a common scalar, the quadratic function $q(x)=\exp(\pi\I x^2/n)$.
The two primary summands of $\Z/n$ are orthogonal for its polarization.
In \eqref{eq:word} one may choose the selector also for the order of $q$.
On the full space the word therefore gives, up to scalar, the Fourier
transform on $\Z/P$ times the identity on $\Z/Q$. Indeed for the
negative transform $F$ of the polar pairing, the $(x,y)$ entry of
$Fq^{-1}F^{-1}$ is a fixed Gauss sum times $q(y-x)$ by completing
the square. The two exterior factors $q^{-1}$ give the negative pairing.
All operators preserve the odd subspace.

For (i) use representatives $(x,r)$ with $x\in\Z/P$. This gives the
cyclic Fourier matrix up to scalar and simultaneous signs. Its column
translations give $P$ diagonal symmetries. Apply
Corollary~\ref{cor:sharp}. For (ii) one obtains, up to phases common
to the matrix and signs of representatives, the entries
\begin{equation}\label{eq:sinediff}
              P^{-1/2}(\zeta_P^{-cxy}-\zeta_P^{cxy})
                     \qquad(c\in(\Z/P)^\times).
\end{equation}
A line symmetry taking a unit column $a_0$ to $b$ must preserve the
absolute values in row $1$. Hence $2b=\pm2a_0\bmod P$.
For even $P$ the shift by $P/2$ acts by the diagonal $(-1)^x$ up to
column signs, giving the extra symmetry exactly for $P\ge8$.
For even $P$, divide \eqref{eq:sinediff} by row $1$ and permute
columns by $c$. This gives the sine ratios at level $P/2-2$.
For odd $P$ take the odd representatives $1,3,\ldots,P-2$ and replace
$2cy$ by its representative up to sign modulo $P$. For odd $x$ the
ratio $\sin(\pi xj/P)/\sin(\pi j/P)$ is unchanged by $j\mapsto j+P$
or $j\mapsto-j$. These are precisely the characters on even
highest weights at level $P-2$. The level-zero convention is $\Vec$.
\end{proof}

\begin{cor}[Frobenius for the sine series]\label{cor:su-fr}
Write $k_0$ for the residue field and put $r=|B|$. In the notation of Theorem~\ref{thm:su},
\[
  \bar R_B\simeq k_0[z]/(z^r),\qquad
  \dim_{k_0}\mathrm{Fr}^{\,j}(\bar R_B)
                      =\left\lceil r/p^j\right\rceil .
\]
For $r>1$ the two orders in Corollary~\ref{cor:torsfrob} are
\[
  (p^{m_B},p^{b_B})=
  \begin{cases}
      (P,P)&p\text{ odd},\\
      (P,2P)&p=2\text{ in (i)},\\
      (P/2,2P)&p=2\text{ in (ii)}.
  \end{cases}
\]
Both orders are one on a singleton. Thus the projective twist bound
is sharp at every odd prime and strict on every nontrivial dyadic block.
\end{cor}
\begin{proof}
The simple class labeled $2$ generates the fusion ring over $\Z$
by the path recurrence. Hence it generates each reduced block
algebra over $k_0$. Subtract its residue to obtain a nilpotent generator.
The dimension $r$ then gives the stated presentation and the powers
of $z$ give the ranks, since $k_0$ is perfect. The least Frobenius
power killing the radical is the least power of $p$ at least $r$.
Use $r=P$ in (i), and in (ii) use $P/p<(P-1)/2<P$ for odd $P>3$
or $P/4<P/2-1<P/2$ for even $P\ge8$.

The order of a ratio $T_i/T_j$ at $p$ is at most $(2n)_p$ and
attains this value when $i^2-j^2$ is prime to $p$.
In (i) choose $P$-coordinates $0,1$. In (ii) choose $1,2$,
except at $p=3$, where $r>1$ implies $P\ge9$ and we choose $1,3$.
Changing representatives up to sign does not affect the test.
\end{proof}

\begin{ex}[Two different kinds of block at rank eight]\label{ex:su7}
For $\SU(2)_7$ take $p=3$. Then $n=18$, $P=9$, $Q=2$ and both
residues are self-inverse. Each of the two blocks has four labels,
three of defect $5/6$ and one of defect $1/2$. In particular the
height $1/3$ occurs and the local symmetry group is trivial.
At $p=2$ one has $P=2$, $Q=9$. There are four blocks of size two,
all attaining the rank bound. For comparison, at $p=3$ the pair of non-self-inverse residues
modulo $4$ for $\SU(2)_4$ gives $|B^0|=3$ and
$\Gamma_B\simeq\Z/3$. Thus even at the same prime $|B^0|$
does not determine the local symmetry group.

\end{ex}

\begin{cor}[Local multiplication at small defect]\label{cor:smallring}
If some $i\in B$ has $0<\delta_i<1/2$, then $\Gamma_B=1$.
After a choice of height-zero unit and signs the normalized basis
of $R_B$ has the multiplication table of the adjoint subcategory of
$\mathcal C(\mathfrak{sl}_2,p-2)$.
\end{cor}
\begin{proof}
By Theorem~\ref{thm:small}, the local matrix on $B$ has precisely
the form \eqref{eq:sinediff} for $P=p$ and $c=2r$, up to a scalar
of modulus one and simultaneous signs. These operations preserve the
group of diagonal symmetries, and the scalar cancels from the
ratios \eqref{eq:x}. The odd-$P$ computation in
Theorem~\ref{thm:su}(ii) applies verbatim.
\end{proof}
Here the conclusion concerns a block order. For the principal block
Corollary~\ref{cor:factor} gives the stronger categorical factorization.

\section{Complementary primes, projections and factorization}\label{sec:sections}

\subsection{A general source of partial isometries}
For a subset $A\subset I$ there are two ways to project. One can retain
the simple coordinates in $A$, or one can retain the characters in $A$,
which acts on the simple basis as $SP_A S^{-1}$. The following criterion
explains when the latter projection can be computed with just the local
transformation.

\begin{prop}[Section criterion]\label{prop:cut}
For $A\subset I$ the following conditions are equivalent.
\begin{enumerate}[(i)]
\item $[SP_A S^{-1},T_{p'}]=0$.
\item $[P_A,V]=0$.
\item $A$ is a union of blocks at each prime $\ell\ne p$.
\end{enumerate}
In this case put $Q_A=SP_A S^{-1}=W P_A W^*$. If $P_J$ is any
coordinate projector commuting with $Q_A$, the rectangular map
$P_J W P_A$ is a partial isometry with final projection $P_JQ_A$,
of rank $\sum_{i\in J,k\in A}|w_{ik}|^2$.
\end{prop}

\begin{proof}
Conjugating (i) gives $[P_A,S^{-1}T_{p'}S]=0$, and
$S^{-1}T_{p'}S=ST_{p'}S^{-1}$. Use the word for $V$ and commutation
with diagonal matrices to see the equivalence with (ii).
Condition (i) holds precisely when it holds with $T_\ell$ for all
$\ell\ne p$, since each is a power of $T_{p'}$ and their product is
$T_{p'}$. The same argument with $W_\ell$ and Corollary~\ref{cor:graph}
gives (iii). Equation \eqref{eq:crt} yields the equality defining $Q_A$.
The product of the rectangular map and its adjoint is $P_JQ_AP_J=P_JQ_A$,
an orthogonal projection. Take its trace.
\end{proof}

For example if $SP_AS^{-1}$ is multiplication by an element of a fusion
subring, one may take $J$ to be any component for multiplication by the
subring. More intrinsically, we may use a $p$-block $B$ for $J$. Then
\begin{equation}\label{eq:cells}
       \sum_{i\in B,\,j\in A}|S_{ij}|^2
       =\sum_{i\in B,\,j\in A}|w_{ij}|^2=|B\cap A|,
\end{equation}
since $P_B$ commutes with $W$. Thus the overlap of two spectral
decompositions is an integer with a direct combinatorial meaning.

\subsection{A criterion for a Deligne factorization}
Let $\mathscr P$ be the partition into $p$-blocks and $\mathscr Q$
the partition into components of $V$. By Proposition~\ref{prop:cut},
$\mathscr Q$ is the join of the partitions at all other primes.
Only primes dividing $N$ need be considered. Denote the parts
containing $0$ by $B_*$ and $A_*$ respectively. Every $A\in\mathscr Q$
meets $B_*$, by \eqref{eq:cells} and the nonvanishing of the vacuum row
of $S$. Likewise every $B\in\mathscr P$ meets $A_*$.

\begin{thm}[Prime factor criterion]\label{thm:split}
The following conditions are equivalent.
\begin{enumerate}[(i)]
\item $\M$ is a ribbon Deligne product of modular categories with twist
orders a $p$-power and a number prime to $p$, respectively.
\item $|B_*|=|\mathscr Q|$.
\item $|A_*|=|\mathscr P|$.
\item Each $B\in\mathscr P$ meets each $A\in\mathscr Q$ in exactly one label.
\end{enumerate}
In this case the factors have simple sets $B_*$ and $A_*$.
It is enough to assume $B_*\cap A_*=\{0\}$ and that on one of
these two sets no nonzero nonnegative integral combination of
the dimensions vanishes. In particular this holds if the
dimensions on that set are positive in some embedding.

\end{thm}
\begin{proof}
In a product as in (i), $W$ acts up to scalar by the full modular
matrix of the first factor and $V$ by that of the second. Each such
matrix has connected support by its vacuum row. This gives (iv), which
implies (ii) and (iii).

For (ii), the multiplication operators $SP_A S^{-1}$,
$A\in\mathscr Q$, span a unital algebra of dimension $|\mathscr Q|$.
Their unit columns are supported in $B_*$ since they equal $W P_A W^*$.
Thus (ii) identifies this algebra with the span of the simple classes in
$B_*$. It is closed under the duality involution since the projections
are Hermitian and $L_i^*=L_{i^*}$. It therefore defines a fusion
subcategory $\mathcal K$. The joint character fibers on $\mathcal K$
are exactly the parts of $\mathscr Q$. In particular $A_*$ consists
of the labels restricting to the dimension character of $\mathcal K$.
By the centralizer criterion \cite[eq.~(30), Prop.~C.3]{DGNO}, these
are precisely the simples of $\mathcal K'$. As each part meets $B_*$
once, $\mathcal K\cap\mathcal K'=\Vec$. The decomposition theorem
\cite[Thm.~3.13]{DGNO} gives $\M\simeq\mathcal K\boxtimes\mathcal K'$.
The prime-to-$p$ twist is one on $B_*$ by Theorem~\ref{thm:integral}
and the $p$-twist is one on $A_*$ by the same result at the complementary
primes. For (iii) interchange $W$ and $V$ and the two partitions.

Finally suppose $B_*\cap A_*=\{0\}$. For $i\in B_*$ and $j\in A_*$,
the product $WV$ has just one possible intermediate index, giving
$S_{ij}=\xi^{-1}w_{i0}V_{0j}$. In particular
\[
 S_{ij}=d_i d_j/\mathscr D,\qquad
 \sum_{i\in B_*}d_i^2=|w_{00}|^{-2},\qquad
 \sum_{j\in A_*}d_j^2=|V_{00}|^{-2}.
\]
Suppose the nonvanishing condition holds on $B_*$, interchanging
the two partitions if necessary. Since $W P_{A_*} W^*$ restricts
to the rank-one projector on the vacuum column of $W$ on $B_*$,
\[
 e_{A_*}=|w_{00}|^2\sum_{i\in B_*}d_i i,\qquad
          j e_{A_*}=d_j e_{A_*}\qquad(j\in B_*).
\]
Taking the coefficient of any $k\notin B_*$ gives
$\sum_{i\in B_*}N_{ji}^k d_i=0$. Hence all these multiplicities
vanish. As the duality permutation commutes with $W$ and fixes $0$, $B_*$ is stable under duality. Thus it defines a fusion
subcategory $\mathcal K$. The displayed formula for $S_{ij}$
and the same centralizer criterion give $A_*\subset\Irr(\mathcal K')$.
The two dimension sums have product $\dim\M$. Since all squared
dimensions are positive, \cite[Thm.~3.10]{DGNO} forces equality
$A_*=\Irr(\mathcal K')$. The intersection is trivial and the
same decomposition argument applies.

\end{proof}

\subsection{Comparison along a branching matrix}
Here is a way to compare defects even if ranks change. For an integral
nonnegative rectangular matrix $M$ from the simple basis of a modular
category $\D$ to that of $\M$, suppose
$S_\M M=MS_\D$ and $T_\M M=MT_\D$.
Such a matrix sends duals to duals by squaring the first identity.

\begin{prop}[Comparison on each fiber]\label{prop:comparison}
Suppose $\bar\lambda_b(M^t\bar e_B)\ne0$ for blocks $B$ of
$\M$ and $b$ of $\D$. For \emph{every} $y\in b$,
\begin{equation}\label{eq:comparison-bound}
       \delta_y\le\max_{i\in B}\bigl(\delta_i-v_p(M_{iy})\bigr).
\end{equation}
In particular $d_B\ge d_b$.

Assume also $\bar\lambda_B(M\bar e_b)\ne0$. Attach values in a
common set to the labels of both categories so that $M_{iy}\ne0$
forces equal values. Then every value occurs on both blocks or
neither. On each nonempty fiber the two maximum defects agree.
Each maximizing label on either side is linked to a maximizing
label on the other by an entry of $M$ prime to $p$.
In particular $d_B=d_b$ and the prime-to-$p$ twists agree.
\end{prop}
\begin{proof}
By \eqref{eq:verlinde}, intertwining and duality,
\begin{equation}\label{eq:comparison}
 S^\D_{0y}\lambda_y(M^t e_B)=
             \sum_{i\in B} M_{iy} S^\M_{0i}.
\end{equation}
Indeed for $x$ in place of $e_B$ one sums over all $i$ with
the additional factor $\lambda_i(x)$. The character value on
the left is a unit for every $y\in b$. Taking valuations gives
\eqref{eq:comparison-bound}. The transpose satisfies the same
intertwining identities. Apply the bound in both directions on
each fiber. At a maximum, any term attaining the bound must
have $p\nmid M_{iy}$. Take the constant function and then the
twist as the common values.
\end{proof}

\begin{cor}[A congruence at the maximum]\label{cor:congruence}
Suppose the two residues in Proposition~\ref{prop:comparison}
are both $1$. On a nonempty fiber let $J\subset B$, $J'\subset b$
be the sets of maximizing labels. Fix $a\in J$. The numbers
\[
       x_i=\overline{S^\M_{0i}/S^\M_{0a}}\quad (i\in J),
       \qquad
       y_j=\overline{S^\D_{0j}/S^\M_{0a}}\quad (j\in J')
\]
belong to $\FF_p^\times$ and satisfy
\begin{equation}\label{eq:square}
             \sum_{i\in J}x_i^2=\sum_{j\in J'}y_j^2 .
\end{equation}
In particular $|J|\equiv |J'|\pmod p$ if $p=2$ or $3$.
\end{cor}
\begin{proof}
For $r\in B^0$, \eqref{eq:resvec} gives
$x_i=\overline{w_{ri}/w_{ra}}$. These ratios are units in the
totally ramified local cyclotomic field by Lemma~\ref{lem:field}
and Theorem~\ref{thm:lead}. Put $D=(M_{ij}\bmod p)_{i\in J,j\in J'}$.
Divide \eqref{eq:comparison} and its transpose by $S^\M_{0a}$
and reduce. All terms of smaller defect disappear, leaving
$D^t x=y$ and $D y=x$. Thus $y$ also has entries in $\FF_p$,
nonzero by equality of defects. Now $x^t x=x^tD y=y^t y$.
\end{proof}

\paperpart{Relative Brauer theory}{We now specify a Tannakian subcategory with trivial twist.
The first step is to identify the sections it cuts out in the local matrix.
We then construct the relative defect groups, beginning with the case of
a marking by a $p$-group.}

\section{Sectors from a Tannakian subcategory}\label{sec:tann}

\subsection{The additional datum}
Fix a fully faithful symmetric tensor embedding
$\E=\Rep(G)\subset\M$ with trivial twist on $\E$. We call this a
\emph{marking}. Numerical defects were defined using the modular
category alone. A marking gives us, in addition, a way to separate
the contributions of conjugacy classes to a row of $W$. We will attach
to each block a conjugacy class of $p$-subgroups of this particular $G$.
The construction proceeds first by condensation for $p$-groups
and then by cyclic traces for arbitrary $G$.

We recall the needed form of de-equivariantization
\cite[\S4, especially Lemma 4.24, Thm.~4.44 and Prop.~4.56]{DGNO}.
Let $A=\Fun(G)$ with left translation and put
\[
 \F=\M_A=\bigoplus_{g\in G}\F_g,\qquad
 \D=\F_1=\M_A^0,\qquad
 \M_H=\left(\bigoplus_{h\in H}\F_h\right)^H\quad (H\le G).
\]
The superscript $0$ denotes local modules, those for which moving
$A$ around the module leaves the action unchanged. The superscript $H$
denotes equivariant objects. The category $\F$ is faithfully $G$-graded,
$g$ carries $\F_h$ to $\F_{ghg^{-1}}$, and for $U\in\F_g$ the crossed
braiding has target $\hgrp g Y\otimes U$ on $U\otimes Y$. We have
$\M_G\simeq\M$, $\M_1=\D$, and every $\M_H$ is nondegenerate since
the grading restricted to $H$ is faithful with nondegenerate neutral
component $\D$. Its marking is $\Rep(H)$.
The neutral objects of $\M_G$ form the centralizer $\E'\simeq\D^G$.

We specify the trace conventions since no positivity assumption
on the spherical dimensions is made. The pivotal structure descends
through the free module functor $F:\M\to\F$. Indeed a morphism
$FX\to FY$ is the image of a morphism $X\to A\otimes Y$ followed by
the map $F(A)\otimes FY\to FY$ given by evaluation at the identity on
the vector space $F(A)$. The pivotal isomorphism is standard on $\E$,
so its images commute with these evaluation maps. They therefore extend
by naturality and direct summands to a pivotal structure on $\F$. It is
$G$-invariant by equivariance on free objects. Left and right dimensions
agree on every simple $Y$ since its translates have equal dimensions and
their direct sum comes from an induced equivariant object. This gives the
spherical structures and hence the ribbon structures on all $\M_H$.
Summing squared dimensions in the grading and the equivariantization gives
$\mathscr D_{\M_H}=|H|\mathscr D_\D$. To see this, put
$R_h=\sum_{Y\in\Irr(\F_h)}d_Y[Y]$. For $Z\in\Irr(\F_g)$,
reciprocity gives $[Z]R_h=d_Z R_{gh}$. Applying the dimension character
and cancelling $d_Z\ne0$ proves equality of the dimensions of the
components. Equivariantization contributes a further factor of $|H|$
to the global dimension, as one also sees by summing the squares
in \eqref{eq:clifford} for $H$ and using the dimension of each twisted
group algebra.

A simple $X$ of $\M_G$ is determined by the orbit of a simple
$Y\in\F_g$ and an irreducible projective representation $\pi$ of
$J=G_Y=\Stab_G(Y)\le C_G(g)$. Choosing isomorphisms
$\hgrp j Y\to Y$ fixes a factor set for the multiplicity space,
inverse to the obstruction to making $Y$ equivariant. We use the
multiplicity-space convention throughout. We may take all factor sets
to have root-of-unity values, by the finite order of the multiplier class.
Write $m=\dim\pi$. Then
\begin{equation}\label{eq:clifford}
 FX=m\bigoplus_{Y'\in GY}Y',\qquad
 d_X=[G:J]\,m\, d_Y,\qquad S^G_{0X}=\frac{m\,d_Y}{|J|\mathscr D_\D}.
\end{equation}
The simple-object assertion and the first formula are
\cite[Cor.~2.13]{BN}. The dimension formulas follow by taking the
spherical trace. The conjugacy class of $g$ will be called the
\emph{sector} of $X$. We use $g_X$ for a representative.

For a representation $U$ in the marking, the double braiding with $X$
acts on a degree-$g$ summand by $g$ on the vector space $U$
\cite[proof of Prop.~4.56]{DGNO}. Thus
\begin{equation}\label{eq:rep}
                \lambda_X(U)=\chi_U(g_X).
\end{equation}
In particular $(g_X)_{p'}$ is constant up to conjugacy on a block.
Indeed reduced ordinary characters ignore the $p$-part by diagonalizing a
single element. To see that they separate $p'$-classes, take $s$ of
$p'$-order and $P$ Sylow in $C_G(s)$. Induce from $\langle s\rangle\times P$
the function selecting $s$ on the first factor and constant one on the
second. Fourier inversion puts it in the $\Ocal$-span of characters.
On $p'$-elements the induced function is supported on $s^G$ and takes the
unit value $[C_G(s):\langle s\rangle P]$ at $s$.

\subsection{Induction between the modular categories}
If $H\le G$, truncate an object to degrees in $H$ and retain
$H$-equivariance. Its adjoint takes the sum of the $G/H$ translates.
Write $M=M_H^G$ for the matrix of this induction, with rows in $\M_G$
and columns in $\M_H$. The transpose is the truncation just described.
By the coset description, $M_{ij}\ne0$ requires the $H$-sector
of $j$ to lie in the $G$-sector of $i$. We will use this observation
to compare height-zero labels. Both functors are additive.
Multiplicativity of a map defined using the transpose requires
a separate check.

\begin{prop}[Intertwining]\label{prop:branch}
With the indicated normalizations,
\[
 S_G M=M S_H,\qquad T_GM=MT_H,\qquad
 W_GM=MW_H,\qquad V_GM=MV_H .
\]
Here the subscripts on modular matrices denote the ambient category, with
the prime fixed. The scalars $\xi$ in \eqref{eq:crt} agree,
and the common modular relation is $(ST)^3=\xi^{-1}S^2$.
\end{prop}
\begin{proof}
On a homogeneous component of degree $g$ the ribbon twist uses the
equivariant structure at $g$. This follows from the crossed braiding
formula \cite[\S4.4.4]{DGNO} by taking the pivotal partial trace of the
self-braiding. Only the matching degree contributes to the trace.
For a translate $\hgrp a Y$ of an $H$-equivariant object the needed element
lies in $aHa^{-1}$, so the twist is the translate of the original twist.
For the $S$-identity compute the unnormalized trace of double braiding
between $X^*$ and $\Ind_H^G Y$. A summand of $X^*$ of degree $g$ moves
the coset $aH$ of the second factor to $gaH$. Only $a^{-1}ga\in H$
contributes to the trace. On this diagonal coset summand the two
braidings are those for the $H$-truncation of $\hgrp{a^{-1}}X^*$ and $Y$.
Equivariance of $X$ identifies all these traces. The $[G:H]$ equal
summands are canceled by the ratio $\mathscr D_{\M_G}/\mathscr D_{\M_H}$.
This proves $S_G M=M S_H$. Use a common selector for the two twist
orders in \eqref{eq:word}, then \eqref{eq:crt} and $M\ne0$.
Finally $(S\kappa T)^3=S^2$ gives the stated modular relation.

\end{proof}

\subsection{The sections detected by the marking}
For a conjugacy class $c$ of $p$-elements of $G$, let $P_c$ select
the labels with $(g_X)_p\in c$. The class $c=\{1\}$ selects all
$p'$-sectors. We denote this projector by $P_{\rm reg}$. The projector
$P_{\rm n}$ onto the neutral sector $g_X=1$ is generally smaller.

\begin{thm}[Section projections]\label{thm:sectors}
The projectors $P_c$ commute with $V$ and
\[
                 W P_c W^*= S P_c S^* .
\]
On the span of labels over a fixed orbit $GY$ this last operator is
multiplication on projective characters of $J=G_Y$ by
$1_{\{z\in J:z_p\in c\}}$. In particular for $X=(Y,\pi)$
\begin{equation}\label{eq:masssection}
 \sum_{i:(g_i)_p\in c}|w_{Xi}|^2
       =\frac1{|J|}\sum_{\substack{z\in J\\z_p\in c}}|\chi_\pi(z)|^2.
\end{equation}
Every block contains a height-zero label in a $p'$-sector
whose twist also has order prime to $p$.
\end{thm}

\begin{proof}
By \eqref{eq:rep}, $S P_c S^{-1}=L_{u_c}$ for the complex linear
combination $u_c$ of representations with character $1_{\{z_p\in c\}}$.
Tensoring $X$ with $U\in\E$ tensors its multiplicity space with $U|_J$.
Thus $L_{u_c}$ has the asserted action, using the ordinary normalized
inner product on projective characters with a common unitary factor set.
This orthogonality follows by passing to a finite central extension.

We record a fact about twists that will also be used below.
For $Y\in\F_g$
one has $\hgrp g Y\simeq Y$. Indeed the twist on an induced equivariant
object is invertible and on its $Y$-summand factors through $\hgrp g Y$
by the partial trace description in Proposition~\ref{prop:branch}.
Hence $g\in Z(J)$. On the multiplicity space the twist is a fixed
nonzero scalar times $\pi(g)$, using the chosen identification of
$\hgrp g Y$ with $Y$. It is scalar on every irreducible multiplicity space.
Choose a finite central extension realizing the factor set, with kernel
a group of roots of unity acting by its tautological character. A lift of
$g$ is central in this extension. Indeed its commutators belong to the
kernel and act trivially in every such multiplicity representation,
whereas the tautological character is faithful. 

For the required commutation there is a direct argument.
At any prime $\ell\ne p$, \eqref{eq:rep} and the separation
argument there give constancy of $(g_X)_{\ell'}$ up to conjugacy
on each geometric $\ell$-block. In particular $(g_X)_p$ has
constant conjugacy class. Thus $P_c$ commutes with $V$ by
Proposition~\ref{prop:cut}. Taking diagonals gives
\eqref{eq:masssection}. Finally $P_{\rm reg}$ and the projection
onto $I(1)$ both commute with $V$ and their product retains the
vacuum. Apply Theorem~\ref{thm:slices} to their intersection.

\end{proof}

In particular if a block lies over the $p'$-class of $s$, it meets the
actual sector $s^G$. Evaluating \eqref{eq:masssection} on a height-zero
row detects exactly the $p$-part classes occurring anywhere in the block.

\section{Condensing a symmetry of prime-power order}\label{sec:condense}

Suppose first that $G$ is a $p$-group. Condensing the regular algebra
$A$ means passing from $\M_G$ to its local module category $\D$.
There is now just one $p'$-sector, the neutral one. In this case the
blocks downstairs, together with the $G$-action on them, suffice.
Write $M=M_1^G$ and let $q=|G|$.

\begin{thm}[Orbit correspondence]\label{thm:condense}
There is a canonical bijection
\[
                  G\backslash\Blocks_p(\D)\ \longrightarrow\
                          \Blocks_p(\M_G).
\]
A block $b$ containing $Y\in\Irr(\D)$ maps to the block $B$ of every
constituent of $\Ind_1^G Y$. Put $L=G_b$ and $J=G_Y\le L$.
For $X=(Y,\pi)$ in the neutral sector, with $m=\dim\pi$,
\begin{equation}\label{eq:condheight}
        d_B=d_b+\log_p |L|,\qquad
        h_X=h_Y+\log_p[L:J]+v_p(m).
\end{equation}
In particular some $Y\in b^0$ is fixed by $L$ and admits a genuine
$L$-equivariant structure. If $n_b$ counts these $Y$, the number of
neutral height-zero labels of $B$ is $|L/[L,L]|\,n_b$.
\end{thm}

\begin{proof}
The assertion is immediate for $G=1$. Suppose $|G|=p$.
The sector grading on $\M_G$ gives
$x^p\in R_k(\E')$ for every $x\in R_k(\M_G)$. Indeed the grading
is by $G$, and the characteristic-$p$ ring is commutative. Restriction
to the neutral subring therefore induces a bijection on residue
characters. Injectivity follows from injectivity of Frobenius on the
field, and surjectivity from the integral inclusion of finite-dimensional
algebras. Forgetting equivariance gives a surjection
\[
                    R_k(\E')\longrightarrow R_k(\D)^G .
\]
Each orbit sum has a lift with multiplicity one because cyclic stabilizers
have trivial multiplier and linear irreducibles. The kernel is spanned by
differences of such lifts. The lifts differ by tensoring with a linear
character of $G$, so these differences are nilpotent in characteristic
$p$. The characters of the invariant ring are the orbits of characters
downstairs. Indeed orbit sums of block idempotents are primitive in the
invariant ring, as every idempotent of the full algebra is a sum of
block idempotents. For a neutral $X$ over $Y$ and a neutral $i$, we have
\begin{equation}\label{eq:restriction}
           \lambda_X^G(i)=\lambda_Y^\D(Fi).
\end{equation}
Indeed $\lambda_X^G(i)$ is the scalar of the partial trace of the
double braiding. Transport this trace by the
braided pivotal forgetful functor on $\E'$ and restrict it to the summand
$Y$ of $FX$. This identifies the asserted bijection.

For $|G|>p$ take $N\triangleleft G$ of index $p$.
The first step for the marking $\Rep(G/N)$ has local category
$\M_N$. Indeed the centralizer consists of objects supported in degrees
in $N$, and removing the $G/N$-equivariance leaves precisely
$(\bigoplus_{g\in N}\F_g)^N$. This is equivariantization in stages
\cite[Lemma 4.32 and (75)]{DGNO}. The quotient acts by the original
transport on $N$-orbits, and induction is transitive. The orbit
correspondence follows by induction on $|G|$.

For the numerical claims we can work with the whole group at once.
Use the reduced column $r_b$ from \eqref{eq:resvec} in $\D$.
Equation \eqref{eq:restriction}, preservation of the neutral coordinates
by $V_G$ from Theorem~\ref{thm:sectors}, and Proposition~\ref{prop:branch}
give
\begin{equation}\label{eq:branchres}
                         P_{\rm n}r_B=M r_b .
\end{equation}
Indeed $M$ has only neutral rows in its support, and the vector
$M(\bar\lambda_b(i^*))_i$ has neutral entries
$\bar\lambda_B(X^*)$ by \eqref{eq:restriction}. Commute $M$ through
$V^{-1}$ in \eqref{eq:resvec} and use equality of the scalars
in \eqref{eq:crt}. The left side of \eqref{eq:branchres} is nonzero
by Theorem~\ref{thm:sectors}.
At a row $X=(Y,\pi)$ with $Y\in b$, the right side equals
$m[L:J]\,r_b(Y)$, since $GY\cap b=LY$ and $r_b$ is $L$-invariant.
The degree $m$ is a power of $p$, by realizing the multiplier on
a central extension by a finite $p$-group. Thus a surviving row has
$Y\in b^0$, $J=L$ and $m=1$. Substitute that row into
\eqref{eq:clifford} to obtain the first formula in \eqref{eq:condheight}.
The second holds on every neutral row by the same dimension formula.
A one-dimensional projective multiplicity space exists exactly when
the obstruction is trivial, in which case the choices form a torsor
for the linear characters of $L$. Each eligible orbit meets $b$ once.
\end{proof}

\begin{prop}[A map in residue characteristic]\label{prop:frob}
The map
\[
 \beta_G:R_k(\M_G)\to R_k(\D)^G,\qquad
                       x\longmapsto M^t(x^q)
\]
is unital, multiplicative and semilinear for $c\mapsto c^q$. It takes
$\bar e_B$ to the sum of the distinct $\bar e_{gb}$ in its orbit.
\end{prop}
\begin{proof}
For $|G|=p$ this is the power map followed by forgetting equivariance
on the neutral ring, as above. In the index-$p$ step of the proof,
write $M=M_N^G M_1^N$. For $x^p$ in the intermediate neutral ring
the map $(M_N^G)^t$ restricts to the forgetful ring homomorphism,
so
\[
             M^t(x^q)=(M_1^N)^t\bigl(((M_N^G)^t x^p)^{|N|}\bigr).
\]
Induction proves the assertion and identifies the map on residue
characters, hence on idempotents. The image is invariant by the coset
description of induction.
\end{proof}

\begin{cor}[Neutral mass and sector distribution]\label{cor:condmass}
Let $B$ and $b$ correspond. For a conjugacy class $c$ in $G$
and any neutral height-zero label $a$ of $B$ we have
\begin{equation}\label{eq:mass}
 \sum_{X\in B\cap\Irr(\E')}p^{-2\delta_X}=\frac{\mu(b)}{|L|},
 \qquad
 \sum_{i:g_i\in c}|w_{ai}|^2=\frac{|L\cap c|}{|L|}.
\end{equation}
In particular $B$ meets exactly the sectors intersecting $L$. If
$L=1$, induction identifies $b$ with all of $B$, preserving $W$, the
twists and all heights.
\end{cor}
\begin{proof}
For each $L$-orbit in $b$ the sum over projective multiplicity spaces is
$p^{-2\delta_Y}\sum_\pi m^2/|J|^2=p^{-2\delta_Y}/|J|$, by the dimension
of the twisted group algebra. Sum over the orbits. The second formula
is \eqref{eq:masssection} with $J=L$, $m=1$. Now use full support.
For $L=1$ every orbit meets $b$ once and has trivial stabilizer.
The corresponding columns of $M$ are distinct coordinate vectors.
Apply Proposition~\ref{prop:branch}.
\end{proof}

\begin{cor}[Reduction to a stabilizer]\label{cor:inertia}
If $L\le H\le G$, induction from $\M_H$ to $\M_G$ identifies the block
of $Hb$ with the block of $Gb$ by a permutation of labels preserving
$W,T$, defects and heights. In particular this applies to $H=N_G(L)$.
\end{cor}
\begin{proof}
Choose a subnormal chain from $H$ to $G$ with steps of index $p$.
At a step $K\triangleleft K'$ the stabilizer of $Kb$ in $K'/K$ is
trivial since $G_b\le K$. Use Corollary~\ref{cor:condmass} at every step.
\end{proof}

\begin{ex}[Two Ising factors]\label{ex:condIsing}
Let $\mathcal I$ have simples $1,\psi,\sigma$ with
$\psi^2=1$, $\psi\sigma=\sigma$, $\sigma^2=1+\psi$.
In $\mathcal I\boxtimes\mathcal I^{\rm rev}$ the invertible
$\psi\boxtimes\psi$ generates a copy of $\Rep(C_2)$ with trivial twist.
At $2$ the twist order is a power of two. There is one block with
$\mathscr D=4$. The five neutral labels are the four invertibles
and $\sigma\boxtimes\sigma$, by the monodromy with the chosen invertible.
The latter fixes $\sigma\boxtimes\sigma$ and pairs the four invertibles.
These data determine the orbits in the local category. A fixed simple
downstairs has two lifts exchanged by tensoring with the nontrivial
character, whereas a two-element orbit has one lift. Thus downstairs
there are two fixed simples of dimension one and one exchanged pair,
also of dimension one by \eqref{eq:clifford}. The category is pointed
of dimension four, with a single block of defect one.

The stabilizer of that block has order two, so $d_B=2$. The two fixed
simples give four neutral labels of height zero. The exchanged pair
gives the neutral label of height one. The four remaining labels have
dimension $\sqrt2$ and height $1/2$. Thus $\mu(B)=4/16+1/4+4/8=1$,
and the neutral part contributes exactly $1/2$.
\end{ex}

\begin{prop}\label{prop:massdescent}
For a $p$-group marking, $\mu(B)=1$ implies $\mu(b)=1$.
\end{prop}
\begin{proof}
Use a neutral height-zero label in \eqref{eq:mass}. Under equality
the summands of the two expressions with $c=\{1\}$ agree individually
by Theorem~\ref{thm:bound}. Hence $\mu(b)/|L|=1/|L|$.
\end{proof}

\begin{conj}[Ascent of equality]\label{conj:mass}
For a $p$-group marking, if $\mu(b)=1$ then $\mu(B)=1$.
\end{conj}
This holds when $L=1$ by Corollary~\ref{cor:condmass}. For general
$L$, the formulas determine the total squared norm in each sector.
The remaining problem is to control the individual norms
in nonneutral sectors.

\begin{ex}[A nontrivial orbit of blocks]\label{ex:sucond}
Take $\M=\SU(2)_8$ in the labeling of Theorem~\ref{thm:su}.
The invertible $9$ has twist one and acts by $j\mapsto10-j$.
It generates $\Rep(C_2)$, with neutral labels $1,3,5,7,9$.
In the local category the pairs $\{1,9\},\{3,7\}$ give fixed simples
$1,w$, while $5$ gives two exchanged simples $u,v$. Their dimensions
are $1,\phi^2,\phi,\phi$ respectively, where $\phi=(1+\sqrt5)/2$.
Indeed these follow from \eqref{eq:clifford} and the sine dimensions.

These dimensions determine the fusion rules. If $u^*=v$ then $uv$
would be self-dual of dimension $1+\phi$ containing the unit once,
which would leave one non-self-dual summand. Hence $u,v$ are self-dual
and $uv=w$. Reciprocity then gives $u^2=1+u$ and $v^2=1+v$.
The twists of $u,v$ are $\zeta_5^3$ and that of $w$ is $\zeta_5$.
Thus the two Fibonacci subcategories centralize one another and
generate the local category.

At $2$ its blocks are singletons. The two fixed blocks lift to
$\{1,4,6,9\}$ and $\{2,3,7,8\}$, each of defect one. The exchanged
pair lifts to $\{5\}$ of defect zero. This agrees with the direct
calculation modulo $5$ in Theorem~\ref{thm:su} at the prime $2$.
\end{ex}

\section{Recovering blocks from cyclic traces}\label{sec:trace}

For a general marking we must distinguish the different $p'$-sectors.
We now retain the trace of one prime-to-$p$ symmetry on each multiplicity
space. The resulting ring need not receive the fusion ring surjectively
over $\Ocal$. The key point is that the failure disappears on idempotents.

\subsection{The integral twisted ring}
Fix $s\in G$ of order $n$ prime to $p$ and set $H=C_G(s)$.
Consider the specialization
\begin{equation}\label{eq:As}
 A_s=K_0(\F^{\langle s\rangle})
              \otimes_{K_0(\Rep\langle s\rangle),\,\ev_s}\Ocal,
 \qquad \ev_s(U)=\chi_U(s),\qquad \bar A_s=k\otimes_{\Ocal} A_s .
\end{equation}
The tensor product uses the central action of representations on
equivariant objects. This is an integral form of the twisted Grothendieck
algebra of \cite[Rem.~4.42]{AD}, compare \cite[Def.~5.1, Prop.~5.2]{DM}.
For each simple $Y$ fixed up to isomorphism by $s$, choose a cyclic
equivariant structure $\phi_Y$ and write $[Y,\phi_Y]$ for its basis
vector. Such a structure exists by rescaling an intertwiner to satisfy
the cyclic relation. These vectors form an $\Ocal$-basis. Indeed on an
orbit of size greater than one a nontrivial character trivial on the
stabilizer fixes each simple equivariant object. Its value at $s$ differs
from $1$ by a unit, so the orbit contributes zero. On a singleton the
possible structures differ freely by the characters of $\langle s\rangle$.
The coefficient at $Y$ of an object with a cyclic action is the trace of
$s$ on its multiplicity space relative to $\phi_Y$.

The degrees of surviving labels belong to $H$. The $H$-action is monomial
on this basis with scalars in $\mu_n$. For homogeneous $x$ of degree $t$
the crossed braiding, compatible with the cyclic structures since $ts=st$,
gives
\begin{equation}\label{eq:cross}
                          xy=(\hgrp t y)x .
\end{equation}
In particular $A_s^H$ is central. Reduction commutes with taking invariants
for this action. Each basis orbit contributes one orbit sum with the
appropriate scalars if its stabilizer acts trivially on the line, and zero
otherwise, since reduction is injective on $\mu_n$. The same holds for
all subgroups. For $s=1$ this construction gives the ordinary fusion ring
of $\F$ with coefficients in $\Ocal$.

Restriction of the equivariance to $\langle s\rangle$ gives a unital map
\[
           \Phi_s:R_{\Ocal}(\M_G)\longrightarrow A_s^H.
\]
It sends an object to the traces just described. Its reduction is written
$\bar\Phi_s$. The image is invariant because the starting structure was
$G$-equivariant.

\begin{lem}[Spectrum in characteristic zero]\label{lem:spec}
After extension to a splitting field, $\Phi_s$ is onto and its kernel
consists of functions on $I$ vanishing on the sector $s^G$.
\end{lem}
\begin{proof}
Fix an orbit $GY$ and $J=G_Y$. Its summand in the fusion ring as a
$\Rep(G)$-module is the space of projective characters of $J$ with the
specified factor set. Over a splitting field these span the twisted class
functions. Indeed these are the ordinary class functions of a finite
central extension transforming by the prescribed central character.
At a class of $z\in J$ there is one free value if its centralizer acts
trivially on the line of a lift in the twisted group algebra, and zero
otherwise. The free values with $z\in J\cap s^G$ are precisely the orbit
coordinates of $\Phi_s$ over $GY$. To see this, $aY$ is fixed by $s$ if
$a^{-1}sa=z\in J$, and the $H$-orbits of such translates correspond to
$J$-classes of $z$. A centralizer element changes the chosen cyclic
structure by the commutator of the two projective lifts or its inverse,
so the two triviality tests agree. This proves surjectivity and identifies
the kernel with the kernel of multiplication by $1_{s^G}$ in the
complexified representation ring acting on $R$. Now use \eqref{eq:rep}.
\end{proof}

\subsection{Fixed coordinates in characteristic \texorpdfstring{$p$}{p}}
For $Q\le H$ a $p$-subgroup and $U\le Q$ write
$\Tr_U^Q(x)=\sum_{a\in Q/U}\hgrp a x$ on invariant elements. Form the
quotient
\begin{equation}\label{eq:fixed}
 A_s(Q)=\bar A_s^Q\Big/\sum_{U<Q}\Tr_U^Q(\bar A_s^U),
 \qquad \br_Q:\bar A_s^Q\longrightarrow A_s(Q).
\end{equation}
The denominator is a two-sided ideal by the projection formula for
traces. In basis coordinates $\br_Q$ deletes everything except the
$Q$-fixed simple labels. Indeed a stabilizer in $Q$ acts trivially on its
line since $p\nmid n$. After rescaling along each orbit the action is by
permutations. Nontrivial orbit sums are transfers, and transfers from
proper subgroups vanish on fixed coordinates. In particular the quotient
is supported in degrees centralizing $Q$.

\begin{lem}[The obstruction grading]\label{lem:obs}
The algebra $A_s(Q)$ is graded by $H^2(Q,\C^\times)$, with the degree of a
surviving simple given by its equivariance obstruction on $Q$. If
$x\in(\bar A_s)^H$, the homogeneous components of $\br_Q(x)$ for this
grading are central in $A_s(Q)$.
\end{lem}
\begin{proof}
Choose $Q$-intertwiners on each surviving simple. They respect its chosen
cyclic structure, because the $Q$-stabilizer of the line acts trivially.
On $\Hom(Z,X\otimes Y)$ the intertwiners give a projective $Q$-action of
class $\alpha_X\alpha_Y\alpha_Z^{-1}$ for the obstruction convention.
It commutes with the operator induced by $s$. The trace of the latter is
the structure constant at $Z$. Each eigenspace has the same multiplier
class. If that class is nontrivial, its order is a positive power of $p$
and divides the dimension of each nonzero eigenspace, by taking
determinants. The trace reduces to zero. This proves the grading.

The group $C_H(Q)$ preserves the degrees of this grading, so every such
component of $\br_Q(x)$ is $C_H(Q)$-invariant. Each basis element of
$A_s(Q)$ has original group degree in $C_H(Q)$. Thus \eqref{eq:cross}
proves centrality in the quotient.
\end{proof}

\begin{prop}[Lifting a power]\label{prop:power}
For $x\in(\bar A_s)^H$ one has $x^{|H|_p}\in\im\bar\Phi_s$.
\end{prop}
\begin{proof}
Put $q=|H|_p$. The obstruction group of $Q$ is killed by $|Q|$ by
restriction and transfer. In Lemma~\ref{lem:obs} we can take $q$-th
powers term by term. Thus $\br_Q(x^q)$ lies in trivial obstruction
degree. If $Y$ occurs in $x^q$, take $Q$ Sylow in $H_Y$. The coefficient
at $Y$ survives this quotient, so $Y$ admits a $Q$-equivariant structure.
It is compatible with $\phi_Y$, again because the action on the cyclic
line is trivial. Hence $Y$ extends to $L=\langle s\rangle\times Q$.

In the equivariantization by $L$, multiply this extension by the virtual
representation selecting $s$ on $\langle s\rangle$, constant one on $Q$,
and induce to $G$. This is allowed over $\Ocal$ since $n$ is a unit.
In the cyclic trace of the induction only cosets $aL$ with
$a^{-1}sa\in L$ can contribute. The selector then forces $a^{-1}sa=s$,
since the order is prime to $p$. The resulting sum over $H/L$ is
$[H_Y:L]$ times the invariant orbit vector normalized at $Y$.
Here invariance of $x^q$ and its nonzero coefficient ensure trivial
action of $H_Y$ on the line, also before reduction. The index is a unit.
This puts each required orbit vector in the image.
\end{proof}

\begin{thm}[Block parametrization]\label{thm:trace}
The map $\bar\Phi_s$ identifies the blocks over the $p'$-class
$s^G$ with the primitive idempotents of $(\bar A_s)^H$. Here a block
lies over $s^G$ if $(g_i)_{p'}\in s^G$ for its labels $i$. More precisely,
$B$ corresponds to $b=\bar\Phi_s(\bar e_B)$. Taking one $s$ per
$p'$-class gives all blocks, without repetition.
\end{thm}
\begin{proof}
By Lemma~\ref{lem:spec}, $\Phi_s(e_B)$ is nonzero exactly when $B$
meets the sector $s^G$. A nonzero idempotent in a finite free
$\Ocal$-algebra stays nonzero on reduction, since one in $\p A_s$ belongs
to every $\p^i A_s$. By Theorem~\ref{thm:sectors} these are exactly the
blocks over the specified $p'$-class. The nonzero images are orthogonal
and sum to one. The image of each local summand is local. By
Proposition~\ref{prop:power} every idempotent of the target already
belongs to the image, so none of these summands splits further.
\end{proof}

We record a support observation. As a coefficient column
$e_B=V P_B V^{-1}\one$, where $\one$ here is the unit vector.
By Theorem~\ref{thm:sectors} it is supported in $p'$-sectors.
Consequently $\Phi_s(e_B)$ is supported in $p'$-degrees of $A_s$.
Here the support refers to the expansion of the idempotent in the
simple basis. The block itself may also contain labels in other sectors.

\section{Relative defect groups and normalizers}\label{sec:normalizer}

\subsection{The subgroup selected by an idempotent}
Let $B$ correspond to $(s,b)$ as in Theorem~\ref{thm:trace}, with
$H=C_G(s)$. Formula \eqref{eq:fixed} makes the following definition
computable in the basis of the twisted ring.

\begin{defn}\label{def:defgroup}
A \emph{relative defect group} of $B$ for the marking $\E$ is a maximal
$p$-subgroup $P\le H$ for which $\br_P(b)\ne0$.
\end{defn}

In particular one may look at the $H$-stabilizers of the nonzero
coordinates of $b$ and take maximal Sylow subgroups among them. The
construction depends on the marking. A change of representative of
$s^G$ transports the whole definition by conjugation.

\begin{lem}[Trace criterion]\label{lem:transfer}
All the maximal subgroups in Definition~\ref{def:defgroup} are
$H$-conjugate. They are also the minimal $p$-subgroups $P$ such that
$b\in\Tr_P^H(\bar A_s^P)$.
\end{lem}
\begin{proof}
A Sylow subgroup has the trace property, since its index is a unit.
Choose $P$ minimal with $b=\Tr_P^H(x)$. A $Q$-fixed coordinate of
this sum is zero unless $Q$ fixes some coset in $H/P$, by grouping
the terms in $Q$-orbits. Hence $\br_Q(b)\ne0$ forces
$Q\le\hgrp a P$ for some $a\in H$. If $\br_P(b)=0$, then
$bx$ is a sum of transfers from proper subgroups of $P$ by
\eqref{eq:fixed}. Transitivity of traces writes $b=\Tr_P^H(bx)$ as a
sum of elements in the corresponding trace ideals of $(\bar A_s)^H$.
On the local summand cut out by $b$ one summand is a unit, contrary to
minimality. Thus $P$ is maximal with nonzero image, and the same argument
applies to every minimal choice.
\end{proof}

\begin{thm}[Relative normalizer correspondence]\label{thm:norm}
Fix $P\le G$ a $p$-subgroup and put $U=N_G(P)$. There is a bijection
\begin{equation}\label{eq:normal}
 \Blocks_p(\M_G;P)
 \ \longleftrightarrow\
 \Blocks_p(\M_U;P).
\end{equation}
Here the second argument specifies the conjugacy class of the relative
defect group in the indicated ambient group.
Choose the parameter $(s,b)$ so that $P$ is an actual defect group.
The parameter of $B'$ is $(s,b')$, determined by
$\br_P(b')=\br_P(b)$. The numerical defects agree,
$d_{B'}=d_B$, and the prime-to-$p$ twists of the two blocks agree.
\end{thm}

\begin{proof}
\emph{Matching idempotents.}
Fix $s\in C_G(P)$ of prime-to-$p$ order. Write $H=C_G(s)$ and
$D=N_H(P)=C_U(s)$. The twisted ring for $\M_U$ at $s$ is the subalgebra
$A_s[U]$ of $A_s$ supported on degrees in $U$. This follows directly
from the cyclic basis of \eqref{eq:As}. Both fixed-coordinate quotients
at $P$ are identical, since every $P$-fixed degree centralizes $P$.
Put $A=A_s(P)$ and consider the ideal
\[
                  J=\Tr_{1}^{D/P}(A)\subset A^{D/P}.
\]
In either ambient ring the image under $\br_P$ of the trace ideal from
$P$ is exactly $J$. For $H$ this follows by grouping the sum
$\Tr_P^H(x)$ in $P$-orbits of cosets. The fixed cosets are exactly $D/P$,
and $\br_P$ on $P$-invariants is onto. For $D$ the formula is immediate.

The algebra $A^{D/P}$ is commutative. Indeed every basis vector
of $A$ has degree in $C_H(P)\subset D$, so \eqref{eq:cross} makes
every $D$-invariant element central. In either ring the primitive
idempotents of defect $P$ map bijectively to the primitive idempotents
of $A^{D/P}$ lying in $J$. Their images lie in $J$ and are nonzero by
Lemma~\ref{lem:transfer}. Any further idempotent splitting would lie
in $J$ and hence in the image. Multiplication by the original
idempotent would give the same splitting in the image of a local
summand, which is impossible. Conversely take a primitive
idempotent in $J$ and a preimage
in the trace ideal. On some primitive summand the image contains the
given idempotent. The preimage on this summand cannot be nilpotent,
so it is a unit there. The summand belongs to the trace ideal and
survives $\br_P$, which proves the assertion by Lemma~\ref{lem:transfer}.

The matching is equivariant under simultaneous transport by $U$.
If two eligible parameters are $G$-conjugate, adjust the transporter
by an element of the second centralizer to match the two chosen defect
groups. This is possible by Lemma~\ref{lem:transfer}, and the adjusted
element belongs to $U$. Taking orbits proves \eqref{eq:normal}.

\emph{Matching the numerical invariants.}
Write $M=M_U^G$. In the following formulas use the reduced block
characters $\bar\lambda_B,\bar\lambda_{B'}$. We claim
\begin{equation}\label{eq:pairing}
       \bar\lambda_{B'}(M^t\bar e_B)=1,\qquad
       \bar\lambda_B(M\bar e_{B'})=1 .
\end{equation}
For the first equality, truncation followed by cyclic trace deletes the
degrees outside $U$ in $\bar\Phi_s(\bar e_B)$. Applying $\br_P$
deletes these degrees anyway. The resulting element agrees with the
image of $\bar e_{B'}$. A homomorphism out of a finite commutative
algebra detects its residue character on every local summand whose
idempotent survives. Indeed the kernel on such a summand is a proper
ideal, hence in its maximal ideal. This proves the first equality.

For the second, the cyclic trace of induction sums over cosets $aU$
with $a^{-1}sa\in U$, transporting the trace at $a^{-1}sa$ by $a$.
This follows by taking the trace on the direct sum over cosets.
Only the $U$-class of $s$ can contribute for $\bar e_{B'}$ by
Lemma~\ref{lem:spec}. Consequently
$\bar\Phi_s(M\bar e_{B'})=\Tr_D^H(b')$, using the inclusion of the
truncated ring. In the projection at $P$ only cosets $aD$ fixed by
$P$ contribute. Such a coset has $a^{-1}Pa\le D$. Its contribution
is zero unless $a^{-1}Pa=P$, since $b'$ has defect $P$ and
$P\triangleleft D$. The only remaining coset is $D$ itself.
We obtain $\br_P(b')=\br_P(b)$, proving the second equality.
The two inequalities from Proposition~\ref{prop:comparison} now give
$d_{B'}=d_B$. The same proposition gives a common twist on some
pair of labels linked by $M$, hence the equality of the prime-to-$p$
twists.
\end{proof}

The ranks of corresponding blocks can differ. We can still prescribe
both the sector and the twist when comparing heights.

\begin{cor}[Minimum height for each sector and twist]\label{cor:top-support}
Let $B,B'$ correspond under \eqref{eq:normal}. For any conjugacy
class $c$ in $G$ and root of unity $z$,
\begin{equation}\label{eq:pairmin}
 \min_{\substack{i\in B\\g_i^G=c,\;\theta_i=z}} h_i
       =\min_{\substack{j\in B'\\g_j^G=c,\;\theta_j=z}}h_j ,
       \qquad\min\varnothing=+\infty .
\end{equation}
The same equality holds after specifying the original $G$-orbit
of the underlying simple in $\F$ in place of the sector.
Thus the pairs of sectors and twists agree as sets, both on the
entire blocks and at height zero. At $p=2,3$ the numbers of labels
attaining each finite minimum are congruent modulo $p$.
\end{cor}
\begin{proof}
For $M=M_U^G$ a nonzero entry preserves the $G$-orbit and thus
the $G$-class of the sector by the definition of induction, and the twist by
Proposition~\ref{prop:branch}. Use \eqref{eq:pairing} and apply
Proposition~\ref{prop:comparison} and Corollary~\ref{cor:congruence}
with these pairs as values. The two block defects are equal.
\end{proof}

\begin{cor}[A vanishing property]\label{cor:indvan}
Suppose $L\le G$ contains no $G$-conjugate of the relative defect
group $P$ of $B$. Then
\[
        \bar\lambda_B M_L^G=0,\qquad (M_L^G)^t r_B=0 .
\]
\end{cor}
\begin{proof}
For $s$ as above, compute $\bar\Phi_s$ of induction by summing over
cosets $aL$ fixed by $s$. The group $P$ acts on this set without a fixed
point. Each orbit sum maps to zero under $\br_P$. Since
$\br_P\bar\Phi_s$ detects the $B$-summand as in \eqref{eq:pairing},
the first equality follows. Induction respects duality and intertwines
$V$, so the second equality follows from \eqref{eq:resvec}
in the notation of \mref{sec:order}.
\end{proof}

\begin{prop}[Compatibility with condensation]\label{prop:compat}
For the $p$-group marking of Theorem~\ref{thm:condense} the relative
defect group is the stabilizer $L=G_b$. In this case the normalizer
bijection is the inverse to the induction identification of
Corollary~\ref{cor:inertia}.
\end{prop}
\begin{proof}
Here $s=1$ and $e_B$ is supported in the neutral sector. Thus
$\bar\Phi_1(\bar e_B)=M^t\bar e_B=\sum_{gb\in Gb}\bar e_{gb}$
by Proposition~\ref{prop:frob}. This is a trace from $L$.
Its projection at $L$ is nonzero. Indeed $\bar e_b$ survives since
$\bar\lambda_b$ is $L$-invariant and vanishes on all proper transfers
to $L$ in $R_k(\D)$. The nonfixed terms disappear in orbit sums and
the remaining images are orthogonal idempotents. The same argument
applies inside $N_G(L)$. A translate $gb$ is fixed by $L$ precisely when
$g\in N_G(L)$, so the two projections agree.
\end{proof}

\section{Heights and support in all sectors}\label{sec:support}

We next relate the subgroup of Definition~\ref{def:defgroup} to the
numbers of \mref{sec:order}. The part of the defect left over after
measuring the subgroup can be seen in a smaller modular category.

\begin{thm}[Defect and support]\label{thm:relative}
Let $B$ have parameter $(s,b)$ and relative defect group $P$.
Take any height-zero label $a=(Y,\pi)$ of $B$ and choose $Y$ of
degree $g=su$ with $u$ a $p$-element of $H=C_G(s)$. Put
$J=G_Y$ and $\Delta_Y=v(\mathscr D_\D/d_Y)$. Then
\begin{align}
 v_p(|J|/\dim\pi)&=\log_p|P|,\label{eq:releq}\\
 d_B&=\log_p|P|+\Delta_Y,\qquad \Delta_Y\ge0 .\label{eq:resdef}
\end{align}
In particular a regular height-zero label, which exists by
Theorem~\ref{thm:sectors}, realizes $\Delta_Y$ as the defect of any
cyclic lift of $Y$ to $\M_{\langle s\rangle}$. Furthermore
\begin{equation}\label{eq:relset}
 \{(g_i)_p^G:i\in B\}=\{u^G:u\in P\}.
\end{equation}
Thus $|P|\le p^{d_B}$. The residual term in \eqref{eq:resdef} is
independent of the height-zero label.
\end{thm}

In \eqref{eq:relset}, superscript $G$ means conjugacy class. Thus the
sectors recover the classes meeting $P$. To prove the formula for
$d_B$ we first compare two cyclic traces, then isolate the projective
character theory of the stabilizer $J$.

\subsection{From a regular sector to an arbitrary sector}
We use the cyclic trace also at $g=su$ of possibly noninvertible
order in $\Ocal$. Define $A_g$ as the free $\Ocal$-span of the basis
$[Z,\phi_Z]$ for $g$-stable simples with a chosen cyclic structure,
inside the characteristic-zero twisted algebra. This lattice is closed
under multiplication, since its structure constants are traces of a
finite cyclic action on multiplicity spaces. The cyclic trace $\Phi_g$
takes values in this lattice. This free image convention avoids torsion
in an integral specialization when $p\mid\ord(g)$.

\begin{lem}[Change of sector]\label{lem:change}
Write $U_0=\langle u\rangle$. With compatible choices there is an
isomorphism of $C_H(u)$-algebras
\[
       k\otimes A_g\simeq A_s(U_0),\qquad
                         \bar\Phi_g=\br_{U_0}\bar\Phi_s .
\]
\end{lem}
\begin{proof}
A simple is fixed by $g$ exactly when it is fixed by $s$ and $u$.
The cyclic structure at $s$ extends to one at $g$, since a cyclic
stabilizer action has trivial obstruction and any character of
$\langle s\rangle$ extends. The choice of extension disappears upon
reduction. The trace of $su$ on every multiplicity space reduces to the
trace of $s$ by simultaneous diagonalization, because all eigenvalues
of $u$ reduce to $1$. Apply this to the tensor
product multiplicities, the transport of the chosen structures, and
the multiplicities of an arbitrary equivariant object. These give the
three assertions on multiplication, action and cyclic trace.
\end{proof}

\subsection{A partial trace on a single simple object}

Fix a simple $Y\in\F_g$, set $J=G_Y$ and let $\alpha$ be the
factor set for the multiplicity spaces at $Y$. Write $\Lambda=\Ocal^\alpha[J]$ for the twisted group algebra
with basis $u_t$, so $u_tu_v=\alpha(t,v)u_{tv}$. Conjugation by $u_t$
defines an honest $J$-action. As before use root-of-unity factor sets.
All lattices can be taken over a common sufficiently large valuation ring.

\begin{lem}\label{lem:crossedrep}
There is a $J$-equivariant unital algebra map
$\Psi_Y:A_g\to\Lambda$ sending degree $t$ to $\Ocal u_t$ for $t\in J$
and to zero otherwise. For an irreducible multiplicity space $\rho$ of $J$,
\begin{equation}\label{eq:evaluation}
       \rho(\Psi_Y(\Phi_g(x)))=\lambda_{(Y,\rho)}(x)\id_\rho .
\end{equation}
\end{lem}
\begin{proof}
We give the construction to keep track of the integral structure.
Work first over $\C$. For $X=(Y,\rho)$ let $X_g$ be its homogeneous
component in $\F_g$. It is $C_G(g)$-equivariant. For a
$g$-equivariant object $Z$ of degree $t\in C_G(g)$ use the two maps
\[
 X_g\otimes Z\xrightarrow{\,c\,}\hgrp g Z\otimes X_g
   \xrightarrow{\phi_Z\otimes1} Z\otimes X_g,\qquad
 Z\otimes X_g\xrightarrow{\,c\,}\hgrp t X_g\otimes Z
   \xrightarrow{u_t^X\otimes1} X_g\otimes Z ,
\]
where $u_t^X$ denotes the equivariant structure of $X$. Take the right
partial trace of their composite over $Z$. This construction is additive.
It is multiplicative as an endomorphism of $X_g$. In the composite for
$Z\otimes Z'$ the crossed hexagons and equivariance expand the middle
two crossings to those for $Z'$ between the outward and return crossings
for $Z$. Tracing over $Z'$ first inserts its endomorphism on $X_g$.
It slides through the outward crossing for $Z$ by naturality in the
degree-$g$ variable. Tracing over $Z$ now gives the product, in the
order $Z,Z'$. A cyclic character on the unit contributes its value
at $g$. This proves the specialization relation over the splitting
field. It suffices here to use the subcategory supported in $C_G(g)$
since it contains all surviving basis vectors, with the same multiplication.

The endomorphism sends the $Y$-isotypic summand to the summand indexed
by $\hgrp t Y$. It vanishes there unless $t\in J$, because it is a
morphism in $\F$. In the latter case its action on the multiplicity
space is $a_Z\rho(u_t)$, where the scalar $a_Z$ only involves the two
crossings with $Y$, the fixed intertwiner $\hgrp t Y\to Y$ and the
trace over $Z$. Thus it is independent of $\rho$. The family of all
$\rho$ is faithful on the complex twisted group algebra, so these formulas
define the asserted homomorphism. Transporting the diagram by $j\in J$
conjugates the action by $\rho(u_j)$, proving equivariance.

The scalar $a_Z$ for a basis vector is integral. Indeed the trace
operator satisfies the monic characteristic polynomial of multiplication
by that vector on the finite free algebra $A_g$, while the
eigenvalues of $\rho(u_t)$ are roots of unity. This permits a finite
extension of $\Ocal$ if needed. Finally, for $Z$ obtained from a
$G$-equivariant object, the trace on $X_g$ is the restriction of its
ordinary double-braiding partial trace. Terms with degrees moved by $g$
have zero diagonal trace, and the others contribute the cyclic traces
on the multiplicity spaces. On the simple $X$ the partial trace is
$\lambda_X(Z)$ by \eqref{eq:verlinde}. This proves \eqref{eq:evaluation}.
\end{proof}

\subsection{Least degrees with a prescribed scalar character}
We isolate a calculation which also applies to ordinary blocks.
Let $J$ be finite, let $\alpha$ be a normalized root-of-unity factor
set, and use $\Lambda=\Ocal^\alpha[J]$ with basis $u_t$ as above.
In the associated finite central extension, take representations on
which the scalar kernel acts tautologically.

\begin{lem}\label{lem:packetminimum}
Let $e=\sum_{t\in J}e_tu_t$ be a nonzero central idempotent of
$\Lambda$ supported on $p'$-elements. Suppose a $p$-subgroup $R$
and a $p'$-element $s$ have central lifts. Fix a projective
linear character $\eta_0$ of $R$ with factor set $\alpha|_R$.
Let $q$ be the largest order of a $p$-subgroup $Q$ satisfying
\[
 R\le Q\le C_J(t)\qquad\text{for some }t\text{ with }e_t\in\Ocal^\times
\]
and admitting a projective linear extension of $\eta_0$ with
factor set $\alpha|_Q$. Central lifts mean that the full
preimages of $R$ and $\langle s\rangle$ are central, so in
particular these subgroups are central in $J$. Then
\begin{equation}\label{eq:packetmax}
            \max_\rho v_p(|J|/\dim\rho)=\log_p q ,
\end{equation}
where $\rho$ runs through the irreducibles selected by $e$
on which $R$ acts by $\eta_0$. For maximizing $Q,t$ and
$L=Q\times C$ with $C=\langle s,t\rangle$, a projective linear
extension $\eta$ to $L$ can be chosen so that the $e$-summand
of $\Ind_L^J\eta$ has dimension $[J:L]$ times a $p$-unit.
\end{lem}
\begin{proof}
At least one $e_t$ is a unit, since an idempotent in $\p\Lambda$
belongs to every $\p^j\Lambda$. Thus $Q=R$ is available.

\emph{Upper bound.}
For a selected $\rho$ there is $t$ such that both $e_t$ and
\[
                    [J:C_J(t)]\,\frac{\tr\rho(u_t)}{\dim\rho}
\]
are units. Indeed each nonzero class component of $e$ is $e_t$
times the sum of the conjugates of $u_t$, one per coset of
$C_J(t)$, since the stabilizer must act trivially on its line.
The class sum is integral and central, so the displayed scalar
is integral. Now use that $e$ acts as the identity.

Choose $S\in\Syl_p(C_J(t))$. The lifts of $t$ commute with the lifts
of $S$, since their central commutators have order dividing both
$|t|$ and $|S|$. Thus each eigenspace of $u_t$ is an
$\alpha|_S$-projective $S$-module over $\eta_0$, as $R\le S$.
Every such module $V$ satisfies
\[
              v_p(\dim V)\ge \log_p|S|-\log_p q .
\]
Indeed the preimage of $S$ is the direct product of its Sylow
$p$-subgroup and the $p'$-part of the central kernel.
Each irreducible of this product is induced from a linear character.
For the $p$-group factor, pass to a faithful quotient.
If it is nonabelian, use the abelian normal subgroup generated
by its center and a lift of a nonidentity central element modulo
the center. A weight has proper stabilizer by faithfulness and
Schur's lemma. Induce from the weight space and iterate.
Then reattach the central $p'$-factor.
The inducing subgroup contains the preimage of $R$, since an
omitted central element would have trace zero. Its linear
character restricts there to the prescribed scalar character,
so the image of the inducing subgroup is an admissible $Q$.
This proves the bound. The eigenvalues are roots of unity, so
the same bound holds for $v(\tr\rho(u_t))$. The unit equality gives
\[
         v_p(|J|/\dim\rho)=\log_p|S|-v(\tr\rho(u_t))\le\log_p q .
\]

\emph{Attainment.}
Choose $Q,t$ realizing $q$. The lifts of $s,t$ commute, so the
multiplier splits on the abelian $p'$-group $C=\langle s,t\rangle$.
Indeed its abelian preimage admits a linear character extending the
tautological character of the kernel. The mixed commutators with
$Q$ are trivial by coprimality. Hence a projective linear extension
to $Q$ extends further to $L=Q\times C$.
For such an extension $\eta$, the dimension of the $e$-summand of
$\Ind_L^J\eta$ is
\begin{equation}\label{eq:min}
          [J:L]\sum_{z\in L}e_z\eta(u_z)
              =[J:L]\sum_{z\in C}e_z\eta(u_z).
\end{equation}
Indeed all diagonal coset blocks of $e$ have equal trace by
centrality, and $e$ has $p'$-support. Varying $\eta$ by the
characters of $C$ leaves $\eta_0$ fixed and makes the last sum
a unit for some choice, by Fourier inversion and the unit
coefficient at $t$. The constituents all lie over $\eta_0$,
and their degrees have valuation at least $v_p([J:L])$ by
the upper bound. Thus one constituent attains equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:relative}]
First consider any $Y$ occurring under a label of $B$, with
degree $g=su$. Write $J=G_Y$ and use the factor set $\alpha$
and notation of Lemma~\ref{lem:crossedrep}. By \eqref{eq:evaluation}
\[
           e=\Psi_Y(\Phi_g(e_B))=\sum_{t\in J}e_tu_t
\]
is the nonzero central idempotent of $\Lambda$ selecting precisely
the multiplicity spaces $\rho$ with $(Y,\rho)\in B$. By
Lemma~\ref{lem:change},
\begin{equation}\label{eq:packet}
        \bar e=\bar\Psi_Y\bigl(\br_{\langle u\rangle}(b)\bigr).
\end{equation}
Here $e$ has $p'$-support since $e_B$ does and both maps preserve
degrees where nonzero.

For each $t$ with $e_t$ a unit choose $Q_t\in\Syl_p(C_J(t))$.
Since $u$ is central in $J$, we have
\begin{equation}\label{eq:tracefamily}
              u\in Q_t\le\hgrp x P\qquad\text{for some }x\in H.
\end{equation}
Indeed if $\br_{Q_t}(b)=0$, deleting fixed coordinates in two stages
shows that $\br_{\langle u\rangle}(b)$ is a sum of transfers from
proper subgroups of $Q_t$. Their images under the equivariant map
$\bar\Psi_Y$ cannot contribute to the $t$-coordinate, because $Q_t$
fixes its line and acts trivially on it in characteristic $p$.
This contradicts the unit coefficient, so Lemma~\ref{lem:transfer}
applies.

Lifts of $g$, hence of its powers $s,u$, are central by the
proof of Theorem~\ref{thm:sectors}. Apply
Lemma~\ref{lem:packetminimum} with $R=\langle u\rangle$.
Its number $q$ is at most $|P|$ by \eqref{eq:tracefamily},
for every $\eta_0$. Specifying $\eta_0$ is equivalent on this
orbit in $B$ to specifying the twist. Indeed $u_u$ and $u_s$
are scalar multiples of powers of $u_g$, and $u_g$ acts by
a fixed nonzero multiple of the twist. Ratios of its scalars
are $|g|$-th roots of $p$-power order by
Theorem~\ref{thm:integral}. Since $u=g^a$ for
$a\equiv1\bmod |u|$, these ratios are unchanged on passing
to $u_u$.
Thus the least height on this orbit at the indicated twist is
\begin{equation}\label{eq:orbitmin}
                       d_B-\Delta_Y-\log_p q .
\end{equation}

\emph{An orbit meeting height zero.}
Suppose now $(Y,\pi)\in B^0$. Use its own $\eta_0$.
By \eqref{eq:clifford} and \eqref{eq:packetmax},
\[
             d_B=\Delta_Y+\log_p q,\qquad
             v_p(|J|/\dim\pi)=\log_p q .
\]
Take $Q,t,L,\eta$ as in Lemma~\ref{lem:packetminimum}.
Here $u\in Q$ and $s\in C$, so $g\in L\le J$.
Take $y=(Y,\eta)$ in $\M_L$. Its label
defect is $d_B$. For $M=M_L^G$, its induction over the orbit $GY$
induces the multiplicity space from $L$ to $J$.
Thus \eqref{eq:comparison}, valid for every $y$, gives
\[
 \lambda_y(M^t e_B)
   =\frac1{[J:L]}\sum_{(Y,\rho)\in B} M_{(Y,\rho),y}\dim\rho
   =\sum_{z\in C} e_z\eta(u_z),
\]
a unit by \eqref{eq:min}.
It follows that $(M^t r_B)_y\ne0$. Indeed on $B$ the vector
$r_B$ is a nonzero scalar multiple of
$(\overline{S^G_{0i}/S^L_{0y}})_{i\in B}$ by symmetry of $W$
in \eqref{eq:resvec}, fixing one index in $B^0$ and using
$\delta_y=d_B$. Now Corollary~\ref{cor:indvan} forces $L$ to
contain a conjugate of $P$. Hence $q=|P|$, proving
\eqref{eq:releq} and the equality in \eqref{eq:resdef}.
At a regular height-zero label any cyclic lift to
$\M_{\langle s\rangle}$ has defect $\Delta_Y$ by
\eqref{eq:clifford}, giving nonnegativity for this label and
therefore for all height-zero labels.

\emph{Support.}
The upper inclusion in \eqref{eq:relset} holds for every nonempty
orbit by \eqref{eq:tracefamily}. Conversely use the unit class
term for $\pi$ in the proof of Lemma~\ref{lem:packetminimum}.
The Sylow subgroup $S$ of $C_J(t)$ has order at most $|P|$, so
\[
              \log_p |P|=\log_p|S|-v(\tr\pi(u_t))
\]
forces $|S|=|P|$ and $\tr\pi(u_t)$ a unit.
For $w\in S$ take commuting lifts of $w,t$ of $p$-power
and $p'$-order in the extension. The trace at their product
reduces to that at the second lift. Changing a lift only
multiplies by a unit, so $\tr\pi(u_{wt})\ne0$.
Equation~\eqref{eq:masssection} now gives all the classes
meeting $S$, hence those meeting $P$ by \eqref{eq:tracefamily}.
\end{proof}

\subsection{The residual defect}

\begin{cor}[Gap for the residual defect]\label{cor:residual}
Put $\varepsilon_B=d_B-\log_p|P|$. If $0<\varepsilon_B<1/2$, then
\[
                 p\ge5,\qquad
                 \varepsilon_B=\frac{p-3}{2(p-1)}.
\]
If $\M$ is the Drinfeld center of a spherical fusion category
with its canonical ribbon structure, then $\varepsilon_B=0$ or
$\varepsilon_B\ge1/2$ for every marking. At $p=2$ this strengthens
to $\varepsilon_B=0$ or $\varepsilon_B\ge1$.
\end{cor}
\begin{proof}
Choose a height-zero label in the sector $s^G$ with $s$ of order
prime to $p$, as in Theorem~\ref{thm:sectors}. By
Theorem~\ref{thm:relative}, $\varepsilon_B$ is the label defect
of a cyclic lift in $\M_{\langle s\rangle}$. Applying
Theorem~\ref{thm:small} to this lift proves the first assertion.
In particular, it is the block of the lift that has $(p-1)/2$ labels.

For a center, the normalized matrices satisfy $(S_GT_G)^3=S_G^2$.
By Proposition~\ref{prop:branch} the anomaly is the same for
$\M_{\langle s\rangle}$. The latter therefore admits the linear
lift with $t=T$ and $(t_p)_{00}=1$. Corollary~\ref{cor:gap} now
excludes the indicated interval for the defect of the lift.
At $p=2$ use Theorem~\ref{thm:half}(i).
\end{proof}

\begin{cor}\label{cor:heightreg}
In a fixed orbit over $Y\in\F_g$, every $(Y,\rho)\in B$ satisfies
\[
 h_{(Y,\rho)}
  =\bigl(d_B-\log_p|P|-\Delta_Y\bigr)
     +\bigl(v_p(\dim\rho)-v_p(|J|/|P|)\bigr).
\]
The second parenthesis is nonnegative. The first vanishes on every
such orbit containing a height-zero label.
\end{cor}
\begin{proof}
Use \eqref{eq:clifford} and \eqref{eq:packetmax} with $q\le|P|$.
The last assertion follows from Theorem~\ref{thm:relative}.
\end{proof}

\begin{cor}[Equal square sums at each twist]\label{cor:orbitsquares}
Fix $(Y,\rho_0)\in B$, with $Y$ of degree $g=su$, and put
$J=G_Y$, $n=|u|$, $\theta_0=\theta_{(Y,\rho_0)}$.
On this orbit the twists in $B$ are exactly $\theta_0\mu_n$,
where $\mu_n$ denotes the $n$-th roots of unity.
Set $m_\rho=\dim\rho\cdot |P|/|J|_p$ for $(Y,\rho)\in B$.
Then
\[
    \sum_{\substack{(Y,\rho)\in B\\
                    \theta_{(Y,\rho)}=\theta_0 z}}m_\rho^2
       \quad(z\in\mu_n)
\]
is independent of $z$ and is a positive integer divisible by $|P|/n$.
\end{cor}
\begin{proof}
The numbers $m_\rho$ are integers by Corollary~\ref{cor:heightreg}.
As in the proof of Theorem~\ref{thm:sectors}, $u_g$ acts on $\rho$
by a fixed nonzero multiple of the twist. Its $\ord(g)$-th power
is scalar in $\Lambda$, and the twists in $B$ have the same
prime-to-$p$ part. Thus their ratios on this orbit lie in $\mu_n$.
Take the factor set normalized, so $u_1=1$. Put $e=\Psi_Y(\Phi_g(e_B))$ as in \eqref{eq:packet}. For $0<j<n$,
\[
      \operatorname{Tr}_{\Lambda}(e u_g^j)
         =|J|\,[u_1](e u_g^j)=0
\]
in the regular representation, since $e$ has $p'$-support.
In the split algebra each selected $\rho$ occurs $\dim\rho$ times.
Fourier inversion gives the equal sums and hence all $n$ twists.
At $j=0$ the trace is $|J|[u_1]e$. To bound this coefficient,
retain just the terms of $e$ with unit coefficient, obtaining a
central element $a\equiv e\bmod\p$. Then $ae$ is a unit in the
$e$-summand, so $e=ac$ for some central $c\in\Lambda$.
The contributions to $[u_1](ac)$ from the terms of $a$ are
constant on each conjugacy class, by invariance of $c$ and
of $[u_1]$ under conjugation. Each such class has size
$[J:C_J(t)]$, with $|C_J(t)|_p\le |P|$ by
\eqref{eq:tracefamily}. Thus $v([u_1]e)\ge v_p(|J|/|P|)$.
Multiplying the trace by $(|P|/|J|_p)^2/n$ proves the divisibility.
\end{proof}

In particular, on an orbit meeting $B^0$, the height-zero counts
at the $n$ twists are congruent modulo $4$ if $p=2$ and modulo
$3$ if $p=3$. At $2$ each count is divisible by
$\gcd(4,|P|/n)$, and at $3$ each is divisible by $3$ if $n<|P|$.
Indeed height zero on this orbit means $p\nmid m_\rho$.
The same conclusions hold on every orbit if one counts instead the
labels of height $\varepsilon_B-\Delta_Y$.

\begin{cor}[Variation of the least height]\label{cor:orbitspread}
Fix an orbit $GY$ meeting $B$, of degree represented by $g=su$.
Write $h(z)$ for the least height on this orbit at an occurring twist
$z$. Then
\[
       \max_z h(z)-\min_z h(z)
                 \le \left\lfloor\frac12\log_p\frac{|P|}{|u|}\right\rfloor .
\]
If $P$ is abelian, $h(z)$ is constant.
\end{cor}
\begin{proof}
Put $R=\langle u\rangle$ and choose $Q,t$ in
Lemma~\ref{lem:packetminimum} for a twist attaining the least
height on the orbit. Thus $|Q|$ is maximal over all twists.
Changing the twist amounts to multiplying the prescribed projective
character on $R$ by an ordinary linear character $\nu$ of $R$.
An irreducible of $Q$ over $\nu$ has degree at most
$\sqrt{[Q:R]}$, since the sum of their squared degrees is $[Q:R]$.
As in that lemma, it is induced from a linear character on a
subgroup $Q_0\ge R$ restricting to $\nu$. Multiply this character
by the original projective extension restricted to $Q_0$.
This makes $Q_0$ admissible for the new twist. Thus the least
height increases by at most $\log_p[Q:Q_0]$, by \eqref{eq:orbitmin}.
Apply \eqref{eq:tracefamily} and note that this logarithm is
integral. If $P$ is abelian so is $Q$, and one takes $Q_0=Q$.
\end{proof}

Both bounds are attained at $p=2$ in the ordinary double of the
quaternion group $G=Q_8$. The canonical marking has local category
$\operatorname{Vec}$. Hence there is a single block of defect three
with $P=G$. At the central flux $-1$ its labels come from the four
linear characters and the degree-two character of $G$. By the twist
formula in the proof of Theorem~\ref{thm:sectors}, the twists differ
by a factor of $-1$ between the two groups of labels. Their heights
are zero and one, respectively. The square sums are both four and
the height-zero counts are four and zero.

\subsection{Reduction to a cyclic group times the defect group}
For a label $X=(Y,\pi)$ in any $\M_L$, $L\le G$, record the pair
$(GY,\theta_X)$, using the original group on the first coordinate.
This refines the pair consisting of the $G$-sector and the twist.
The minimum over an empty set is $+\infty$.

\begin{thm}[Reduction of least heights]\label{thm:leastreduction}
Let $B$ have parameter $(s,b)$ with relative defect group
$P\le C_G(s)$. Put $K=\langle s\rangle\times P$.
There is a block $E$ of $\M_K$ over $s$ with relative defect group
$P$ and $d_E=d_B$ such that for every orbit $\mathcal Y$ and twist
$\theta$,
\begin{equation}\label{eq:leastorbit}
 \min_{\substack{X=(Y,\pi)\in B\\GY=\mathcal Y,\ \theta_X=\theta}}h_X
 =
 \min_{\substack{X=(Y,\pi)\in E\\GY=\mathcal Y,\ \theta_X=\theta}}h_X.
\end{equation}
For the marking of $\M_K$ by $\Rep(P)$, this $E$ corresponds to a
$P$-fixed block of $\M_{\langle s\rangle}$ of defect
$\varepsilon_B=d_B-\log_p|P|$.
\end{thm}

\begin{proof}
\emph{A comparison at the full $p$-part.}
For $L\le G$ with $|L|_p=|P|$, put $M=M_L^G$. We claim
\[
 \bar\lambda_B M=\sum_F c_F\bar\lambda_F,\qquad
 M^t r_B=\sum_F c_F r_F ,
\]
where $F$ runs over the blocks of $\M_L$. Indeed take $X=(Y,\pi)\in B^0$.
If $M_{Xy}\ne0$, the label $y$ lies over a translate of $Y$.
Hence \eqref{eq:clifford} and \eqref{eq:resdef} give
\[
                  \delta_y\le \Delta_Y+\log_p|L|_p=d_B .
\]
The terms in the expansion of $\lambda_X M$ in the $\lambda_y$
have coefficients $M_{Xy}S^L_{0y}/S^G_{0X}$ by \eqref{eq:comparison},
so each coefficient is integral. Reduction proves the first formula.
The second follows by \eqref{eq:resvec}, duality and
Proposition~\ref{prop:branch}.

Suppose $c_F\ne0$. Then $\bar\lambda_B(M\bar e_F)=c_F$, so
$d_F\ge d_B$ by Proposition~\ref{prop:comparison}.
For each $y\in F^0$ we have $(M^t r_B)_y=c_F r_F(y)\ne0$.
Thus $y$ occurs under some $X\in B^0$, giving $d_F\le d_B$
by the preceding bound. Theorem~\ref{thm:relative} applied at
$X,y$ now gives order $|P|$ for the relative defect group of $F$.
Furthermore $\bar\lambda_F(M^t\bar e_B)\ne0$.
Indeed with $v(\eta)=d_B$ the vector $r_B$ on $B$ is a nonzero
scalar multiple of $(\overline{\eta S^G_{0i}})_{i\in B}$ by
symmetry of $W$ in \eqref{eq:resvec}, fixing one index in $B^0$.
Multiply \eqref{eq:comparison} at $y\in F^0$ by $\eta$ and reduce.
The factor $\eta S^L_{0y}$ on the left is a unit, and the right
side reduces to a nonzero multiple of $(M^t r_B)_y$.
This gives the second nonzero residue. A nonzero entry of $M$
preserves the original $G$-orbit by truncation and the twist by
Proposition~\ref{prop:branch}. Proposition~\ref{prop:comparison}
with these two coordinates now gives \eqref{eq:leastorbit}
with $F$ in place of $E$.

\emph{Finding a subgroup with nonzero comparison.}
Take the subgroup $L=Q\times C$ and the label $y=(Y,\eta)$
constructed for a height-zero orbit in the proof of
Theorem~\ref{thm:relative}. Here $|Q|=|P|$, so by
\eqref{eq:tracefamily} we may conjugate in $H$ to take $Q=P$.
Since $(M^t r_B)_y\ne0$, the block $F$ containing $y$ has
$c_F\ne0$. It lies over $s$, since $g=su$ and $s$ is central in $L$.

\emph{Removing the extra $p'$-factor.}
Now $K\triangleleft L$ with abelian $p'$-quotient $A=L/K$.
Every label of $F$ has degree in $K$, since $s$ is central in $L$.
For $N=M_K^L$ and $X\in F^0$ the coset formula gives
\[
                  NN^t X=\sum_{\chi\in\Irr(A)}\chi\otimes X .
\]
Indeed the induced truncation tensors $X$ by the regular
representation of $A$. These linear characters permute the
blocks, since $S L_\chi=H_\chi S$ scales the ratios
$S_{i^*,X}/S_{0X}$ by units depending only on $i$ and $\chi$.
They preserve dimensions. Thus
$(NN^t r_F)_X=|\Stab_{\Irr(A)}(F)|\,r_F(X)\ne0$,
using the proportionality above. Hence $N^t r_F\ne0$.
Apply the first step to $F$ and $K\le L$. Some block $E$ has
the required nonzero coefficient. Its relative defect group is
$P$, it lies over $s$ by a nonzero entry at height zero, and
the equalities of least heights compose, retaining the original
$G$-orbits throughout.

Finally the marking by $\Rep(P)$ has local category
$\M_{\langle s\rangle}$ by equivariantization in stages.
All conjugacy classes of $P$ occur as sectors of $E$ by
\eqref{eq:relset} for the $K$-marking, since $K=\langle s\rangle
\times P$. By Corollary~\ref{cor:condmass} the stabilizer of
the block downstairs meets every class of $P$. A proper subgroup
would lie in a normal subgroup of index $p$. Hence the stabilizer
is $P$ and \eqref{eq:condheight} gives the stated defect.
\end{proof}

\begin{cor}[The residual term in every sector]\label{cor:cyclicresidual}
Let $(Y,\pi)\in B$ and $g=su$ be the degree of $Y$.
Every cyclic lift of $Y$ to $\M_{\langle g\rangle}$ belongs
to a block of defect $\varepsilon_B+\log_p|u|$ and has
height $\varepsilon_B-\Delta_Y$. In particular both terms
of Corollary~\ref{cor:heightreg} are nonnegative.
\end{cor}
\begin{proof}
First take a marking by a finite $p$-group $P$. Let $E$
correspond to a $P$-fixed
block $a$ downstairs. For any $U\le P$, let $E_U$ be the
block corresponding to $a$ for the $U$-marking, with
$N=M_U^P$. Then
\[
                             N^t e_E=e_{E_U}.
\]
Indeed $e_E$ is supported in neutral degrees by the observation
after Theorem~\ref{thm:trace}. There truncation is a ring
homomorphism, so $N^t e_E$ is an idempotent. Its reduction
has image $\bar e_a$ under $\beta_U$ by Proposition~\ref{prop:frob},
since on this idempotent forgetting in stages is ordinary
forgetting and $\beta_P(\bar e_E)=\bar e_a$.
That proposition distinguishes block idempotents and their sums,
so idempotent lifting proves the equality.
By \eqref{eq:comparison}, if $X\in E$ and $N_{Xy}\ne0$ then
$y\in E_U$. Indeed the nonzero summands in
$\lambda_y(N^t e_E)$ are positive rational numbers by
\eqref{eq:clifford}. The common homogeneous dimension cancels,
regardless of its sign.

Apply this observation to the $P$-marking of $\M_K$ in
Theorem~\ref{thm:leastreduction}. By \eqref{eq:leastorbit} some
translate of $Y$ occurs under a label $X$ of $E$. Its degree has
prime-to-$p$ part $s$, so the translating element centralizes $s$.
Conjugating $P$ and $E$ accordingly we may suppose that this is
$Y$ itself and $u\in P$.
For $U=\langle u\rangle$ the category at $U$ in this marking is
$\M_{\langle s\rangle\times U}=\M_{\langle g\rangle}$
by equivariantization in stages. The truncation of $X$ contains
a cyclic lift of $Y$. It belongs to $E_U$, whose defect is
$\varepsilon_B+\log_p|u|$ by \eqref{eq:condheight}.
Every other lift differs by a linear character of $\langle g\rangle$,
and tensoring by such a character preserves block defects.
The label defect of each lift is $\Delta_Y+\log_p|u|$
by \eqref{eq:clifford}.
\end{proof}

\begin{cor}[A denominator on each homogeneous simple]\label{cor:crossedcodegree}
For every simple $Y\in\F_g$, the number $\dim(\D)/d_Y^2$ is
an algebraic integer and a $d$-number. In particular, on every
orbit meeting $B$ one has
\[
        0\le\Delta_Y\le\varepsilon_B.
\]
If $\varepsilon_B=0$ all heights in $B$ are integers.
\end{cor}
\begin{proof}
Put $C=\langle g\rangle$, $n=|C|$, and choose a cyclic lift
$X$ of $Y$ to $\M_C$. The marked linear characters $\chi$ of $C$
act freely on $X$ by tensor product. By \eqref{eq:rep} and
\eqref{eq:verlinde}, the neutral projection conjugated by $S$
is $n^{-1}\sum_\chi L_\chi$, so
\[
                  \sum_{Z\ \mathrm{neutral}} |S_{XZ}|^2=1/n.
\]
Here $|\lambda_X(Z)|=|S_{XZ}/S_{0X}|$. A nonzero value forces
the action on $Z$ to be free as well, since
$\lambda_X(\chi)=\chi(g)\ne1$ for every nontrivial $\chi$.
The moduli are constant on the orbits. Taking one representative
from each free neutral orbit gives
\[
        \sum_Z |\lambda_X(Z)|^2
                =\frac{1}{n^2 S_{0X}^2}
                =\frac{\dim(\D)}{d_Y^2}
\]
by \eqref{eq:clifford}. This proves integrality. The principal
ideal is Galois invariant since $n^2 S_{0X}^2$ is $n^2/f_X$.
Use Corollaries~\ref{cor:cyclicresidual} and \ref{cor:heightreg}
for the other claims.
\end{proof}

\subsection{Matching multiplicities at height zero}
Corollary~\ref{cor:top-support} identifies the pairs of sectors and
twists of minimum height zero on each side. We ask whether
each occurs equally often at that height.

\begin{conj}[Counting with a marking]\label{conj:count}
For the corresponding blocks of Theorem~\ref{thm:norm}, the multisets
\[
       \bigl\{(g_i^G,\theta_i): i\in B^0\bigr\},\qquad
       \bigl\{(g_j^G,\theta_j): j\in (B')^0\bigr\}
\]
agree, counting multiplicities. The sector of the second category is
read as a conjugacy class in the original group $G$.
\end{conj}
This holds for $p$-group markings by Corollary~\ref{cor:inertia}.
The final application below relates the general assertion to a
classical conjecture. In particular the unqualified statement is not
an input to any of the preceding results.

\paperpart{Group doubles and applications}{The ordinary double makes the categorical correspondence
explicit in terms of centralizers. Twisted doubles require central
extensions, which also enter the final counting argument for general
markings.}

\section{Blocks and contributions in the untwisted double}
\label{sec:group}\label{sec:ordinary}

The choice of a marking has a familiar interpretation for the double
of a finite group. Its cyclic traces take values in ordinary group
algebras, and its section projections act on ordinary characters.
The two descriptions recover the block partition and the entries of
the contribution matrices, respectively.

\subsection{How ordinary blocks arise}
Let $G$ now be an arbitrary finite group and give
\[
             \M=\mathcal Z(\Rep(G))\simeq
                 \mathcal Z(\Vec_G)\simeq\Rep(D(G))
\]
its canonical marking by $\Rep(G)$. This is the untwisted double.
An object can be viewed as a $G$-equivariant bundle $X$ on $G$ for
conjugation, with fibers $X_x$ and convolution tensor product.
Indeed the central structure on a representation is equivalently a
compatible group-algebra coaction, hence a $G$-grading with
$aX_x=X_{axa^{-1}}$. In the graded model the braiding sends
$v_x\otimes w$ to $xw\otimes v_x$. Objects supported at $1$ are
called \emph{electric}. We call the conjugacy class of the first
coordinate the \emph{flux}. In the notation of \mref{sec:tann}, $\F=\Vec_G$ with
conjugation action, $\D=\Vec$, and $\M_U=\mathcal Z(\Rep(U))$ for
each subgroup $U$. The simple labels are pairs $(g,\gamma)$, up to
conjugation, where $\gamma\in\Irr(C_G(g))$. Write $L=C_G(g)$. Then
\begin{equation}\label{eq:groupdims}
 d_{(g,\gamma)}=[G:L]\gamma(1),\quad
 \theta_{(g,\gamma)}=\frac{\gamma(g)}{\gamma(1)},\quad
 \delta_{(g,\gamma)}=v_p\!\left(\frac{|L|}{\gamma(1)}\right).
\end{equation}
Here $\mathscr D_\D=1$. The residual term of \eqref{eq:resdef}
vanishes identically.

There is just one simple in each component of $\F$. For $s$ of
$p'$-order the basis surviving \eqref{eq:As} consists of the elements
of $H=C_G(s)$, with their usual multiplication. Consequently
\begin{equation}\label{eq:grouptrace}
      A_s=\Ocal H,\quad (\bar A_s)^H=Z(kH),\qquad
      \Phi_s(X)=\sum_{x\in H}\tr(s\mid X_x)\,x .
\end{equation}
The primitive idempotents of Theorem~\ref{thm:trace} are precisely
ordinary blocks of $H$. For $Q\le H$ a $p$-subgroup, the fixed-coordinate
map \eqref{eq:fixed} becomes the Brauer homomorphism
$\Br_Q^H:(kH)^Q\to kC_H(Q)$ deleting the coefficients outside
$C_H(Q)$. Thus Definition~\ref{def:defgroup} gives precisely the ordinary
defect groups of the block of $H$. We use the same letter for an
ordinary block and its idempotent in $Z(kH)$, and write $\Irr(H,b)$
for the ordinary irreducible characters belonging to $b$.

\begin{cor}[Bonnafé's parametrization]\label{cor:bon}
The blocks of the fusion ring of the double are parametrized by the
$G$-orbits of pairs $(s,b)$ with $s$ a $p'$-element and $b$ a block
of $H=C_G(s)$. The block of this pair is
\begin{equation}\label{eq:bon}
 B_G(s,b)=\left\{(su,\gamma)\ \middle|\
 \begin{array}{l}
   u\in H\text{ a }p\text{-element},\quad L=C_H(u),\\
   \gamma\in\Irr(L,c),\quad c\text{ a block of }L,\\
   c\,\Br_{\langle u\rangle}^H(b)=c
 \end{array}\right\}\bigg/H .
\end{equation}
\end{cor}
\begin{proof}
Only membership needs checking after \eqref{eq:grouptrace}. For
$g=su$, $C_G(g)=C_H(u)$. The partial trace in
Lemma~\ref{lem:crossedrep} for the one-dimensional object of degree
$g$ takes a surviving basis vector $x$ to $x$ in the group algebra of
$C_G(g)$. Equivalently,
tracing the action of $x$ on $\gamma$ gives
\[
  \lambda_{(g,\gamma)}(X)=\chi_{(g,\gamma)}(X^\vee)
   =\omega_\gamma(\Phi_g(X))
   =\frac1{\gamma(1)}\sum_{x\in C_G(g)}\tr(g\mid X_x)\gamma(x),
\]
where $\omega_\gamma$ is the central character. On these fibers the
traces of $su$ and $s$ have the same reduction, since the eigenvalues
of $u$ reduce to one. The map from $kH$ to $kC_H(u)$ on the
$u$-fixed subalgebra deletes all other coordinates. Thus the
idempotent in \eqref{eq:packet} is $\Br_{\langle u\rangle}^H(b)$,
which acts as the identity on the summand $c$ precisely under the
last condition in \eqref{eq:bon}.
\end{proof}

This recovers \cite[\Bpdf{4}{Thm.~1.2}]{Bon}. Bonnafé's character
$\Psi_{g,\gamma}$ in \cite[\Bpdf{5}{(2.6)}]{Bon} is precisely our
$\lambda_{(g,\gamma)}$. His $\beta_g^{\Ocal}(b)$ lifts the \emph{whole}
Brauer image, which may be zero or a sum of blocks. These are blocks
of the commutative fusion order. In the algebra $kD(G)$ the conjugation
groupoid instead gives matrix algebras over $kC_G(g)$ separately at
each flux class. Formula \eqref{eq:bon} may join several fluxes.

For a defect group $P$ of $b$, \eqref{eq:resdef} now gives
$d_B=\log_p|P|$. If $P_c$ is a defect group of $c$ in
\eqref{eq:bon}, then
\[
    h_{(su,\gamma)}=h_c(\gamma)+\log_p(|P|/|P_c|),
\]
where $h_c$ is the ordinary character height. Theorem~\ref{thm:norm}
sends $B_G(s,b)$ to $B_{N_G(P)}(s,b^\sharp)$ where $b^\sharp$ is the
ordinary Brauer correspondent in $N_H(P)$. Indeed the two idempotents
have the same image at $P$ in $kC_H(P)$. This is the usual first
main theorem on this centralizer \cite[Thm.~6.7]{First}. In
particular, for $s=1$, the electric labels of $B_G(1,b)$ are
exactly $(1,\chi)$ with $\chi\in\Irr(G,b)$. Their heights are
the ordinary character heights, and the normalizer correspondence
on these blocks recovers Brauer's first main theorem for $G$.

\subsection{The local action on commuting pairs}

For an equivariant bundle $V$ write $F_V(x,y)=\Tr(y\mid V_x)$ when
$xy=yx$. Its character is invariant under simultaneous conjugation.
Give the space of these class functions the Hermitian inner product
\begin{equation}\label{eq:inner}
  \langle F,F'\rangle=\frac1{|G|}\sum_{xy=yx}
                       \overline{F(x,y)}F'(x,y).
\end{equation}
The function $F_{g,\gamma}$ of a simple object vanishes off
$x\sim_G g$ and equals $\gamma(a^{-1}ya)$ for $x=aga^{-1}$.
For a fixed flux $g^G$, evaluating at $x=g$ identifies that summand
isometrically with $\CF(C_G(g))$ with its usual inner product.
Consequently the $F_{g,\gamma}$ form an orthonormal basis.

In the canonical lift the action is by pullback along the right
action on commuting pairs,
\[
  \left(\rho\mi{a}{b}{c}{d} F\right)(x,y)=F(x^a y^c,x^b y^d).
\]
Indeed $(TF)(x,y)=F(x,xy)$ gives the twist in \eqref{eq:groupdims}.
For $(SF)(x,y)=F(y,x^{-1})$, the matrix coefficient
$\langle F_U,SF_V\rangle$ is the sum of
$\overline{F_U(x,y)F_V(y,x)}$ over commuting pairs, divided by $|G|$.
This is the normalized trace of the double braiding with one entry
dualized, since only commuting grades contribute to its diagonal.
The two generators determine the action.

Here $N=\exp G$. Each twist has order dividing the order of its
flux representative, and the regular representation of $C_G(x)$
restricts to copies of the regular representation of $\langle x\rangle$.
Thus all eigenvalues of $x$ of order $\ord(x)$ occur. The word
\eqref{eq:word} now gives exactly $W=s_p$, and
\begin{equation}\label{eq:partial}
                  (WF)(x,y)=F(x_{p'}y_p,\ y_{p'}x_p^{-1}).
\end{equation}
Writing $x=su$, $y=zv$ with $s,z$ of order prime to $p$ and $u,v$
of $p$-power order, all four elements commute. In this notation
\begin{equation}\label{eq:swap}
                   (s_p F)(su,zv)=F(sv,zu^{-1}).
\end{equation}

\subsection{From section projections to contribution matrices}

Fix a $p$-regular element $s$ and write $H=C_G(s)$. For a $p$-element
$u\in H$ put $L=C_H(u)$. Let $J_u$ be the submatrix of $W$ with
rows $(s,\chi)$, $\chi\in\Irr(H)$, and columns $(su,\gamma)$,
$\gamma\in\Irr(L)$. For any finite group $K$ put
$K_{p'}=\{x\in K:p\nmid\ord(x)\}$ and let $M_K$ be the orthogonal
projection onto class functions supported there, expressed in the
ordinary irreducible character basis.

\begin{thm}[Mixed sections]\label{thm:mixed}
With the preceding normalization,
\begin{align}
 (J_u)_{\chi\gamma}
    &=\frac1{|L|}\sum_{r\in L_{p'}}\overline{\chi(ur)}\,\gamma(r),
                 \label{eq:Ju}\\
 J_u^*J_u&=M_L,\qquad J_uJ_u^*=Q_u,\qquad
                           \sum_{[u]_H} Q_u=1, \label{eq:Jproj}
\end{align}
where $Q_u$ is multiplication on $\CF(H)$ by the characteristic
function of $\{y\in H:y_p\sim_H u\}$, and the sum runs over
$H$-conjugacy classes of $p$-elements.
In particular, with $D_H$ the ordinary decomposition matrix,
\begin{equation}\label{eq:contribution}
  J_1=M_H=
  \left(\frac1{|H|}\sum_{r\in H_{p'}}
                  \overline{\chi(r)}\psi(r)\right)_{\chi,\psi}
        =D_H(D_H^tD_H)^{-1}D_H^t .
\end{equation}
\end{thm}

\begin{proof}
At $x=s$, equation \eqref{eq:swap} restricts the contribution from
flux $(su)^G$ to those $y$ with $y_p\sim_H u$. Indeed a conjugator
from $sy_p$ to $su$ must fix the prime-to-$p$ part $s$.
Write $y=a(ur)a^{-1}$ with $a\in H$ and $r\in L_{p'}$.
There are $|L|$ such presentations, since choosing $a$ amounts to
conjugating $u$ to $y_p$ and then $r$ is determined. Substituting
in \eqref{eq:inner} gives \eqref{eq:Ju}. Hence $J_u$ restricts a
function on $L$ to $L_{p'}$ and extends it to the $u$-section in $H$
by conjugation. The same count shows that this extension is isometric
on functions supported on $L_{p'}$, which proves \eqref{eq:Jproj}.

At $u=1$ the restriction map to $H_{p'}$ has matrix $D_H^t$ in the
basis of irreducible Brauer characters. It is onto by extension by
zero, and its kernel is $\ker M_H$. The orthogonal projection onto
the complementary space $\im D_H$ gives \eqref{eq:contribution}.
\end{proof}

\begin{cor}[The identity subsection]\label{prop:contribution}
On the labels at $s$ belonging to an ordinary block $b$ of $H$,
\begin{equation}\label{eq:ordinary}
 \big((s_p)_{(s,\chi),(s,\psi)}\big)_{\chi,\psi\in\Irr(H,b)}
       =D_b C_b^{-1}D_b^t,\qquad C_b=D_b^tD_b .
\end{equation}
Here $D_b$ and $C_b$ are the decomposition and Cartan matrices of
$b$. Entries between different blocks vanish.
\end{cor}
\begin{proof}
The decomposition matrix is the direct sum of its block matrices.
Apply \eqref{eq:contribution} to each summand.
\end{proof}

For $s=1$, \eqref{eq:contribution} is the observation of D.~Nikshych
that motivated this study. The denominator is $|G|$, although the
sum runs only over $p$-regular elements. In the integral normalization
of Brauer's contribution matrices \cite{Brauer,Sam}, the contribution
of the identity subsection is the matrix in \eqref{eq:ordinary}
multiplied by the order of a defect group of $b$.
The compression to all $p'$-fluxes is $\bigoplus_{[s]}M_{C_G(s)}$,
since \eqref{eq:swap} preserves the prime-to-$p$ part of the first
coordinate. The maps $J_u$ refine the projections of
Theorem~\ref{thm:sectors} from $G$-classes of $p$-parts to
$C_G(s)$-classes.

For comparison with the generalized decomposition matrices in
\mref{sec:contributions}, place the rows at $su$ and the columns at
$s$. By symmetry of $s_p$ this gives the transpose $J_u^t$.
Substitution of $r=z^{-1}$ in \eqref{eq:Ju} gives
\begin{equation}\label{eq:untwistedcross}
  (s_p)_{(su,\gamma),(s,\chi)}
     =\frac1{|L|}\sum_{z\in L_{p'}}
                 \overline{\gamma(z)}\chi(u^{-1}z).
\end{equation}
The rectangles used there further select the rows and columns
belonging to a specified subsection and its parent block.

\begin{cor}[Testing a Brauer image with one row]\label{cor:mixed}
Let $\chi$ have height zero in $b$ and let $\gamma\in\Irr(L,c)$.
Then
\[
 c\Br_{\langle u\rangle}^H(b)=c
 \ \Longleftrightarrow\ (J_u)_{\chi\gamma}\ne0
 \ \Longleftrightarrow\
 v((J_u)_{\chi\gamma})=-v_p(|L|/\gamma(1)).
\]
\end{cor}
\begin{proof}
Use \eqref{eq:groupdims}, Corollary~\ref{cor:bon} and the full-support
and valuation assertions of Theorem~\ref{thm:lead}.
\end{proof}

\subsection{Two primes in rank eight}\label{ex:s3}
For $G=S_3$ put $t=(12)$, $r=(123)$, $\epsilon=\operatorname{sgn}$,
let $\sigma$ be the standard character and let $\omega(r)=\zeta_3$.
Use the order
\[
 \underbrace{(1,1),(1,\epsilon),(1,\sigma)}_{A,B,C},\qquad
 \underbrace{(t,1),(t,-)}_{D,E},\qquad
 \underbrace{(r,1),(r,\omega),(r,\omega^2)}_{F,G,H}.
\]
The dimensions are $1,1,2,3,3,2,2,2$. The twists are
$1,1,1,1,-1,1,\zeta_3,\zeta_3^2$. Selectors for $N=6$ are $e=3$ at
$2$ and $e=4$ at $3$.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.77cm,y=.69cm,inner sep=0pt,outer sep=0pt]
\colorlet{paleplus}{blue!8!white}
\colorlet{corner}{link!15!white}
\colorlet{neg}{orange!18!white}
\colorlet{linecol}{ink!40!white}

\begin{scope}[xshift=0.0cm]
\node[font=\small\bfseries,text=link] at (4,9.25) {$p=2\qquad W=\frac1{2}\ \text{times the array below}$};
\node[font=\small\bfseries,text=ink] at (0.5,8.42) {A};
\node[font=\small\bfseries,text=ink] at (-.45,7.5) {A};
\fill[corner] (0,7) rectangle (1,8);\node[text=ink,font=\small] at (0.5,7.5) {$1$};
\fill[corner] (1,7) rectangle (2,8);\node[text=ink,font=\small] at (1.5,7.5) {$1$};
\fill[ink!44] (2.5,7.5) circle[radius=.9pt];
\fill[paleplus] (3,7) rectangle (4,8);\node[text=ink,font=\small] at (3.5,7.5) {$1$};
\fill[paleplus] (4,7) rectangle (5,8);\node[text=ink,font=\small] at (4.5,7.5) {$1$};
\fill[ink!44] (5.5,7.5) circle[radius=.9pt];
\fill[ink!44] (6.5,7.5) circle[radius=.9pt];
\fill[ink!44] (7.5,7.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (1.5,8.42) {B};
\node[font=\small\bfseries,text=ink] at (-.45,6.5) {B};
\fill[corner] (0,6) rectangle (1,7);\node[text=ink,font=\small] at (0.5,6.5) {$1$};
\fill[corner] (1,6) rectangle (2,7);\node[text=ink,font=\small] at (1.5,6.5) {$1$};
\fill[ink!44] (2.5,6.5) circle[radius=.9pt];
\fill[neg] (3,6) rectangle (4,7);\node[text=brown!70!black,font=\small] at (3.5,6.5) {$-1$};
\fill[neg] (4,6) rectangle (5,7);\node[text=brown!70!black,font=\small] at (4.5,6.5) {$-1$};
\fill[ink!44] (5.5,6.5) circle[radius=.9pt];
\fill[ink!44] (6.5,6.5) circle[radius=.9pt];
\fill[ink!44] (7.5,6.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (2.5,8.42) {C};
\node[font=\small\bfseries,text=ink] at (-.45,5.5) {C};
\fill[ink!44] (0.5,5.5) circle[radius=.9pt];
\fill[ink!44] (1.5,5.5) circle[radius=.9pt];
\fill[corner] (2,5) rectangle (3,6);\node[text=ink,font=\small] at (2.5,5.5) {$2$};
\fill[ink!44] (3.5,5.5) circle[radius=.9pt];
\fill[ink!44] (4.5,5.5) circle[radius=.9pt];
\fill[ink!44] (5.5,5.5) circle[radius=.9pt];
\fill[ink!44] (6.5,5.5) circle[radius=.9pt];
\fill[ink!44] (7.5,5.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (3.5,8.42) {D};
\node[font=\small\bfseries,text=ink] at (-.45,4.5) {D};
\fill[paleplus] (0,4) rectangle (1,5);\node[text=ink,font=\small] at (0.5,4.5) {$1$};
\fill[neg] (1,4) rectangle (2,5);\node[text=brown!70!black,font=\small] at (1.5,4.5) {$-1$};
\fill[ink!44] (2.5,4.5) circle[radius=.9pt];
\fill[paleplus] (3,4) rectangle (4,5);\node[text=ink,font=\small] at (3.5,4.5) {$1$};
\fill[neg] (4,4) rectangle (5,5);\node[text=brown!70!black,font=\small] at (4.5,4.5) {$-1$};
\fill[ink!44] (5.5,4.5) circle[radius=.9pt];
\fill[ink!44] (6.5,4.5) circle[radius=.9pt];
\fill[ink!44] (7.5,4.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (4.5,8.42) {E};
\node[font=\small\bfseries,text=ink] at (-.45,3.5) {E};
\fill[paleplus] (0,3) rectangle (1,4);\node[text=ink,font=\small] at (0.5,3.5) {$1$};
\fill[neg] (1,3) rectangle (2,4);\node[text=brown!70!black,font=\small] at (1.5,3.5) {$-1$};
\fill[ink!44] (2.5,3.5) circle[radius=.9pt];
\fill[neg] (3,3) rectangle (4,4);\node[text=brown!70!black,font=\small] at (3.5,3.5) {$-1$};
\fill[paleplus] (4,3) rectangle (5,4);\node[text=ink,font=\small] at (4.5,3.5) {$1$};
\fill[ink!44] (5.5,3.5) circle[radius=.9pt];
\fill[ink!44] (6.5,3.5) circle[radius=.9pt];
\fill[ink!44] (7.5,3.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (5.5,8.42) {F};
\node[font=\small\bfseries,text=ink] at (-.45,2.5) {F};
\fill[ink!44] (0.5,2.5) circle[radius=.9pt];
\fill[ink!44] (1.5,2.5) circle[radius=.9pt];
\fill[ink!44] (2.5,2.5) circle[radius=.9pt];
\fill[ink!44] (3.5,2.5) circle[radius=.9pt];
\fill[ink!44] (4.5,2.5) circle[radius=.9pt];
\fill[paleplus] (5,2) rectangle (6,3);\node[text=ink,font=\small] at (5.5,2.5) {$2$};
\fill[ink!44] (6.5,2.5) circle[radius=.9pt];
\fill[ink!44] (7.5,2.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (6.5,8.42) {G};
\node[font=\small\bfseries,text=ink] at (-.45,1.5) {G};
\fill[ink!44] (0.5,1.5) circle[radius=.9pt];
\fill[ink!44] (1.5,1.5) circle[radius=.9pt];
\fill[ink!44] (2.5,1.5) circle[radius=.9pt];
\fill[ink!44] (3.5,1.5) circle[radius=.9pt];
\fill[ink!44] (4.5,1.5) circle[radius=.9pt];
\fill[ink!44] (5.5,1.5) circle[radius=.9pt];
\fill[paleplus] (6,1) rectangle (7,2);\node[text=ink,font=\small] at (6.5,1.5) {$2$};
\fill[ink!44] (7.5,1.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (7.5,8.42) {H};
\node[font=\small\bfseries,text=ink] at (-.45,0.5) {H};
\fill[ink!44] (0.5,0.5) circle[radius=.9pt];
\fill[ink!44] (1.5,0.5) circle[radius=.9pt];
\fill[ink!44] (2.5,0.5) circle[radius=.9pt];
\fill[ink!44] (3.5,0.5) circle[radius=.9pt];
\fill[ink!44] (4.5,0.5) circle[radius=.9pt];
\fill[ink!44] (5.5,0.5) circle[radius=.9pt];
\fill[ink!44] (6.5,0.5) circle[radius=.9pt];
\fill[paleplus] (7,0) rectangle (8,1);\node[text=ink,font=\small] at (7.5,0.5) {$2$};
\draw[step=1,ink!20,line width=.23pt] (0,0) grid (8,8);
\foreach \a in {0,3,5,8}{
\draw[linecol,line width=.44pt] (\a,0)--(\a,8);
\draw[linecol,line width=.44pt] (0,\a)--(8,\a);}
\draw[link,line width=1pt] (0,5) rectangle (3,8);
\end{scope}
\begin{scope}[xshift=7.45cm]
\node[font=\small\bfseries,text=link] at (4,9.25) {$p=3\qquad W=\frac1{3}\ \text{times the array below}$};
\node[font=\small\bfseries,text=ink] at (0.5,8.42) {A};
\node[font=\small\bfseries,text=ink] at (-.45,7.5) {A};
\fill[corner] (0,7) rectangle (1,8);\node[text=ink,font=\small] at (0.5,7.5) {$2$};
\fill[neg] (1,7) rectangle (2,8);\node[text=brown!70!black,font=\small] at (1.5,7.5) {$-1$};
\fill[corner] (2,7) rectangle (3,8);\node[text=ink,font=\small] at (2.5,7.5) {$1$};
\fill[ink!44] (3.5,7.5) circle[radius=.9pt];
\fill[ink!44] (4.5,7.5) circle[radius=.9pt];
\fill[paleplus] (5,7) rectangle (6,8);\node[text=ink,font=\small] at (5.5,7.5) {$1$};
\fill[paleplus] (6,7) rectangle (7,8);\node[text=ink,font=\small] at (6.5,7.5) {$1$};
\fill[paleplus] (7,7) rectangle (8,8);\node[text=ink,font=\small] at (7.5,7.5) {$1$};
\node[font=\small\bfseries,text=ink] at (1.5,8.42) {B};
\node[font=\small\bfseries,text=ink] at (-.45,6.5) {B};
\fill[neg] (0,6) rectangle (1,7);\node[text=brown!70!black,font=\small] at (0.5,6.5) {$-1$};
\fill[corner] (1,6) rectangle (2,7);\node[text=ink,font=\small] at (1.5,6.5) {$2$};
\fill[corner] (2,6) rectangle (3,7);\node[text=ink,font=\small] at (2.5,6.5) {$1$};
\fill[ink!44] (3.5,6.5) circle[radius=.9pt];
\fill[ink!44] (4.5,6.5) circle[radius=.9pt];
\fill[paleplus] (5,6) rectangle (6,7);\node[text=ink,font=\small] at (5.5,6.5) {$1$};
\fill[paleplus] (6,6) rectangle (7,7);\node[text=ink,font=\small] at (6.5,6.5) {$1$};
\fill[paleplus] (7,6) rectangle (8,7);\node[text=ink,font=\small] at (7.5,6.5) {$1$};
\node[font=\small\bfseries,text=ink] at (2.5,8.42) {C};
\node[font=\small\bfseries,text=ink] at (-.45,5.5) {C};
\fill[corner] (0,5) rectangle (1,6);\node[text=ink,font=\small] at (0.5,5.5) {$1$};
\fill[corner] (1,5) rectangle (2,6);\node[text=ink,font=\small] at (1.5,5.5) {$1$};
\fill[corner] (2,5) rectangle (3,6);\node[text=ink,font=\small] at (2.5,5.5) {$2$};
\fill[ink!44] (3.5,5.5) circle[radius=.9pt];
\fill[ink!44] (4.5,5.5) circle[radius=.9pt];
\fill[neg] (5,5) rectangle (6,6);\node[text=brown!70!black,font=\small] at (5.5,5.5) {$-1$};
\fill[neg] (6,5) rectangle (7,6);\node[text=brown!70!black,font=\small] at (6.5,5.5) {$-1$};
\fill[neg] (7,5) rectangle (8,6);\node[text=brown!70!black,font=\small] at (7.5,5.5) {$-1$};
\node[font=\small\bfseries,text=ink] at (3.5,8.42) {D};
\node[font=\small\bfseries,text=ink] at (-.45,4.5) {D};
\fill[ink!44] (0.5,4.5) circle[radius=.9pt];
\fill[ink!44] (1.5,4.5) circle[radius=.9pt];
\fill[ink!44] (2.5,4.5) circle[radius=.9pt];
\fill[paleplus] (3,4) rectangle (4,5);\node[text=ink,font=\small] at (3.5,4.5) {$3$};
\fill[ink!44] (4.5,4.5) circle[radius=.9pt];
\fill[ink!44] (5.5,4.5) circle[radius=.9pt];
\fill[ink!44] (6.5,4.5) circle[radius=.9pt];
\fill[ink!44] (7.5,4.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (4.5,8.42) {E};
\node[font=\small\bfseries,text=ink] at (-.45,3.5) {E};
\fill[ink!44] (0.5,3.5) circle[radius=.9pt];
\fill[ink!44] (1.5,3.5) circle[radius=.9pt];
\fill[ink!44] (2.5,3.5) circle[radius=.9pt];
\fill[ink!44] (3.5,3.5) circle[radius=.9pt];
\fill[paleplus] (4,3) rectangle (5,4);\node[text=ink,font=\small] at (4.5,3.5) {$3$};
\fill[ink!44] (5.5,3.5) circle[radius=.9pt];
\fill[ink!44] (6.5,3.5) circle[radius=.9pt];
\fill[ink!44] (7.5,3.5) circle[radius=.9pt];
\node[font=\small\bfseries,text=ink] at (5.5,8.42) {F};
\node[font=\small\bfseries,text=ink] at (-.45,2.5) {F};
\fill[paleplus] (0,2) rectangle (1,3);\node[text=ink,font=\small] at (0.5,2.5) {$1$};
\fill[paleplus] (1,2) rectangle (2,3);\node[text=ink,font=\small] at (1.5,2.5) {$1$};
\fill[neg] (2,2) rectangle (3,3);\node[text=brown!70!black,font=\small] at (2.5,2.5) {$-1$};
\fill[ink!44] (3.5,2.5) circle[radius=.9pt];
\fill[ink!44] (4.5,2.5) circle[radius=.9pt];
\fill[paleplus] (5,2) rectangle (6,3);\node[text=ink,font=\small] at (5.5,2.5) {$2$};
\fill[neg] (6,2) rectangle (7,3);\node[text=brown!70!black,font=\small] at (6.5,2.5) {$-1$};
\fill[neg] (7,2) rectangle (8,3);\node[text=brown!70!black,font=\small] at (7.5,2.5) {$-1$};
\node[font=\small\bfseries,text=ink] at (6.5,8.42) {G};
\node[font=\small\bfseries,text=ink] at (-.45,1.5) {G};
\fill[paleplus] (0,1) rectangle (1,2);\node[text=ink,font=\small] at (0.5,1.5) {$1$};
\fill[paleplus] (1,1) rectangle (2,2);\node[text=ink,font=\small] at (1.5,1.5) {$1$};
\fill[neg] (2,1) rectangle (3,2);\node[text=brown!70!black,font=\small] at (2.5,1.5) {$-1$};
\fill[ink!44] (3.5,1.5) circle[radius=.9pt];
\fill[ink!44] (4.5,1.5) circle[radius=.9pt];
\fill[neg] (5,1) rectangle (6,2);\node[text=brown!70!black,font=\small] at (5.5,1.5) {$-1$};
\fill[neg] (6,1) rectangle (7,2);\node[text=brown!70!black,font=\small] at (6.5,1.5) {$-1$};
\fill[paleplus] (7,1) rectangle (8,2);\node[text=ink,font=\small] at (7.5,1.5) {$2$};
\node[font=\small\bfseries,text=ink] at (7.5,8.42) {H};
\node[font=\small\bfseries,text=ink] at (-.45,0.5) {H};
\fill[paleplus] (0,0) rectangle (1,1);\node[text=ink,font=\small] at (0.5,0.5) {$1$};
\fill[paleplus] (1,0) rectangle (2,1);\node[text=ink,font=\small] at (1.5,0.5) {$1$};
\fill[neg] (2,0) rectangle (3,1);\node[text=brown!70!black,font=\small] at (2.5,0.5) {$-1$};
\fill[ink!44] (3.5,0.5) circle[radius=.9pt];
\fill[ink!44] (4.5,0.5) circle[radius=.9pt];
\fill[neg] (5,0) rectangle (6,1);\node[text=brown!70!black,font=\small] at (5.5,0.5) {$-1$};
\fill[paleplus] (6,0) rectangle (7,1);\node[text=ink,font=\small] at (6.5,0.5) {$2$};
\fill[neg] (7,0) rectangle (8,1);\node[text=brown!70!black,font=\small] at (7.5,0.5) {$-1$};
\draw[step=1,ink!20,line width=.23pt] (0,0) grid (8,8);
\foreach \a in {0,3,5,8}{
\draw[linecol,line width=.44pt] (\a,0)--(\a,8);
\draw[linecol,line width=.44pt] (0,\a)--(8,\a);}
\draw[link,line width=1pt] (0,5) rectangle (3,8);
\end{scope}
\end{tikzpicture}
\caption{The \suppdata{matrices.json}{local matrices} for $\mathcal Z(\Rep(S_3))$. Each outline
encloses the electric corner. Dots denote zero. The common factor shown
above each array applies to the whole matrix.}
\label{fig:s3}
\end{figure}

The character columns at $1,t,r$ are $a=(1,1,2)^t$,
$b=(1,-1,0)^t$, $c=(1,1,-1)^t$ with class sizes $1,3,2$.
Keeping the $p$-regular columns in the weighted inner product gives
\[
 M_2=\frac{aa^t+2cc^t}{6}
   =\frac12\begin{pmatrix}1&1&0\\1&1&0\\0&0&2\end{pmatrix},
 \qquad
 M_3=\frac{aa^t+3bb^t}{6}
   =\frac13\begin{pmatrix}2&-1&1\\-1&2&1\\1&1&2\end{pmatrix}.
\]
Both matrices have rank two. At $2$ the missing direction is $b$.
The mixed corner is $J_t=b(1,1)/2$, so $J_tJ_t^*=bb^t/2=1-M_2$.
On the first two electric coordinates, $M_2$ and $J_tJ_t^*$
are complementary projections of rank one. The standard character
gives a singleton, as do the three labels at $r$ because $C_G(r)$
has odd order. The remaining block $\{A,B,D,E\}$ has defect one
and all heights zero. At $3$ the missing direction is $c$, and
$J_r=c(1,1,1)/3$ gives $J_rJ_r^*=cc^t/3=1-M_3$. The only block of
size greater than one is $\{A,B,C,F,G,H\}$, also of defect one with all
heights zero. Its mass is $6/9$, showing that height zero alone does
not imply equality in the mass bound.

\subsection{An image with two summands}
Take $G=D_{30}=\langle r,t:r^{15}=t^2=1,\ trt=r^{-1}\rangle$ at $p=3$.
Put $u=r^5$, $a=r^3$, $L=\langle r\rangle=\langle u\rangle\times
\langle a\rangle$ and $s=1$. Let $\lambda_i(u)=\zeta_3^i$ and
$\eta_j(a)=\zeta_5^j$. The three characters
$\chi_i=\Ind_L^G(\lambda_i\boxtimes\eta_1)$, $i=0,1,2$, are irreducible
and distinct by the index-two restriction formula. Define
\[
          e_j=\tfrac15\sum_{m=0}^4\zeta_5^{-jm}a^m,\qquad
                          b=e_1+e_{-1}.
\]
The central idempotent $b$ selects precisely the $\chi_i$. They have
the same reduced central character since $\zeta_3$ reduces to one,
their degrees are units and they vanish off $L$. Thus $b$ is a single
block. Its image at $\langle u\rangle$ in $kL$ is
$\bar e_1+\bar e_{-1}$, with both summands primitive since each cuts
out a copy of $kC_3$. Indeed \eqref{eq:Ju} gives
\[
 (J_u)_{\chi_i,\lambda_k\boxtimes\eta_j}
   =\tfrac13\left(\zeta_3^{-i}1_{j=1}+\zeta_3^i1_{j=-1}\right).
\]
As $u$ and $u^{-1}$ are conjugate, the block has three electric labels
and six at the other flux. The common defect is one and the rank is nine.

\Needspace{15\baselineskip}
\subsection{A normalizer can change the rank and the colength}\label{ex:rankchange}
At $2$ all ordinary characters of $S_4$ belong to its principal block.
For instance the reductions of their central characters agree on the
five class sums, with values $1,0,1,0,0$ in the class order
$1,2,2^2,3,4$. A Sylow subgroup $P=D_8$ is self-normalizing.
For $B=B_{S_4}(1,b_0)$ the centralizers give the following counts.
\begin{center}
\begin{tabular}{@{}llcrr@{}}
\toprule
Flux & Centralizer & Degrees & $h=0$ & $h=1$\\
\midrule
$1$ & $S_4$ & $1,1,2,3,3$ & 4 & 1\\
$(12)$ & $C_2^2$ & $1,1,1,1$ & 0 & 4\\
$(12)(34)$ & $D_8$ & $1,1,1,1,2$ & 4 & 1\\
$(1234)$ & $C_4$ & $1,1,1,1$ & 0 & 4\\
\midrule
\multicolumn{3}{@{}l}{The block of $\mathcal Z(\Rep(S_4))$} & 8 & 10\\
\multicolumn{3}{@{}l}{Its correspondent in $\mathcal Z(\Rep(D_8))$} & 8 & 14\\
\bottomrule
\end{tabular}
\end{center}
Indeed in $D_8$ each central flux contributes four linear characters
and one of degree two. Each of the three other classes contributes four
height-one labels. The two blocks have defect three and equal counts at
height zero. Their ranks are $18$ and $22$, and their masses are
$3/4$ and $1$, respectively. The normalized colength of each block
order in its split normalization is $\sum_i\delta_i$ by
Theorem~\ref{thm:localalg}. Since $\delta_i=3-h_i$, the two
colengths are
\[
        8\cdot3+10\cdot2=44,\qquad
        8\cdot3+14\cdot2=52.
\]
The full twist sets agree, as predicted by Theorem~\ref{thm:twists}.
In the order $(1,\I,-1,-\I)$ the multiplicities are $(12,1,4,1)$ and
$(14,1,6,1)$, respectively. One obtains these counts from $\gamma(g)/\gamma(1)$ in \eqref{eq:groupdims}. In both blocks the flux of order four contributes each
fourth root once and all eight height-zero labels have twist one.

Consider the $S_4$-sector of a double transposition and twist $-1$.
Its minimum height is one in both blocks. In $S_4$ only the
degree-two character of $D_8$ gives this twist. In the normalizer,
the same $S_4$-class contains the central involution and a noncentral
class. The former gives one such label and the latter two, from
the characters of $C_2^2$ nontrivial on the flux. Thus the
multiplicities at a positive minimum can differ, here $1$ and $3$,
in agreement with Corollary~\ref{cor:top-support}.

\subsection{Why the obstruction and the marking matter}
The same double of $D_8$ has a smaller marking, from the quotient
$K=D_8/Z(D_8)=C_2^2$. Here the local category is
$\mathcal Z(\Rep(C_2))$. More generally the marking by $\Rep(G/N)$
for a normal subgroup $N$ gives as local category the double of $N$.
In the bundle description one keeps the fluxes in $N$ and takes the
fiber at the identity coset of a $\Fun(G/N)$-module. The remaining
equivariance is exactly that of $N$.
In the present case the four labels downstairs are fixed by $K$.
For each central flux the trivial character of $Z(D_8)$ lifts to the
four linear characters of $D_8$. The nontrivial character only occurs
in the irreducible of degree two. Its obstruction is nonzero, as no
linear character can be nontrivial on $D_8'=Z(D_8)$. Thus
Theorem~\ref{thm:condense} gives $3=1+2$ for the defect, but only
two of the four fixed labels contribute neutral height-zero lifts.
In particular an abelian relative defect group need not force all
heights to vanish.

\begin{counter}[Even the full group need not be intrinsic]\label{ex:dual}
There is no rule invariant under unmarked braided equivalence which
recovers the ordinary defect group up to isomorphism on every
untwisted double.
\end{counter}
\begin{proof}
Take $A=\FF_p^3$ and $K=\FF_p^2$ acting by
$(r,t)(a,b,c)=(a+rb+tc,b,c)$. Let $G=A\rtimes K$ and
$G^\vee=\widehat A\rtimes K$ with contragredient action.
Both actions are faithful, so the centers are the fixed subgroups
in the abelian factors. The center orders are $p$ and $p^2$,
since the dual action is $(x,y,z)\mapsto(x,y-rx,z-tx)$.

For completeness the split duality of \cite[Cor.~5.9]{Naidu} can be
seen on graded bimodules over $\C[A]$ in $\Vec_G$. Simple bimodules
$M_{\chi,k}$ have basis $m_a$ of degree $(a,k)$ with actions
$e_bm_a=m_{b+a}$ and $m_ae_b=\chi(kb)m_{a+kb}$.
Indeed the left translations identify all fibers in a coset and
the right translations corrected by inverse left translations give
a character on a simple fiber. The balanced product with $M_{\psi,l}$
maps to $M_{\chi(\psi\circ k^{-1}),kl}$ by
$m_a\otimes n_b\mapsto\chi(kb)q_{a+kb}$. This respects both actions
and both associations on three factors give
$\chi(kb)\chi(klc)\psi(lc)$. Thus the dual pointed category has
trivial associator. Morita equivalence yields braided-equivalent
centers \cite[Thm.~3.1]{ENO}, preserving the positive spherical structures.
Both groups are $p$-groups, so each double has one block with the
whole group as relative defect group for its full marking.
Their distinct center orders rule out an isomorphism between them.
\end{proof}

\section{Blocks of twisted doubles}\label{sec:twist}

For the untwisted double the algebra of cyclic traces is the group
algebra of a centralizer. A cocycle changes this algebra and also
changes the representations attached to the individual sectors.
The two changes have different effects at $p$. The prime-to-$p$
part of the cocycle determines the block parameters. Its $p$-part
can still affect heights, twist orders and the matrices that realize
the contributions. We first describe these two effects on the labels.

\subsection{Twisted characters and central elements}

Let $\omega$ be a normalized $3$-cocycle of a finite group $G$
with values in roots of unity. Every class with coefficients
in $\C^\times$ has such a representative, by the finite
exponent of positive-degree group cohomology and the power
exact sequence. We use the convention
\[
                       \M(G,\omega)=\cZ(\Vec_G^{\,\omega^{-1}})
\]
of Gruen and Morrison~\cite{GM}. The objects supported at the identity
give the canonical marking by $\Rep(G)$. Its de-equivariantization is
$\Vec_G^{\,\omega^{-1}}$ with the crossed structure of the double,
and the neutral component is $\Vec$. Restricting the grading and
equivariantizing by a subgroup $U$ gives $\M(U,\omega|_U)$.
In particular the residual defect in \eqref{eq:resdef} is zero,
since each homogeneous simple has dimension one.

For $g\in G$ put $H_g=C_G(g)$ and
\begin{equation}\label{eq:alpha}
 \alpha_g(x,y)=
 \frac{\omega(g,x,y)\omega(x,y,g)}{\omega(x,g,y)}
                  \qquad(x,y\in H_g).
\end{equation}
Write $[x]_g$ for a basis element of the twisted group algebra,
so $[x]_g[y]_g=\alpha_g(x,y)[xy]_g$. In the equivariant
bundle description, an object $V$ has fibers $V_h$ and maps
$x:V_h\to V_{xhx^{-1}}$. A composite of arrows $x,y$
with target $a$ differs from the arrow $xy$ by
\begin{equation}\label{eq:theta}
     \vartheta_a(x,y)=
       \frac{\omega(a,x,y)\omega(x,y,(xy)^{-1}a(xy))}
            {\omega(x,x^{-1}ax,y)} .
\end{equation}
At the stabilizer this is \eqref{eq:alpha}. On $V_h\otimes V'_k$
with $x$ centralizing $h$ and $k$, the map of $x$ acts by
\begin{equation}\label{eq:tensor}
           [x]_{hk}\ \longmapsto\
               \alpha_x(h,k)[x]_h\otimes [x]_k .
\end{equation}
In particular \eqref{eq:tensor} is multiplicative on the
common centralizer. These formulas follow from the product
and coproduct of the twisted double in \cite[\S2.2]{GM}.

Set $F_V(h,x)=\Tr(x|V_h)$ for $hx=xh$. The simple labels
are conjugacy classes of $(g,\pi)$ with $\pi$ an irreducible
$\alpha_g$-projective representation of $H_g$.
At first coordinate $g$ their functions are projective
characters. They are orthonormal for \eqref{eq:inner}, by
ordinary character orthogonality on a central extension.
The formulas of \cite[Theorem~2.1]{GM} become
\begin{align}
    S_{V,W}&=\frac{1}{|G|}
           \sum_{hx=xh}\overline{F_V(h,x) F_W(x,h)},\label{eq:SG}\\
    \theta_{(g,\pi)}&=\frac{\Tr\pi([g]_g)}{\dim\pi},&
    S_{0,(g,\pi)}&=\frac{\dim\pi}{|H_g|}.\label{eq:TG}
\end{align}
Here and below we use the same notation for a representation
and its character when taking values on group elements.

\begin{lem}\label{lem:central}
There is an algebra homomorphism
\[
     \Phi_g:R_{\Ocal}\longrightarrow Z(\Ocal^{\alpha_g}H_g),
     \qquad
     \Phi_g(V)=\sum_{h\in H_g}F_V(h,g)[h]_g .
\]
The central character of $\pi$ takes the value $\lambda_{(g,\pi)}(V)$
on $\Phi_g(V)$ and $\chi_{(g,\pi)}(V)$ on
$\Theta_g(V)=\Phi_g(V^\vee)$.
\end{lem}
\begin{proof}
The coefficients are integral traces of finite order operators.
For $x,h\in H_g$ and $h'=xhx^{-1}$ the two ways of composing
the arrows $x,g$ in \eqref{eq:theta} give
\[
      F_V(h',g)=
        \frac{\vartheta_{h'}(g,x)}{\vartheta_{h'}(x,g)}F_V(h,g)
      =\frac{\alpha_g(x,h)}{\alpha_g(h',x)}F_V(h,g).
\]
This is the centrality condition. In the trace on a tensor
product only the pairs of degrees fixed by $g$ contribute.
Equation~\eqref{eq:tensor} then gives the multiplication law
of the twisted group algebra. The tensor unit maps to $[1]_g$.
For simple $V$, summing \eqref{eq:SG} over conjugates of $g$
and dividing by $S_{0,(g,\pi)}$ gives the complex conjugate
of the scalar by which $\Phi_g(V)$ acts. The phases of the
two factors cancel under simultaneous conjugation, as follows
also from \eqref{eq:theta}. Use
$\chi_i(V^\vee)=\overline{\chi_i(V)}$ on simple objects
and extend linearly.
\end{proof}

\begin{rem}[The cyclic trace in homogeneous coordinates]\label{rem:twistedtrace}
For a $p$-regular element $s$ this is exactly the cyclic trace
of Section~\ref{sec:trace}. To see the identification, write $Y_h$
for the line of degree $h$ with $h\in H_s$. Choose a cyclic structure
$\phi_h$ and let $a_h$ be the scalar of its arrow $s$ in the bundle
coordinates of \eqref{eq:theta}. This scalar is a root of unity,
since its $|s|$-th power is a product of factor-set values. The basis
change
\[
   A_s \longrightarrow \Ocal^{\alpha_s}H_s,\qquad
             [Y_h,\phi_h]\longmapsto a_h[h]_s
\]
is integral and invertible. On $Y_h\otimes Y_k$ the scalar is
$\alpha_s(h,k)a_ha_k$ by \eqref{eq:tensor}, proving multiplicativity.
The coefficient of the cyclic trace at $h$ is $F_V(h,s)/a_h$,
giving precisely the formula for $\Phi_s$. The crossed commutation
relation of Section~\ref{sec:trace} identifies the action of
$x\in H_s$ with conjugation by the unit $[x]_s$. Thus the invariant
algebra identifies with the center. In particular the change of
coordinates leaves all fixed-coordinate tests unchanged.
\end{rem}

\subsection{Comparing the centralizers of \texorpdfstring{$s$ and $su$}{s and su}}

Write $\omega=\omega^0\omega^p$, with values of $\omega^0$
in a cyclic group $A$ of roots of unity of order prime to $p$,
and values of $\omega^p$ in a cyclic $p$-group $Z$ of roots
of unity. Use $\nu:A\to\C^\times$ and $\lambda:Z\to\C^\times$
for the inclusions. The superscript $p$ on a cocycle denotes its
$p$-primary component throughout this discussion. Put
\[
 E_g^0=A\times_{\alpha_g^0} H_g,\qquad
 E_g^p=Z\times_{\alpha_g^p} H_g ,
\]
using the law $(a,x)(b,y)=(ab\alpha(x,y),xy)$.
The standard sections are denoted by $[x]_{g,0},[x]_{g,p}$.
We will use two elementary facts. An element of order prime to
the order of the central kernel has a unique lift of the same
order, by taking the coprime part of any lift.
Lifts of commuting elements of coprime orders commute, since
their central commutator is killed by both orders.

Fix a $p$-regular element $s$ and put
\[
    H=H_s,\qquad \widetilde H=E_s^0 .
\]
For a $p$-element $u\in H$ let $\widehat u$ be its unique
$p$-element lift in $\widetilde H$. Then
\[
 K=H_{su}=C_H(u),\qquad
 \widetilde K=C_{\widetilde H}(\widehat u),\qquad
 L_u=Z\times_{\alpha_{su}^p}\widetilde K ,
\]
where the last cocycle is inflated from $K$.
Indeed $\widetilde K$ is the whole preimage of $K$, by
uniqueness of the lift. The subgroup $A$ embeds centrally
in $L_u$. We write $e_\nu=|A|^{-1}\sum_{a\in A}\nu(a)^{-1}a$,
also after reduction.

For $h\in K$ define $c_u(h)\in A$ by
\begin{equation}\label{eq:c}
 [su]_{h,0}=c_u(h)[s]_{h,0}\widehat u_{h,0}
                     \quad\text{in }E_h^0,
\end{equation}
using the unique $p$-element lift on the right. For $y$ of
order prime to $p$ commuting with $x$ put
\begin{equation}\label{eq:r}
      [y]_{x,p}=r_y(x)\widehat y_{x,p}
                      \quad\text{in }E_x^p,
\end{equation}
where $\widehat y_{x,p}$ has order prime to $p$.

\begin{lem}\label{lem:untwist}
For $h,k\in K$ one has
\begin{align}
 \alpha_{su}^0(h,k)c_u(h)c_u(k)&=c_u(hk)\alpha_s^0(h,k),
       \label{eq:comp0}\\
 \alpha_s^p(h,k)&=\frac{r_s(hk)}{r_s(h)r_s(k)} .
       \label{eq:compp}
\end{align}
The second formula holds on all of $H$.
Consequently the labels at $su$ are parametrized by
$\gamma\in\Irr(L_u)$ over $\nu$ and $\lambda$, with
\begin{equation}\label{eq:pi}
      \pi_{su}([h]_{su})=c_u(h)^{-1}\gamma(1,[h]_{s,0}).
\end{equation}
At $s$ we can use simply $\chi\in\Irr(\widetilde H\mid\nu)$,
with
\begin{equation}\label{eq:pis}
      \pi_s([h]_s)=r_s(h)^{-1}\chi([h]_{s,0}) .
\end{equation}
\end{lem}
\begin{proof}
Use \eqref{eq:tensor} for $\omega^0$ on the subgroup centralizing
$h,k$. On section elements with scalars in $A$ it is a group
map to the product of the two extensions with their central
copies of $A$ identified, so the two scalar factors multiply.
The kernel of this central product over the common centralizer has
order prime to $p$. Hence the map sends the unique $p$-lift of $u$
to the tensor of the two unique $p$-lifts.
Applying it to \eqref{eq:c} at $hk$ gives
\eqref{eq:comp0}. The same argument for $\omega^p$ and the
prime-to-$p$ lift of $s$ gives
$\alpha_s^p(h,k)r_s(h)r_s(k)=r_s(hk)$.
These are exactly the factor-set identities for
\eqref{eq:pi} and \eqref{eq:pis}. Conversely these formulas
extend the representations to the designated scalar actions
on the kernels, proving the parametrizations.
\end{proof}

\subsection{Specialization and separation}

For a $p$-element $w$ of a group $J$, the Brauer map
$\Br_w:(kJ)^{\langle w\rangle}\to kC_J(w)$ deletes the
coefficients outside $C_J(w)$. Its restriction to the center
has central image. A block is identified with its primitive
central idempotent in characteristic $p$ or its lift to $\Ocal$.
We use the basic facts of ordinary block theory as in
\cite{Navarro,SambaleBook}. In particular, ordinary characters
in the same block have equal residual central character,
and block idempotents in characteristic $p$ are supported on
$p$-regular elements.

Reduce the twisted algebra at $su$ modulo $\p$.
Equation~\eqref{eq:comp0} identifies it with $k\widetilde K e_\nu$
by $[h]_{su}\mapsto c_u(h)^{-1}[h]_{s,0}e_\nu$,
where scalars are reduced. Indeed $\alpha_{su}^p$ reduces to one,
whereas the elements of $A$ retain their distinct values. At $s$
the analogous identification sends $[h]_s$ to $[h]_{s,0}e_\nu$,
since $r_s(h)$ reduces to one. Use these identifications on
$\overline\Theta_{su}$ and $\overline\Theta_s$.

\begin{lem}[Specialization]\label{lem:special}
As maps from $R_k$ to $Z(k\widetilde K)e_\nu$ one has
\begin{equation}\label{eq:special}
       \overline\Theta_{su}=\Br_{\widehat u}\overline\Theta_s .
\end{equation}
\end{lem}
\begin{proof}
It suffices to work with $\Phi$ before composing with duality.
For $h\in K$ take the projective action on $V_h$ in the product
of the two central extensions over $H_h$. In the prime-to-$p$
extension use \eqref{eq:c}. In the other extension all scalar
discrepancies reduce to one. The lift of $u$ in this second
extension has $p$-power order. The lifts of $s$ and $u$ commute,
so simultaneous diagonalization gives
\[
              F_V(h,su)\equiv c_u(h)F_V(h,s)
                                      \pmod{\p}.
\]
The factor $c_u(h)$ cancels in the identification of algebras.
The terms with $h\notin K$ are precisely the terms deleted by
the Brauer map.
\end{proof}

The general parametrization in Theorem~\ref{thm:trace} now applies.
For later use we give the more explicit separation statement on
regular coordinates, which also leads to a direct proof of the
parametrization in this case.

\begin{lem}[Separation]\label{lem:separate}
In the product of the maps $\overline\Theta_s$, with $s$
running through representatives of the $p$-regular conjugacy
classes of $G$, the image contains every tuple of central elements
of $k\widetilde H_s e_\nu$ supported on $p$-regular elements.
Here $\widetilde H_s=E_s^0$.
\end{lem}
\begin{proof}
We may again use $\Phi$. We first record an elementary spanning
argument for a finite group $J$. The reductions of ordinary
characters on $J_{\ppr}$ span all $k$-valued class functions
there. Indeed for $t\in J_{\ppr}$ choose a Sylow $p$-subgroup
$P$ of $C_J(t)$. Inflate the delta function at $t$ from
$\langle t\rangle$ to $\langle t\rangle\times P$. It is an
$\Ocal$-linear combination of characters by cyclic Fourier
inversion. Induce to $J$. On the $p$-regular set the result is
supported on the class of $t$ and its value there is
$|C_J(t)|/(|t||P|)$, a $p$-unit. When $J$ contains $A$ centrally,
projection by averaging over $A$ shows that characters over
$\nu$ span the functions satisfying $f(ax)=\nu(a)f(x)$.

Now take only objects with $p$-regular first coordinate $y$ up
to conjugacy. By \eqref{eq:pis}, their reduced traces at
$(y,s)$ for all $p$-regular $s\in H_y$ are the values at
$[s]_{y,0}$ of precisely this space of class functions for
$J=\widetilde H_y$. Their dimension is the dimension of the
$p$-regular part of $Z(k\widetilde H_y)e_\nu$, by the vector
space isomorphism $f\mapsto\sum_{x\in J_{\ppr}} f(x^{-1})x$.

Passing from these traces to the tuple of central elements
loses no information. Indeed the coefficient of $[h]_{s,0}e_\nu$
at a representative $s$ records $F_V(h,s)$ after reduction.
Every commuting pair of $p$-regular elements is conjugate to
one of these pairs, and conjugation changes traces only by
the prescribed nonzero scalars from \eqref{eq:theta}.
The image is supported on $p$-regular elements. Summing the
dimension just computed over $y$ gives exactly the dimension of
the asserted target, since $s$ and $y$ run through the same
representatives. This proves surjectivity onto that subspace.
\end{proof}

For clarity we include the facts on central $p$-extensions
needed below. For a $p$-subgroup $P$, write $\Br_P$ for
deletion of coefficients outside the centralizer of $P$.
A defect group of a block $b$ is a maximal $P$ for which
$\Br_P(b)\ne0$.

\begin{lem}\label{lem:centralp}
If $Z$ is a central $p$-subgroup of $L$ and $J=L/Z$, each
block $c$ of $J$ is dominated by a unique block $\widehat c$
of $L$. The defect groups of $\widehat c$ are the full preimages
of those of $c$. For every linear character $\lambda$ of $Z$
the set $\Irr(\widehat c\mid\lambda)$ is nonempty.
\end{lem}
\begin{proof}
The kernel of $kL\to kJ$ is generated by the central nilpotent
augmentation ideal of $kZ$. Idempotents lift across this ideal.
If $e$ lifts a central idempotent, the two off-diagonal corners
$e(kL)(1-e)$ and $(1-e)(kL)e$ equal their products by that
augmentation ideal, hence are zero. This proves the assertion
on blocks.

For $P\le J$ with full preimage $\widehat P$, the image of
$\Br_{\widehat P}(\widehat c)$ in $kJ$ equals $\Br_P(c)$.
Over every element centralizing $P$, nontrivial $\widehat P$-orbits
in the fiber have size divisible by $p$ and constant coefficients.
Over the other elements there are no fixed points. A nonzero
idempotent cannot map to zero through a nilpotent kernel.
Since adjoining $Z$ does not change a centralizer, this proves
the assertion on maximal subgroups. Finally $\Ocal L\widehat c$
is a nonzero projective, hence free, $\Ocal Z$-module since
$\Ocal Z$ is local. Its characteristic-zero fiber at every
$\lambda$ is nonzero.
\end{proof}

\subsection{The parametrization}

An ordinary $b$-subsection of $\widetilde H$ is a pair
$(\widehat u,c)$ where $c$ is a block of $\widetilde K$
and $c\Br_{\widehat u}(b)=c$. We say that a block lies over
$\nu$ when multiplication by $e_\nu$ fixes its idempotent.

\begin{thm}[Blocks of a twisted double]\label{thm:blocks}
The geometric $p$-blocks of $K_0(\M(G,\omega))$ are parametrized
by the pairs
\[
             (s,b),\qquad
 s\in G_{\ppr}\text{ up to conjugacy},\qquad
 b\text{ a }p\text{-block of }\widetilde H=E_s^0
                                  \text{ over }\nu.
\]
For fixed $s$, choose $u$ up to $H$-conjugacy among its
$p$-elements. The block $B_G(s,b)$ consists of the labels at
$su$ given by \eqref{eq:pi} with
\begin{equation}\label{eq:membership}
   (\widehat u,c)\text{ a }b\text{-subsection},\qquad
   \gamma\in\Irr(\widehat c\mid\lambda),
\end{equation}
where $\widehat c$ is the block of $L_u$ over $c$.
At $s$ itself these labels are just $\Irr(b)$ via \eqref{eq:pis}.
\end{thm}
\begin{proof}
The labels at $su$ have been parametrized in
Lemma~\ref{lem:untwist}. In characteristic $p$ the central
$p$-kernel acts trivially on simple modules. Reduction of an
invariant lattice for $\gamma$ in \eqref{eq:pi} thus computes
the residual central character of the block $c$ of
$\widetilde K$ below $\widehat c$, by Lemma~\ref{lem:centralp}.
For the fusion character this is evaluation on
$\Br_{\widehat u}\overline\Theta_s$ by Lemmas~\ref{lem:central}
and~\ref{lem:special}. The map $\Br_{\widehat u}$ is a unital
homomorphism on the center and preserves $e_\nu$. Composing
with the residue character of $c$ gives the residue character
of the unique block $b$ with $c\Br_{\widehat u}(b)=c$.
All characters in \eqref{eq:membership} therefore reduce
as claimed.

For different $(s,b)$ the resulting maps on $R_k$ are distinct.
In fact Lemma~\ref{lem:separate} gives a tuple supported at $s$
with value $b$ there, since $b$ is supported on $p$-regular
elements. Its two evaluations are one and zero.
All pairs occur already at $u=1$.
To compare the two character conventions, let $e_B$ be the
idempotent indexed by $B$ in the $\lambda$ convention. The
idempotent for the same labels in the $\chi$ convention is
$e_B^\vee$. Hence $\overline\Theta_s(\bar e_B^\vee)
=\bar\Phi_s(\bar e_B)=b$, in agreement with Theorem~\ref{thm:trace}.
\end{proof}

\begin{rem}\label{rem:choices}
Conjugating the representative $s$ transports the twisted
centralizer algebra by conjugating arrows in \eqref{eq:theta}.
For $\omega^0$ this carries the central extension to the new
extension, fixing $A$ and inducing ordinary conjugation in $G$.
The scalar in a composition of transporting arrows disappears
under conjugation. Choices of arrows differ by inner
automorphisms of the centralizer extension. These facts apply
also on restriction to a subgroup containing the elements
and arrows in question. In the untwisted case
Theorem~\ref{thm:blocks} gives Bonnaf\'e's parametrization
of Corollary~\ref{cor:bon}. For a general twist it is the
prime-to-$p$ extension at $s$ that indexes the blocks, while
the $p$-extension at $su$ determines their individual labels.
\end{rem}
\section{Defect groups and the twist spectrum of a double}\label{sec:corr}

\subsection{Defects of subsections}

Let $B=B_G(s,b)$ be as in Theorem~\ref{thm:blocks}.
A defect group $\widetilde D$ of $b$ maps isomorphically
to a subgroup $D\le H$, since $|A|$ is prime to $p$.
Conversely each $p$-subgroup of $H$ lifts uniquely to a
$p$-subgroup of $\widetilde H$ mapping isomorphically onto it.
Indeed the preimage has a Sylow $p$-subgroup of the desired
order, and each of its elements is forced by uniqueness of
the $p$-element lift.

\begin{defn}\label{def:group}
A \emph{defect group of $B$ in $G$} is any $G$-conjugate
of the image $D$ of a defect group of $b$.
\end{defn}

This is exactly the relative defect group of
Definition~\ref{def:defgroup} for the canonical marking. Indeed,
for $Q\le H$ a $p$-subgroup with lift $\widetilde Q$, the quotient
map $\br_Q$ in \eqref{eq:fixed} retains the basis coordinates
$h\in C_H(Q)$ by Remark~\ref{rem:twistedtrace}. Every lift of such
an $h$ centralizes $\widetilde Q$, since conjugation by this lift
fixes the unique $p$-element above each $q\in Q$. No lift of any
other $h$ centralizes $\widetilde Q$. In the identification with
$k\widetilde H e_\nu$ these are exactly the coordinates retained by
$\Br_{\widetilde Q}$. Thus the two maximality tests agree.

The definition uses the given presentation as a twisted double.
Changing a cocycle by a coboundary
identifies the extensions after enlarging their scalar groups,
via rescaling the sections. Enlarging the prime-to-$p$ scalar
group with its tautological character leaves the corresponding
twisted group algebra unchanged. The preceding coordinate test
therefore also proves invariance of the projected defect groups
under these changes.

Recall that $d(c)$ denotes the base-$p$ logarithm of the order
of an ordinary defect group of $c$. The ordinary height of
$\gamma\in\Irr(\widehat c)$ is
$h_{\widehat c}(\gamma)=d(\widehat c)-v(|L_u|/\gamma(1))$.

\begin{thm}\label{thm:formula}
For $i=(su,\pi_{su})$ attached to the subsection
$(\widehat u,c)$ and character $\gamma$ of \eqref{eq:membership},
\begin{equation}\label{eq:subheight}
    d_B=d(b)=\log_p |D|,\qquad
    h_i=d(b)-d(c)+h_{\widehat c}(\gamma).
\end{equation}
The $p$-elements occurring at first coordinates $su$, up to
$H$-conjugacy, are exactly those conjugate into $D$.
\end{thm}
\begin{proof}
We recall the ordinary subsection facts used here.
Any $b$-subsection is contained in a maximal Brauer pair,
and all maximal pairs are conjugate. Every element of a fixed
defect group occurs in a subsection by taking the subpair on
the cyclic subgroup it generates. After choosing a fully
centralized representative in the block fusion system,
the defect group of $c$ is the centralizer of that element
in the defect group of $b$. In particular $d(c)\le d(b)$,
with equality for every subsection if $D$ is abelian.
See \cite[\S1, Lemma~1.29]{SambaleBook}.
Together with Lemma~\ref{lem:centralp} these facts prove
the assertion on first coordinates.

By \eqref{eq:TG} and Lemma~\ref{lem:centralp},
\[
 \delta_i=v(|K|/\gamma(1))
       =v(|L_u|/\gamma(1))-v(|Z|)
       =d(c)-h_{\widehat c}(\gamma)\le d(b).
\]
At $s$ the values are the defects of the ordinary characters
of $b$, among which there is a character of height zero.
This proves \eqref{eq:subheight}.
\end{proof}

\subsection{A Brauer correspondence for doubles}

For a fixed subgroup $D\le G$ of $p$-power order write
$\mathcal B_D(G,\omega)$ for the geometric blocks having $D$
as a defect group in $G$. Write $N_D=N_G(D)$ in the next theorem.

\begin{thm}[Normalizer correspondence for a twisted double]\label{thm:correspond}
There is a bijection
\[
          \mathcal B_D(G,\omega)
               \ \longrightarrow\
          \mathcal B_D(N_D,\omega|_{N_D}).
\]
For a representative $(s,b)$ chosen with defect group over $D$,
it sends $B_G(s,b)$ to $B_{N_D}(s,b_N)$, where $b_N$ is the
ordinary Brauer correspondent of $b$ in
$N_{\widetilde H}(\widetilde D)$. It preserves the defect
and the common prime-to-$p$ part of the twist.
\end{thm}
\begin{proof}
A block on the left amounts to a $G$-orbit of triples
$(s,b,D')$ with $D'$ conjugate to $D$ and the lift of $D'$
a defect group of $b$. Indeed the choices of a defect group
for fixed $(s,b)$ are conjugate under $H$. Taking $D'=D$
leaves the action of $N_D$. Necessarily $s\in C_G(D)$.

For the projection $\tau:\widetilde H\to H$, uniqueness of lifts gives
\[
      N_{\widetilde H}(\widetilde D)
        =\tau^{-1}(N_H(D))=\tau^{-1}(C_{N_D}(s)).
\]
This is exactly the extension at $s$ defined by the restricted
cocycle. Brauer's first main theorem gives the bijection between
ordinary blocks of these groups with the specified defect group.
It preserves the $\nu$-part, since $e_\nu$ survives the Brauer
map at $\widetilde D$. The construction is equivariant for
transport of triples, by Remark~\ref{rem:choices} and the
description of the ordinary correspondence by the Brauer map.
Conversely a triple in $N_D$ with the given defect group has
$s\in C_{N_D}(D)=C_G(D)$, so the same argument applies in reverse.
Passing to orbits gives the bijection. The equality of Brauer
images at $\widetilde D$ is precisely the fixed-coordinate
condition in Theorem~\ref{thm:norm}, so the bijection coincides
with the relative correspondence.

For the last assertion, at $s$ the element $[s]_{s,0}$ is central
of prime-to-$p$ order in $\widetilde H$. The scalar by which it
acts on a character of $b$ is the prime-to-$p$ part of the twist
by \eqref{eq:pis}. Its central spectral idempotents are preserved
by the Brauer map at $\widetilde D$. Thus the scalar is unchanged
in the correspondent, and Theorem~\ref{thm:integral} applies
throughout both blocks.
\end{proof}

\subsection{The local twist spectrum}

For $x\in G$ set
\begin{equation}\label{eq:Xi}
             \Xi_x=\prod_{j=0}^{|x|-1}\omega(x,x^j,x).
\end{equation}
This evaluates the restriction class on the cyclic subgroup.
It is unchanged by a coboundary by telescoping. Recall that for
a generator $x$ of a cyclic group of order $m$ the representatives
$\omega(x^i,x^j,x^k)=\zeta_m^{\,t i\lfloor(j+k)/m\rfloor}$
for $0\le i,j,k<m$ give $\Xi_x=\zeta_m^t$.
These cocycles are distinct in cohomology by this formula
and exhaust $H^3(C_m,\C^\times)\simeq\mu_m$ by the periodic
resolution. In particular $\Xi_x$ has order dividing $|x|$.

Let $B_D$ be the block of $\M(D,\omega|_D)$, unique
by Theorem~\ref{thm:blocks} since $D$ is a $p$-group. Denote the
$p$-part of the twist of a label $i$ by $\theta_{i,p}$.
For a $p$-power root of unity $z$ set
\[
       m_B(z)=\min\{h_i:i\in B,\ \theta_{i,p}=z\},
       \qquad \min\varnothing=+\infty.
\]
\begin{cor}\label{cor:leastD}
For $B=B_G(s,b)$ one has $m_B(z)=m_{B_D}(z)$.
For each $u\in D$ this still holds upon retaining the sector
$(su)^G$ on the left and the labels with first coordinate in
$u^H\cap D$ on the right, where $H=C_G(s)$.
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:leastreduction} with $P=D$.
The restriction class on $\langle s\rangle\times D$ is the product
of the inflations of the two restrictions. Indeed on each primary
part restriction to the corresponding direct factor is injective
by transfer and has inflation as a section. The resulting double
is the product of the two doubles, with the same group degrees.
For the cyclic $p'$-factor the blocks are singletons of defect
zero with $p'$-twists, by \eqref{eq:TG} and \eqref{eq:Xi}.
The block in Theorem~\ref{thm:leastreduction} therefore consists
of a single label at $s$ in that factor times $B_D$, with the
heights and $p$-parts of the twists of $B_D$.
Two elements $su,sv$ are $G$-conjugate precisely when $u,v$
are $H$-conjugate, by uniqueness of primary decomposition.
This proves both assertions.
\end{proof}

The preceding minimum calculation has the following ordinary
form. For a central $p$-subgroup $W$ of a finite $p$-group $P$
and $\eta\in\Irr(W)$ put
\[
     a(P,\eta)=\min_{\rho\in\Irr(P\mid\eta)}v_p(\rho(1)).
\]

\begin{lem}\label{lem:mincentral}
Let $e$ be a block of a finite group $L$ with defect group $P$
and $W$ a central $p$-subgroup of $L$. For any $\eta\in\Irr(W)$,
\[
        \min_{\chi\in\Irr(e\mid\eta)}h_e(\chi)=a(P,\eta).
\]
\end{lem}
\begin{proof}
The lifted block idempotent $e=\sum_{t\in L}e_t t$ is supported
on $p'$-elements. Indeed $|L|e_t$ is the value of the projective
character of $\Ocal Le$ at $t^{-1}$. Restricting to
$\langle t\rangle$, each eigenspace of the $p'$-part is free
over the group algebra of the $p$-part, so the trace vanishes
for $p\mid |t|$.

Apply Lemma~\ref{lem:packetminimum} with trivial multiplier,
$s=1$, $R=W$ and $\eta_0=\eta$. For $Q\ge W$, a unit coefficient
at some $t\in C_L(Q)$ exists exactly when $\Br_Q(\bar e)\ne0$. Up to conjugation such $Q$ are precisely the
groups between $W$ and $P$. Thus the maximal order $q$ with the
extension condition is the same as for the unique block of $P$
itself. Subtracting \eqref{eq:packetmax} from $\log_p |P|$
in each case gives the result.
\end{proof}

For minimum zero this is the central case of Murai's extension
criterion \cite[Theorem~4.4]{Murai}, see also
\cite[Lemmas~3--4]{KL}. A height-zero character over $\eta$
exists exactly when $\eta$ extends to $P$. The upper bound
also follows from \cite[Lemma~4.3]{Murai} by taking a subgroup
of order $q$ as above.

The group exponent formula in \cite[Theorem~9.2]{NSexp}
is a global counterpart of the following block statement.

\begin{thm}[Twist spectrum and subsection minima]\label{thm:twists}
The set of $p$-parts of the twists of $B_G(s,b)$ is
\begin{equation}\label{eq:spectrum}
            \bigcup_{u\in D}\{z\in\C:z^{|u|}=\Xi_u\}.
\end{equation}
At any fixed subsection $(\widehat u,c)$ all the roots indicated by
$u$ occur, with the least heights given by \eqref{eq:minsub} below.
The correspondence of Theorem~\ref{thm:correspond} preserves the
set of twists and the least height at each twist.
The projective order of $T_p$ on $B$ is
\begin{equation}\label{eq:orderB}
               p^{b_B}=\max_{u\in D}|u|\ord(\Xi_u).
\end{equation}
For $\omega=1$ this is the exponent of $D$.
\end{thm}
\begin{proof}
Let $g=su$, $m=|s|$, $q=|u|$. On $\langle g\rangle$
the $p$-primary part of the cohomology class is inflated from
$\langle u\rangle$ by transfer and the direct product structure.
Using such a representative in \eqref{eq:Xi} gives
$(\Xi_g)_p=\Xi_u^m$. The element $w=(1,[g]_{s,0})\in L_u$
is central. Indeed $[g]_{s,0}$ differs by an element of $A$
from $[s]_{s,0}\widehat u$, central in $\widetilde K$,
and $\alpha_g^p(g,h)=\alpha_g^p(h,g)$ for $h\in K$.
The $p$-part $w_p$ maps to $\widehat u$ in $\widetilde K$,
and its scalar on $\gamma$ is $\theta_{i,p}$ by \eqref{eq:pi},
since $c_u(g)$ has $p'$-order. Forgetting the $A$-coordinate
sends $w$ to $[g]_{g,p}$, whose $mq$-th power is $(\Xi_g)_p$
by \eqref{eq:alpha}. Hence $w_p^q=\Xi_u$ in $Z$,
as raising to $m$ is an automorphism on $Z$.
The characters of $W=Z\langle w_p\rangle$ extending $\lambda$
are therefore exactly the $\eta_z$ with $\eta_z(w_p)=z$,
$z^q=\Xi_u$.

If $\widetilde U$ is a defect group of $c$ projecting to $U$,
let $P_U$ be its preimage in $L_u$. This is a defect group of
$\widehat c$ by Lemma~\ref{lem:centralp}. All characters of $\widehat c$
lie over $\nu$ on $A$, since $e_\nu$ survives both the Brauer map
and the quotient by $Z$. Thus Lemma~\ref{lem:mincentral} with
\eqref{eq:subheight} gives the minimum at $z$ in this subsection as
\begin{equation}\label{eq:minsub}
                    d_B-d(c)+a(P_U,\eta_z).
\end{equation}
In particular every indicated root occurs. Theorem~\ref{thm:formula}
now gives \eqref{eq:spectrum}. The spectrum contains $1$ from $u=1$,
so the projective and ordinary orders coincide. The largest order
among the $q$ roots is $q\ord(\Xi_u)$, giving \eqref{eq:orderB}.
For the correspondence use Corollary~\ref{cor:leastD} and the
common prime-to-$p$ part of the twist.
\end{proof}

\section{Height zero and the alternating form}\label{sec:zero}

For a commuting triple define
\begin{equation}\label{eq:Alt}
 \Alt_\omega(u,h,k)=\frac{\alpha_u(h,k)}{\alpha_u(k,h)}
   =\frac{\omega(u,h,k)\omega(h,k,u)\omega(k,u,h)}
          {\omega(h,u,k)\omega(u,k,h)\omega(k,h,u)} .
\end{equation}
On an abelian subgroup this is an alternating tricharacter.
Indeed for fixed $u$ it is a commutator in a central extension
of an abelian group, hence a bicharacter in $h,k$.
Cyclic symmetry gives multiplicativity also in $u$, and the
display shows alternation. A coboundary has trivial alternating
form. In particular this invariant vanishes on every subgroup
generated by two commuting elements, in the sense that its
value is identically one there.

\begin{thm}[Height zero for twisted doubles]\label{thm:heightzero}
Let $D$ be a defect group of $B_G(s,b)$ in $G$. The following
are equivalent.
\begin{enumerate}
\item Every label of $B_G(s,b)$ has height zero.
\item The group $D$ is abelian and $\Alt_\omega|_{D^3}=1$.
\end{enumerate}
In particular the height-zero property is preserved in both
directions by the normalizer correspondence.

More precisely, suppose $D$ is abelian and take a subsection with
$\widehat u$ in a defect group of $c$ projecting onto $D$, after
conjugation. Put
\[
 R_u=\{h\in D:\Alt_\omega(u,h,k)=1\text{ for every }k\in D\}.
\]
At each $z^{|u|}=\Xi_u$, the least height among its labels
with $\theta_{i,p}=z$ equals $\tfrac12\log_p[D:R_u]$.
\end{thm}
\begin{proof}
If all labels have height zero, those at $s$ show that all
ordinary characters of $b$ have height zero. Hence $D$ is abelian
by Brauer's height zero theorem \cite{KM,BHZ}.

Now assume $D$ is abelian. Every subsection is major and
may be conjugated as stated, by the subsection facts used in
Theorem~\ref{thm:formula}. For $U=D$ the commutator
of lifts of $h,k\in D$ to $P_D$ is
\[
     \frac{\alpha_{su}^p(h,k)}{\alpha_{su}^p(k,h)}
       =\Alt_{\omega^p}(su,h,k)=\Alt_\omega(u,h,k),
\]
since $s$ centralizes $D$ and has $p'$-order, and a tricharacter
of $D$ has $p$-power values. Over the
faithful character $\lambda$ the group algebra of $P_D$
becomes the twisted group algebra of $D$ for the restriction of $\alpha_{su}^p$. Its center has basis the elements
indexed by $R_u$, by commutation with the group basis.
By cosets it is free of rank $[D:R_u]$ over this center.
Each simple matrix summand therefore has dimension $[D:R_u]$,
so every irreducible character over $\lambda$ has degree
$\sqrt{[D:R_u]}$. Equation~\eqref{eq:minsub} gives the claimed
minimum, also after specifying $z$.

Every $u\in D$ occurs with this defect group by the subsection
facts in Theorem~\ref{thm:formula}. Thus all heights
zero force $R_u=D$ for all $u$. Conversely, if this holds,
each $P_D$ is abelian by the commutator formula. Brauer's height
zero theorem applied to $\widehat c$ and \eqref{eq:subheight}
give height zero for every label. The normalizer correspondence
keeps $D$ and the restriction of $\omega$ to $D$.
\end{proof}

This also follows at the level of the equivalence from the
projective height zero criterion proposed by Malle and
Navarro~\cite{MN} and reduced by Sambale~\cite[Theorem~3]{SambaleHZ}
to the ordinary theorem \cite{KM,BHZ}. Indeed for abelian $D$ that criterion asks
whether $\lambda$ extends to $P_D$, equivalently whether $P_D$
is abelian, since $P_D/Z$ is abelian and $\lambda$ is faithful.

\begin{cor}\label{cor:abelian}
For the ordinary double a block has all heights zero if and
only if its defect group is abelian. This equivalence holds
also for twists of order prime to $p$ in cohomology, and for
blocks whose defect groups can be generated by at most two
elements.
\end{cor}

\begin{cor}[Height zero and maximal rank]\label{cor:doublemass}
For a block $B=B_G(s,b)$ with defect group $D$ one has
\[
             |B|\ \le\ \sum_{i\in B} p^{2h_i}\ \le\ |D|^2 .
\]
The outer terms agree precisely when $\mu(B)=1$, $D$ is abelian
and $\Alt_\omega|_{D^3}=1$. If $G$ is a $p$-group, the first
condition is automatic.
\end{cor}
\begin{proof}
Apply Theorem~\ref{thm:bound} with \eqref{eq:subheight}. Equality
on the left means that all heights vanish, so the assertion
follows from Theorem~\ref{thm:heightzero}. For a $p$-group there
is one block with $D=G$. Each simple dimension $d_i$ is a power
of $p$, since the projective representations can be realized on
central $p$-extensions after replacing $\omega$ by a cohomologous
$p$-power valued cocycle. Thus $p^{h_i}=d_i$ and the sum is the
global dimension $|G|^2$.
\end{proof}

For comparison, the six-element block of the untwisted double of
$S_3$ at $3$ in Section~\ref{sec:group} has all heights zero but
$|D|^2=9$. In this example $\mu(B)=2/3$.

The following example shows why the alternating form in
Theorem~\ref{thm:heightzero} is needed even for an elementary
abelian group.

\begin{ex}\label{ex:three}
Take $G=\FF_p^3$ additively and
$\omega(x,y,z)=\zeta_p^{\,x_1 y_2 z_3}$. Trilinearity gives the
cocycle identity and \eqref{eq:Alt} gives
$\Alt_\omega(u,h,k)=\zeta_p^{\det(u,h,k)}$ with the vectors
as rows. There is just one block, of defect three, by
Theorem~\ref{thm:blocks}. At $u=0$ there are $p^3$ labels of
height zero. At any $u\ne0$ the alternating bicharacter has
radical $\langle u\rangle$. The center of the twisted group
algebra has the basis indexed by that radical, by commutation
with the group basis. The algebra is free of rank $p^2$ over
its center, by cosets. Its $p$ simple summands are thus each
of dimension $p^2$. There are $p$ labels of degree $p$ at each
nonzero $u$, all of height one. In particular for $p=2$
the block has eight labels of height zero and fourteen of
height one.
\end{ex}
\section{Generalized decomposition and contributions}
\label{sec:contributions}

We refine the rectangles of \eqref{eq:untwistedcross} by separating the
individual blocks in the Brauer image at $u$. The row sets are
determined by \eqref{eq:membership}. We retain
the notation of Theorem~\ref{thm:blocks} and use $M^\dagger$
for conjugate transpose. Fix a subsection $(\widehat u,c)$
of $b$ and write $C_c$ for the Cartan matrix of $c$.

Let $Q_{u,c}$ be the generalized decomposition matrix of $b$
at this subsection. Its rows are indexed by $\chi\in\Irr(b)$
and its columns by $\phi\in\IBr(c)$. In the expansion of
$\chi(\widehat u\,z)$ on $z\in\widetilde K_{\ppr}$ it gives
the coefficients of the Brauer characters in $c$. Let
$D_{c,\lambda}$ be the ordinary decomposition matrix of
$\widehat c$ restricted to rows $\gamma\in\Irr(\widehat c\mid\lambda)$.
Its columns are also indexed by $\IBr(c)$, since the central
$p$-kernel acts trivially on simple modules in characteristic
$p$. Finally put
\[
     A_{u,c}=
     \left((s_p)_{(su,\pi_{su}(\gamma)),(s,\pi_s(\chi))}\right)_{
             \gamma\in\Irr(\widehat c\mid\lambda),\ \chi\in\Irr(b)} ,
\]
using \eqref{eq:pi} and \eqref{eq:pis} for the two label sets.

\begin{thm}[Contribution formula]\label{thm:rectangles}
With these choices one has
\begin{align}
       A_{u,c}&=D_{c,\lambda} C_c^{-1}Q_{u,c}^\dagger,
          & A_{u,c}^\dagger D_{c,\lambda}&=Q_{u,c},\label{eq:factor}\\
       A_{u,c}^\dagger A_{u,c}
           &=Q_{u,c} C_c^{-1}Q_{u,c}^\dagger,
          & A_{u,c} A_{u,c}^\dagger
           &=D_{c,\lambda} C_c^{-1}D_{c,\lambda}^{\mathsf t}.
                                                        \label{eq:gram}
\end{align}
Both Gram matrices are orthogonal projections of rank
$|\IBr(c)|$. In particular $p^{d(c)}A_{u,c}^\dagger A_{u,c}$
is Brauer's contribution matrix of the subsection, with the
normalization of \cite[Proposition~1.31]{SambaleBook}.
\end{thm}

This extracts the contribution from $s_p$ once the rows and
columns are marked. Recovering the generalized decomposition
numbers by \eqref{eq:factor} additionally uses the ordinary
decomposition matrix on the indicated central character.
We prove the assertions in three steps.

\subsection{Local exchange with phases}

In the character model of Section~\ref{sec:twist} the two generators act by
\begin{equation}\label{eq:pull}
 \begin{split}
    (SF)(x,y)&=\alpha_y(x,x^{-1})^{-1}F(y,x^{-1}),\\
    (TF)(x,y)&=\alpha_x(x,y)F(x,xy).
 \end{split}
\end{equation}
Indeed projective representations can be made unitary by
passing to an ordinary central extension. Thus on a character
$F_V$ the first formula gives $\overline{F_V(y,x)}$, as
required by \eqref{eq:SG}. To see that it lies in the
character space, use \eqref{eq:theta} to transport the pair
by conjugation. The scalar for the swapped pair is the
inverse of the original one. Alternatively at fixed $x$ the
centrality calculation of Lemma~\ref{lem:central} shows that
$\overline{F_V(y,x)}$ is an $\alpha_x$-projective class
function of $y$. Such functions are spanned by projective
characters by ordinary character theory of the extension.
The second formula follows from the scalar action of $[x]_x$.
Composing the operators in \eqref{eq:pull} evaluates a
function at the transformed pair, times a root of unity
depending only on the restriction of $\omega$ to the
subgroup generated by the pair and on the word in $S,T$.

For $y\in K_{\ppr}$ let $y^\sharp\in L_u$ be the unique
prime-to-$p$ lift of $[y]_{s,0}\in\widetilde K$.
Write $F_{su,\gamma}$ and $F_{s,\chi}$ for the functions
corresponding to the parametrizations above.

\begin{lem}\label{lem:phases}
At $(su,y)$ with $y\in K_{\ppr}$ one has
\begin{align}
 F_{su,\gamma}(su,y)
   &= r_y(su)c_u(y)^{-1}\gamma(y^\sharp),\label{eq:phase1}\\
 (s_pF_{s,\chi})(su,y)
   &= r_y(su)c_u(y)^{-1}\chi(\widehat u^{-1}[y]_{s,0}).
                                                      \label{eq:phase2}
\end{align}
The second function vanishes at $(su,y)$ for $y\in K$
which is not $p$-regular.
\end{lem}
\begin{proof}
Equation~\eqref{eq:phase1} is \eqref{eq:pi} since
$(1,[y]_{s,0})=r_y(su)y^\sharp$.
Choose a word for $s_p$ which is $\mathsf s$ at the $p$-part
and the identity at the prime-to-$p$ part of a common multiple
of the levels and exponents in use. We may include the levels
of all the restricted doubles below. This is possible by
surjectivity of reduction for $\SL_2(\Z)$ and does not change
the given operator. Regardless of phases, the transformation
of the pair is that of \eqref{eq:swap}. Thus a nontrivial
$p$-part of $y$ precludes support at the class of $s$.
For $y$ $p$-regular the value to be multiplied by the word's phase
is $F_{s,\chi}(s,u^{-1}y)$.

It suffices to compute the phase on the abelian group
$J=\langle su,y\rangle=\langle u\rangle\times\langle s,y\rangle$.
First take a cocycle on $J$ for which the prime-to-$p$ factor
is inflated from $\langle s,y\rangle$ and the $p$-factor
from $\langle u\rangle$. Then $c_u(y)=r_y(su)=1$.
The double on $J$ is the product of the two doubles, whose
levels have relatively prime supports. Indeed for a group
of prime-to-$p$ order with prime-to-$p$ cocycle all twists
have order prime to $p$ by \eqref{eq:Xi}, and similarly for
a $p$-group and a $p$-power cocycle. The word acts as the
identity on the first factor and as $S$ on the second.
At $(u,1)$ the latter phase is one by \eqref{eq:pull}.
This computation determines the word's scalar on the pair.
Indeed, on a two-generator abelian group the alternating form is
trivial. Each relevant twisted group algebra is therefore commutative
and its irreducible characters are nonzero on every group basis element.
In the split presentation $r_s(u^{-1}y)=1$ and
$[u^{-1}y]_{s,0}=\widehat u^{-1}[y]_{s,0}$. This proves
\eqref{eq:phase2} in that presentation.

We give the change of cocycle calculation to keep track of
both scalars. Each part of the restriction to $J$ is cohomologous
to an inflation as above, with coefficients in its own scalar
group. Indeed cohomology in positive degree of the complementary
factor with these coefficients vanishes by averaging. For
$\omega'=\omega\,\partial\beta$ with a normalized cochain put
\[
       d_x(y)=\beta(y,x)/\beta(x,y)=d_x^0(y)d_x^p(y)
                    \qquad(x,y\in J).
\]
Then $\alpha'_x=\alpha_x\partial d_x$ and
$[y]'_x\mapsto d_x(y)[y]_x$. The functions change by
$F'(x,y)=d_x(y)F(x,y)$, and substitution in \eqref{eq:pull}
conjugates both operators by this diagonal change.
Uniqueness of the coprime lifts in \eqref{eq:c} and
\eqref{eq:r} gives
\[
 c'_u(y)=\frac{d_y^0(su)}{d_y^0(s)}c_u(y),\qquad
 r'_y(su)=d_{su}^p(y)r_y(su).
\]
The character value on $\widehat u^{-1}[y]_{s,0}$ changes by
$d_s^0(y)$. Since $d_y^0(s)d_s^0(y)=1$, the right hand side
of \eqref{eq:phase2} changes by exactly $d_{su}(y)$.
All these calculations concern only the indicated elements
of $J$ and the restricted character. No extension of the
cochain from $J$ to $G$ is needed.
\end{proof}

\subsection{A Cartan identity on one central character}

\begin{lem}\label{lem:cartan}
In the notation above, $D_{c,\lambda}^{\mathsf t}D_{c,\lambda}=C_c$.
\end{lem}
\begin{proof}
Choose primitive idempotents $e_i$ of $\Ocal L_u\widehat c$
for the indecomposable projectives, one per simple module.
Their images modulo $\p$ and $z-1$ for $z\in Z$
give the corresponding idempotents for $k\widetilde K c$,
by lifting across the radical. The corner
$e_i\Ocal L_u e_j$ is a direct summand of a free $\Ocal Z$-module,
hence is free. Its rank is the dimension of its residual
fiber, namely $(C_c)_{ij}$. The same rank is the dimension
of its characteristic-zero fiber at $\lambda$.
In the split semisimple algebra that dimension is
$\sum_\gamma d_{\gamma i}d_{\gamma j}$ over the characters
of $\widehat c$ above $\lambda$, by Brauer reciprocity.
\end{proof}

\subsection{Proof of the contribution formula}

\begin{proof}[Proof of Theorem~\ref{thm:rectangles}]
By \eqref{eq:inner} and Lemma~\ref{lem:phases}, the common
phase cancels, giving
\[
   (A_{u,c})_{\gamma\chi}
      =\frac1{|K|}\sum_{y\in K_{\ppr}}
          \overline{\gamma(y^\sharp)}
                          \chi(\widehat u^{-1}[y]_{s,0}).
\]
We can replace $[y]_{s,0}$ by all its translates by $A$,
using their unique prime-to-$p$ lifts for the first factor.
Both characters lie over $\nu$, so the two scalar changes
cancel. The result is the inner product on the $p$-regular
set of $\widetilde K$ with measure $1/|\widetilde K|$.

Expand the first character on this set using $D_{c,\lambda}$.
For the second, the coefficients on $\IBr(c)$ are the
complex conjugates of those in $Q_{u,c}$, by applying
complex conjugation to the expansion at $\widehat u\,z^{-1}$.
Brauer characters of different blocks are orthogonal for
this inner product and the Gram matrix within $c$ is $C_c^{-1}$.
Indeed the projective characters are dual to the irreducible
Brauer characters for this product, and their expansions have
coefficient matrix $C_c$. This proves the first formula of
\eqref{eq:factor}. The second follows by Lemma~\ref{lem:cartan}.

For completeness $Q_{u,c}^\dagger Q_{u,c}=C_c$ by ordinary
generalized column orthogonality. To see the normalization,
restriction of an ordinary class function $f$ to
$z\mapsto f(\widehat u\,z)$ on the regular set of
$\widetilde K$ is a coisometry. Its adjoint extends by
conjugation to the $\widehat u$-section of $\widetilde H$
and by zero elsewhere, an isometry by comparison of
centralizers. The coefficient functionals in the Brauer
character expansion are pairing with the projective
characters, which have Gram matrix $C_c$. Brauer's second
main theorem ensures that only the rows in $b$ occur
for these columns. This gives the stated orthogonality.
Multiplication in \eqref{eq:factor} now gives \eqref{eq:gram}
and the claims about projections.
\end{proof}

\begin{cor}\label{cor:decomposition}
Fix $(s,b)$ and choose representatives of its subsections.
On the coordinate space indexed by $\Irr(b)$ the matrices
$A_{u,c}^\dagger A_{u,c}$ are pairwise orthogonal projections
with sum the identity. In particular
\[
              |\Irr(b)|=\sum_{(\widehat u,c)}|\IBr(c)|.
\]
\end{cor}
\begin{proof}
The rectangles exhaust the columns at $s$ in the block by
Theorem~\ref{thm:blocks} and Corollary~\ref{cor:graph}.
Unitarity gives the sum. Orthogonal projections whose sum
is the identity have pairwise orthogonal images, by testing
the sum on a vector in one image. Take traces.
\end{proof}

The numerical identity is Brauer's ordinary subsection formula
\cite[Theorem~1.30]{SambaleBook}. Here the summands are realized
as the ranks of disjoint row rectangles of a single local
matrix of the twisted double.

\section{Examples and limits of the group analogy}\label{sec:limits}

The order of the local twist, the exponent of a defect group and the
least Frobenius power annihilating the radical can differ. We first
compare these numbers for a cyclic group. We then give a pointed
counterpart of Counterexample~\ref{ex:dual}, allowing a cocycle on one
side.

\subsection{A cyclic double}

Let $G=C_p$ written additively with representatives
$0,\ldots,p-1$ and
\[
             \omega(x,y,z)=\zeta_p^{\,x\lfloor(y+z)/p\rfloor}.
\]
There is one block of defect one and all heights are zero.
Theorem~\ref{thm:twists} gives local twist order $p^2$.
In fact all simples are invertible and may be written
$(x,j)$ with projective character at $x$ given by
\[
             y\longmapsto \zeta_{p^2}^{xy}\zeta_p^{jy},
             \qquad \zeta_{p^2}^p=\zeta_p .
\]
Substitution in \eqref{eq:alpha} gives the required factor
set. By \eqref{eq:tensor} multiplication is
\[
       (x,i)(y,j)=
       \left(x+y\bmod p,\ i+j+2\lfloor(x+y)/p\rfloor\bmod p\right).
\]
One carry comes from replacing $x+y$ by its representative
and the other from the coproduct. Thus $(1,0)^p=(0,2)$.
For odd $p$ the group of labels is $C_{p^2}$ and the least
Frobenius power killing the radical is $p^2$. The case $p=3$ realizes the metric group of
Counterexample~\ref{ex:nine}, since the twist of the generator is
$\zeta_9$. For $p=2$ the group is $C_2\times C_2$ and the least such power is
two, although the twist order is four. This gives both equality
and strict inequality in the Frobenius bound of
Corollary~\ref{cor:nilpotence}.

\subsection{Dependence on the presentation}

The defect group in Definition~\ref{def:group} can depend on
the realization as a double, even when the cocycle is trivial
in one realization. We give an elementary example of the type of Morita equivalence studied in~\cite{Uribe}. Let
$G=C_{p^2}$ and identify $C_{p^2}/pC_{p^2}$ and $pC_{p^2}$
with $C_p$. The untwisted double is pointed with group of
labels $C_{p^2}^2$ and twist
\[
                             q(a,b)=\zeta_{p^2}^{ab}.
\]
On $G'=C_p^2$ consider the cocycle
\[
      \omega'(x,y,z)=\zeta_p^{\,x_1\lfloor(y_2+z_2)/p\rfloor}.
\]
It is a cocycle by the carry identity for addition modulo $p$.
At $x$ the projective characters are
\[
        y\longmapsto
        \zeta_{p^2}^{x_1 y_2}\zeta_p^{i_1 y_1+i_2 y_2}.
\]
As in the cyclic example, the new character indices in the
product of $(x,i)$ and $(y,j)$ are
\[
       \left(i_1+j_1+\lfloor(x_2+y_2)/p\rfloor,\quad
             i_2+j_2+\lfloor(x_1+y_1)/p\rfloor\right)\bmod p .
\]
Consequently
\[
       (x,i)\longmapsto
             (a,b)=(x_1+p i_2,\ x_2+p i_1)
\]
identifies the group of labels with $C_{p^2}^2$. The twist
at $(x,i)$ is
$\zeta_{p^2}^{x_1x_2}\zeta_p^{i_1x_1+i_2x_2}=q(a,b)$.
By the classification of pointed braided fusion categories
by metric groups \cite[Proposition~2.41 and \S2.11.5]{DGNO}, the two pointed modular
categories with their canonical positive spherical structures
are equivalent. Each has a single block. Its defect group
in the first presentation is $C_{p^2}$ and in the second
is $C_p^2$. Thus even the equivalence class of the modular
category cannot select a group agreeing with
Definition~\ref{def:group} for all presentations.

\section{Height-zero counting and the Alperin--McKay conjecture}\label{sec:count}

We return to an arbitrary marking. Theorem~\ref{thm:heightzero}
characterizes the blocks of a twisted double in which every height
vanishes. Here the question is how many height-zero labels of each
sector and twist occur in two corresponding blocks. Write $\Irr_0(f)$
for the set of ordinary irreducible characters of height zero in a
finite group block $f$.

\begin{thm}[Reduction to Alperin--McKay]\label{thm:count}
Fix a prime $p$. Conjecture~\ref{conj:count} for all marked modular
categories is equivalent to the ordinary Alperin--McKay conjecture
at $p$ for all finite groups, namely
$|\Irr_0(f)|=|\Irr_0(f^\sharp)|$ for every block $f$ and its Brauer
correspondent $f^\sharp$ in the normalizer of a defect group.
In particular, Conjecture~\ref{conj:count} holds at $p=2$ and, for
arbitrary $p$, whenever the marking group is $p$-solvable.

More precisely, under ordinary Alperin--McKay at $p$ the two
multisets agree even in the following stronger form. Retain the
pairs $(GY,\theta_X)$ for all $X=(Y,\pi)$ with
\begin{equation}\label{eq:relativezero}
       v_p(|G_Y|/\dim\pi)=\log_p|P|,
\end{equation}
using the stabilizer in the appropriate marking group on each side
and the original $G$ for the orbit in both cases. Equivalently these
are the labels of height $\varepsilon_B-\Delta_Y$.
\end{thm}

One implication follows already from the untwisted double. In
\eqref{eq:bon} take $s=1$ and an arbitrary block of $G$. The labels
in sector $1$ are precisely its ordinary irreducible characters,
with their ordinary heights. The same holds on the normalizer side
for its Brauer correspondent. Retaining sector $1$ in the multiset
equality gives Alperin--McKay. For the converse we need to keep track
of the central characters that determine the projective representations
and their twists.

\subsection{Central extensions and fixed coordinates}
Let $B,B'$ be corresponding blocks with parameters $(s,b),(s,b')$
and common relative defect group $P$. Put $H=C_G(s)$ and $U=N_G(P)$.
For a simple $Y$ of degree $g=su$, with $u$ a $p$-element of $H$, put
$J=G_Y$. Realize its multiplicity factor set $\alpha$ by a finite
central extension
\[
           1\longrightarrow Z\longrightarrow\widetilde J
           \xrightarrow{\ \tau\ } J\longrightarrow1
\]
with $Z$ a cyclic group of roots of unity and tautological character
$\nu$. Thus representations over $\nu$ afford the required projective
representations. Any lift $\tilde g$ of $g$ is central in $\widetilde J$.
Indeed $g\in Z(J)$ and $\tilde g$ acts by a scalar on each irreducible
over $\nu$ by the proof of Theorem~\ref{thm:sectors}. Its commutators
therefore lie in $\ker\nu=1$. The twist is the scalar of $\tilde g$
times a root of unity depending only on $Y$ and the chosen
intertwiners. The same choices work for subgroups of $J$ containing $g$.

\begin{lem}\label{lem:cover}
Primitive central idempotents of $k^\alpha J$ correspond to blocks
of $\widetilde J$ over $\nu|_{Z_{p'}}$. For a $p$-subgroup $Q\le J$,
let $\widetilde Q$ denote the unique Sylow $p$-subgroup of $\tau^{-1}(Q)$.
On corresponding idempotents, deletion of nonfixed coordinates at $Q$
is nonzero exactly when the ordinary Brauer image at $\widetilde Q$
is nonzero. The lift of the twisted idempotent to $\Ocal^\alpha J$
selects precisely the ordinary characters in the corresponding block
lying over $\nu$.
\end{lem}
\begin{proof}
The inverse image of $Q$ is the direct product of a Sylow $p$-subgroup
and the central $Z_{p'}$, proving uniqueness. Cut $k\widetilde J$ by
the central idempotent $e_{\nu_{p'}}$ for $\nu|_{Z_{p'}}$ and then
impose $z=1$ for $z\in Z_p$. The resulting quotient
\[
      q:k\widetilde J e_{\nu_{p'}}\longrightarrow k^\alpha J
\]
has kernel generated by the central nilpotents $z-1$. The argument
of Lemma~\ref{lem:centralp} gives a bijection on central idempotents.
Over $\Ocal$ impose $z=\nu(z)$ instead. The image of the ordinary
block idempotent lifts the corresponding twisted idempotent and acts
on precisely the indicated characters.

Write $\br_Q^\alpha$ for deletion of the basis coordinates outside
$C_J(Q)$ on $Q$-invariants of the twisted algebra. As in
\eqref{eq:fixed}, a $p$-group stabilizing a basis line acts trivially
on it over $k$. Thus this deletion realizes the Brauer quotient.
For an invariant element $x$ in the domain of $q$ one has
\[
           \br_Q^\alpha(q(x))=q(\Br_{\widetilde Q}(x)).
\]
Indeed over each $Q$-fixed element of $J$, every nontrivial orbit
of lifts contributes zero to the projected coefficient, since all
its terms have the same image with the same coefficient. Elsewhere
no lift is fixed. The ordinary Brauer image remains in the prescribed
$Z_{p'}$-summand, and a nilpotent kernel kills no nonzero idempotent.
\end{proof}

\subsection{Matching the ordinary blocks}
\begin{proof}[Proof of the converse in Theorem~\ref{thm:count}]
For each $Y$, write $E_Y$ for the sum of the ordinary block
idempotents of $k\widetilde J$ corresponding by Lemma~\ref{lem:cover}
to the primitive summands of $\bar e$ in \eqref{eq:packet}. Let $f$
be one such block, with defect group $\widetilde Q$ and image $Q$ in
$J$. Since $Z_p$ is central it lies in $\widetilde Q$. The fixed-coordinate
image of $\bar e$ at $Q$ is nonzero by orthogonality of the summands
and Lemma~\ref{lem:cover}. Thus some unit coefficient $e_t$ has
$Q\le C_J(t)$. Choosing $Q_t$ to contain $Q$ in \eqref{eq:tracefamily}
gives $\langle Q,u\rangle\le\hgrp x P$ for some $x\in H$.

For $\pi\in\Irr(f)$ over $\nu$, the ordinary height formula
\cite[\S1]{BHZ} and $|\widetilde Q|=|Z_p||Q|$ give
\begin{equation}\label{eq:classht}
           v_p(|J|/\dim\pi)=\log_p|Q|-h_f(\pi).
\end{equation}
Thus \eqref{eq:relativezero} is equivalent to
\[
                 |Q|=|P|,\qquad h_f(\pi)=0 .
\]
We may therefore conjugate so that $Q=P$.
Then $u\in P$ and $g\in C_G(P)$.
We compare all $Y$ of degree $su$ with $u\in P$ and $P\le G_Y$,
allowing an empty sum $E_Y$. This also covers the reverse
direction, since the corresponding argument in $U$ has
$P\triangleleft U$.

\emph{Comparison at $P$.}
In $\M_U$ the same $Y$ has stabilizer $J'=N_J(P)$ and we take
$\widetilde J'=\tau^{-1}(J')=N_{\widetilde J}(\widetilde P)$,
using uniqueness of the Sylow subgroup above $P$. Denote the
corresponding sum of block idempotents by $E'_Y$. We claim that
\[
        \Br_{\widetilde P}(E_Y)=\Br_{\widetilde P}(E'_Y)
                \quad\text{in }k\widetilde J'.
\]
First compare their images in $k^\alpha J'$ using
Lemma~\ref{lem:cover}. In \eqref{eq:packet} delete coordinates moved
by $u$ and then take the quotient at $P$. The map $\bar\Psi_Y$
is $P$-equivariant, so proper transfers map to proper transfers.
Since $u\in P$, the surviving input coordinates are exactly the
$P$-fixed ones. They agree for $b,b'$ by Theorem~\ref{thm:norm},
and their degrees centralize $P$. On these coordinates the two partial
traces use identical crossings and intertwiners. This proves equality
after projection. Both ordinary images are central idempotents of
$k\widetilde J'$ in the prescribed $Z_{p'}$-summand, by normalizer
invariance. Uniqueness of central idempotent lifting through the
nilpotent kernel of the restricted quotient proves the claim.

Every constituent on either side surviving at $\widetilde P$ has
defect group $\widetilde P$, by the bound on $|Q|$ proved above in
each ambient group. Brauer's first main theorem
\cite[Thm.~6.7]{First} now matches these constituents bijectively.
Indeed their nonzero images at $\widetilde P$ are the corresponding
block idempotents of $\widetilde J'$.

\emph{Orbit multiplicities.}
After fixing $s$, pairs consisting of $Y$ and a primitive summand of
\eqref{eq:packet} are taken up to $H$-conjugacy. For those of full
relative defect, choosing $P$ reduces this to $N_H(P)$-conjugacy.
Indeed a transporter between two such representatives takes $P$ to
a defect group of the target summand. Conjugacy of defect groups in
the target stabilizer allows us to adjust the transporter to normalize
$P$. This is exactly the orbit convention on the other side, since
$C_U(s)=N_H(P)$. The stabilizer of $Y$ acts by inner conjugation in
its twisted algebra, so no characters at a fixed representative are
further identified. The covers may be chosen on representatives and
transported along their orbits.

\emph{Counting each twist.}
For a matched pair $f,f^\sharp$ put
$Z_0=\langle Z,\tilde g\rangle\le Z(\widetilde J)$ and $A=(Z_0)_p$.
The central character on $(Z_0)_{p'}$ is fixed by the block and
agrees on its correspondent, since the associated central idempotent
is fixed by the Brauer map.

In fact the matched summands have the same least height at
each twist independently of Alperin--McKay.
For an extension to $Z_0$ of the prescribed characters on
$Z$ and $(Z_0)_{p'}$, let $\eta$ be its restriction to $A$.
By Lemma~\ref{lem:mincentral}, \eqref{eq:classht} and
\eqref{eq:clifford} the least label height at this central
character in either summand is
\[
                \varepsilon_B-\Delta_Y+a(\widetilde P,\eta).
\]
Here the character on $Z_0$ is determined by the twist whenever
compatible, since it suffices to prescribe the scalar of $\tilde g$.

Put
\[
   L=\{\eta\in\Irr(A):\eta\text{ extends to a linear character of }
                                      \widetilde P\}.
\]
By \cite[Lemmas~3--4 and the proof of Lemma~4]{KL},
\[
 |\Irr_0(f\mid\eta)|=
 \begin{cases}
       |\Irr_0(f)|/|L|,&\eta\in L,\\
       0,&\eta\notin L.
 \end{cases}
\]
The same formula holds for $f^\sharp$ with the same $L$, since the
defect group is unchanged. Assuming ordinary Alperin--McKay for this
pair makes these counts equal for every $\eta$. Specifying $\nu$
on $Z$ and a scalar on $\tilde g$ amounts to prescribing a character
of $Z_0$ whenever these requirements are compatible. Thus the counts
agree for each twist in the same original orbit $GY$. Summing over the matched pairs
proves the stronger multiset assertion. By
\eqref{eq:releq}--\eqref{eq:resdef} and \eqref{eq:clifford},
the height-zero labels are exactly those retained labels for
which $\Delta_Y=\varepsilon_B$. This condition is identical on
the two sides. Restricting to these labels and recording only
the $G$-sector and twist proves Conjecture~\ref{conj:count}.

At $p=2$ use \cite[Thm.~A]{Ruh}. If $G$ is $p$-solvable then every
stabilizer and each of its cyclic central extensions above is
$p$-solvable, so \cite[Thm.~A]{MR} applies.
\end{proof}

\Needspace{15\baselineskip}
\section{Further questions}\label{sec:questions}
A block carries an integral order, an action of the local modular group
and a height function. Some relations between them can already be
expressed without a marking.

\begin{question}
Let $p^{b_B}$ be the projective order of $T_p|_B$. When is this the
least Frobenius power annihilating the radical of $\bar R_B$?
More generally, which constraints on the heights and the twist
spectrum determine the sequence
$\dim_k\mathrm{Fr}^{\,j}(\bar R_B)$ for $0\le j\le b_B$?
\end{question}
Corollary~\ref{cor:torsfrob} gives a lower bound and answers the
dimension question in terms of $\Gamma_B$ at maximal rank.
The cyclic examples in \mref{sec:limits} show that even then the two
powers of $p$ in the first question can differ. For the sine series,
Corollary~\ref{cor:su-fr} determines both powers and all the ranks.

\begin{question}
Given a modular category with a specified Lagrangian algebra, under
what hypotheses can one decompose its local Weyl matrix into rectangles
whose Gram matrices are orthogonal projections as in
Theorem~\ref{thm:rectangles}? Can such projections be obtained from
the forgetful functor to the category of modules over the algebra?
\end{question}
Proposition~\ref{prop:cut} gives a sufficient condition in terms of
commuting projectors. For a marking, Theorem~\ref{thm:sectors} constructs
the projections associated with $G$-classes of $p$-elements. In a
double the subsection projections refine these by centralizer classes
and block idempotents.

\begin{question}
Which aspects of Theorem~\ref{thm:norm} extend to a chosen realization
as a center without a Tannakian marking? For a marked category, which
invariants of the two completed block orders agree under the
normalizer correspondence?
\end{question}
Even for untwisted doubles, rank, mass and normalized colength may change
(\mref{ex:rankchange}). On the other hand, the sector and twist pairs
have the same minimum heights by Corollary~\ref{cor:top-support}.
Their multiplicities at height zero are the subject of Conjecture~\ref{conj:count}.
For twisted doubles the restriction of the cocycle to cyclic subgroups
controls the twist spectrum, whereas the criterion in
Theorem~\ref{thm:heightzero} also involves commuting triples.

\subsection*{Computational checks}
The \suppguide{computational supplement on GitHub} gives instructions
for reproducing the checks. \href{https://github.com/\supprepo/tree/\supprev/\suppdir/computations}{The scripts} use exact cyclotomic arithmetic in an integral
power basis. No computational assertion is used in a proof.
For $\SU(2)$ at levels $1$ through $30$, for every prime dividing
$2(k+2)$, the script \suppfile{check_modular.py}{\texttt{check\_modular.py}} evaluates the word
\eqref{eq:word} directly. It compares connected components with both
reduced generator values and the residue description in
Theorem~\ref{thm:su}. It checks \suppfile{modular.txt}{278 blocks and 6,539 basis products}.
Valuations are computed by repeated integral division by a cyclotomic
uniformizer. The script \suppfile{check_markings.py}{\texttt{check\_markings.py}} checks the two
branching examples in \mref{sec:condense} and \suppfile{markings.txt}{155 orbits for eleven
quotient markings}. It also compares the sector and twist multisets
in Conjecture~\ref{conj:count} on the \suppdata{blocks.json}{316 blocks} computed by
\suppfile{verify.py}{\texttt{verify.py}} for \suppfile{checks.txt}{ten untwisted doubles and 22 group--prime choices}.
\suppfile{verify.py}{The latter script} compares the word, the commuting-pair action, character
congruences and \eqref{eq:bon}. Figure~\ref{fig:s3} uses its \suppdata{matrices.json}{integer data}. The additional check
\suppfile{check_doubles.py}{\texttt{check\_doubles.py}} recomputes the support components and
compares the recorded defect groups with the heights and twist sets in
Theorems~\ref{thm:twists} and~\ref{thm:heightzero} in the untwisted case.
Of the \suppfile{doubles.txt}{64 blocks of positive defect}, 59 have abelian defect group,
48 have mass one and 46 have maximal rank. \suppguide{These computations} do not
test nontrivial associators.

\Needspace{6\baselineskip}
\subsection*{Acknowledgments}
Dmitri Nikshych observed the contribution matrix in the electric
corner and suggested studying defects and a block correspondence for
modular categories. These questions motivated the present work.

Earlier arguments for centers appear in the
\href{https://hexagonmath.org/2611.00645v3}{rank four paper}
of Jingcheng Dong, Sébastien Palcoux and Arnaud Plessis
and in the papers on
\href{https://hexagonmath.org/2611.00986v3}{rank five},
\href{https://hexagonmath.org/2611.01078v3}{rank six} and
\href{https://hexagonmath.org/2612.01766v1}{rank seven}.
The local integrality theorem and the block graph criterion
already appeared in Sébastien Palcoux's
\href{https://hexagonmath.org/2612.04377v1}{\emph{Grothendieck rings of
complex fusion categories: rank 8}, v1},
\href{https://hexagonmath.org/pdf/2612.04377v1\#page=19}{Theorem~2.1} and
\href{https://hexagonmath.org/pdf/2612.04377v1\#page=20}{Corollary~2.2}.

In \href{https://hexagonmath.org/2612.04377v3}{v3 of that paper},
Sébastien Palcoux and Kai Wang treated special cases of the results
on the vacuum column and inertia
(\href{https://hexagonmath.org/pdf/2612.04377v3\#page=29}{Lemmas~2.5--2.6}),
local multiplication and rotations
(\href{https://hexagonmath.org/pdf/2612.04377v3\#page=1437}{Lemma~373.1} and
\href{https://hexagonmath.org/pdf/2612.04377v3\#page=1439}{Lemmas~373.3--373.5}),
and valuation bounds
(\href{https://hexagonmath.org/pdf/2612.04377v3\#page=1599}{Lemma~433.2}).
The proofs here start from the indicator and congruence theorems.
Earlier material is adapted under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\clearpage
\phantomsection
\end{document}